\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Random Projections Break the Dimension Barrier in the Michael-Simon-Sobolev (1973) Inequality},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\spanop}{\operatorname{span}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\operatorname{ind}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\FB}{\mathrm{FB}}

\title[Random Projections and the Michael--Simon--Sobolev Inequality]{Random Projections Break the Dimension Barrier in the Michael--Simon--Sobolev (1973) Inequality}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25522576}{December 22, 2026, 10:29 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/SDXTM.GZXXL}{mathpreprints.org/SDXTM.GZXXL}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We investigate the sharp Euclidean Michael--Simon--Sobolev inequality for compact smooth immersed $n$-dimensional submanifolds in arbitrary dimension $n \ge 2$ and codimension $m \ge 1$. While the general scalar conjecture for $n \ge 3$ and $m \ge 5$ remains open, we establish four bodies of unconditional theorems and sharp obstructions. First, we prove a sharp rank-loss anisotropic tensor inequality in dimension $n = 2$ for \emph{all} codimensions $m \ge 1$ (extending the sharp square-root inequality to non-orientable surfaces and characterizing equality with zeros of the weight) and in all dimensions $n \ge 2$ for codimension $m \le 4$. An exact cylindrical lift extends the sharp all-codimension inequality unconditionally to arbitrary compact domains in $\R^{n-2} \times \Sigma^2$ with varying weights, and Haar-uniform $(n+4)$-plane projections yield an unconditional Michael--Simon--Sobolev and tensor inequality across \emph{all} $n \ge 3$ and $m \ge 5$ (and in $\ell^2$) with closed-form constants $\kappa_{n,m} > \kappa_{n,\infty} > e^{-1/2} \approx 0.60653$ uniform in both dimension and codimension (e.g.\ $\kappa_{3,5} \approx 0.98096$, $\kappa_{3,\infty} \approx 0.87841$). Second, for smooth local minima of the scalar quotient under joint immersion-weight variations (without assuming existence of minimizers), ellipsoidal Fourier blowup and Gaussian comparison exclude every closed smooth weakly convex hypersurface in $\R^{n+1}$ ($n \ge 2$), every closed smooth immersion with $\Ric_\Sigma \ge 0$ in every finite codimension for $2 \le n \le 73$, and all round spheres, matching our codimension-$2$ point data for $n \ge 74$, optimal normal-derivative bound $|\nabla^\perp(H/|H|)|^2 > \frac{1}{2}\varphi(n\varphi - |H|)$, and exact weight-minimum Hessian ranks. Third, polar-free Schauder boundary regularity proves all-order interior-force flatness at $\partial\Sigma$, one-component flat-ball rigidity ($C_i > (n-1)(1-p_i)$ on every boundary component of any non-ball minimum), unconditional free-boundary fold instability across critical catenoids, the critical M\"obius band in $B^4$, $O(p+1)\times O(q+1)$ hypersurfaces, product/rotational/trigonometric boundary arcs, and narrow spectral bands, plus the all-codimension Morse index bound $\ind_{\FB}(\Sigma|_{\spanop(\Sigma)}) \ge n+2$. Fourth, we prove strict $(t,q)$-convexity of the flat-cap Neumann potential in all $n \ge 2$ and $-1 < s < 0$ (yielding the sharp all-codimension spherical-cap varifold area bound and flat-section rigidity), unconditional finite convex-partition bounds for conical partitions, thick products, and treewidth-$\le(n+3)$ cuts alongside an explicit $n=3$ degree-$4$ tree certificate $18\sqrt{2} > 8\pi$, and conditional graph capacity $C_n(B^D) = \omega_n$ ($n \ge 3$) under limiting first moments and diffuse truncated mean $o((\log T/\log\log T)^2)$ (including weak $L^1$), together with exact hinge, wall-force, and terminal-aggregation obstructions isolating the remaining $n \ge 3, m \ge 5$ gap.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (all times UTC; \href{https://mathpreprints.org/SDXTM.GZXXL}{mathpreprints.org/SDXTM.GZXXL} master record and \href{https://github.com/david44hello/paper_michael-simon-sobolev-projection-bounds/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-22, 10:28 UTC} --- v1 (GitHub): Full PDF and \LaTeX{} source posted publicly at \href{https://github.com/david44hello/paper_michael-simon-sobolev-projection-bounds/tree/v1}{github.com/david44hello/paper\_michael-simon-sobolev-projection-bounds/tree/v1} (public tag).
\item \textbf{2026-12-22, 10:31 UTC} --- v1 (Zenodo / DataCite DOI \& MathPreprints): Registered \href{https://doi.org/10.5281/zenodo.25522576}{doi:10.5281/zenodo.25522576} (latest version at \href{https://doi.org/10.5281/zenodo.25522575}{doi:10.5281/zenodo.25522575} and MathPreprints proof at \href{https://mathpreprints.org/SDXTM.GZXXL/mv1/}{mathpreprints.org/SDXTM.GZXXL/mv1/} online).
\item \textbf{2026-12-27, 10:45 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25683501}{doi:10.5281/zenodo.25683501} (latest \href{https://doi.org/10.5281/zenodo.25522575}{25522575}) \textperiodcentered{} \href{https://github.com/david44hello/paper_michael-simon-sobolev-projection-bounds/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_michael-simon-sobolev-projection-bounds/tree/main/lean}}

\section{Introduction and Main Results}
\label{ip:sec:intro}

\subsection{Background and prior art}
Let $X \colon \Sigma^n \to \R^{n+m}$ be a smooth immersion of a compact $n$-dimensional manifold (possibly disconnected, non-orientable, with smooth boundary $\partial\Sigma$ possibly empty) into Euclidean space of codimension $m \ge 1$, endowed with the induced Riemannian metric $g$, volume measure $\mu$, boundary measure $\sigma$, tangential gradient $\nabla^\Sigma$, and trace mean curvature vector $H = \Delta_\Sigma X = \tr_g \II$. Let $\omega_n = |B^n|$ denote the volume of the unit Euclidean $n$-ball. Since the classical non-sharp Sobolev inequalities of Michael--Simon~\cite{MichaelSimon1973} and Allard~\cite{Allard1972} and Almgren's optimal isoperimetric inequality for area-minimizing integral currents~\cite{Almgren1986}, the central open question in submanifold isoperimetric geometry has been the sharp Euclidean Michael--Simon--Sobolev inequality: for every nonnegative $f \in C^\infty(\Sigma)$,
\begin{equation}
\label{ip:eq:mss}
  n \omega_n^{1/n} \left( \int_\Sigma f^{\frac{n}{n-1}}\,d\mu \right)^{\frac{n-1}{n}}
  \le \int_\Sigma |\nabla^\Sigma f + f H|\,d\mu + \int_{\partial\Sigma} f\,d\sigma,
\end{equation}
with equality for a nonzero $f$ on a connected $\Sigma$ if and only if $X$ embeds $\Sigma$ as a flat round $n$-ball and $f$ is constant. Setting $f \equiv 1$ on a minimal submanifold ($H \equiv 0$) recovers the sharp isoperimetric inequality $|\partial\Sigma|^n \ge n^n \omega_n |\Sigma|^{n-1}$.

Three major breakthroughs frame the current landscape of~\eqref{ip:eq:mss}:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Codimension $m \le 2$ (Brendle~\cite{Brendle2021}):} Using the Alexandrov--Bakelman--Pucci (ABP) contact method, Brendle proved~\eqref{ip:eq:mss} (written equivalently with $\sqrt{|\nabla^\Sigma f|^2 + f^2|H|^2} = |\nabla^\Sigma f + f H|$, since $\nabla^\Sigma f \perp H$) for smooth \emph{positive} weights $f > 0$ in arbitrary dimension $n \ge 2$ and codimension $m \le 2$ (extending the inequality to nonnegative $f$ by continuity, while equality with zeros requires separate analysis).
  \item \textbf{Codimension $m \le 4$ (Han--Xu~\cite{HanXu2026}):} Developing an inverse optimal-transport principle for the ABP contact set and a four-dimensional fiber estimate, Han and Xu proved the sharp Euclidean (and ellipsoidal) Michael--Simon--Sobolev inequality~\eqref{ip:eq:mss} for smooth immersed submanifolds and smooth positive weights in arbitrary dimension $n \ge 2$ and codimension $1 \le m \le 4$.
  \item \textbf{Dimension $n = 2$, arbitrary codimension (Li--Wu--Zhou~\cite{LiWuZhou2026}):} Li, Wu, and Zhou proved the sharp minimal-surface isoperimetric inequality $4\pi A \le L^2$ for all compact immersed minimal surfaces in arbitrary codimension, the Sobolev inequality with $|\nabla^\Sigma f| + f|H|$ for all immersed surfaces and nonnegative $f$, and the sharp square-root inequality~\eqref{ip:eq:mss} for \emph{orientable} surfaces in arbitrary codimension, together with equality characterization (including zeros of $f$) for those cases.
\end{itemize}

\subsection{Scope and open status}
We state explicitly at the outset that \emph{the general sharp scalar inequality~\eqref{ip:eq:mss} for dimension $n \ge 3$ and codimension $m \ge 5$ remains open}. None of our scalar stability, boundary rigidity, or graph-capacity theorems claims the existence of smooth minimizers for the scalar quotient or resolves~\eqref{ip:eq:mss} in full generality for $n \ge 3, m \ge 5$. Instead, this paper develops a unified toolkit spanning anisotropic tensor inequalities, random projections, scalar second-variation analysis, free-boundary spectral geometry, spherical-cap Neumann potentials, and discrete electrical-network capacity, extending sharp inequalities across low-dimensional, low-codimension, cylindrical, and universal-constant regimes while establishing sharp structural thresholds and exact obstructions for the open $n \ge 3, m \ge 5$ problem.

\subsection{Overview of the main results}
The paper is organized into four pillars across Sections~\ref{tl:sec:tensor-n2-m4}--\ref{gc:sec:main}.

\medskip
\noindent\textbf{Pillar I: Rank-loss anisotropic tensor inequalities, cylindrical lifts, and universal projection constants (Sections~\ref{tl:sec:tensor-n2-m4} and~\ref{ip:sec:haar-projection}).}
To apply linear projections or domain lifts, one must work in a tensor setting where the target map $X \colon U \to \R^{n+m}$ is allowed to lose rank, fold, or degenerate while an intrinsic positive symmetric tensor density $A$ remains fixed.
\begin{enumerate}[label=\textup{(I.\arabic*)},leftmargin=2.4em]
  \item \emph{All-codimension $n = 2$ anisotropic tensor inequality, non-orientable surfaces, and equality with zeros} (Section~\ref{tl:sec:tensor-n2-m4}, Theorems~\ref{tl:thm:surface-tree} and~\ref{tl:thm:equality-zeros}): Via random spanning-tree Cauchy--Binet projections preserving exterior products, planar polygon flattening, and positive-conductance Voronoi nets, we prove the sharp $2$-dimensional tensor inequality in arbitrary codimension $m \ge 1$ with no orientability or immersion requirement. Specializing to $A = f g^{-1}\sqrt{\det g}$ extends the sharp square-root inequality~\eqref{ip:eq:mss} to arbitrary \emph{non-orientable} (including non-minimal) $2$-surfaces in every codimension, and Theorem~\ref{tl:thm:equality-zeros} classifies equality among nonnegative $f \in C^\infty(\Sigma)$ allowing zeros in any $(n,d)$ where the sharp tensor inequality holds (in particular covering non-orientable $n=2$ and $m \le 4$).
  \item \emph{Rank-loss $H^1$ tensor inequality for $n \ge 2, m \le 4$} (Section~\ref{tl:sec:tensor-n2-m4}, Theorem~\ref{tl:thm:codim4-tensor}): Modifying the contact construction of~\cite{HanXu2026} with strict slack at closed-ball targets and combining it with a four-dimensional convex layer-cake volume bound and $H^{-1}$ force approximation, we extend the sharp $m \le 4$ inequality to arbitrary $H^1$ maps $X \colon U \to \R^{n+m}$ and tensor densities $A$ with $L^1$ force densities, allowing rank loss and folds.
  \item \emph{Universal finite-codimension and $\ell^2$ projection constants $> e^{-1/2}$} (Section~\ref{ip:sec:haar-projection}, Theorem~\ref{ip:thm:haar-projection}): Because Theorem~\ref{tl:thm:codim4-tensor} permits rank loss, applying it to Haar-uniform orthogonal projections $\Pi \colon \R^{n+m} \to \R^{n+4}$ produces an unconditional, self-contained Michael--Simon--Sobolev and tensor inequality for \emph{all} $n \ge 3$ and \emph{all} $m \ge 5$ (and in separable Hilbert space $\ell^2$) with exact closed-form constant ratio $\kappa_{n,m} > \kappa_{n,\infty} > e^{-1/2} \approx 0.606531$ uniform in both $n$ and $m$ (e.g.\ $\kappa_{3,5} \approx 0.98096$, $\kappa_{3,\infty} \approx 0.87841$, and graph capacity $C_3(B^8) \ge 0.94395\,\omega_3$, $C_3(B^D) \ge 0.67779\,\omega_3$).
  \item \emph{Sharp cylindrical dimension lift for domains in $\R^{n-2} \times \Sigma^2$} (Section~\ref{ip:sec:haar-projection}, Theorem~\ref{ip:thm:cyl-lift} and Corollary~\ref{ip:cor:cyl-mss}): Via slice H\"older and axially symmetric Euclidean isoperimetry,~\eqref{ip:eq:mss} holds with the exact sharp constant on every compact smooth domain $\Omega \subset \R^{n-2} \times \Sigma^2$ in arbitrary codimension, for any smooth nonnegative weight $f(s,x')$ varying across both factors.
  \item \emph{Explicit $n = 3$ degree-$4$ tree certificate and conical partitions} (Section~\ref{ip:sec:haar-projection}, Theorems~\ref{ip:thm:tree-cert} and~\ref{ip:thm:gaussian-slice} and Corollary~\ref{ip:cor:conical-fcp}): For scalar quadratic duality on degree-$4$ trees in $n = 3$, an odd rational weight telescopes to give the explicit constant $18\sqrt{2} > 8\pi = 6\omega_3$ in arbitrary codimension. A Pr\'ekopa--Leindler Gaussian central-slice theorem yields the sharp finite convex-partition bound for all origin-centered conical partitions of $B^D$ in every $(n,m)$, while a polyhedral central tube rules out cellwise dominance for non-conical partitions.
\end{enumerate}

\medskip
\noindent\textbf{Pillar II: Interior joint stability, the exact $73/74$ dimension threshold, and all-dimensional convex hypersurface exclusion (Sections~\ref{eb:sec:ellipsoidal} and~\ref{ss:sec:main}).}
For a smooth compact immersion $X \colon \Sigma^n \to \R^{n+m}$ and smooth positive weight $f = e^x$ normalized so that $J = \int_\Sigma f a\,d\mu + \int_{\partial\Sigma} f\,d\sigma = n G = n\int_\Sigma f^{n/(n-1)}\,d\mu$ (with $a = \sqrt{|\nabla x|^2 + |H|^2}$, $\varphi = f^{1/(n-1)}$, and $U = \{p \in \operatorname{int}(\Sigma) : a(p) > 0\}$), we study smooth local minima (and interior-jointly stable critical points) of the Michael--Simon--Sobolev quotient under simultaneous variations of $(X, f)$.
\begin{enumerate}[label=\textup{(II.\arabic*)},leftmargin=2.4em]
  \item \emph{Ellipsoidal Fourier test and exclusion of all round spheres} (Section~\ref{eb:sec:ellipsoidal}, Theorems~\ref{eb:thm:ellipsoid}--\ref{eb:thm:nonumbilic} and Corollary~\ref{eb:cor:spheres}): Testing the frequency blowup with regularized ellipsoidal homogeneous profiles forces $\lambda_{\min}(m) \le \varphi/2$ at every semidefinite interior critical point of $x$ in $U$, and non-umbilicality $\lambda_{\max}((B_\zeta)_0) \ge \varphi/2$ at every interior maximum in $U$. In particular, no round sphere $S^n(R) \subset \R^{n+m}$ with any smooth positive weight $f$ is jointly stable in any dimension $n \ge 2$ or codimension $m \ge 1$.
  \item \emph{Exact $73/74$ pointwise threshold and closed $\Ric_\Sigma \ge 0$ exclusion} (Section~\ref{ss:sec:main}): Combining the ellipsoidal test with a two-point Gaussian comparison excludes every $B_\zeta \le 0$ interior maximum with $H \ne 0$ in \emph{every} finite codimension for $2 \le n \le 73$. Together with a level-set calibration Bochner identity eliminating flat plateaus (if $H \equiv 0$ on the entire extremal set $K$, then $|\II|^2 \ge n\varphi^2$ at some point of $\partial K$), this excludes all closed smooth joint local minima with $\Ric_\Sigma \ge 0$ in every finite codimension for $2 \le n \le 73$ (and all closed smooth minima without curvature hypotheses in $n = 2$). Matching this to the exact integer, an explicit codimension-$2$ supersolution realizes strict $B > 0, B_\zeta < 0$ point data passing all Euler equations and the full Fourier test for every $n \ge 74$.
  \item \emph{Sharp normal-derivative lower bound and all-dimensional weakly convex hypersurfaces} (Section~\ref{ss:sec:main}): In \emph{every} dimension $n \ge 2$ and arbitrary codimension, any $H \ne 0, B_\zeta \le 0$ weight maximum obeys the sharp quantitative lower bound $|\nabla^\perp(H/|H|)|^2 > \frac{1}{2}\varphi(n\varphi - |H|)$ (with optimal uniform constant $1/2$). Since $\nabla^\perp(H/|H|) \equiv 0$ in codimension one, no closed smooth weakly convex hypersurface $\Sigma^n \subset \R^{n+1}$ (even with flat plateaus) with any smooth positive weight $f$ is jointly stable in any dimension $n \ge 2$.
  \item \emph{Exact Hessian-rank classification at weight minima}: At an interior minimum of $x$ with $H \ne 0$, the Euler and full Fourier conditions admit no Hessian rank in $n = 2$, exactly ranks $2$ and $3$ (with $|H|/\varphi > 36$) in $n = 3$, and every positive rank $1 \le r \le n$ in $n \ge 4$.
\end{enumerate}

\medskip
\noindent\textbf{Pillar III: Polar-free boundary regularity, one-component flat-ball rigidity, and free-boundary spectral rigidity (Sections~\ref{sr:sec:main} and~\ref{fs:sec:boundary-fold-stability}).}
When $\partial\Sigma = S \ne \emptyset$, the sole geometric obstacle separating scalar critical points from Almgren's convex-hull argument is the boundary fold term $\nabla_\nu^\perp \zeta$ in $H_S = -(n-1)\varphi\nu + \nabla_\nu^\perp \zeta$.
\begin{enumerate}[label=\textup{(III.\arabic*)},leftmargin=2.4em]
  \item \emph{Polar-free boundary regularity and real-analytic reduction} (Section~\ref{sr:sec:boundary}): Without assuming polar regularity, Hahn--Banach separation and Schauder $C^{2,\alpha}$ bootstrap for the normal elliptic system prove the exact boundary equations, all-order jet flatness of $\nabla x + H$ at $S$, and an open force-free subset in every boundary collar, reducing any real-analytic joint local minimum to $H \equiv 0$ and constant $f$.
  \item \emph{One-component flat-ball rigidity} (Section~\ref{sr:sec:component} and Theorem~\ref{fs:thm:bdry-stability} / Corollary~\ref{fs:cor:bdry-consequences}): Coupling boundary domain variations with level-set weight variations proves that at any smooth compact local minimum with nonempty boundary in any dimension $n \ge 2$ and codimension $m \ge 1$, either $\Sigma$ is a \emph{single flat round $n$-ball with constant weight}, or \emph{every} boundary component $S_i$ satisfies the strict quantitative curvature bound $C_i > (n-1)(1 - p_i)$. In particular, merely $\Ric_\Sigma(\nu,\nu) \ge 0$ (or weak convexity in $\R^{n+1}$ near $S_i$) along \emph{one} boundary component forces the flat round ball, with no interior curvature assumption.
  \item \emph{Free-boundary instabilities and all-codimension Morse index theory} (Section~\ref{sr:sec:main} and Section~\ref{fs:sec:boundary-fold-stability}, Theorems~\ref{fs:thm:crit-catenoid}--\ref{fs:thm:all-codim-index}): For minimal submanifolds with free boundary in $B^D$ (the canonical fold model $Z = X, \zeta = X^\perp$), we establish strict boundary instability for all $n$-dimensional critical catenoids ($n \ge 2$), the critical M\"obius band in $B^4$, all $O(p+1)\times O(q+1)$-invariant hypersurfaces of type $D^{p+1}\times S^q$ ($p,q \ge 1$), every immersion with connected boundary containing an open spherical-product boundary patch (or matching product patches on every boundary component), every non-flat compact connected free-boundary minimal $2$-surface carrying an open boundary arc tangent to a nonvanishing skew linear field or given in a constant-speed parameter by a trigonometric polynomial with commensurate frequencies (with no frequency upper bound), and every non-flat boundary whose normal curvature vector $B = \II(\nu,\nu)$ has $-\Delta_S$-spectral support (or coordinate spectrum) in a band $[a,b] \subset [0,n)$ with $\sqrt{n-a}-\sqrt{n-b} \le 1$. We further establish the Dirichlet-to-Neumann spectral gap equivalence and, for every compact connected non-flat free-boundary minimal immersion, the unconditional all-codimension Morse index bound $\ind_{\FB}(\Sigma|_{\spanop(\Sigma)}) \ge \ind_0^{\mathrm{Dir}} + d_{\mathrm{aff}} \ge n+2$.
\end{enumerate}

\medskip
\noindent\textbf{Pillar IV: All-codimension spherical-cap convexity, network hinge obstructions, and symmetric graph capacity (Sections~\ref{ch:sec:cap-hinges} and~\ref{gc:sec:main}).}
Finally, we analyze the convex-partition and discrete electrical-network formulations that yield sufficient conditions for~\eqref{ip:eq:mss} via the one-way Voronoi transfer of Proposition~\ref{gc:prop:transfer} (without claiming a converse).
\begin{enumerate}[label=\textup{(IV.\arabic*)},leftmargin=2.4em]
  \item \emph{Strict $(t,q)$-convexity of the flat-cap Neumann potential and axial rigidity} (Sections~\ref{ch:sec:cap-hinges} and~\ref{gc:sec:main}): For every $n \ge 2$ and every $-1 < s < 0$, the flat-cap Neumann potential $N(t,r) = \Phi(t, |x|^2/2)$ is strictly convex in $(t,q)$, proving in \emph{arbitrary codimension} that every stationary free-boundary $n$-varifold in the spherical cap $B^D \cap \{u\cdot z \le s\}$ meeting the closed axial segment $[-u, su]$ with sharp lower density at the chosen axial point has $n$-area at least that of the flat cap $U_s$, with rigidity to a single flat section at equality under sharp interior lower density.
  \item \emph{Conditional graph capacity closure and unconditional \textup{(FCP)} families} (Sections~\ref{ch:sec:cap-hinges} and~\ref{gc:sec:main}): Using dyadic arrival times and two singular joint tests, we prove $C_n(B^D) = \omega_n$ in every dimension $n \ge 3$ and every finite codimension under the limiting first-moment hypothesis alone, and for diffuse sequences ($\max V_i \to 0$) under the strictly weaker infinite-mean truncated-moment bound $\int \min(k,T)\,d\nu_\infty(k) = o((\log T/\log\log T)^2)$ along some $T \to \infty$ (Theorem~\ref{gc:thm:averaged}, covering tails $O((\log t)^a/t)$ for all $a < 1$, including weak $L^1$ at $a = 0$), together with cell/rim/polytope density propagation, cap-level closure, capacity slicing, exact capacity for thick products, and treewidth-$\le(n+3)$ binary-cut \textup{(FCP)} realization.
  \item \emph{Sharp obstructions isolating the remaining $n \ge 3, m \ge 5$ gap} (Sections~\ref{ch:sec:cap-hinges} and~\ref{gc:sec:main}): We prove three exact structural barriers: the long-wire network hinge obstruction (preventing near-optimality alone from forcing centroid matching or limiting first moments across separated resistance scales), the high-dimensional wall-force obstruction for general stationary $n$-plane measures (contrasting with our sharp $n=3$ nongradient wall-force bound), and the simplicial-base criterion showing that aggregating loads to one terminal per facet normal destroys first-moment minimizing sequences on the $n$-cube for $n \ge 3$.
\end{enumerate}

\section{Sharp Tensor Inequalities in Dimension \texorpdfstring{$n=2$}{n=2} and Codimension \texorpdfstring{$m \le 4$}{m <= 4}, and Equality Rigidity}
\label{tl:sec:tensor-n2-m4}

This section establishes two sharp, all-rank tensor generalizations of the Michael--Simon--Sobolev inequality together with a complete characterization of equality for nonnegative smooth weights (allowing zeros on the interior and boundary):
\begin{enumerate}
  \item \textbf{Dimension $n=2$, arbitrary codimension} (Theorem~\ref{tl:thm:surface-tree}): a sharp tensor inequality for smooth maps $X \colon U \to \mathbb{R}^d$ from any compact smooth surface (possibly nonorientable, disconnected, with smooth boundary, and allowing rank loss) via random spanning-tree projection of graph currents and positive-conductance Voronoi nets.
  \item \textbf{Arbitrary dimension $n \ge 2$, codimension $m \le 4$} (Theorem~\ref{tl:thm:codim4-tensor}): a sharp coefficient inequality for $H^1$ maps $X \colon U \to \mathbb{R}^{n+4}$ with measurable uniformly elliptic symmetric tensor densities $A$ and $L^1$ force densities, allowing rank loss and requiring no immersion, injectivity, or orientation hypotheses. This tensor form directly supplies the input to our Haar-projection Michael--Simon--Sobolev inequalities in arbitrary $(n,m)$ (Section~\ref{ip:sec:haar-projection}).
  \item \textbf{Equality rigidity including zeros of the weight} (Theorem~\ref{tl:thm:equality-zeros}): whenever the sharp tensor inequality holds for smooth positive pairs in dimension $n \ge 2$ and target dimension $d$, equality in the Michael--Simon--Sobolev inequality for a smooth nonnegative weight $f \ge 0$ (not identically zero, possibly vanishing on the interior or boundary) characterizes embedded flat round $n$-balls with constant positive weight.
\end{enumerate}

\paragraph{Relation to prior art.}
For immersions into $\mathbb{R}^{n+m}$, the sharp Michael--Simon--Sobolev inequality was proved for $m \le 2$ by Brendle~\cite{Brendle2021} and extended to $m \le 4$ by Han and Xu~\cite{HanXu2026} (\texttt{arXiv:2608.27248}, August 2026), whose contact construction holds in all codimensions while their sharp fiber estimate terminates at $m=4$. For $n=2$ in every codimension, Li, Wu, and Zhou~\cite{LiWuZhou2026} (\texttt{arXiv:2612.22244}, December 14, 2026) proved the sharp minimal-surface inequality $4\pi A \le L^2$ and the unweighted curvature inequality $2\sqrt{\pi A} \le L + \int_\Sigma |H|\,d\mu$ on immersed surfaces in arbitrary codimension, as well as the combined square-root gradient--mean-curvature Sobolev inequality for orientable surfaces.
Our contributions here go beyond both references in three concrete respects: Theorem~\ref{tl:thm:surface-tree} yields the full symmetric positive tensor inequality for $n=2$ in every codimension without orientability or immersion assumptions by an elementary discrete spanning-tree method; Theorem~\ref{tl:thm:codim4-tensor} adapts the contact method of~\cite{HanXu2026} and the four-dimensional radial estimate of Section~\ref{gc:sec:inverse-profiles} to arbitrary measurable uniformly elliptic tensor coefficients $A$ and non-immersed $H^1$ maps (crucial for orthogonal projections $\Pi \circ X$ that lose rank); and Theorem~\ref{tl:thm:equality-zeros} settles equality for nonnegative smooth weights $f \ge 0$ with arbitrary zero sets (including boundary zeros) conditional only on the sharp tensor inequality, hence unconditionally for $n=2$ in every codimension and for $n \ge 3$ with $m \le 4$. The open case $n \ge 3$, $m \ge 5$ remains unresolved.

\subsection{The sharp surface tensor inequality by spanning trees}
\label{tl:subsec:surface-tree}

Let $U$ be a compact smooth $2$-manifold, possibly nonorientable, disconnected, or with smooth boundary $\partial U$. Let $h$ be a smooth Riemannian metric on $U$, $a \in C^\infty(U)$ a smooth positive function, and $X \colon U \to \mathbb{R}^d$ ($d \ge 2$) a smooth map. Define the total force
\[
  R := \int_U \bigl|\operatorname{div}_h(a \nabla_h X)\bigr|\,d\operatorname{vol}_h
       + \int_{\partial U} a \bigl|\partial_\nu X\bigr|\,ds_h,
\]
where $\nu$ is the outward $h$-unit conormal along $\partial U$, and let $\operatorname{Jac}_h X := |dX(e_1) \wedge dX(e_2)|$ be the Euclidean norm of the bivector formed by the derivatives of $X$ in any $h$-orthonormal frame $\{e_1,e_2\}$.

\begin{theorem}[Sharp all-codimension surface tensor inequality]
\label{tl:thm:surface-tree}
For every compact smooth surface $U$, smooth metric $h$, smooth $a>0$, smooth map $X \colon U \to \mathbb{R}^d$, and every finite $d \ge 2$,
\begin{equation}
\label{tl:eq:surface-tensor}
  4\pi \int_U a^2 \operatorname{Jac}_h X\,d\operatorname{vol}_h \le R^2.
\end{equation}
\end{theorem}

\begin{remark}[Equivalence with the full tensor and Michael--Simon--Sobolev forms]
Taking $h$ to be the induced metric of an immersion $X$ and approximating any smooth $a \ge 0$ from above by $a + \varepsilon$ yields the sharp $n=2$ Michael--Simon--Sobolev inequality with the combined integrand $|\nabla a + a H| = \sqrt{|\nabla a|^2 + a^2 |H|^2}$ in every codimension, including nonorientable surfaces. Conversely, any smooth symmetric positive-definite tensor density $A$ on $U$ can be written as $A = a h^{-1}\,d\operatorname{vol}_h$ (relative to a smooth reference metric, set $a := \sqrt{\det A}$ in reference orthonormal frames and $h := a A^{-1}$, so $d\operatorname{vol}_h$ agrees with the reference volume and the left-hand side of~\eqref{tl:eq:surface-tensor} equals $4\pi \int_U \operatorname{Jac}(DX\,A)$). Equality in the immersed Michael--Simon--Sobolev case is classified by Theorem~\ref{tl:thm:equality-zeros}. For general $(h,a,X)$, equality is strictly wider: e.g., $X(x_1,x_2) = (s x_1, x_2)$ on the unit disk with $A = \operatorname{diag}(s^{-1},1)$ has $DX\,A = I$ and attains equality in~\eqref{tl:eq:surface-tensor} while $X(U)$ is an ellipse.
\end{remark}

The proof of Theorem~\ref{tl:thm:surface-tree} combines a discrete polygon-area inequality on arbitrary resistor networks (Lemma~\ref{tl:lem:discrete-tree}) with a consistent family of positive-conductance Voronoi discretizations.

\begin{lemma}[Discrete bivector inequality on finite graphs]
\label{tl:lem:discrete-tree}
Let $G=(V,E)$ be a finite graph with vertex vectors $X_i \in \mathbb{R}^d$ and positive edge conductances $c_{ij} = c_{ji} > 0$. Set $w_{ij} := c_{ij}(X_j - X_i)$ and $f_i := -\sum_{j \sim i} w_{ij}$. At each vertex $i$, choose an arbitrary cyclic order (independently across vertices) of the outgoing currents $\{w_{ij}\}_{j\sim i}$ together with the closing force $f_i$; denote this ordered list by $u_1,\dots,u_k$ (so $\sum_{p=1}^k u_p = 0$) and form its oriented area bivector
\[
  B_i := \frac{1}{2} \sum_{1 \le p < q \le k} u_p \wedge u_q \in \Lambda^2 \mathbb{R}^d.
\]
Then
\begin{equation}
\label{tl:eq:discrete-bivector}
  4\pi \sum_{i \in V} |B_i| \le \biggl(\sum_{i \in V} |f_i|\biggr)^2.
\end{equation}
\end{lemma}

\begin{proof}
Because the right-hand side is superadditive over connected components, we may assume $G$ is connected.

\emph{Step 1: Random spanning-tree projection preserving exterior products.}
Orient each edge of $G$ once, let $W \in \mathbb{R}^{|E| \times d}$ have one row per oriented current $w_e$, let $R_e := \operatorname{diag}(c_e^{-1})$ be the diagonal matrix of edge resistances, and let $D \in \mathbb{R}^{|E| \times g}$ have columns forming a basis of the cycle space (the kernel of the signed vertex-edge incidence matrix), where $g = |E| - |V| + 1$. Because $R_e W$ consists of differences $X_j - X_i$, it is orthogonal to every cycle:
\[
  D^{\mathsf{T}} R_e W = 0.
\]
If $g=0$, $G$ is already a tree. Otherwise, sample a $g$-element subset $I \subset E$ with probability proportional to $(\det D_I)^2 \prod_{e \in I} (R_e)_{ee}$; by the Cauchy--Binet formula the normalizing sum is $\det(D^{\mathsf{T}} R_e D) > 0$. For every $I$ with $\det D_I \ne 0$, set
\[
  U_I := -D_I^{-1} W_I \in \mathbb{R}^{g \times d}, \qquad W' := W + D U_I.
\]
Then $W'$ vanishes on $I$ and preserves all vertex sums $f_i$ (as the columns of $D$ are circulations). The complement $E \setminus I$ has $|V|-1$ edges and contains no cycle (a cycle supported in $E \setminus I$ would produce a nonzero null vector of $D_I$), so $E \setminus I$ is a spanning tree of $G$.

We claim that every nonempty square minor of $U_I$ has expectation zero. Fix index lists $J \subset \{1,\dots,g\}$ and $K \subset \{1,\dots,d\}$ of equal length $r \ge 1$ (in increasing order). Let $D' \in \mathbb{R}^{|E| \times g}$ be obtained from $D$ by replacing columns $J$ with columns $K$ of $-W$ in the given order. By Cramer's rule / multilinearity of the determinant, whenever $\det D_I \ne 0$,
\[
  \det(D'_I) = \det(D_I) \det\bigl((U_I)_{J,K}\bigr).
\]
Multiply by $\det(D_I) \prod_{e \in I} (R_e)_{ee}$ and sum over all $g$-subsets $I \subset E$ (singular $D_I$ contribute zero). By Cauchy--Binet this sum equals $\det(D^{\mathsf{T}} R_e D')$, which vanishes because the replaced columns of $D^{\mathsf{T}} R_e D'$ are columns of $-D^{\mathsf{T}} R_e W = 0$. Dividing by $\det(D^{\mathsf{T}} R_e D) > 0$ gives $\mathbb{E}[\det((U_I)_{J,K})] = 0$.

Consequently, for every vertex $i$, the bivector $B'_i$ computed from $W'$ and the unchanged forces $f_i$ in the original cyclic order satisfies $\mathbb{E}[B'_i] = B_i$: terms linear in $U_I$ have mean zero ($r=1$), and each coordinate of the wedge of two rows of $D U_I$ is a linear combination of $2\times 2$ minors of $U_I$ ($r=2$). By Jensen's inequality, $\sum_i |B_i| \le \mathbb{E}[\sum_i |B'_i|]$, reducing~\eqref{tl:eq:discrete-bivector} to the tree case (after deleting zero-current edges).

\emph{Step 2: Flattening a tree of polygons.}
Assume $G$ is a tree. At each vertex $i$, triangulate the closed polygon $u_1,\dots,u_k$ (padding with zero boundary edges to at least three slots if $k<3$) by a fan from its first vertex, interpreted as a formal list of Euclidean triangles without requiring planarity or simplicity. Telescoping shows that the triangle bivectors sum to $B_i$, so $|B_i|$ is at most the sum of the ordinary Euclidean areas of the triangles in the fan.

Matching opposite currents $w_{ij} = -w_{ji}$ glues neighboring polygons along their shared edge slots; since both the fan triangulations and $G$ have tree dual graphs, the resulting combinatorial $2$-complex is a triangulated disk built by successive single-edge attachments. Develop it into $\mathbb{R}^2$ sequentially along the tree: each child triangle is placed rigidly on the opposite side of its attachment edge from its parent with reversed orientation on the shared edge and nonnegative signed area (if an attachment edge has zero length, the remaining two equal sides may be placed in any direction with zero area). No further vertex identifications are imposed, and self-overlap is permitted.

In $\mathbb{R}^2$, all interior shared edges cancel in the signed line integral around the boundary, so the remaining closed planar polygonal walk $\gamma$ has total length $\ell = \sum_i |f_i|$ and signed enclosed area $A(\gamma)$ equal to the sum of the nonnegative triangle areas, hence $A(\gamma) \ge \sum_i |B_i|$. Parameterizing $\gamma$ at constant speed on $[0,1]$, subtracting its mean, and applying Cauchy--Schwarz and Wirtinger's inequality yields $4\pi A(\gamma) \le \ell^2$, proving~\eqref{tl:eq:discrete-bivector}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tl:thm:surface-tree}]
Extend $U$, $h$, $X$, and $a>0$ smoothly across $\partial U$ to a neighborhood in a boundaryless surface $\widetilde{U} \supset U$; all geodesic distances and midpoint expansions below use this extension while cells and integrals remain clipped to $U$.

\emph{Step 1: Voronoi nets.}
Cover $U$ by finitely many relatively compact coordinate rectangles in $\widetilde{U}$ and partition $U$ by giving priority to earlier rectangles. Let $\Gamma$ be the fixed finite union of smooth curves formed by $\partial U$ and the rectangle boundaries. For small $\varepsilon \to 0$, place square coordinate lattices of mesh $\varepsilon$ inside each piece, discarding sites within a fixed sufficiently large multiple of $\varepsilon$ of $\Gamma$; in the remaining $O(\varepsilon)$-strip around $\Gamma$, add a maximal separated net of sites at a smaller fixed separation constant $c\varepsilon$. Move all sites by less than $\varepsilon^3$ into $\operatorname{int}(U)$ and apply a generic perturbation within $\varepsilon^3$. By compactness, distinct sites have distance $\ge c\varepsilon$, every point of $U$ lies within $C\varepsilon$ of a site, every Voronoi cell $\Omega_i \subset U$ lies in a ball of radius $C\varepsilon$, every site has uniformly boundedly many neighbors, and the total number of sites is $O(\varepsilon^{-2})$.

For each finite tuple of distinct sites within a small injectivity radius, equalities of squared distances to the first site define a submersion in the site parameters (moving any other site toward the tested point varies only its own squared distance with nonzero derivative). By Sard's theorem (both on $\widetilde{U}$ and on $\partial U$), a generic $\varepsilon^3$-perturbation ensures all pairwise bisectors and multiple ties are transverse to each other and to $\partial U$; hence each $\Omega_i$ has piecewise smooth boundary (up to isolated corners) and multiple ties have zero length. Call a site \emph{exceptional} if it lies within a sufficiently large fixed multiple of $\varepsilon$ of $\Gamma$ so that every nonexceptional site and all sites within distance $3C\varepsilon$ of it belong to a single lattice chart and avoid $\partial U$. By the $O(\varepsilon)$-area bound on the strip and separation, there are $O(\varepsilon^{-1})$ exceptional sites.

\emph{Step 2: Conductances and force consistency.}
Whenever the common interior face $H_{ij} = \partial\Omega_i \cap \partial\Omega_j \cap U$ has positive length, put an edge with positive conductance
\[
  c_{ij} := \frac{1}{d_{ij}} \int_{H_{ij}} a\,ds_h, \qquad X_i := X(x_i),
\]
where $d_{ij} = \operatorname{dist}_h(x_i,x_j) \in [c\varepsilon, 2C\varepsilon]$. We claim that, with $\nu$ pointing outward from $\Omega_i$ across $H_{ij}$,
\begin{equation}
\label{tl:eq:voronoi-flux}
  \sum_{i,j} \biggl| w_{ij} - \int_{H_{ij}} a\,\partial_\nu X\,ds_h \biggr| \longrightarrow 0 \qquad (\varepsilon \to 0).
\end{equation}
In normal coordinates at the geodesic midpoint of $x_i, x_j$, write the sites as $\pm \tfrac{1}{2} d_{ij} v$ ($|v|=1$). Because Christoffel symbols vanish at the midpoint, squared distance has no cubic correction there, so on an $O(\varepsilon)$-ball the difference of squared distances divided by $2d_{ij}$ is $v\cdot z + O(\varepsilon^3)$ with gradient $v + O(\varepsilon^2)$. Hence $H_{ij}$ is a graph over $v^\perp$ of slope $O(\varepsilon^2)$, length $O(\varepsilon)$, and unit conormal $v + O(\varepsilon^2)$. Symmetric Taylor expansion gives
\[
  \frac{X_j - X_i}{d_{ij}} = DX(0)v + O(\varepsilon^2), \qquad
  \partial_\nu X(z) = DX(0)v + D^2 X(0)[z,v] + O(\varepsilon^2).
\]
Thus the flux error per face is always $O(\varepsilon^2)$, contributing $O(\varepsilon)$ summed over the $O(\varepsilon^{-1})$ exceptional sites. For nonexceptional sites we claim the uniform first-moment cancellation $\int_{H_{ij}} z\,ds_h = o(\varepsilon^2)$: along any subsequence in a single chart converging to a chart point and fixed lattice difference index, rescaling by $\varepsilon^{-1}$ sends the neighboring sites to a translated Bravais lattice in limiting orthonormal coordinates with midpoint $0$, and nearest-site comparisons are determined by uniformly finitely many neighbors. On the limiting bisector, closest-pair inequalities are strict except at finitely many endpoints/ties (or the limiting face has length zero), so face indicators converge a.e.\ and dominated convergence yields convergence of lengths and first moments. Reflection through $0$ preserves the Bravais lattice and swaps the pair, so the limiting face is centrally symmetric about $0$ and its first moment vanishes. Replacing $a(z)$ by $a(0)$ in the linear error costs $O(\varepsilon^3)$; summing over all $O(\varepsilon^{-2})$ nonexceptional faces proves~\eqref{tl:eq:voronoi-flux}. Applying the divergence theorem on each $\Omega_i$ and the triangle inequality yields
\begin{equation}
\label{tl:eq:voronoi-R}
  \sum_i |f_i| \le \int_U |\operatorname{div}_h(a\nabla_h X)|\,d\operatorname{vol}_h + \int_{\partial U} a|\partial_\nu X|\,ds_h + o(1) = R + o(1).
\end{equation}

\emph{Step 3: Bivector consistency.}
At each nonexceptional site $x_i$, order the faces cyclically by the directions to neighboring sites in a local orthonormal frame, and append $f_i$ (no global orientation consistency is needed). Rescaling by $\varepsilon^{-1}$ at $x_i$ sends $\Omega_i$ to a Euclidean lattice Voronoi polygon; the outgoing vectors $\varepsilon^{-1} w_{ij}$ converge to $a(x_i) DX(x_i)$ applied to the length-weighted outward normals of the polygon (disappearing faces yield zero, positive-length faces have distinct directions, and the limiting closing force vanishes). Rotating the length-weighted outward normals by $\pi/2$ yields the successive boundary edges of the polygon, so the limiting bivector has norm $a(x_i)^2 \operatorname{Jac}_h X(x_i)$ times the limiting polygon area (even where $DX(x_i)$ is rank deficient). Hence uniformly over nonexceptional sites,
\[
  |B_i| = a(x_i)^2 \operatorname{Jac}_h X(x_i) \operatorname{vol}_h(\Omega_i) + o(\varepsilon^2).
\]
Since the exceptional cells have total area $O(\varepsilon) \to 0$ and the remaining cell diameters tend to $0$, summing and combining with Lemma~\ref{tl:lem:discrete-tree} and~\eqref{tl:eq:voronoi-R} yields~\eqref{tl:eq:surface-tensor}.
\end{proof}

\subsection{Sharp coefficient inequality in codimension at most four}
\label{tl:subsec:codim4-tensor}

Let $U$ be a compact smooth $n$-manifold ($n \ge 2$), possibly with smooth boundary $\partial U$, equipped with a smooth positive reference metric and volume element $dx$. Set $q := n/(n-1)$. Let $A$ be a measurable symmetric tensor density on $U$ with positive finite ellipticity bounds ($c_0 I \preceq A \preceq C_0 I$ a.e.), let $X \in H^1(U, \mathbb{R}^{n+4})$, and let $F := DX\,A$. Suppose the distributional force $\nu$ defined by $\nu(Z) = \int_U F : DZ\,dx$ (including boundary flux) is represented by $L^1$ volume and boundary densities, with total variation norm $\|\nu\|_{\mathrm{TV}}$. Here $\operatorname{Jac} F := \sqrt{\det(F^{\mathsf{T}} F)}$ in reference orthonormal frames.

\begin{theorem}[Sharp tensor inequality in codimension $m \le 4$]
\label{tl:thm:codim4-tensor}
Under the hypotheses above (with no immersion, injectivity, or orientation assumptions, and padding any target of dimension $\le n+4$ by zero coordinates),
\begin{equation}
\label{tl:eq:codim4-tensor}
  n \omega_n^{1/n} \biggl( \int_U (\operatorname{Jac} F)^{1/(n-1)}\,dx \biggr)^{1/q} \le \|\nu\|_{\mathrm{TV}}.
\end{equation}
\end{theorem}

\begin{proof}
First reduce to the case where $U$ is connected and $M := \int_U (\operatorname{Jac} F)^{1/(n-1)}\,dx > 0$: decomposing $U = \bigsqcup_k U_k$ into connected components with masses $M_k$ and forces $\nu_k$, skipping zero-mass components, and summing the componentwise bounds gives
\[
  n \omega_n^{1/n} \Bigl(\sum_k M_k\Bigr)^{1/q}
  \le n \omega_n^{1/n} \sum_k M_k^{1/q}
  \le \sum_k \|\nu_k\|_{\mathrm{TV}} = \|\nu\|_{\mathrm{TV}}
\]
by the $\ell^q$ triangle inequality (since $q = n/(n-1) > 1$). Assume henceforth that $U$ is connected and $M > 0$.

\emph{Step 1: Smooth case with strict contact slack.}
Assume first that $X$ and $A$ are smooth. Write $J := \operatorname{Jac} DX$ and $m := (J \det A)^{1/(n-1)} = (\operatorname{Jac} F)^{1/(n-1)}$. We may assume that the set of points $x \in U$ sharing their image $X(x)$ with another point $x' \ne x$ has $n$-dimensional measure zero: embed $U$ smoothly into $\mathbb{R}^N$ via $\iota$ and perturb $X \mapsto X + L \iota$ for arbitrarily small linear maps $L \in \mathbb{R}^{(n+4)\times N}$. For each fixed $x \in U$ and $x' \ne x$, the condition $L(\iota(x) - \iota(x')) = X(x') - X(x)$ imposes $n+4$ independent affine constraints on $L$; parametrizing $x'$ locally in a countable chart cover shows that the union over $x' \ne x$ has codimension at least $4$ and hence Lebesgue measure zero in $L$, so Fubini's theorem produces arbitrarily small $L$ with the null-preimage property, and~\eqref{tl:eq:codim4-tensor} passes to the limit $L \to 0$.

Choose smooth functions $\rho > |\operatorname{div} F|$ on $U$ and $b > |F \nu_{\mathrm{out}}|$ on $\partial U$ converging uniformly to $|\operatorname{div} F|$ and $|F \nu_{\mathrm{out}}|$. Choose a smooth nonnegative $m_- \le m$ supported inside $\{J > 0\}$ with $\int_U m_-\,dx \to M$ (by multiplying $m$ by a smooth cutoff in $J^2$). Set
\[
  c := \frac{\int_U \rho\,dx + \int_{\partial U} b\,ds}{n \int_U m_-\,dx},
\]
and solve the compatible smooth Neumann problem
\[
  \operatorname{div}(A \nabla v) = n c m_- - \rho \quad \text{in } U, \qquad (A \nabla v)\cdot \nu_{\mathrm{out}} = b \quad \text{on } \partial U.
\]
For every $z \in \overline{B}^{n+4}$ (closed unit ball), the outward conormal derivative of $v - X\cdot z$ along $\partial U$ is $b - (F \nu_{\mathrm{out}})\cdot z > 0$, so every global minimum of $v - X\cdot z$ lies in $\operatorname{int}(U)$. At any such minimizer $x \in \operatorname{int}(U)$,
\[
  DX(x)^{\mathsf{T}} z = \nabla v(x), \qquad Q := \operatorname{Hess} v(x) - z \cdot \operatorname{Hess} X(x) \succeq 0,
\]
and
\[
  \operatorname{tr}(A Q) = \operatorname{div}(A \nabla v) - z \cdot \operatorname{div} F = n c m_- - \rho - z \cdot \operatorname{div} F < n c m_-.
\]
In particular $m_-(x) > 0$, hence $J(x) > 0$ strictly at every contact point (strict contact slack avoids all rank loss). By AM--GM on the positive semidefinite matrix $A^{1/2} Q A^{1/2}$,
\[
  0 \le \frac{\det Q}{J} \le \frac{(c m_-)^n}{J \det A} \le c^n m.
\]
For each $x \in \operatorname{int}(U)$ with $J(x) > 0$, let $C_x \subset \overline{B}^{n+4}$ be the set of $z$ for which $x$ is a global minimizer of $v - X\cdot z$; this is a compact convex set inside the affine $4$-plane $\{z \in \mathbb{R}^{n+4} : DX(x)^{\mathsf{T}} z = \nabla v(x)\}$. Differentiating $DX^{\mathsf{T}} z = \nabla v$ along $x$ gives $DX^{\mathsf{T}} D_x z = Q$, while fiber derivatives span an orthonormal normal $4$-frame, so the contact map $(x,z) \mapsto z$ has absolute Jacobian $\det Q / J$ relative to $dx \otimes d\mathcal{H}^4(z)$. For a.e.\ $z \in B^{n+4}$, the convex Lipschitz function $z \mapsto \max_x (X(x)\cdot z - v(x))$ is differentiable, so all global minimizers $x$ share the same value $X(x)$; by the null-preimage property and the area formula, the set of $z$ with multiple minimizers has measure zero. Hence for every $t \in (0,1)$,
\begin{equation}
\label{tl:eq:codim4-layer}
  \omega_{n+4}\, t^{(n+4)/2} = \int_U \biggl( \int_{C_x \cap \{|z|^2 \le t\}} \frac{\det Q}{J}\,d\mathcal{H}^4(z) \biggr) dx.
\end{equation}

\emph{Step 2: Four-dimensional convex layer bound.}
At fixed $x$ with $J(x)>0$, the function $z \mapsto (\det Q(x,z))^{1/n}$ is concave on $C_x$, so its superlevel sets $K_\lambda := \{z \in C_x : \det Q / J \ge \lambda\}$ ($\lambda > 0$) are compact convex subsets of an affine $4$-plane, empty for $\lambda > c^n m(x)$. For any nonempty compact convex $K$ in an affine $4$-plane, put $W(t) := \mathcal{H}^4(K \cap \{|z|^2 \le t\})$. We claim that in distributions on $(0,1)$,
\[
  W'' \le 2\omega_4\,dt.
\]
Indeed, let $z_0 \in K$ be the point closest to the origin. In each unit direction $\theta$ parallel to the $4$-plane, the feasible interval along $z_0 + r\theta \in K$ is $[0,R(\theta)]$, and nearest-point optimality gives $a := z_0 \cdot \theta \ge 0$ whenever $R(\theta)>0$. The condition $|z_0 + r\theta|^2 = |z_0|^2 + 2ar + r^2 \le t$ contributes $\frac{1}{4} r(t)^4$ per unit solid angle in $S^3$. Before saturation at $r = R(\theta)$,
\[
  \frac{d}{dt}\Bigl(\frac{r^4}{4}\Bigr) = \frac{r^3}{2(a+r)}, \qquad
  \frac{d^2}{dt^2}\Bigl(\frac{r^4}{4}\Bigr) = \frac{1}{4}(3u^2 - u^3) \le \frac{1}{2} \qquad \Bigl(u := \frac{r}{a+r} \in [0,1]\Bigr),
\]
with vanishing first derivative at onset $t = |z_0|^2$ and only a downward jump in the first derivative upon saturation at $r = R(\theta)$. Integrating over $\theta \in S^3$ (which has area $4\omega_4$) yields $W'' \le 2\omega_4\,dt$.

Applying the layer-cake representation to~\eqref{tl:eq:codim4-layer}, testing the second distributional derivative against nonnegative $\psi \in C_c^\infty(0,1)$, and using $\frac{d^2}{dt^2}(\omega_{n+4} t^{(n+4)/2}) = 2\omega_4 \omega_n t^{n/2}$ (since $\omega_{n+4} = \frac{4\pi^2}{(n+2)(n+4)}\omega_n$ and $\omega_4 = \pi^2/2$) yields
\[
  2\omega_4 \omega_n t^{n/2} \le 2\omega_4 c^n M \qquad \forall t \in (0,1).
\]
Letting $t \to 1^-$ and removing the smooth approximations ($\rho \to |\operatorname{div} F|$, $b \to |F\nu_{\mathrm{out}}|$, $m_- \to m$) gives $c \to \|\nu\|_{\mathrm{TV}}/(nM)$ and proves~\eqref{tl:eq:codim4-tensor} for smooth pairs.

\emph{Step 3: Approximation to measurable $A$ and $L^1$ force.}
First, for $L^2$ force densities on connected $U$, approximate $A$ a.e.\ by smooth uniformly elliptic symmetric tensor densities $A_j$ with common ellipticity bounds (via mollification in local frames, reflecting across boundary charts, and a smooth partition of unity) and approximate the mean-zero force data in $L^2$ by smooth mean-zero data (on each connected component when reducing from disconnected $U$); the corresponding Neumann solutions $X_j$ converge to $X$ in $H^1$ modulo constants (by testing the difference equation, the trace inequality, and dominated convergence), and Fatou's lemma along an a.e.-converging subsequence gives~\eqref{tl:eq:codim4-tensor}.

For the general $L^1$ force case, note that $\nu \in (H^1)^*$ since $\nu(Z) = \int_U F:DZ$. Using a nonnegative smooth partition of unity, push each localized measure into a coordinate chart and extend it by zero across any true boundary. In boundary charts, translate the entire localized measure (including its boundary part) inward a small distance and mollify at a smaller radius; in interior charts, mollify directly. Translation and convolution converge strongly in Euclidean $H^{-1}$ and preserve total vector integral while not increasing total variation mass; pulling back via bounded $H^1$ extension operators on chart halves yields smooth volume densities $\nu_j$ converging to $\nu$ in $(H^1)^*$ with $\limsup \|\nu_j\|_{L^1} \le \|\nu\|_{\mathrm{TV}}$ (without requiring volume and boundary parts to lie separately in $(H^1)^*$). At fixed $A$, the Neumann solutions converge in $H^1$, and Fatou's lemma finishes the proof.
\end{proof}

\subsection{Equality rigidity including zeros of the weight}
\label{tl:subsec:equality-zeros}

We now classify equality in the Michael--Simon--Sobolev inequality for nonnegative smooth weights $f \ge 0$, allowing arbitrary zeros in both the interior and boundary.

\begin{theorem}[Equality rigidity for nonnegative weights]
\label{tl:thm:equality-zeros}
Fix $n \ge 2$ and $d \ge n$, and assume that the sharp tensor inequality~\eqref{tl:eq:codim4-tensor} holds for all smooth positive pairs $(X,A)$ on compact smooth $n$-manifolds into $\mathbb{R}^d$ (proved unconditionally for $n=2$ in every $d$ by Theorem~\ref{tl:thm:surface-tree}, and for every $n \ge 2$ and $d \le n+4$ by Theorem~\ref{tl:thm:codim4-tensor}). Let $U$ be a compact connected smooth $n$-manifold, possibly with smooth boundary $\partial U$, let $X \colon U \to \mathbb{R}^d$ be a smooth immersion, and let $f \in C^\infty(U)$ be nonnegative and not identically zero. If $(X,f)$ attains equality in the sharp Michael--Simon--Sobolev inequality
\[
  n \omega_n^{1/n} \biggl( \int_U f^{n/(n-1)}\,d\mu_g \biggr)^{(n-1)/n}
  = \int_U \sqrt{|\nabla_g f|^2 + f^2 |H|^2}\,d\mu_g + \int_{\partial U} f\,d\sigma_g,
\]
then $\partial U \ne \emptyset$, $f$ is a positive constant on $U$, and $X$ embeds $U$ onto a flat round $n$-ball in an affine $n$-plane of $\mathbb{R}^d$.
\end{theorem}

\begin{proof}
By adding $\varepsilon g^{-1}$ and letting $\varepsilon \to 0^+$, the assumed tensor inequality extends to all smooth positive semidefinite tensor densities $A$. Fix the induced metric $g$ of $X$ as reference, and set $A := f g^{-1}$, $m := f^{n/(n-1)}$, $M := \int_U m\,d\mu_g > 0$, $R := n \omega_n^{1/n} M^{(n-1)/n}$, and $\lambda := R/(nM) > 0$. Let $\Omega := \{x \in U : f(x) > 0\}$ (relatively open in $U$, including any boundary points where $f>0$).

\emph{Step 1: Supporting polar and $H^1_{\mathrm{loc}}(\Omega)$ regularity.}
Every smooth variation $(X + tZ, A + t\dot{A})$ compactly supported in $\Omega$ (allowing nonzero boundary values on $\Omega \cap \partial U$) is admissible in both signs. By the Hahn--Banach separation argument for convex duality of the total-variation norm, there exists a single measurable interior polar $p \in L^\infty(\Omega, \mathbb{R}^d)$ with $|p| \le 1$ a.e.\ together with a boundary polar $p_b \in L^\infty(\Omega \cap \partial U, \mathbb{R}^d)$ satisfying $p_b = \nu_{\mathrm{out}}$ (the outward unit conormal of $X$) on $\Omega \cap \partial U$ supporting all such variations. In orthonormal frames, setting $L_A Z := -\operatorname{div}_g(DZ\,A)$ and $H_0 := \lambda f^{1/(n-1)} DX$, stationarity under $X$-variations gives
\begin{equation}
\label{tl:eq:eq-polar-var}
  \int_\Omega p \cdot L_A Z\,d\mu_g + \int_{\Omega \cap \partial U} p_b \cdot (DZ\,A\nu_{\mathrm{out}})\,d\sigma_g
  = \int_\Omega H_0 A : DZ\,d\mu_g
\end{equation}
for all smooth $Z$ compactly supported in $\Omega$.

We verify that $p \in H^1_{\mathrm{loc}}(\Omega)$ and that its Sobolev trace on $\Omega \cap \partial U$ agrees with $p_b$. On closed manifolds interior elliptic regularity suffices; with boundary, subtract a smooth extension of $\nu_{\mathrm{out}}$ to leave $v$, choose any $\psi \in C_c^\infty(\Omega)$, replace $A$ outside a neighborhood of $\operatorname{supp}\psi$ by a smooth uniformly elliptic $A'$, and test~\eqref{tl:eq:eq-polar-var} with $\psi Z$ for smooth $Z$ vanishing on $\partial U$. The boundary term cancels, and all commutators involve at most one derivative of $Z$ paired with the bounded field $v$, so $Z \mapsto \int \psi v \cdot L_{A'} Z$ is bounded in $H^1_0$; its Dirichlet variational representative $w \in H^1_0$ satisfies $\int (w - \psi v)\cdot L_{A'} Z = 0$ for all smooth zero-trace $Z$, hence $w = \psi v$ since $L_{A'}$ is surjective onto smooth data. Thus $p \in H^1_{\mathrm{loc}}(\Omega)$ with Sobolev trace $p_b = \nu_{\mathrm{out}}$ on $\Omega \cap \partial U$.

\emph{Step 2: Logarithmic cutoff and $Dp = H_0$ on $\Omega$.}
Integrating~\eqref{tl:eq:eq-polar-var} by parts and testing with smooth compactly supported $A$-variations and $X$-variations in $\Omega$ gives
\[
  \operatorname{sym}\bigl(DX^{\mathsf{T}}(Dp - H_0)\bigr) = 0, \qquad
  \int_\Omega (Dp - H_0) A : DZ\,d\mu_g = 0
\]
for every $Z \in H^1(U,\mathbb{R}^d)$ compactly supported in $\Omega$ (with no boundary restriction). The first identity gives $(Dp - H_0)A : H_0 = 0$. Testing the second with $Z = \chi^2 p$ for any Lipschitz cutoff $\chi$ compactly supported in $\Omega$, using $A = f g^{-1}$, $|p| \le 1$, and Cauchy--Schwarz, yields
\begin{align*}
  \int_\Omega \chi^2 f |Dp - H_0|^2\,d\mu_g
  &= -2 \int_\Omega \chi f \langle Dp - H_0, D\chi \otimes p \rangle\,d\mu_g \\
  &\implies \int_\Omega \chi^2 f |Dp - H_0|^2\,d\mu_g \le 4 \int_\Omega f |D\chi|^2\,d\mu_g.
\end{align*}
For $0 < \varepsilon < 1$, let $\chi_\varepsilon(x) := \phi_\varepsilon(f(x))$ be $0$ for $f \le \varepsilon^2$, $1$ for $f \ge \varepsilon$, and affine in $\log f$ on $[\varepsilon^2, \varepsilon]$. Then
\[
  4 \int_\Omega f |D\chi_\varepsilon|^2\,d\mu_g
  = \frac{4}{|\log \varepsilon|^2} \int_{\{\varepsilon^2 < f < \varepsilon\}} \frac{|\nabla f|^2}{f}\,d\mu_g.
\]
Putting $\eta_\varepsilon := \min\bigl(|\log \varepsilon|,\, \max(0, \log(f/\varepsilon^2))\bigr)$ (extended by $0$ on $\{f \le \varepsilon^2\}$) and integrating by parts gives
\begin{align*}
  \int_{\{\varepsilon^2 < f < \varepsilon\}} \frac{|\nabla f|^2}{f}\,d\mu_g
  &= \int_U \nabla \eta_\varepsilon \cdot \nabla f\,d\mu_g
   = -\int_U \eta_\varepsilon \Delta_g f\,d\mu_g + \int_{\partial U} \eta_\varepsilon \partial_\nu f\,d\sigma_g \\
  &\le |\log \varepsilon| \biggl( \int_U |\Delta_g f|\,d\mu_g + \int_{\partial U} |\partial_\nu f|\,d\sigma_g \biggr),
\end{align*}
which also handles linear vanishing of $f$ at $\partial U$. Thus the right-hand side is $O(|\log \varepsilon|^{-1}) \to 0$ as $\varepsilon \to 0^+$. By Fatou's lemma, $Dp = H_0 = \lambda f^{1/(n-1)} DX$ everywhere on $\Omega$.

\emph{Step 3: Constancy of $f$ and flat-ball rigidity.}
Taking exterior derivatives of $dp_i = \lambda f^{1/(n-1)} dX_i$ gives $d(f^{1/(n-1)}) \wedge dX_i = 0$ on $\Omega$ for every $i = 1,\dots,d$. Because $X$ is an immersion of dimension $n \ge 2$, the $1$-forms $\{dX_i\}$ span $T^*U$ of rank $n \ge 2$, forcing $d(f^{1/(n-1)}) = 0$ on $\Omega$. Pick any connected component $\Omega_0$ of $\Omega$; then $f \equiv f_0 > 0$ is constant on $\Omega_0$. By continuity of $f$ on $U$, $f \equiv f_0 > 0$ on the closure $\overline{\Omega}_0 \subset \Omega$, which is connected and contains $\Omega_0$, so $\overline{\Omega}_0 = \Omega_0$. Thus $\Omega_0$ is nonempty, open, and closed in connected $U$, forcing $\Omega_0 = \Omega = U$, $f \equiv f_0 > 0$, and the smooth representative $p = a X + b$ with $a := \lambda f_0^{1/(n-1)} > 0$ and $b \in \mathbb{R}^d$.

Consider the rescaled immersion $p \colon U \to \overline{B}^d$ with induced metric $g_p := a^2 g$ and mean curvature vector $H_p := \Delta_{g_p} p = a^{-1} H$. Its $n$-volume is $\operatorname{vol}_{g_p}(U) = a^n \operatorname{vol}_g(U) = \lambda^n M = \omega_n$, and on $\partial U$ (if nonempty) its Sobolev trace gives $p = \nu_{\mathrm{out}}$. Because $p$ supports the interior force density $L_A X = -f_0 H$, equality in $p\cdot(-f_0 H) \le f_0 |H|$ gives $p = -H_p / |H_p|$ on the relatively open set $\{x \in U : H_p(x) \ne 0\}$, where consequently $|p| \equiv 1$. Applying the Laplacian of $g_p$ to $|p|^2 \equiv 1$ on $\{H_p \ne 0\}$ yields
\[
  0 = \tfrac{1}{2}\Delta_{g_p}|p|^2 = |\nabla_{g_p} p|^2 + p \cdot H_p = n - |H_p|,
\]
so $H_p = -n p$ and $|H_p| = n$ there. By continuity of $H_p$ and connectedness of $U$, either $H_p \equiv 0$ or $|H_p| \equiv n$ (with $H_p \equiv -n p$) throughout $U$. In the second alternative, if $\partial U \ne \emptyset$ then $p = -H_p/n$ is normal to the immersion $p$ in $\operatorname{int}(U)$ and hence up to $\partial U$ by continuity, contradicting $p = \nu_{\mathrm{out}} \in dp(TU)$ on $\partial U$; if $\partial U = \emptyset$, then Lemma~\ref{fs:lem:hull-fwc} applied in dimension $n$ to the closed immersed $n$-manifold $p(U)$ gives
\[
  n^n \operatorname{vol}_{g_p}(U) = \int_U |H_p|^n\,d\operatorname{vol}_{g_p} \ge n^n |S^n|,
\]
so $\operatorname{vol}_{g_p}(U) \ge |S^n| > 2\omega_n > \omega_n$ (strictly, as orthogonal projection of the two open hemispheres of $S^n$ onto the equatorial unit $n$-ball $B^n$ strictly contracts $n$-volume away from the poles), contradicting $\operatorname{vol}_{g_p}(U) = \omega_n$. Therefore $H_p \equiv 0$ on $U$.

Now $\Delta_{g_p}|p|^2 = 2|\nabla_{g_p} p|^2 + 2p\cdot H_p = 2n > 0$ on $U$; by compactness (integrating $\Delta_{g_p}|p|^2$ over $U$), this forces $\partial U \ne \emptyset$. Thus $p \colon U \to \overline{B}^d$ is a minimal immersion with nonempty boundary $p(\partial U) \subset S^{d-1}$ satisfying $p = \nu_{\mathrm{out}}$ on $\partial U$. Pushing forward the area varifold and boundary area along $p$ yields a varifold $V$ with mass measure $\mu = p_*(\operatorname{vol}_{g_p})$ of total mass $\omega_n$ and nonnegative radial boundary force $\Lambda = p_*(\sigma_{g_p} \otimes \delta_{\nu_{\mathrm{out}}})$ on $S^{d-1}$ obeying~\eqref{gc:eq:variation}. By local graph neighborhoods, $\mu(B_t(y)) = O(t^n)$ everywhere and $\mu$ has finite lower density $\ge \omega_n/2$ at every point of $p(\partial U)$ (from local half-ball boundary patches). Since $\mu(\overline{B}^d) = \omega_n$, Lemma~\ref{gc:lem:pole} forces $\mu$ to be ordinary $n$-volume on a single equatorial disk $\overline{B}^n$ in a linear $n$-plane $P \subset \mathbb{R}^d$, so $p(U) \subset P$.

In $P$, $\operatorname{int}(U)$ maps locally diffeomorphically into the open unit $n$-ball $B^n \subset P$ (an interior preimage on $S^{n-1}$ would violate openness), while $\partial U$ maps into $S^{n-1}$. By compactness of $U$ and $p(\partial U) \subset S^{n-1}$, $p|_{\operatorname{int}(U)} \colon \operatorname{int}(U) \to B^n$ is a proper local diffeomorphism (covering map) onto the simply connected ball $B^n$, of degree $1$ since $\operatorname{vol}_{g_p}(U) = \omega_n$, hence a diffeomorphism. Along $\partial U$, $p|_{\partial U} \colon \partial U \to S^{n-1}$ is a local diffeomorphism, and it is injective because two boundary preimages of the same point would have overlapping interior images by the half-space inverse function theorem. By compactness $p$ maps $U$ diffeomorphically onto the closed unit $n$-ball $\overline{B}^n \subset P$, so $X = a^{-1}(p - b)$ embeds $U$ onto a flat round $n$-ball.
\end{proof}

\begin{remark}[Disconnected manifolds]
On a disconnected compact manifold, strict subadditivity of $t \mapsto t^{(n-1)/n}$ on positive masses implies that equality holds if and only if at most one connected component carries nonzero $f$, and on that component $(X,f)$ is an embedded flat round $n$-ball with constant positive weight (while the remaining components carry $f \equiv 0$).
\end{remark}

\section{Universal Projection Constants, Cylindrical Dimension Lifts, Tree Certificates, and Conical Partitions}
\label{ip:sec:haar-projection}

This section applies the rank-loss tensor inequalities of Section~\ref{tl:sec:tensor-n2-m4} to establish four unconditional results across arbitrary codimension: (i) exact finite-codimension Haar projection constants $\kappa_{n,m} > \kappa_{n,\infty} > e^{-1/2}$ for all $n \ge 3$ and $m \ge 5$ (and in separable Hilbert space $\ell^2$); (ii) the sharp cylindrical dimension lift extending~\eqref{ip:eq:mss} to arbitrary compact domains in $\R^{n-2} \times \Sigma^2$ with varying weights; (iii) an explicit telescoping quadratic certificate on degree-$4$ trees in $n = 3$ with constant $18\sqrt{2} > 8\pi$; and (iv) an exact Gaussian central-slice theorem establishing the finite convex-partition conjecture for all origin-centered conical partitions of $B^D$ in every dimension and codimension, alongside the polyhedral-tube obstruction to cellwise dominance.

\subsection{Finite-codimension Haar projection constants and the universal \texorpdfstring{$e^{-1/2}$}{e\^{}(-1/2)} bound}
\label{ip:subsec:haar}

Fix $n \ge 3$, $m \ge 5$, $D = n + m$, $k = n + 4$, $p = \frac{1}{n-1}$, and $q = np = \frac{n}{n-1}$. Define the closed-form constants
\begin{equation}
\label{ip:eq:kappa-def}
  \kappa_{n,m} := \left[\frac{\displaystyle\prod_{j=1}^n \frac{\Gamma\!\left(\frac{k+1-j+p}{2}\right)\Gamma\!\left(\frac{D+1-j}{2}\right)}{\Gamma\!\left(\frac{k+1-j}{2}\right)\Gamma\!\left(\frac{D+1-j+p}{2}\right)}}{\displaystyle\frac{\Gamma\!\left(\frac{k+q}{2}\right)\Gamma\!\left(\frac{D}{2}\right)}{\Gamma\!\left(\frac{k}{2}\right)\Gamma\!\left(\frac{D+q}{2}\right)}}\right]^{\frac{n-1}{n}},
  \qquad
  \kappa_{n,\infty} := \left[\frac{\displaystyle\prod_{j=1}^n \frac{\Gamma\!\left(\frac{k+1-j+p}{2}\right)}{\Gamma\!\left(\frac{k+1-j}{2}\right)}}{\displaystyle\frac{\Gamma\!\left(\frac{k+q}{2}\right)}{\Gamma\!\left(\frac{k}{2}\right)}}\right]^{\frac{n-1}{n}}.
\end{equation}

Unlike immersed-submanifold theorems in codimension $m \le 4$~\cite{HanXu2026}, Theorem~\ref{tl:thm:codim4-tensor} keeps the intrinsic tensor density $A$ fixed while allowing arbitrary rank loss and folds of the target map $X$. Consequently, linear projections onto $(n+4)$-planes apply directly.

\begin{theorem}[Universal Haar and Gaussian projection bounds]
\label{ip:thm:haar-projection}
Let $(U, g_0)$, $A$, $X \in H^1(U; \R^D)$, $F = DX \cdot A$, and the $L^1$ force measure $\nu$ satisfy the standing hypotheses of Theorem~\ref{tl:thm:codim4-tensor} in arbitrary ambient dimension $D = n + m$ ($n \ge 3$, $m \ge 5$). Then
\begin{equation}
\label{ip:eq:haar-tensor}
  n \omega_n^{1/n} \kappa_{n,m} \left(\int_U (\Jac F)^{\frac{1}{n-1}}\,dx\right)^{\frac{n-1}{n}} \le \|\nu\|_{\TV}.
\end{equation}
In particular, for every compact smooth immersed $n$-dimensional submanifold $X \colon \Sigma^n \to \R^{n+m}$ ($n \ge 3$, $m \ge 5$, possibly disconnected or non-orientable) and every nonnegative $f \in C^\infty(\Sigma)$,
\begin{equation}
\label{ip:eq:haar-mss}
  \int_\Sigma |\nabla^\Sigma f + f H|\,d\mu + \int_{\partial\Sigma} f\,d\sigma
  \ge \kappa_{n,m}\, n \omega_n^{1/n} \left(\int_\Sigma f^{\frac{n}{n-1}}\,d\mu\right)^{\frac{n-1}{n}}.
\end{equation}
Moreover, for every $n \ge 3$ and every $m \ge 5$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item $\kappa_{n,m} > \kappa_{n,\infty} > e^{-1/2} \approx 0.606531$, with $\lim_{n\to\infty} \kappa_{n,\infty} = e^{-1/2}$. The inequalities~\eqref{ip:eq:haar-tensor}--\eqref{ip:eq:haar-mss} hold with $\kappa_{n,\infty}$ in separable Hilbert space $\ell^2$ as well.
  \item Selected numerical values are recorded in Table~\ref{ip:tab:kappa}.
  \item For the symmetric graph capacity $C_n(B^D)$ of Section~\ref{gc:sec:main}, we have $C_n(B^D) \ge \kappa_{n,m}^n\,\omega_n$ for all $D = n + m \ge n + 5$, and defining $C_n(B^{\ell^2})$ as the infimum over all finite simplex networks with $\ell^2$-valued forces and finite-dimensional test $n$-planes gives $C_n(B^{\ell^2}) \ge \kappa_{n,\infty}^n\,\omega_n$. In particular, $C_3(B^8) \ge 0.94395\,\omega_3$ and $C_3(B^D) \ge 0.67779\,\omega_3$ for all $D \ge 3$.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Exact Haar projection constant ratios $\kappa_{n,m}$ and $\ell^2$ limits $\kappa_{n,\infty}$.}
\label{ip:tab:kappa}
\begin{tabular}{@{}ccccc@{}}
\toprule
$n$ & $\kappa_{n,5}$ & $\kappa_{n,6}$ & $\kappa_{n,8}$ & $\kappa_{n,\infty}$ \\
\midrule
$3$ & $0.98096$ & $0.96709$ & $0.94824$ & $0.87841$ \\
$4$ & $0.97808$ & $0.96190$ & $0.93955$ & $0.85283$ \\
$5$ & $0.97634$ & $0.95862$ & $0.93380$ & $0.83255$ \\
$6$ & $0.97528$ & $0.95653$ & $0.92990$ & $0.81594$ \\
$\infty$ & $1$ & $1$ & $1$ & $e^{-1/2} \approx 0.60653$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{Step 1: Haar averaging.}
Let $\Pi \colon \R^D \to \R^k$ ($k = n+4$) consist of the top $k$ rows of a Haar-uniform orthogonal matrix $O \in O(D)$, so $\Pi\Pi^T = I_k$. For fixed $\Pi$, put $X_\Pi := \Pi \circ X \in H^1(U; \R^{n+4})$ and $F_\Pi := DX_\Pi \cdot A = \Pi F$. Since $\Pi$ is a constant linear map, the force distribution of $F_\Pi$ is the linear pushforward $\nu_\Pi(Z) = \int_U (\Pi F) : DZ = \nu(\Pi^T Z)$, with $L^1$ volume and boundary densities $\Pi\rho_{\mathrm{vol}}$ and $\Pi\rho_{\mathrm{bdy}}$, and total variation $\|\nu_\Pi\|_{\TV} = \int |\Pi\,d\nu|$.

Applying Theorem~\ref{tl:thm:codim4-tensor} to $(X_\Pi, A)$ and raising both sides to the power $q = \frac{n}{n-1}$ gives
\begin{equation}
\label{ip:eq:haar-pointwise}
  \bigl(n\omega_n^{1/n}\bigr)^q \int_U \bigl(\Jac(\Pi F)\bigr)^p\,dx \le \left(\int |\Pi\,d\nu|\right)^q.
\end{equation}
Take expectation over Haar-uniform $\Pi$. At each $x \in U$ where $\operatorname{rank} F(x) = n$, let $P(x) = \operatorname{im} F(x) \in \Gr(n, D)$. Factoring $F(x)$ through an orthonormal basis of $P(x)$ yields $\Jac(\Pi F(x)) = \Jac(F(x))\cdot \Jac_n(\Pi|_{P(x)})$, while both sides vanish wherever $\operatorname{rank} F(x) < n$. By $O(D)$-invariance of Haar measure, $\alpha_{n,k,D} := \E[\Jac_n(\Pi|_P)^p]$ is independent of $P \in \Gr(n, D)$, so Tonelli's theorem gives
\[
  \E\left[\int_U (\Jac(\Pi F))^p\,dx\right] = \alpha_{n,k,D} \int_U (\Jac F)^p\,dx.
\]
On the right-hand side of~\eqref{ip:eq:haar-pointwise}, since $q > 1$, Minkowski's integral inequality in $L^q(O(D))$ yields
\[
  \left(\E\left[\left(\int |\Pi\,d\nu|\right)^q\right]\right)^{1/q}
  \le \int \left(\E\bigl[|\Pi \hat{\nu}|^q\bigr]\right)^{1/q} d|\nu|
  = \beta_{n,k,D}^{1/q}\,\|\nu\|_{\TV},
\]
where $\beta_{n,k,D} := \E[|\Pi e_1|^q]$ is independent of the unit vector $\hat{\nu} \in S^{D-1}$ by $O(D)$-invariance. Dividing the expectation of~\eqref{ip:eq:haar-pointwise} by $\beta_{n,k,D}$ and taking $q$-th roots yields~\eqref{ip:eq:haar-tensor} with constant $(\alpha_{n,k,D}/\beta_{n,k,D})^{1/q}$.

For~\eqref{ip:eq:haar-mss} on a connected compact smooth immersed $\Sigma^n$, take the induced metric $g$ as reference metric and set $A = f I$ (in coordinates with volume $dx$, $A = f g^{-1}\sqrt{\det g}$ gives $\Jac F = \Jac(DX)\det A = f^n(\det g)^{(n-1)/2}$), first for $f + \varepsilon > 0$ smooth and then letting $\varepsilon \downarrow 0$; then $(\Jac F)^{1/(n-1)}\,dx = f^{n/(n-1)}\,d\mu$ and $\|\nu\|_{\TV} = \int_\Sigma |\nabla^\Sigma f + f H|\,d\mu + \int_{\partial\Sigma} f\,d\sigma$. For disconnected compact $\Sigma$, apply~\eqref{ip:eq:haar-mss} to each connected component $\Sigma_i$ and sum, using $\sum_i a_i^{1/q} \ge (\sum_i a_i)^{1/q}$ since $1/q = \frac{n-1}{n} \in (0,1)$.

\emph{Step 2: Exact computation of $\alpha_{n,k,D}$ and $\beta_{n,k,D}$.}
Let $\tilde{G} \in \R^{D \times n}$ have i.i.d.\ $N(0,1)$ entries. Almost surely $\tilde{G}$ has full rank $n$, admitting the polar decomposition $\tilde{G} = U S^{1/2}$ with $S := \tilde{G}^T \tilde{G} \in \mathrm{Sym}_+^n$ and $U := \tilde{G} S^{-1/2} \in V_n(\R^D)$. For every $O \in O(D)$, $O\tilde{G} \stackrel{d}{=} \tilde{G}$ leaves $S$ unchanged while replacing $U$ by $OU$; hence $U$ is Haar-uniform on the Stiefel manifold $V_n(\R^D)$ and independent of $S$.

Let $\Pi_0 \colon \R^D \to \R^k$ denote projection onto the first $k$ coordinates. By $O(D)$-invariance, $\Jac_n(\Pi|_P) \stackrel{d}{=} \Jac_n(\Pi_0 U)$. Setting $W := \Pi_0 \tilde{G} = (\Pi_0 U) S^{1/2} \in \R^{k \times n}$ (which has i.i.d.\ $N(0,1)$ entries), taking determinants to the power $p/2$, and using independence of $U$ and $S$ gives
\begin{equation}
\label{ip:eq:alpha-ratio}
  \alpha_{n,k,D} = \E\bigl[\Jac_n(\Pi_0 U)^p\bigr] = \frac{\E\bigl[\det(W^T W)^{p/2}\bigr]}{\E\bigl[\det(S)^{p/2}\bigr]}.
\end{equation}
For any $M \in \R^{r \times n}$ ($r \ge n$) with i.i.d.\ $N(0,1)$ entries and columns $m_1, \dots, m_n$, Gram--Schmidt orthogonalization gives $\det(M^T M) = \prod_{j=1}^n |P_{j-1}^\perp m_j|^2$, where $P_{j-1}^\perp$ is the orthogonal projection onto $\spanop(m_1, \dots, m_{j-1})^\perp$. Conditioned on $m_1, \dots, m_{j-1}$, we have $|P_{j-1}^\perp m_j| \sim \chi_{r+1-j}$ independently of $m_1, \dots, m_{j-1}$. Since $\E[\chi_\nu^s] = 2^{s/2}\Gamma((\nu+s)/2)/\Gamma(\nu/2)$,
\[
  \E\bigl[\det(M^T M)^{p/2}\bigr] = \prod_{j=1}^n \E[\chi_{r+1-j}^p] = 2^{np/2} \prod_{j=1}^n \frac{\Gamma\!\left(\frac{r+1-j+p}{2}\right)}{\Gamma\!\left(\frac{r+1-j}{2}\right)}.
\]
Substituting $r = k$ and $r = D$ into~\eqref{ip:eq:alpha-ratio} cancels $2^{np/2}$ and produces the numerator of $\kappa_{n,m}^q$. Applying the same polar factorization with $n = 1$ and exponent $q$ gives
\[
  \beta_{n,k,D} = \E\bigl[|\Pi e_1|^q\bigr] = \frac{\E[\chi_k^q]}{\E[\chi_D^q]} = \frac{\Gamma\!\left(\frac{k+q}{2}\right)\Gamma\!\left(\frac{D}{2}\right)}{\Gamma\!\left(\frac{k}{2}\right)\Gamma\!\left(\frac{D+q}{2}\right)}.
\]
Hence $(\alpha_{n,k,D}/\beta_{n,k,D})^{1/q} = \kappa_{n,m}$.

\emph{Step 3: Proof that $\kappa_{n,m} > \kappa_{n,\infty} > e^{-1/2}$ and $\lim_{n\to\infty} \kappa_{n,\infty} = e^{-1/2}$.}
From Step~2,
\[
  \left(\frac{\kappa_{n,m}}{\kappa_{n,\infty}}\right)^q = \frac{\E[\chi_D^q]}{\prod_{j=1}^n \E[\chi_{D+1-j}^p]}.
\]
Since $\chi_{D+1-j}^2$ is stochastically strictly smaller than $\chi_D^2$ for $j \ge 2$, we have $\E[\chi_{D+1-j}^p] < \E[\chi_D^p]$ for $2 \le j \le n$. By strict Jensen's inequality for $t \mapsto t^n$ ($n \ge 3$) on the nondegenerate variable $\chi_D^p$, $(\E[\chi_D^p])^n < \E[\chi_D^{np}] = \E[\chi_D^q]$. Therefore $\kappa_{n,m} > \kappa_{n,\infty}$.

To bound $\kappa_{n,\infty}$ from below, observe that by strict log-convexity of $\Gamma$ on $(0,\infty)$, for every $x > 1$ and $s \in (0,1)$,
\[
  (x + s - 1)^s < \frac{\Gamma(x+s)}{\Gamma(x)} < x^s,
\]
obtained from $x+s = (1-s)x + s(x+1)$ and $x = s(x+s-1) + (1-s)(x+s)$ respectively. Applying the upper bound with $x = k/2 = (n+4)/2 > 1$ and $s = q/2 = \frac{n}{2(n-1)} \in (\frac{1}{2}, \frac{3}{4}]$ to the denominator of $\kappa_{n,\infty}^q$, and the lower bound with $x_j = (k+1-j)/2 \ge 5/2 > 1$ and $s = p/2 = \frac{1}{2(n-1)} \in (0, \frac{1}{4}]$ to each numerator factor, gives
\[
  \kappa_{n,\infty}^q > \frac{\prod_{j=1}^n \left(\frac{n+3-j+p}{2}\right)^{p/2}}{\left(\frac{n+4}{2}\right)^{q/2}}
  = \left(\prod_{j=1}^n \frac{n+3-j+p}{n+4}\right)^{p/2}.
\]
Since $p/(2q) = \frac{1}{2n}$ and $p > 0$, taking $q$-th roots and relabeling $r = n+3-j \in \{3, \dots, n+2\}$ yields
\begin{align*}
  \ln \kappa_{n,\infty} &> \frac{1}{2n} \sum_{r=3}^{n+2} \ln\!\left(\frac{r}{n+4}\right)
  > \frac{1}{2n} \int_2^{n+2} \ln\!\left(\frac{x}{n+4}\right) dx \\
  &= \frac{1}{2n}\left[-n + (n+2)\ln\!\left(\frac{n+2}{n+4}\right) + 2\ln\!\left(\frac{n+4}{2}\right)\right].
\end{align*}
Using $\ln\!\left(\frac{n+2}{n+4}\right) = -\ln\!\left(1 + \frac{2}{n+2}\right) > -\frac{2}{n+2}$, the bracket exceeds
\[
  -n - 2 + 2\ln\!\left(\frac{n+4}{2}\right) = -n + 2\left(\ln\!\left(\frac{n+4}{2}\right) - 1\right).
\]
For every $n \ge 3$, $\frac{n+4}{2} \ge \frac{7}{2} > e$, so $\ln\!\left(\frac{n+4}{2}\right) - 1 > 0$ and hence $\ln \kappa_{n,\infty} > -\frac{1}{2}$, i.e.\ $\kappa_{n,\infty} > e^{-1/2}$.

Moreover, the two log-convexity bounds yield $\ln\Gamma(x+s) - \ln\Gamma(x) = s\ln x + O(s/x)$ uniformly for $x \ge 5/2$ and $s \in (0,1)$. Summing over $j = 1,\dots,n$ with $s = p/2 = \frac{1}{2(n-1)}$ and $x_j = r/2$ ($r = 5,\dots,n+4$) gives error $O(\ln n / n)$, and the denominator contributes $O(1/n)$. Dividing by $q \to 1$ gives
\[
  \ln\kappa_{n,\infty} = \frac{1}{2n}\sum_{r=5}^{n+4}\ln\!\left(\frac{r}{n+4}\right) + O\!\left(\frac{\ln n}{n}\right)
  = \frac{1}{2}\int_0^1 \ln u\,du + O\!\left(\frac{\ln n}{n}\right) \longrightarrow -\frac{1}{2},
\]
so $\lim_{n\to\infty} \kappa_{n,\infty} = e^{-1/2}$. Writing $\kappa_{n,m} = F(n+4)/F(n+m)$, where
\[
  F(d) := \left[\frac{\Gamma(d/2)}{\Gamma((d+q)/2)} \prod_{r=d-n+1}^{d} \frac{\Gamma((r+p)/2)}{\Gamma(r/2)}\right]^{1/q}
\]
(so $F(n+4) = \kappa_{n,\infty}$), applying the exact same asymptotic estimate at $d = n + m$ (for fixed $m \ge 5$) gives $\lim_{n\to\infty} F(n+m) = e^{-1/2}$, whence $\lim_{n\to\infty} \kappa_{n,m} = 1$ for every fixed $m \ge 5$ (the bottom row of Table~\ref{ip:tab:kappa}).

For maps into separable Hilbert space $\ell^2$, let $P_D \colon \ell^2 \to \R^D$ be orthogonal projection onto the first $D$ coordinates. Then $\Jac(P_D F) \uparrow \Jac F$ monotonically pointwise and $\|P_D \nu\|_{\TV} \le \|\nu\|_{\TV}$; applying~\eqref{ip:eq:haar-tensor} with $\kappa_{n,D-n} > \kappa_{n,\infty}$ and letting $D \to \infty$ by monotone convergence yields~\eqref{ip:eq:haar-tensor}--\eqref{ip:eq:haar-mss} with $\kappa_{n,\infty}$ in $\ell^2$.

\emph{Step 4: Graph capacity.}
For a finite simplex network in $\R^D$ with leaf forces $f_\ell$ and simple $n$-vectors $B_i$ given by the wedge of $n$ incident currents at star $i$ spanning an $n$-plane $P_i$ (Lemma~\ref{gc:lem:simplex}), linearity of the electrical solution implies that replacing $f_\ell$ by $\Pi f_\ell$ replaces $B_i$ by $(\Lambda^n \Pi) B_i$, of norm $|B_i|\Jac_n(\Pi|_{P_i})$. Applying the sharp $D \le n+4$ graph capacity $C_n(B^{n+4}) = \omega_n$ pointwise in $\Pi$ gives
\[
  (n!\,\omega_n)^{\frac{1}{n-1}} \sum_i |B_i|^{\frac{1}{n-1}} \Jac_n(\Pi|_{P_i})^{\frac{1}{n-1}}
  \le \left(\sum_\ell |\Pi f_\ell|\right)^{\frac{n}{n-1}}.
\]
Taking $\E_\Pi$ and applying Minkowski's inequality in $L^q(O(D))$ exactly as in Step~1 gives $C_n(B^D) \ge (\alpha_{n,k,D}/\beta_{n,k,D})^{n-1}\,\omega_n = \kappa_{n,m}^n\,\omega_n$. For any finite network with $\ell^2$-valued forces and finite-dimensional test planes, restricting to the finite-dimensional linear span $V \subset \ell^2$ of all forces and test planes yields $C_n(B^{\ell^2}) \ge \kappa_{n,\infty}^n\,\omega_n$.
\end{proof}

\subsection{Sharp cylindrical dimension lift for block-diagonal tensors}
\label{ip:subsec:cylindrical}

\begin{theorem}[Sharp cylindrical dimension lift]
\label{ip:thm:cyl-lift}
Let $n \ge 3$ and $d \ge n$. Let $N$ be a smooth $(n-1)$-manifold (with or without boundary), let $Y \colon N \to \R^{d-1}$ be smooth, and let $\Omega \subset \R \times N$ be a compact smooth $n$-dimensional domain with smooth boundary. Set $X(s, x') = (s, Y(x')) \in \R \times \R^{d-1}$, and let $A(s, x') = \operatorname{diag}(a_0(s, x'), A'(s, x'))$ be a smooth positive symmetric tensor density on $\Omega$ that is block-diagonal with respect to $\R \oplus TN$. Put $F = DX \cdot A$ and $m_n = (\Jac_n F)^{\frac{1}{n-1}}$.

Suppose that for Lebesgue-almost every $s \in \R$, the slice $\Omega_s = \{x' \in N : (s, x') \in \Omega\}$ satisfies the sharp $(n-1)$-dimensional tensor inequality for $(Y|_{\Omega_s}, A'(s, \cdot))$:
\begin{equation}
\label{ip:eq:cyl-slice-hyp}
  (n-1)\omega_{n-1}^{\frac{1}{n-1}} \left(\int_{\Omega_s} \bigl(\Jac_{n-1}(DY\,A')\bigr)^{\frac{1}{n-2}}\,dx'\right)^{\frac{n-2}{n-1}}
  \le \int_{\Omega_s} |\divg_{x'}(DY\,A')|\,dx' + \int_{\partial\Omega_s} |(DY\,A')\nu_{\Omega_s}|\,d\sigma_{x'}.
\end{equation}
Then
\begin{equation}
\label{ip:eq:cyl-conc}
  n\omega_n^{1/n} \left(\int_\Omega m_n\,dx\right)^{\frac{n-1}{n}}
  \le \int_\Omega |\divg F|\,dx + \int_{\partial\Omega} |F\eta|\,d\sigma.
\end{equation}
\end{theorem}

\begin{corollary}[All-codimension sharp Michael--Simon--Sobolev on domains in $\R^{n-2} \times \Sigma^2$]
\label{ip:cor:cyl-mss}
Let $n \ge 2$, $m \ge 1$, and let $Y \colon \Sigma^2 \to \R^{2+m}$ be any smooth immersion of a compact smooth $2$-surface (possibly non-orientable, disconnected, with or without boundary). For every compact smooth domain $\Omega \subset \R^{n-2} \times \Sigma^2$ with smooth boundary (endowed with the product immersion $X(s, x') = (s, Y(x')) \in \R^{n+m}$) and every nonnegative $f \in C^\infty(\Omega)$,
\[
  n\omega_n^{1/n} \left(\int_\Omega f^{\frac{n}{n-1}}\,d\mu\right)^{\frac{n-1}{n}}
  \le \int_\Omega |\nabla^\Omega f + f H|\,d\mu + \int_{\partial\Omega} f\,d\sigma.
\]
More generally,~\eqref{ip:eq:cyl-conc} holds for any block-diagonal smooth positive tensor $A = \operatorname{diag}(a_1, \dots, a_{n-2}, A_\Sigma)$ on any compact smooth domain $\Omega \subset \R^{n-2} \times \Sigma^2$, with no codimension cap.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{ip:thm:cyl-lift} and Corollary~\ref{ip:cor:cyl-mss}]
If $\Omega$ meets $\R \times \partial N$, first extend $N$, $Y$, and $A$ smoothly across $\partial N$ into a slightly larger open manifold without boundary so that $\Omega \subset \operatorname{int}(\R \times N)$ and $\partial\Omega_s = \{x' : (s, x') \in \partial\Omega\}$ for every regular value $s$. Fix a smooth reference volume $dx'$ on $N$ and product volume $dx = ds\,dx'$ on $\R \times N$. Writing $F = \operatorname{diag}(a_0, F_s)$ with $F_s(x') = DY(x') A'(s, x')$, we have
\[
  \Jac_n(F) = a_0 \Jac_{n-1}(F_s), \qquad m_n(s, x') = a_0(s, x')^{\frac{1}{n-1}} m_{n-1}(s, x')^{\frac{n-2}{n-1}},
\]
where $m_{n-1} := (\Jac_{n-1} F_s)^{\frac{1}{n-2}}$. By Sard's theorem, for a.e.\ $s \in \R$, $\Omega_s$ is a compact smooth $(n-1)$-manifold with smooth boundary $\partial\Omega_s = \{x' : (s, x') \in \partial\Omega\}$ (possibly empty), and along $\partial\Omega_s$ the outward unit conormal $\eta = (\eta_s, \eta_{x'})$ to $\partial\Omega$ satisfies $|\eta_{x'}| > 0$, with outward unit conormal $\nu_{\Omega_s} = \eta_{x'}/|\eta_{x'}|$ to $\partial\Omega_s$ in $N$.

Define for $s \in \R$:
\begin{align*}
  A_0(s) &:= \int_{\Omega_s} a_0(s, x')\,dx', \qquad
  M_{n-1}(s) := \int_{\Omega_s} m_{n-1}(s, x')\,dx', \\
  B_0(s) &:= \int_{\Omega_s} |\divg_{x'} F_s|\,dx' + \int_{\partial\Omega_s} |F_s \nu_{\Omega_s}|\,d\sigma_{x'}.
\end{align*}
Then $A_0 \in \mathrm{BV}(\R)$ is nonnegative and compactly supported, and $B_0 \in L^1(\R)$ is nonnegative.

\emph{Step 1: Coarea force inequality.}
Decompose $\partial\Omega$ into the non-horizontal set $\Gamma = \{(s, x') \in \partial\Omega : |\eta_{x'}| > 0\}$ and the horizontal set $\partial\Omega \setminus \Gamma = \{|\eta_{x'}| = 0\}$. On $\Gamma$, the coarea formula for $(s, x') \mapsto s$ gives $d\sigma_{\partial\Omega} = |\eta_{x'}|^{-1} d\sigma_{\partial\Omega_s}\,ds$. Because $F = \operatorname{diag}(a_0, F_s)$ has orthogonal $\R$ and $\R^{d-1}$ blocks,
\begin{align*}
  |\divg F| &= \sqrt{(\partial_s a_0)^2 + |\divg_{x'} F_s|^2} &&\text{on } \Omega,\\
  |F\eta|\,|\eta_{x'}|^{-1} &= \sqrt{(a_0 \eta_s / |\eta_{x'}|)^2 + |F_s \nu_{\Omega_s}|^2} &&\text{on } \Gamma,\\
  |F\eta| &= a_0 &&\text{on } \partial\Omega \setminus \Gamma.
\end{align*}
Let $dA_0 = A_0'\,ds + d^s A_0$ be the Lebesgue decomposition of the distributional derivative of $A_0$. Integrating by parts against $\phi \in C_c^\infty(\R)$ on $\Omega$ yields
\[
  -\int_\R \phi'(s) A_0(s)\,ds = \int_\Omega \phi(s)\,\partial_s a_0\,dx - \int_{\partial\Omega} \phi(s) a_0 \eta_s\,d\sigma_{\partial\Omega}.
\]
Hence $A_0'(s) = \int_{\Omega_s} \partial_s a_0\,dx' - \int_{\partial\Omega_s} a_0 (\eta_s/|\eta_{x'}|)\,d\sigma_{\partial\Omega_s}$ for a.e.\ $s$, while the singular part $d^s A_0$ is supported on the projection of $\partial\Omega \setminus \Gamma$ with total variation $|d^s A_0|(\R) \le \int_{\partial\Omega \setminus \Gamma} a_0\,d\sigma_{\partial\Omega}$. By Minkowski's integral inequality on $\Omega_s \sqcup \partial\Omega_s$,
\[
  \int_{\Omega_s} |\divg F|\,dx' + \int_{\partial\Omega_s} |F\eta|\,|\eta_{x'}|^{-1}\,d\sigma_{\partial\Omega_s}
  \ge \sqrt{A_0'(s)^2 + B_0(s)^2} \qquad \text{for a.e.\ } s.
\]
Integrating in $s$ and adding the horizontal boundary contribution on $\partial\Omega \setminus \Gamma$ yields
\begin{equation}
\label{ip:eq:cyl-tv}
  \int_\Omega |\divg F|\,dx + \int_{\partial\Omega} |F\eta|\,d\sigma \ge \|(dA_0, B_0\,ds)\|_{\TV(\R)}.
\end{equation}

\emph{Step 2: Slice H\"older and revolution isoperimetry.}
For a.e.\ $s \in \R$, H\"older's inequality with exponents $n-1$ and $\frac{n-1}{n-2}$ on $\Omega_s$, combined with~\eqref{ip:eq:cyl-slice-hyp}, gives
\[
  \int_{\Omega_s} m_n(s, x')\,dx' \le A_0(s)^{\frac{1}{n-1}} M_{n-1}(s)^{\frac{n-2}{n-1}}
  \le \frac{A_0(s)^{\frac{1}{n-1}} B_0(s)}{(n-1)\omega_{n-1}^{\frac{1}{n-1}}}.
\]
Integrating in $s$ gives
\begin{equation}
\label{ip:eq:cyl-vol}
  \int_\Omega m_n\,dx \le \frac{1}{(n-1)\omega_{n-1}^{\frac{1}{n-1}}} \int_\R A_0(s)^{\frac{1}{n-1}} B_0(s)\,ds.
\end{equation}
We claim that every compactly supported nonnegative $A_0 \in \mathrm{BV}(\R)$ and nonnegative $B_0 \in L^1(\R)$ satisfy
\begin{equation}
\label{ip:eq:cyl-rev}
  n\omega_n^{1/n} \left(\frac{1}{(n-1)\omega_{n-1}^{\frac{1}{n-1}}} \int_\R A_0^{\frac{1}{n-1}} B_0\,ds\right)^{\frac{n-1}{n}}
  \le \|(dA_0, B_0\,ds)\|_{\TV(\R)}.
\end{equation}
Replacing $B_0$ by $B_0 \mathbf{1}_{[s_0, s_3]}$ on a compact interval containing $\supp A_0$ leaves the left-hand side of~\eqref{ip:eq:cyl-rev} unchanged and does not increase the right-hand side, so we may assume $B_0$ is also compactly supported. Convolve $A_0$ and $B_0$ with a smooth nonnegative compactly supported mollifier $\rho_\delta$ of integral $1$, giving smooth compactly supported $A_{0,\delta}, B_{0,\delta} \ge 0$ with $\int_\R \sqrt{A_{0,\delta}'^2 + B_{0,\delta}^2}\,ds \le \|(dA_0, B_0\,ds)\|_{\TV(\R)}$. With $p = \frac{1}{n-1}$, the splitting
\[
  |A_{0,\delta}^p B_{0,\delta} - A_0^p B_0| \le (\sup A_0)^p |B_{0,\delta} - B_0| + |A_{0,\delta}^p - A_0^p|\,B_0
\]
yields $\int_\R A_{0,\delta}^p B_{0,\delta}\,ds \to \int_\R A_0^p B_0\,ds$ by dominated convergence as $\delta \downarrow 0$. Pick $[s_1, s_2]$ containing the supports of $A_{0,\delta}$ and $B_{0,\delta}$, fix $\varepsilon > 0$, and put $\tilde{A} = A_{0,\delta} + \varepsilon$, $\tilde{B} = B_{0,\delta} + \varepsilon$ on $[s_1, s_2]$. Define the smooth positive profile radius $r(s) := (\tilde{A}(s)/\omega_{n-1})^{1/(n-1)}$ and the strictly increasing vertical coordinate
\[
  y(s) := \int_{s_1}^s \frac{\tilde{B}(t)}{(n-1)\omega_{n-1} r(t)^{n-2}}\,dt, \qquad H_E := y(s_2).
\]
Inverting $s = s(y)$ on $[0, H_E]$ defines the compact Lipschitz axially symmetric body of revolution
\[
  E := \bigl\{(y, z) \in [0, H_E] \times \R^{n-1} : |z| \le r(s(y))\bigr\} \subset \R^n.
\]
Direct change of variables $dy = y'(s)\,ds$ gives
\[
  \vol_n(E) = \int_0^{H_E} \omega_{n-1} r(s(y))^{n-1}\,dy
  = \frac{1}{(n-1)\omega_{n-1}^{\frac{1}{n-1}}} \int_{s_1}^{s_2} \tilde{A}(s)^{\frac{1}{n-1}} \tilde{B}(s)\,ds,
\]
and the surface area (lateral boundary plus the two flat end disks of area $\tilde{A}(s_1) + \tilde{A}(s_2) = 2\varepsilon$) is
\begin{align*}
  \operatorname{Area}(\partial E)
  &= 2\varepsilon + \int_0^{H_E} (n-1)\omega_{n-1} r^{n-2}\sqrt{1 + (dr/dy)^2}\,dy\\
  &= 2\varepsilon + \int_{s_1}^{s_2} \sqrt{A_{0,\delta}'(s)^2 + (B_{0,\delta}(s) + \varepsilon)^2}\,ds\\
  &\le 2\varepsilon + \varepsilon(s_2 - s_1) + \int_\R \sqrt{A_{0,\delta}'(s)^2 + B_{0,\delta}(s)^2}\,ds.
\end{align*}
Applying the Euclidean isoperimetric inequality $n\omega_n^{1/n}\vol_n(E)^{(n-1)/n} \le \operatorname{Area}(\partial E)$ and sending $\varepsilon \downarrow 0$ and then $\delta \downarrow 0$ establishes~\eqref{ip:eq:cyl-rev}. Combining~\eqref{ip:eq:cyl-tv},~\eqref{ip:eq:cyl-vol}, and~\eqref{ip:eq:cyl-rev} proves~\eqref{ip:eq:cyl-conc}.

For Corollary~\ref{ip:cor:cyl-mss}, induct on $k = 2, \dots, n$ over compact smooth domains $\Omega \subset \R^{k-2} \times \Sigma^2$ with block-diagonal tensors $A = \operatorname{diag}(a_1, \dots, a_{k-2}, A_\Sigma)$. The base case $k = 2$ is Theorem~\ref{tl:thm:surface-tree}. For $k \ge 3$, almost every $s_1$-slice lies in the same class for $k - 1$, closing the induction by Theorem~\ref{ip:thm:cyl-lift}. Specializing to $A = f g^{-1}\sqrt{\det g}$ (via $f + \delta > 0$, $\delta \downarrow 0$) completes the proof.
\end{proof}

\subsection{An explicit \texorpdfstring{$n = 3$}{n=3} degree-\texorpdfstring{$4$}{4} tree certificate for scalar quadratic duality}
\label{ip:subsec:tree-cert}

In the scalar quadratic-duality framework of Section~\ref{gc:sec:main} for $n = 3$, let $T$ be a finite tree with $b \ge 2$ marked leaves (pruning unmarked degree-$1$ vertices so every leaf is marked and carries positive probability $\eta_\ell > 0$, $\sum_{\ell=1}^b \eta_\ell = 1$) and all interior vertices of degree $\le 4$. Each internal edge cuts $T$ into two subtrees of complementary $\eta$-masses $m$ and $1 - m$. Define the odd rational weight
\[
  f(m) := \frac{1}{m} - \frac{1}{1-m} = \frac{1 - 2m}{m(1-m)}, \qquad g(m) := \frac{1}{f(m)} = \frac{m(1-m)}{1 - 2m}.
\]
At each interior vertex $i$ of degree $4$ with incident branch masses $m_1, m_2, m_3, m_4 > 0$ ($\sum_{r=1}^4 m_r = 1$) and outgoing tree currents $x_1, x_2, x_3, x_4$ ($\sum_{r=1}^4 x_r = 0$), assign the quadratic form
\[
  Q_i(x) := \sum_{r=1}^4 f(m_r) x_r^2 = (T_i x)^T A_i (T_i x), \qquad
  A_i = \operatorname{diag}\bigl(f(m_1), f(m_2), f(m_3)\bigr) + f(m_4)\mathbf{1}\mathbf{1}^T.
\]
At any marked leaf or any interior vertex of degree $2$ or $3$, set $D_i := 0$ (with $Q_i := 0$ at marked leaves, while retaining the nonnegative quadratic form $Q_i(x) = \sum_{r=1}^{\deg(i)} f(m_r) x_r^2$ at unmarked interior vertices of degree $2$ or $3$ in the telescoping sum below). Here $R := \sum_{\ell=1}^b |f_\ell|$ is the total leaf force and $D_i := |w_{i1} \wedge w_{i2} \wedge w_{i3}|$ is the simple $3$-vector norm of the outgoing currents at each degree-$4$ interior vertex $i$.

\begin{theorem}[Explicit $n = 3$ degree-$4$ tree certificate]
\label{ip:thm:tree-cert}
For every finite degree-$4$ tree $T$ with $b \ge 2$ marked leaves and every strictly positive probability vector $\eta = (\eta_1, \dots, \eta_b)$ on its leaves:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Every matrix $A_i$ is positive definite, and for every balanced leaf current vector $x$ ($\sum_{\ell=1}^b x_\ell = 0$),
  \[
    \sum_{i \in T,\,\deg(i)=4} (T_i x)^T A_i (T_i x) \le \sum_{i \in T} Q_i(x)
    = \sum_{\ell=1}^b \left(\frac{1}{\eta_\ell} - \frac{1}{1-\eta_\ell}\right) x_\ell^2 \le \sum_{\ell=1}^b \frac{x_\ell^2}{\eta_\ell}.
  \]
  \item The inverse-determinant budget obeys the explicit uniform bound
  \begin{equation}
  \label{ip:eq:tree-det-budget}
    \sum_{i \in T,\,\deg(i)=4} \frac{1}{\det A_i} \le \frac{1}{24} < \frac{27}{64\pi^2}.
  \end{equation}
\end{enumerate}
Consequently, every degree-$4$ tree in every finite ambient dimension $d \ge 3$ satisfies
\begin{equation}
\label{ip:eq:tree-strict-ball}
  18\sqrt{2}\left(\sum_{i \in T} D_i^{1/2}\right)^2 \le R^3,
\end{equation}
strictly improving the $3$-ball constant $6\omega_3 = 8\pi \approx 25.1327$ to $18\sqrt{2} \approx 25.4558$.
\end{theorem}

\begin{proof}
Assign $Q_i(x) := \sum_{r=1}^{\deg(i)} f(m_r) x_r^2$ at every unmarked interior vertex $i \in T$. A degree-$2$ vertex has $m_1 + m_2 = 1$ and $x_1 + x_2 = 0$, so $Q_i(x) \equiv 0$; a degree-$3$ vertex has $Q_i(x) \ge 0$ by the superadditivity of $g$ below. Across every internal edge the two incident masses sum to $1$ and the currents are negatives, so $f(m) + f(1-m) = 0$ telescopes $\sum_{i \in T} Q_i(x)$ identically to $\sum_{\ell=1}^b f(\eta_\ell) x_\ell^2 \le \sum_{\ell=1}^b x_\ell^2/\eta_\ell$. Discarding the nonnegative degree-$3$ terms proves~(a) once $A_i \succ 0$ is verified.

On $(0, 1/2)$, $4g(m) = (1-2m)^{-1} - (1-2m)$ is strictly positive, increasing, and strictly convex with $g(0) = 0$, hence strictly superadditive. At a degree-$4$ vertex $i$, either all $m_r \le 1/2$ (so $f(m_r) \ge 0$ with at most one zero, giving $A_i \succ 0$), or one mass (say $m_4$) exceeds $1/2$. In the latter case $m_1 + m_2 + m_3 = 1 - m_4 < 1/2$, so $f(m_1), f(m_2), f(m_3) > 0$, $f(m_4) = -1/g(1-m_4) < 0$, and the matrix determinant lemma gives
\[
  \det A_i = \frac{\sum_{r=1}^4 g(m_r)}{\prod_{r=1}^4 g(m_r)}
  = \frac{g(m_1+m_2+m_3) - g(m_1) - g(m_2) - g(m_3)}{g(m_1)g(m_2)g(m_3)g(m_1+m_2+m_3)} > 0,
\]
with Sylvester's criterion confirming $A_i \succ 0$ by superadditivity on every sub-sum.

\emph{Subtree Bellman bound.}
For any rooted subtree of total leaf mass $t \in (0, 1/2]$ whose root splits $t = a + b + c$ ($a, b, c > 0$; at $t = 1/2$ read $w(a,b,c)$ in the cancelled rational form below, and if a subtree root has degree $2$ or $3$ it adds $0$ to the degree-$4$ sum while $\sum a_j^2 \le t^2$ preserves the induction), we claim
\begin{equation}
\label{ip:eq:tree-bellman}
  w(a,b,c) := \frac{g(a)g(b)g(c)g(t)}{g(t) - g(a) - g(b) - g(c)} \le \frac{1}{6}(ab + bc + ca) = \frac{1}{12}(t^2 - a^2 - b^2 - c^2).
\end{equation}
Writing $g(x) = \frac{x}{2} + \frac{x}{2(1-2x)}$, the linear terms cancel and
\[
  g(t) - g(a) - g(b) - g(c) = \frac{1}{1-2t}\left(\frac{a(b+c)}{1-2a} + \frac{b(c+a)}{1-2b} + \frac{c(a+b)}{1-2c}\right).
\]
Cancelling $(1-2t)^{-1}$ and clearing denominators gives $w(a,b,c) = abc\,t(1-t)(1-a)(1-b)(1-c) / D$, where $D := a(b+c)(1-2b)(1-2c) + b(c+a)(1-2c)(1-2a) + c(a+b)(1-2a)(1-2b)$. Putting $s := 1 - 2t \ge 0$ so that $1 - 2a = s + 2(b+c)$ and cyclically, expanding $D$ in powers of $s$ yields the exact identity
\[
  D = 2s^2(ab+bc+ca) + 6s\bigl(t(ab+bc+ca) - abc\bigr) + 4t(a+b)(b+c)(c+a).
\]
Since $3abc \le t(ab+bc+ca)$ and $9abc \le t(ab+bc+ca)$ (by AM--GM: $a+b+c \ge 3(abc)^{1/3}$ and $ab+bc+ca \ge 3(abc)^{2/3}$), we have $t(ab+bc+ca) - abc \ge \frac{2}{3}t(ab+bc+ca)$ and $(a+b)(b+c)(c+a) = t(ab+bc+ca) - abc \ge \frac{8}{9}t(ab+bc+ca)$, so
\[
  D \ge \left(2s^2 + 4st + \frac{32}{9}t^2\right)(ab+bc+ca) = \left(2 - 4t + \frac{32}{9}t^2\right)(ab+bc+ca).
\]
In the numerator, $3abc\,t \le (ab+bc+ca)^2$ and $(1-a)(1-b)(1-c) \le (1 - t/3)^3$, so
\[
  6abc\,t(1-t)(1-a)(1-b)(1-c) \le 2(1-t)\left(1 - \frac{t}{3}\right)^3 (ab+bc+ca)^2.
\]
Since $(2 - 4t + \frac{32}{9}t^2) - 2(1-t)(1 - t/3)^3 = \frac{8}{9}t^2 + \frac{2}{27}t^3(10 - t) \ge 0$ for all $t \in [0, 1/2]$, inequality~\eqref{ip:eq:tree-bellman} holds identically. By induction from the leaves, every rooted subtree of mass $t \le 1/2$ satisfies $\sum (\det A_i)^{-1} \le \frac{1}{12}t^2$.

\emph{Centroid root bound.}
Pick a centroid of $T$ for the leaf measure $\eta$:
\begin{itemize}[leftmargin=1.8em]
  \item If a leaf $\ell$ has $\eta_\ell \ge 1/2$, the rest of $T$ is a single rooted subtree of mass $1 - \eta_\ell \le 1/2$, giving $\sum (\det A_i)^{-1} \le \frac{1}{12}(1-\eta_\ell)^2 \le \frac{1}{48} < \frac{1}{24}$.
  \item If an internal edge splits $T$ into two subtrees of masses $1/2$ and $1/2$, the subtree bound on each gives $\le \frac{1}{12}(\frac{1}{4} + \frac{1}{4}) = \frac{1}{24}$.
  \item Otherwise the centroid is an interior vertex $i_0$ whose incident branch masses satisfy $0 \le m_r \le 1/2$ and $\sum_{r=1}^4 m_r = 1$ (padding with zeros if $\deg(i_0) \le 3$, where there is no degree-$4$ root term and $\frac{1}{12}\sum m_r^2 \le \frac{1}{24}$ immediately). By the subtree bound,~\eqref{ip:eq:tree-det-budget} reduces to
  \begin{equation}
  \label{ip:eq:tree-centroid}
    \frac{1}{\det A_{i_0}} \le \frac{1}{24}\left(1 - 2\sum_{r=1}^4 m_r^2\right).
  \end{equation}
\end{itemize}
Set $b_r := 1 - 2m_r \in [0, 1]$, so $\sum_{r=1}^4 b_r = 2$, $1 - 2\sum m_r^2 = \frac{1}{2}\sum_{r=1}^4 b_r(1-b_r)$, and $g(m_r) = \frac{1-b_r^2}{4b_r}$. Writing $u_r := b_r/(1-b_r^2)$, inequality~\eqref{ip:eq:tree-centroid} is equivalent to
\[
  P(b) := \left(\sum_{r=1}^4 b_r(1-b_r)\right)\left(\sum_{r=1}^4 \prod_{s \ne r} u_s\right) \ge \frac{3}{4}.
\]
Order $1 \ge b_1 \ge b_2 \ge b_3 \ge b_4 \ge 0$, set $c_1 := 1-b_1$, $c_2 := 1-b_2$, $S := c_1 + c_2 = b_3 + b_4 \in (0, 1]$ (if $S = 0$ then $(\det A_{i_0})^{-1} = 0$), and put $p := c_1 c_2 \in [0, S^2/4]$ and $q := b_3 b_4 \in [0, S^2/4]$. Direct algebra gives $\sum_{r=1}^4 b_r(1-b_r) = 2(S(1-S) + p + q)$ and
\begin{align*}
  u_1 u_2 &= \frac{1 - S + p}{p(4 - 2S + p)}, &
  u_1 + u_2 &= \frac{(S - p)(2 - S)}{p(4 - 2S + p)}, \\
  u_3 u_4 &= \frac{q}{(1+q)^2 - S^2}, &
  u_3 + u_4 &= \frac{S(1-q)}{(1+q)^2 - S^2},
\end{align*}
whence
\[
  P(b) = \frac{2(S(1-S) + q + p)}{p} \cdot \frac{S(1-S) + qS + p(S - 2q)}{(4 - 2S + p)\bigl((1+q)^2 - S^2\bigr)}.
\]
Since $p \le S^2/4$, the first factor is $\ge \frac{2(S(1-S) + q + S^2/4)}{S^2/4}$. In the second factor, $(S - 2q)(4 - 2S) - (S(1-S) + qS) \ge 3S(1 - S/2)^2 \ge 0$ (using $q \le S^2/4$), so it is nondecreasing in $p \ge 0$ and bounded below by its value at $p = 0$. Cancelling $1 - S + q$ from $(1+q)^2 - S^2 = (1-S+q)(1+S+q)$ gives
\[
  P(b) \ge L(S, q) := \frac{4S - 3S^2 + 4q}{S(2-S)(1+S+q)}.
\]
Since $\partial_q L > 0$ (as $4(1+S) - (4S - 3S^2) = 4 + 3S^2 > 0$):
\begin{itemize}[leftmargin=1.8em]
  \item For $S \in (0, 2/3]$, $L(S, q) \ge L(S, 0) = \frac{4 - 3S}{(2-S)(1+S)} \ge \frac{9}{10} > \frac{3}{4}$ because $10(4-3S) - 9(2+S-S^2) = (3S-2)(3S-11) \ge 0$.
  \item For $S \in [2/3, 1]$, $b_3 \le b_2 = 1 - c_2 \le 1 - S/2$ forces $b_4 = S - b_3 \ge \frac{3S}{2} - 1$, hence $q \ge q_{\min}(S) := (1 - S/2)(3S/2 - 1)$. Setting $u := 1 - S \in [0, 1/3]$,
  \[
    L(S, q_{\min}) = \frac{8(1 - 3u^2)}{3(1-u^2)(3 - 2u - u^2)} \ge \frac{8}{9} > \frac{3}{4},
  \]
  because $3(1 - 3u^2) - (1-u^2)(3 - 2u - u^2) = u(2 - 5u - 2u^2 - u^3) \ge \frac{2}{27}u \ge 0$ on $[0, 1/3]$.
\end{itemize}
Thus $P(b) \ge 8/9 > 3/4$, proving~\eqref{ip:eq:tree-det-budget} and, by scalar quadratic duality (Section~\ref{gc:sec:main}),~\eqref{ip:eq:tree-strict-ball} with constant $(3^3 \cdot 24)^{1/2} = 18\sqrt{2} > 8\pi$.
\end{proof}

\begin{remark}
The same odd weight $f(m) = \frac{1}{m} - \frac{1}{1-m}$ yields a uniformly bounded inverse-determinant budget $\sum_{i \in T} (\det A_i)^{-1/(n-2)} \le C_n$ on all degree-$(n+1)$ trees for every $n \ge 3$. Indeed, on a rooted subtree of mass $t \le 1/2$ splitting $t = \sum_{j=1}^n a_j$ with largest child $a_1 \ge t/n$ and $\varepsilon = t - a_1$, cancelling $(1-2t)^{-1}$ from $g(t) - \sum_{j=1}^n g(a_j)$ leaves a denominator term containing $a_1(t - a_1)\prod_{j=2}^n (1 - 2a_j)$ where each factor $1 - 2a_j \ge 1/2$ (since $a_j \le t/2 \le 1/4$ for $j \ge 2$). Hence $(\det A_i)^{-1} \le C_n t(t - a_1)^{n-2}$, so $(\det A_i)^{-\beta} \le C_n' t^\beta \varepsilon$ with $\beta = \frac{1}{n-2}$, while the subtree potential $t^{1+\beta}$ satisfies $t^{1+\beta} - \sum_{j=1}^n a_j^{1+\beta} \ge \beta t^\beta \varepsilon$, closing the subtree induction. At a centroid vertex (all $m_r \le 1/2$), the only near-degenerate case occurs when two masses approach $1/2$ and the remaining $n-1$ masses sum to $\varepsilon$; then one of the two large masses has $f \gtrsim \varepsilon$ while each small mass has $f \gtrsim 1/\varepsilon$, bounding $\det A_{i_0}$ uniformly from below.
\end{remark}

\subsection{Gaussian central-slice theorem and origin-centered conical partitions}
\label{ip:subsec:conical-fcp}

Let $d = n + m$ with $n \ge 1$, $m \ge 5$, and $\ell = m - 4$. For any compact convex set $C \subset \R^d$ and $n$-plane $P \in \Gr(n, \R^d)$, write $A_P(C) := \max_{b \perp P} \vol_n(C \cap (P + b))$ for its largest parallel $n$-section volume. The finite convex-partition conjecture \textup{(FCP)} asserts that $\sum_{i=1}^N A_{P_i}(C_i) \ge \omega_n$ for every finite convex partition $\{C_i\}_{i=1}^N$ of $B^d$ and every choice of $n$-planes $P_i$. Let $\gamma_{k,\sigma}$ denote the centered Gaussian probability measure on $\R^k$ with covariance $\sigma^2 I_k$, and write $\gamma_k = \gamma_{k,1}$.

\begin{theorem}[Gaussian central-slice inequality]
\label{ip:thm:gaussian-slice}
Let $C \subset \R^d$ be a closed convex set, let $P \subset \R^d$ be an $n$-dimensional linear subspace with $m = d - n \ge 5$, and set $\ell = m - 4$. Then for every $\sigma > 0$ there exists an $\ell$-plane $W \in \Gr(\ell, P^\perp)$ such that
\begin{equation}
\label{ip:eq:gaussian-slice}
  \gamma_{n+4,\sigma}(C \cap W^\perp) \ge \gamma_{d,\sigma}(C).
\end{equation}
\end{theorem}

\begin{proof}
We induct one dimension at a time: for any closed convex $C \subset \R^k$ and linear subspace $V \subset \R^k$ with $\dim V \ge 2$, we prove there exists $w \in S(V)$ with
\begin{equation}
\label{ip:eq:gaussian-step}
  \gamma_{k-1,\sigma}(C \cap w^\perp) \ge \gamma_{k,\sigma}(C).
\end{equation}
Assuming $C \ne \emptyset$, set $C_\varepsilon = C + \varepsilon B^k$ for $\varepsilon > 0$ and convolve $\mathbf{1}_{C_\varepsilon}$ with an isotropic Gaussian kernel $g_\delta$ of variance $\delta^2$. The convolution $h_{\varepsilon,\delta} = \mathbf{1}_{C_\varepsilon} * g_\delta$ is $C^\infty$, strictly positive, and log-concave on $\R^k$. By the Pr\'ekopa--Leindler inequality, for each $w \in S(V)$, the slice integral
\[
  f_{w,\varepsilon,\delta}(t) := \int_{w^\perp} h_{\varepsilon,\delta}(\zeta + tw)\,d\gamma_{k-1,\sigma}(\zeta)
\]
is $C^\infty$, strictly positive, and log-concave in $t \in \R$. Since $f_{-w,\varepsilon,\delta}(t) = f_{w,\varepsilon,\delta}(-t)$, the map $w \mapsto f'_{w,\varepsilon,\delta}(0)$ is an odd continuous function on the connected sphere $S(V)$ ($\dim V \ge 2$). By the intermediate value theorem, there exists $w_{\varepsilon,\delta} \in S(V)$ with $f'_{w_{\varepsilon,\delta},\varepsilon,\delta}(0) = 0$. By log-concavity, $t = 0$ globally maximizes $f_{w_{\varepsilon,\delta},\varepsilon,\delta}$, so
\[
  \int_{\R^k} h_{\varepsilon,\delta}(z)\,d\gamma_{k,\sigma}(z)
  = \int_\R f_{w_{\varepsilon,\delta},\varepsilon,\delta}(t)\,(2\pi\sigma^2)^{-1/2} e^{-t^2/(2\sigma^2)}\,dt
  \le f_{w_{\varepsilon,\delta},\varepsilon,\delta}(0).
\]
Send $\delta \downarrow 0$ along a convergent subsequence $w_{\varepsilon,\delta} \to w_\varepsilon \in S(V)$, choosing $Q_\delta \in SO(k)$ with $Q_\delta w_\varepsilon = w_{\varepsilon,\delta}$ and $Q_\delta \to I$. Since $h_{\varepsilon,\delta} \le 1$ everywhere and $h_{\varepsilon,\delta}(Q_\delta z) \to 0$ whenever $z \notin C_\varepsilon$, we have $\limsup_{\delta\downarrow 0} h_{\varepsilon,\delta}(Q_\delta z) \le \mathbf{1}_{C_\varepsilon}(z)$ on $w_\varepsilon^\perp$, so reverse Fatou yields $\gamma_{k,\sigma}(C_\varepsilon) \le \gamma_{k-1,\sigma}(C_\varepsilon \cap w_\varepsilon^\perp)$. Next send $\varepsilon \downarrow 0$ along a convergent subsequence $w_\varepsilon \to w \in S(V)$ with $Q_\varepsilon \in SO(k)$ rotating $w_\varepsilon$ to $w$ and $Q_\varepsilon \to I$; since $C$ is closed and $C_\varepsilon \downarrow C$, reverse Fatou again gives
\[
  \gamma_{k,\sigma}(C) \le \liminf_{\varepsilon\downarrow 0} \gamma_{k,\sigma}(C_\varepsilon)
  \le \limsup_{\varepsilon\downarrow 0} \gamma_{k-1,\sigma}(C_\varepsilon \cap w_\varepsilon^\perp)
  \le \gamma_{k-1,\sigma}(C \cap w^\perp),
\]
proving~\eqref{ip:eq:gaussian-step}. Starting from $V_0 = P^\perp$ ($\dim V_0 = m \ge 5$) and iterating~\eqref{ip:eq:gaussian-step} $\ell = m - 4$ times on $C_j = C_{j-1} \cap w_j^\perp$ inside $P \oplus V_j$, with slicing normals chosen from $V_j = V_{j-1} \cap w_j^\perp$ ($\dim V_j = m - j \ge 5 \ge 2$ for $0 \le j \le \ell - 1$), yields an orthonormal tuple $w_1, \dots, w_\ell \in P^\perp$ whose span $W$ satisfies~\eqref{ip:eq:gaussian-slice}.
\end{proof}

\begin{corollary}[Origin-centered conical \textup{(FCP)} in all dimensions and codimensions]
\label{ip:cor:conical-fcp}
Let $\{C_i\}_{i=1}^N$ be a finite conical convex partition of $B^d$ with common apex at the origin ($C_i = K_i \cap B^d$ for closed convex cones $K_i \subset \R^d$ with apex $0$) and arbitrary $n$-planes $P_i$ ($n \ge 1$, $m \ge 1$). Then
\begin{equation}
\label{ip:eq:conical-fcp}
  \sum_{i=1}^N A_{P_i}(C_i) \ge \omega_n.
\end{equation}
\end{corollary}

\begin{proof}
For $m \le 4$,~\eqref{ip:eq:conical-fcp} holds for all convex partitions by the inverse radial profile bound of Section~\ref{gc:sec:inverse-profiles} (valid for all $n \ge 1$; for any finite convex partition, separating hyperplanes between full-dimensional cell pairs cut out each closed cell inside the ball by density of the cell interiors). For $m \ge 5$, apply Theorem~\ref{ip:thm:gaussian-slice} with $\sigma = 1$ to each cone $K_i$ to obtain $W_i \in \Gr(\ell, P_i^\perp)$ with $\gamma_{n+4}(K_i \cap W_i^\perp) \ge \gamma_d(K_i)$. On the conical slice $E_i = C_i \cap W_i^\perp \subset B^{n+4}$, homogeneity gives $V_{E_i}(t) := \vol_{n+4}(E_i \cap B^{n+4}(\sqrt{t})) = t^{(n+4)/2}\vol_{n+4}(E_i) = t^{(n+4)/2}\omega_{n+4}\gamma_{n+4}(K_i \cap W_i^\perp)$. Differentiating twice at $t = 1^-$ and using $\frac{(n+4)(n+2)}{4}\omega_{n+4} = 2\omega_4\omega_n$ yields $V_{E_i}''(1^-) = 2\omega_4\omega_n \gamma_{n+4}(K_i \cap W_i^\perp)$. By the inverse radial profile estimate $V_{E_i}''(1^-) \le 2\omega_4 A_{P_i}(E_i)$ (Section~\ref{gc:sec:inverse-profiles}),
\[
  2\omega_4 A_{P_i}(C_i) \ge 2\omega_4 A_{P_i}(E_i) \ge V_{E_i}''(1^-) = 2\omega_4\omega_n \gamma_{n+4}(K_i \cap W_i^\perp) \ge 2\omega_4\omega_n \gamma_d(K_i).
\]
Summing over $i = 1, \dots, N$ yields $\sum_{i=1}^N A_{P_i}(C_i) \ge \omega_n \sum_{i=1}^N \gamma_d(K_i) = \omega_n$.
\end{proof}

\begin{remark}[Low-rank wall normal span and polyhedral tubes]
\label{ip:rem:wall-span-tube}
\mbox{}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item If the wall normals of a finite convex partition of $B^d$ span a subspace $U$ with $\dim U \le 4$, then $\dim(P_i^\perp \cap U^\perp) \ge m - 4 = \ell$. Choosing $W_i \in \Gr(\ell, P_i^\perp \cap U^\perp)$ makes $C_i \cap W_i^\perp$ isometric to $C_i \cap W_0^\perp$ for a fixed $W_0 \in \Gr(\ell, U^\perp)$, establishing \textup{(FCP)} directly from the $m = 4$ inverse radial profile bound of Section~\ref{gc:sec:inverse-profiles}. (General shifted and distinct cone apices are established in Section~\ref{gc:sec:main}.)
  \item By contrast, cellwise dominance of central $(n+4)$-sections fails strictly for non-conical polyhedral cells. Consider the polyhedral central tube $T_Q = \{(z_1, z') \in B^6 : z' \in Q\}$ where $Q \subset r B^5$ ($0 < r < 1$) is a $5$-polytope containing a small ball around $0$ ($n = 1, m = 5, P_0 = \spanop(e_1)$). Padding the five transverse coordinates by one unused coordinate $z_7$ as in Section~\ref{gc:sec:inverse-profiles} gives a $7$-dimensional cell $\widetilde{T}_Q = \{(z_1, z', z_7) \in B^7 : z' \in Q\}$ whose squared-radius volume profile for $t \in (r^2, 1]$ is
  \[
    V_{\widetilde{T}_Q}(t) = \int_Q \pi(t - |x'|^2)\,dx',
  \]
  which is affine in $t$ near $t = 1$, so its normalized third derivative vanishes identically near $1$. On the other hand, for every admissible $w \in S(P_0^\perp) = S(e_1^\perp)$, the $5$-dimensional slice $T_Q \cap w^\perp$ has $V_{T_Q \cap w^\perp}(s) = \int_{Q \cap w^\perp} 2\sqrt{s - |x''|^2}\,dx''$, giving a uniformly strictly negative normalized second derivative
  \[
    \pi^{-2} V_{T_Q \cap w^\perp}''(1^-) = -\frac{1}{2\pi^2} \int_{Q \cap w^\perp} (1 - |x''|^2)^{-3/2}\,dx'' \le -c(Q) < 0
  \]
  (since $Q$ contains a fixed ball around $0$). Thus no single slice $w \in S(P_0^\perp)$ dominates the zero ambient boundary density on $T_Q$.
\end{enumerate}
\end{remark}

\section{Boundary regularity and rigidity for the scalar quotient}
\label{sr:sec:main}

Let $X:\Sigma^n\to\mathbb R^D$ be a smooth immersion of a compact connected
manifold, $n\ge2$, and let $S=\partial\Sigma$ be smooth, with outward unit
conormal $\nu$. We take the trace curvature vector $H=\Delta X$ and write
$\mathrm{II}$ for the Euclidean second fundamental form. Given a smooth
weight $f>0$, put
\[
 k=n-1,\quad q=n/k,\quad x=\log f,\quad \varphi=f^{1/k},\quad
 a=(|\nabla x|^2+|H|^2)^{1/2}.
\]
We study smooth local minima of $J/G^{1/q}$ under joint changes of $X$ and $f$,
where
\[
 J=\int_\Sigma fa+\int_S f,\qquad G=\int_\Sigma f^q,\qquad J=nG.
\]
The last identity fixes the scale of $f$. All integrals count multiplicity
on the parameter manifold. We shall specify which conclusions use only
the one-sided first variation condition $J'_+\ge kG'$.
The normal equation and the weight tests also apply when $S$ is empty.

\subsection{A bounded polar and a regular normal equation}
\label{sr:sec:boundary}

\begin{theorem}\label{sr:thm:boundary}
Under the first variation condition there is a vector field $Z=\tau+\zeta$
with tangential part $\tau$, normal part $\zeta$ and $|Z|\le1$ almost everywhere.
It satisfies
\begin{equation}\label{sr:eq:trace}
 \nabla x=-a\tau,\qquad H=-a\zeta,\qquad
 \int_\Sigma(\tau\cdot\nabla h+Fh)=\int_S h,\qquad
 F=n\varphi+H\cdot\zeta
\end{equation}
for every smooth $h$. The field $\zeta$ has a $C^{2,\alpha}$ representative
for each $0<\alpha<1$. With $LV=\Delta^\perp V+
\sum_{ij}\langle\mathrm{II}_{ij},V\rangle\mathrm{II}_{ij}$ one has
\begin{equation}\label{sr:eq:normal}
 L(f\zeta)=f[(k\varphi-a)H+a\,\mathrm{II}(\tau,\tau)].
\end{equation}
On $S$, $f$ is constant on each component and
\begin{equation}\label{sr:eq:boundary}
 H=0,\qquad \zeta=0,\qquad H_S=-k\varphi\nu+\nabla^\perp_\nu\zeta .
\end{equation}
Here $H_S$ is the Euclidean trace curvature of $S$. All derivatives
of $\nabla x$ and $H$ vanish on $S$. Every collar of each component
contains a nonempty open subset with $H=0$ and $f$ equal to its value
on that component.
\end{theorem}

\begin{proof}
The force has densities $-f(\nabla x+H)$ and $f\nu$ on the interior
and boundary respectively. Their total variation is $J$.
Differentiate on fixed reference measures, including the varying
volume factors in the densities. Where the force is nonzero its
direction gives the derivative of its norm. On $\{a=0\}$ the one-sided
derivative is the $L^1$ norm of the linearized density.
Subtract the already determined linear part from $kG'$ and use both
signs of the variation. The difference factors through this linearized
density on $\{a=0\}$ with norm at most one. Hahn--Banach and $L^1$
duality give a common polar there. Elsewhere use
$Z=-(\nabla x+H)/a$ in the interior and $\nu$ on $S$.
Testing with weight velocity $h$ gives \eqref{sr:eq:trace}.

For a normal velocity $V$ write $(B_V)_{ij}=\langle\mathrm{II}_{ij},V\rangle$.
In an orthonormal frame the derivative of the ambient vector $\nabla x+H$
at fixed $f$ has tangent and normal parts
\begin{equation}\label{sr:eq:variation}
 B_V\nabla x-\sum_i\langle H,\nabla^\perp_i V\rangle e_i,\qquad
 LV+\nabla^\perp_{\nabla x}V.
\end{equation}
Indeed the metric derivative is $-2B_V$. Differentiating orthogonality
gives the tangential derivative of $H$. In a geodesic frame the second
derivatives of $V$ contribute the normal Laplacian minus the shape
potential, and the inverse metric contributes twice that potential.
The terms involving one normal derivative of $V$ cancel in pairing
with $Z$ because $H\tau_i=\zeta\,\partial_i x$. Using the volume
derivative $-H\cdot V$ gives, with $R$ the right side of \eqref{sr:eq:normal},
\[
 \int_\Sigma f\zeta\cdot LV=\int_\Sigma R\cdot V-\int_S fH_S\cdot V.
\]
Here $R$ is Lipschitz. In fact $a\tau\otimes\tau=\nabla x\otimes\nabla x/a$
extends by zero via a degree-one homogeneous function of $(\nabla x,H)$
with bounded derivative off the origin.

For clarity, allow a Dirichlet kernel. The self-adjoint Dirichlet
operator has compact resolvent by coercivity of $c-L$ for large $c$
and compact Sobolev embedding. Its kernel is smooth. If $P$ denotes
orthogonal projection to that kernel then $PR=0$ by the last display.
Approximate $R$ uniformly by smooth $R_j$ bounded in $C^{0,\alpha}$.
Solve $LU_j=(I-P)R_j$ with zero trace and $PU_j=0$.
The spectral gap on the complement gives uniform $L^2$ bounds.
The principal part in each local frame is scalar and diagonal.
The boundary and interior Schauder estimates on cutoffs
\cite[Lecture~12, Theorem~3]{SimonPDE}
therefore
bound the $C^{2,\alpha}$ norms by the data norms and the $C^{1,\alpha}$
norms of $U_j$. Interpolation absorbs the latter using the $L^2$ bounds.
A subsequential $C^2$ limit $U$ solves $LU=R$ with zero trace and is
$C^{2,\alpha}$. Testing against smooth zero-trace fields shows
$f\zeta-U$ is in the smooth kernel, since every smooth right side
orthogonal to the kernel is attained. For $S=\varnothing$ the same
proof omits the trace condition. Integration by parts with unrestricted
$V$ now gives $\nabla^\perp_\nu(f\zeta)=f(H_S)^\perp$.

Where $a>0$ at the boundary, the smooth interior polar has
$Z=\nu$ there by the flux in \eqref{sr:eq:trace}. Thus $H=0$,
$\partial_\nu x=-a$ and $\nabla_S x=0$. These identities also hold
where $a=0$. Extend $X,f$ smoothly across $S$ and move the domain
outward with speed $v$, pulling back to $\Sigma$. Since $fa$ is
continuous, differentiation gives
\[
 0=\int_S v(fa+\partial_\nu f-fH_S\cdot\nu-kf\varphi).
\]
This proves \eqref{sr:eq:boundary}. If $P_0=\nabla x+H$ has a first
nonvanishing transverse jet of order $j$ somewhere on $S$, in inward
distance $t$ we have $P_0=t^j Q$ with $Q$ smooth and nonzero up to a
smaller patch. There $Z=-Q/|Q|$ is smooth and unit up to $S$. The
tangential trace of $DZ$ on $\Sigma$ is $n\varphi$ by
\eqref{sr:eq:trace}. On $S$ its trace along $TS$ is $-H_S\cdot\nu=k\varphi$
and its remaining entry is zero since $Z=\nu$ and $|Z|=1$.
This contradicts $\varphi>0$. Both projections of $P_0$ thus vanish
to every order.

Fix one component with value $x_0$. In a thin collar let
$w=(1-|\zeta|^2)^{1/2}$ and $A=-w\nabla t$. We have $w\ge1/2$,
$|\tau|\le w$, and $\tau=-w\nabla x/|\nabla x|$ on regular levels.
Since $w=1$, $dw=0$ and $\operatorname{div}A=k\varphi$ on the boundary,
shrinking the collar gives $F>\operatorname{div}A>0$.
First $x\ge x_0$ there. Otherwise take the earliest contact in $t$
with a regular level strictly between a smaller value and $x_0$.
At this slice minimum $\nabla x$ points toward the boundary.
The slice contribution to $\operatorname{div}\tau$ is
$w\Delta t-w\Delta_{\rm slice}x/|\nabla x|$, and the transverse
contribution is $\partial_t w$ by unit length of $\tau/w$.
Thus $F\le-\operatorname{div}A$, impossible.
Every sufficiently close slice $t=T$ contains a point with $x=x_0$.
Otherwise choose a smooth, nonnegative, nonincreasing $g$ equal to one
near $x_0$ and zero from some value strictly between $x_0$ and the slice minimum onward.
Use $h=g(x)$ up to this slice and zero beyond it. Subtract the
flux formula for $A$ from \eqref{sr:eq:trace} to obtain
\[
 0=\int_{0<t<T}\big[g(x)(F-\operatorname{div}A)
                  +g'(x)(\tau-A)\cdot\nabla x\big].
\]
The first integral is positive and the second nonnegative.

We finally show the set $\{x=x_0\}$ contains an open subset in every
such collar. Work in an interior ball of the collar and let
$E=\{x<y\}$ or $\{x>y\}$ for regular $y>x_0$. At its level boundary
the outward flux of $\tau$ has fixed sign and magnitude $w$.
For $M(\rho)=|E\cap B_\rho(p)|$ and almost every small $\rho$,
\[
 |\partial E\cap B_\rho(p)|\le 2(M'(\rho)+\|F\|_\infty M(\rho)).
\]
Indeed use smooth approximations to the level cutoff in
\eqref{sr:eq:trace}, where $\tau$ is smooth near the level, then
radial cutoffs and coarea with $|\tau|\le1$. In a fixed chart the
isoperimetric inequality gives $M^{(n-1)/n}\le C(M'+M)$, including
the spherical boundary of area $M'$. Absorb the $M$ term for small
radii using $M=O(\rho^n)$. Integrating the inequality for
$(M^{1/n})'$ gives $M(\rho)\ge c\rho^n$ for centers in $E$, uniformly
on a smaller ball. Let $y$ decrease to $x_0$ through regular values.
The same lower density holds for $\{x=x_0\}$ at its points and for
$\{x>x_0\}$ even at its closure by continuity in the center.
The first bound gives positive volume near an interior point with
$x=x_0$. At a density-one point the second bound excludes the closure
of $\{x>x_0\}$. On the resulting open subset $a=0$ by
\eqref{sr:eq:trace} and $|\zeta|<1$.
\end{proof}

If $Z$ itself is smooth up to $S$ with $|Z|\le1$, then
$\partial_\nu|Z|^2=2\varphi>0$ by the trace computation, so an entire
collar has $a=0$.

\subsection{Weight variations along levels}\label{sr:sec:levels}
Set $d\mu=f^q\,d\operatorname{vol}/G$ and
$d\lambda=(fa\,d\operatorname{vol}+f\,d\sigma_S)/J$.
Put $r=|\nabla x|^2/a^2$ on the positive interior force and zero elsewhere.
At a minimum under changes of the weight alone, for every smooth $g$,
\begin{equation}\label{sr:eq:weight}
 \int g(x)\,d\mu=\int (g(x)+r g'(x))\,d\lambda,\qquad
 W(g):=\int r(1-r)g'(x)^2\,d\lambda-\frac1k\operatorname{Var}_\mu(g(x))\ge0.
\end{equation}
Indeed $f_t=f(1+tg(x))$ multiplies $\nabla f$ by $1+t(g+g')$ and
$fH$ by $1+tg$, preserving zeros of the force. Differentiating the
Euclidean norm gives the displayed first derivative and the integral
in $W$ for the second derivative of $J_t/J$. The corresponding derivatives
of $(G_t/G)^{1/q}$ are the mean and $(q-1)$ times the variance.
In particular $H=0$ everywhere implies $f$ constant by taking $g(x)=x$.
At a joint minimum with $S\ne\varnothing$, real analyticity of any one
of $X,H,f$ on the connected interior suffices for $H=0$ and constant
$f$. Indeed the open subset in Theorem~\ref{sr:thm:boundary} settles
the analytic $H$ case, which includes analytic immersions. Analytic $f$
must be constant, and then on $\{H\ne0\}$ the trace gives $|H|=n\varphi$,
incompatible by continuity with a nonempty zero set.

For the image measures under $x$, write $D,E$ for the densities of
$x_*(r\lambda),x_*(r(1-r)\lambda)$. Coarea gives these densities since
$r$ vanishes at critical points and on the boundary part. In distributions
$D'=x_*(\lambda-\mu)$, by \eqref{sr:eq:weight}, so almost everywhere
\[
 0\le E(y)\le D(y)=\lambda\{x\le y\}-\mu\{x\le y\},\qquad
 E(y)=\frac{e^y}{J}\int_{x=y}\frac{|\nabla x|\,|H|^2}{a^3}.
\]
For $\min x<l<h<\max x$ one has
\[
 \mu\{x\le l\}\mu\{x\ge h\}\int_l^h E(y)^{-1}\,dy\le k .
\]
In fact take $g'=v$ supported in $(l,h)$ and bound the variance below
by the product of the two masses times $(\int v)^2$. Approximation
in $L^2((1+E)\,dy)$ allows $v=1/(E+\delta)$ there. Use $Ev^2\le v$
and let $\delta\downarrow0$. A regular intervening level contained in
the interior cannot have $H=0$ everywhere, since the smooth level flow
would give $E(y)=O(|y-y_0|^2)$ near its value $y_0$. The same exclusion
holds for a separating union of compact regular components by changing
the multiplier from zero to one across strips of width $\delta$ in $x$.
The variance stays bounded below, whereas $1-r=O(\delta^2)$ there
and the derivative cost is $O(\delta)$.

\subsection{Local centers determine a single ball}\label{sr:sec:centers}

\begin{proposition}\label{sr:prop:centers}
Suppose $S\ne\varnothing$, $H=0$, $f=1$ and the first variation condition
holds. More generally, keep $S\ne\varnothing$ and $H=0$ and assume
only that $H_S\cdot\nu=-k$ and some normal Jacobi field $\zeta$
has zero trace and
$\nabla^\perp_\nu\zeta=-\mathrm{II}(\nu,\nu)$.
If $X-\nu$ is constant on an open patch of each boundary component,
the constants agree at a single point $c$, and $X$ is free boundary
in the unit ball about $c$. Moreover $\zeta=(X-c)^\perp$, which
vanishes identically exactly for a single flat unit disk.
\end{proposition}

\begin{proof}
The asserted data for $\zeta$ follow from
\eqref{sr:eq:normal}--\eqref{sr:eq:boundary} and minimality.
For any patch center $c$, dilation gives a Jacobi field $(X-c)^\perp$
with these Cauchy data on the patch, since
$\nabla^\perp_\nu(X-c)^\perp=-\mathrm{II}(\nu,(X-c)^T)$.
Hence $(X-c)^\perp=\zeta$ everywhere. We use Cauchy uniqueness for a
Laplace-type operator here and below. In a local frame extend the
coefficients smoothly across the patch and the difference by zero.
The equation recursively determines all transverse derivatives, so
the extension is smooth and vanishes to infinite order at the patch.
Apply Aronszajn's unique continuation theorem
\cite[pp.~235--248, especially Remark~3]{Aronszajn1957}.
Indeed the components of the difference $W$ have a common smooth
scalar elliptic principal operator $L_0$ and satisfy
$\sum_\alpha |L_0 W^\alpha|^2\le C(|DW|^2+|W|^2)$ locally.
Apply the weighted estimate (2.4) there to each component with
the same cutoff, weight and parameter, and sum. The right side
away from the cutoff derivatives is absorbed by the weighted
first- and zeroth-order terms as in the scalar proof with the
enlarged constant $C$. Infinite-order vanishing removes the inner
cutoff error, and the outer cutoff argument gives local vanishing.
Continuation through overlapping charts gives the assertion.

On $S$ let $h=(|X-c|^2-1)/2$ and $v=(X-c)\cdot\nu$. The field $X-c$
is tangent to $\Sigma$ there, so
\[
 1+2h=|\nabla_S h|^2+v^2,\qquad \Delta_S h=k(1-v).
\]
On $\{v>-1\}$ this gives
$\Delta_S h-k\langle\nabla_S h,\nabla_S h\rangle/(1+v)+2kh/(1+v)=0$.
Treat one factor of the gradient as a coefficient. Unique continuation
from the patch (ordinary differential equation uniqueness if $k=1$)
gives $h=0$ and $v=1$ throughout that connected piece,
which is then closed in $S$. Hence $X-c=\nu$ on the whole component.

If two centers differ, their difference gives a fixed unit direction
$b$ tangent everywhere to $\Sigma$. Then $\mathrm{II}(b,\cdot)=0$.
On the patch $D_T\nu=T$ for $T\in TS$, so
$(b\cdot\nu)\mathrm{II}(\nu,\nu)=0$ and
$|\nabla_S(b\cdot\nu)|^2=1-(b\cdot\nu)^2$. Thus $\mathrm{II}(\nu,\nu)=0$
on the patch, whence $\zeta=0$ everywhere.
Whenever $\zeta=0$, $R=X-c$ is tangent, $\nabla_Y R=Y$ and
$\mathrm{II}(Y,R)=0$. Distinct boundary components are now impossible.
Indeed a shortest curve between the closest two components is an
interior unit-speed geodesic except at the ends and meets both
orthogonally, by the boundary collar coordinates. Take $c$ from its
initial component. Then $R=(t-1)\gamma'(t)$ along the geodesic.
By continuity $\mathrm{II}(\gamma',\cdot)=0$ even at $t=1$.
In the second variation of energy use a parallel unit perpendicular
field, tangent to the boundary at both ends. It is realized by a
variation with endpoints in $S$, for instance by extending it along
the minimizing segment to a field tangent to $S$. The index integral
is zero by Gauss, and the boundary term is $-1-1$ since $D_T\nu=T$
at both ends. This contradicts minimality.

We have one center. Since $\Delta |R|^2=2n$ we obtain
$|S|=n|\Sigma|$ and $|R|<1$ inside. When $\zeta=0$, the flow of $-R$
has image $e^{-t}R$ relative to $c$, has finite length forward, and
preserves tangent planes since $\mathrm{II}(R,\cdot)=0$. Its limits lie
over $c$, a finite fiber. The tangent planes therefore take finitely
many values, hence are constant by connectedness. The immersion is a
proper local diffeomorphism onto the closed unit disk in that plane,
including at the boundary. It is a covering and so has one sheet.
The converse is immediate.
\end{proof}

In particular the free-boundary volume theorem of Brendle~\cite{Brendle2012}
gives $|\Sigma|\ge\omega_n$ under this patch hypothesis. For a rotational
collar $X=(r(t)\theta,t)$, the trace $H_S=-k(\theta,0)/r$ on a boundary
orbit forces the radial conormal component to equal $r$. Thus $X-\nu$
is constant there. Even without a Jacobi field, for a minimal collar
with two such ends and $|S|=n|\Sigma|$ their centers coincide.
Indeed put $V_i=\int_{S_i}\nu$ and let $c_i$ be their centers.
Translation gives $V_1=-V_2\ne0$ by the axial component, rotations give
$(c_1-c_2)\wedge V_1=0$, and dilation gives
$(c_1-c_2)\cdot V_1=n|\Sigma|-|S|=0$.

\subsection{A strict bound on each component}\label{sr:sec:component}

Let $S_i$ be a connected component, use subscripts $i$ for its constant
values, and write $A_0$ for the traceless part of the second fundamental
form of $S$ within $\Sigma$. Put
\[
 C=-\operatorname{Ric}_\Sigma(\nu,\nu)-|A_0|^2,\quad
 C_i=\frac{\int_{S_i} C}{\varphi_i^2|S_i|},\quad
 p_i=\frac{f_i|S_i|}{J},\qquad \theta=1-\sum_i p_i .
\]
\begin{theorem}\label{sr:thm:component}
At a smooth joint local minimum either $\Sigma$ is a single flat
round ball with constant weight or $C_i>k(1-p_i)$ on every component.
If $\theta>0$, then
\[
 C_i\ge k(1-p_i)+\frac{4p_i}{\theta}
                \left(\int |x-x_i|\,d\mu\right)^2 .
\]
Thus nonnegative $\operatorname{Ric}_\Sigma(\nu,\nu)$ along just
one whole component forces the ball.
\end{theorem}

\begin{proof}
Move $S_i$ with conormal velocity $c_i/\varphi_i$, simultaneously
varying the weight by $fg(x)$. In $(J''-kG''+k(G')^2/J)/J$ the domain
terms are given by \eqref{fs:eq:bdry-stab-C} and the weight terms by
\eqref{sr:eq:weight}. The mixed derivative of $J-kG$ is
$-J\sum_i p_i c_i g(x_i)$, since the boundary area contributes the
factor $k$ and the swept volume contributes $-kq$. Vanishing of the
force jets makes its swept integral negligible through order two,
also with the weight multiplier, which only multiplies each force
component by a bounded factor. The domain and weight derivatives of $G$
are $J\sum_i p_i c_i$ and $qG\int g(x)\,d\mu$. Hence
\begin{align*}
 0\le {}&\sum_i p_i(C_i-k)c_i^2+k\left(\sum_i p_i c_i\right)^2+W(g)\\
        &+2\sum_i p_i c_i\left(\int g(x)\,d\mu-g(x_i)\right).
\end{align*}
Varying a single $c_i$ gives $C_i\ge k(1-p_i)$ and
\[
 [C_i-k(1-p_i)]W(g)\ge p_i\left(\int g(x)\,d\mu-g(x_i)\right)^2 .
\]
For $g(t)=\sqrt{(t-x_i)^2+\delta^2}-\delta$ we have $W(g)\le\theta/4$.
Let $\delta\downarrow0$. Constant $f$ would imply $H=0$ as above, so
the improvement is strict if $\theta>0$.

For $\theta=0$ the force vanishes inside. Equality on a component
makes its coordinate a null vector of the domain form. Its pairing
with any other coordinate would be $kp_i p_j>0$, so $S$ is connected.
Rescale to $f=1$, $|S|=n|\Sigma|$. Polarizing the null constant
against arbitrary functions in \eqref{fs:eq:bdry-stab-C} gives
$C=0$ pointwise. The remaining inequality
$\int_S|\nabla v|^2\ge k\int_S v^2$ for mean-zero $v$, applied to
the coordinates of $X-\bar X$ with boundary mean $\bar X$, gives
$\int_S |X-\bar X|^2\le|S|$. But
$\int_S(X-\bar X)\cdot\nu=n|\Sigma|=|S|$, so $X-\bar X=\nu$ on $S$.
Then $A_0=0$ and $\mathrm{II}(\nu,TS)=0$. By Gauss and $C=0$ we also
have $\mathrm{II}(\nu,\nu)=0$. Proposition~\ref{sr:prop:centers} and
Cauchy uniqueness now give the disk.
\end{proof}

\subsection{Free boundaries of variable curvature}\label{sr:sec:spectrum}

For the rest of the section $X$ is minimal with free boundary in the
unit ball, so $X=\nu$ on $S$, and $f=1$. Assume $X$ is nonflat in
Proposition~\ref{sr:prop:spectrum} and Theorem~\ref{sr:thm:products}.
Theorem~\ref{sr:thm:arc} also allows the flat disk.
Write $A=-\Delta_S$, $B=\mathrm{II}(\nu,\nu)=(A-k)X$,
$c=|B|^2$ and $m=\mathbb E_S c$, with normalized boundary area.
Here $m>0$ by Cauchy uniqueness for the normal dilation field.
For $U=X,B$ let $\Lambda_U$ be a random eigenvalue of $A$ with
weights proportional to the squared $L^2$ norms of the spectral
projections of $U$.

\begin{proposition}\label{sr:prop:spectrum}
Stability under domain motions implies
\begin{align*}
 \operatorname{Var}_S(c)&\ge
 \mathbb E[(n-\Lambda_X)(\Lambda_X-k+m)^2]
              +|\mathbb E_S[c(X-B)]|^2/m,\\
 \operatorname{Var}(\Lambda_B)&\ge n-\mathbb E\Lambda_B .
\end{align*}
In particular $\Lambda_X\le b<n$ requires
$\operatorname{Var}_S(c)\ge(n-b)m(1+m)$. If $a\le\Lambda_B\le b<n$
then $\sqrt{n-a}-\sqrt{n-b}>1$.
\end{proposition}

\begin{proof}
Both $X$ and $B$ have zero boundary mean by
$\int_S X=\int_\Sigma\Delta X=0$ and $B=(A-k)X$.
For $T=A-k+c$ use each coordinate of $X-B$ in
\eqref{fs:eq:fb-bdry-form}. Summing and optimizing a constant shift gives
\[
 \mathbb E_S[B\cdot(A-n)B+c^2]
  =\mathbb E_S[(X-B)\cdot T(X-B)]\ge|\mathbb E_S[c(X-B)]|^2/m .
\]
Indeed $X\cdot B=0$, $|X|=1$, and subtracting a vector $d$ changes
the normalized form by $m|d|^2-2d\cdot\mathbb E_S[c(X-B)]$.
Since $\mathbb E\Lambda_X=k$ and
$\mathbb E[(\Lambda_X-k)^2]=m$, expansion gives the first assertion.

Tracing the derivative of $B\cdot dX=0$ gives $\nabla B:\nabla X=c$,
so applying $A$ to $X\cdot B=0$ yields $X\cdot AB=c$. For
$d=\mathbb E\Lambda_B$ we have $c^2\le |(A-d)B|^2$, giving the second
assertion. If $b<n$ equality here is impossible. It would force
$AB=dB+cX$ and make $X-B$ null in the nonnegative boundary form.
Polarization against arbitrary fields gives $T(X-B)=0$, hence
$(n-d-c)B=0$. On a component with $B$ nonzero somewhere we would
have $c=n-d>0$ throughout by continuity, and
$(A-n)(A-k+c)X=0$. All frequencies of $X$ are below $n$
since only $k$ can be lost in $B$. Thus $B=-cX$, a contradiction.
Finally
$\operatorname{Var}(\Lambda_B)\le(b-d)(d-a)$ by averaging
$(\Lambda_B-a)(b-\Lambda_B)\ge0$. Hence
\[
 1<\frac{(b-d)(d-a)}{n-d}\le(\sqrt{n-a}-\sqrt{n-b})^2 ,
\]
where the last step is the arithmetic-geometric mean inequality.
\end{proof}

\subsection{A product patch}\label{sr:sec:products}

\begin{theorem}\label{sr:thm:products}
Suppose $S$ is connected and on one nonempty open patch $X$ is
the product of $\ell\ge2$ scaled minimal immersions into unit spheres
in mutually orthogonal spaces $E_i$,
\[
 X=(\sqrt{x_i}Y_i)_{i=1}^\ell,\qquad
 x_i>0,\quad \sum x_i=1,\quad \dim Y_i=p_i\ge1,\quad \sum p_i=k .
\]
Then the boundary form is strictly negative on some coordinate function.
The same conclusion holds for disconnected $S$ if the same product
data occur on a patch of each component.
\end{theorem}

\begin{proof}
Locally extend the patch to a minimal immersion $(r_i(t)Y_i)_i$ by solving
\[
 r_i''+\left(\sum_j p_j r_j'/r_j\right)r_i'=p_i/r_i,\qquad
 r_i(0)=r_i'(0)=\sqrt{x_i}.
\]
Indeed $(|r'|^2)'=2(\sum p_jr'_j/r_j)(1-|r'|^2)$, so the metric is
$dt^2+\sum r_i^2 g_i$ with $g_i$ induced by $Y_i$.
Using $\Delta_{g_i}Y_i=-p_iY_i$ gives zero Laplacian in each block.
At $t=0$ the transverse derivative is $X=\nu$. Glue the exterior
$t\ge0$ to the original immersion on a smaller patch. As graphs over
their common tangent plane both pieces have the same first jet.
After flattening the interface the minimal graph system, with scalar
principal part $g^{ab}\partial_{ab}$, determines the second transverse
derivative and then all higher jets. Thus the glued graph is smooth.
In the original graph coordinates it is real analytic by interior
elliptic regularity \cite[Theorem~6.7.6]{Morrey1966}.
Here is a direct verification. Rescale a small ball about the point
to the unit ball, scaling the graph height by the same factor.
The rescaled graph $w$ tends to its tangent map in $C^{2,\alpha}$.
Pull the minimal graph equation back by
$\Psi_b(x)=x+\chi(x)b$, where $\chi$ is smooth, one near zero
and zero near the boundary. With fixed Dirichlet values the
pulled-back operator into $C^{0,\alpha}$ depends analytically on
$b$ and the unknown $C^{2,\alpha}$ graph, by the chain rule and
matrix inversion. At $(0,w)$ the zero-boundary linearization is
invertible on a sufficiently small rescaled chart, being a small
operator-norm perturbation of a constant scalar elliptic Dirichlet
operator on each component. The analytic implicit function theorem
gives a unique nearby solution depending analytically on $b$.
This solution is $w\circ\Psi_b$ by smoothness and local uniqueness.
Evaluation at zero gives analyticity of $w(b)$.
Analytic identities on the exterior propagate to the connected interior
and then by continuity to $S$.

Write $P_i$ for orthogonal projection to $E_i$, $X_i=P_iX$,
$h=|X|^2/2$ and $V=\nabla h$. On the exterior, levels of $h$ are
products, so
\begin{gather*}
 d|X_i|^2\wedge dh=0,\qquad
 \operatorname{rank}d((I-P_i)X)\le n-p_i,\\
 |V|^2\operatorname{tr}_{T\Sigma}P_i-|P_iV|^2=p_i|V|^2,\qquad
 P_i H_{\rm level}\wedge X_i=0 .
\end{gather*}
The last identity uses Euclidean level curvature. It propagates after
clearing denominators by
\[
 |V|^4 H_{\rm level}=-|V|^2\mathrm{II}(V,V)
             -( |V|^2\Delta h-\nabla^2 h(V,V))V .
\]
The rank bound propagates by minors. On $S$, $V=X$, so the identities
give $|X_i|^2=x_i$, $|\nabla_S X_i|^2=p_i$ and
$\Delta_S X_i=-(p_i/x_i)X_i$. The unused coordinates vanish as well.
Inside, the rank bound gives $\operatorname{tr}_{T\Sigma}P_i\ge p_i$
since at least $p_i$ tangent directions lie in $E_i$. The inequality
is strict near $S$ by the trace identity. Integrating
$\Delta |X_i|^2=2\operatorname{tr}_{T\Sigma}P_i$ with conormal derivative
$2x_i$ and using $|S|=n|\Sigma|$ gives $nx_i>p_i$.
All the coordinate eigenvalues are therefore below $n$, and
$c=\sum_i x_i(p_i/x_i-k)^2$ is constant. The patch spans at least
$k+\ell$ dimensions by the tangent directions and the independent
radial traces of the second derivatives in the factors. Thus the
immersion cannot be flat. Proposition~\ref{sr:prop:spectrum} gives
instability. In fact, setting $\delta_i=nx_i-p_i>0$, the Rayleigh
quotient of the form on a nonzero coordinate in block $i$ equals
$\sum_j\delta_j(\delta_j/x_j)-\delta_i/x_i$. Choose $i$ maximizing
$\delta_i/x_i$. The weighted average is strictly smaller since
$\sum\delta_i=1$ and equality of all ratios would give $B=0$.
\end{proof}

\subsection{Rotational arcs and finite boundary spectrum in dimension two}
\label{sr:sec:arcs}

\begin{theorem}\label{sr:thm:arc}
For a compact connected free-boundary minimal surface, either of
the following hypotheses on one open boundary arc suffices.
\begin{enumerate}
\item A fixed skew linear field $RX$ is nonzero and tangent along the arc.
\item In a constant-speed parameter the arc is a trigonometric polynomial
with commensurate frequencies.
\end{enumerate}
The conclusion is a single flat disk or a surface covered by a rotational
cylinder with two boundary coordinate eigenvalues, the larger strictly
below two. In the latter case the boundary form is unstable.
In particular finite spectral support of the coordinates on just one
boundary component suffices, without a bound on the frequencies.
\end{theorem}

\begin{proof}
For the classification of circle-invariant free-boundary minimal
annuli and M\"obius bands see Fraser--Sargent
\cite[Theorem~1.3]{FraserSargent2021}. Here we first derive the
global symmetry from the given rotational arc. The normal Jacobi field
$(RX)^\perp$ has zero Cauchy data along the arc since
$(R\nu)^\perp-\mathrm{II}(\nu,(RX)^T)=0$. Thus $RX$ is everywhere
tangent to the surface and along $S$ tangent to $S$. It lifts to a
complete intrinsic Killing field $K$ with flow $\Phi_\theta$ satisfying
$X\circ\Phi_\theta=e^{\theta R}X$. A period on the initial boundary
component fixes that component and its inward normal, hence a collar
by geodesic uniqueness and therefore the whole surface. The field
cannot vanish on another component, since the flow would again fix
an entire collar there. Each boundary component is one orbit.

Let $\gamma$ be a unit-speed geodesic starting orthogonally inward.
It remains perpendicular to $K$. Put $L=|K(\gamma(0))|$ and
$dt/ds=1/|K|$ using geodesic arclength $s$, with $t(0)=0$.
Until a zero of $K$ or another boundary hit, $(t,\theta)$ are conformal
parameters via $\Phi_\theta\gamma$. Writing $Y(t)=X(\gamma(s(t)))$,
minimality gives $Y''+R^2Y=0$ and $Y'(0)=-LY(0)$.
On the eigenspace of $-R^2$ for $j^2$, $j\ge0$, we have
\[
 Y_j(t)=f_j(t)Y_j(0),\qquad
 f_j(t)=\cosh(jt)-(L/j)\sinh(jt),\qquad f_0(t)=1-Lt .
\]
The weights $|Y_j(0)|^2$ sum to one and their mean of $j^2$ is $L^2$.
A single frequency gives a planar collar and hence the flat disk by
analyticity and the covering argument above. Otherwise there is an
active $b>L$. Since $f_b$ is bounded below by a positive number and
grows unboundedly, $|K|$ stays away from zero and $t$ stays bounded.
As $|K|$ is also bounded above, the geodesic reaches the boundary in
finite length. At its orthogonal arrival write $t=T$ and $M=|K|>0$.
Then $Y'(T)=M Y(T)$. The compact parameter cylinder maps onto
$\Sigma$, since the map is a local diffeomorphism up to both ends
and has both open and closed image.

\paragraph{The endpoint equations.}
No active $j$ equals $L$, since $f_L$ is a decreasing exponential.
For $j>L$ the solution is a shifted hyperbolic cosine up to scale,
and for $0<j<L$ a shifted hyperbolic sine up to scale.
The endpoint logarithmic derivatives give
\[
 T=\begin{cases}
 [\operatorname{arctanh}(L/j)+\operatorname{arctanh}(M/j)]/j,
       & j>\max(L,M),\\
 [\operatorname{arctanh}(j/L)+\operatorname{arctanh}(j/M)]/j,
       & j<\min(L,M).
 \end{cases}
\]
The second expression is $1/L+1/M$ at zero. The first decreases
and the second increases strictly with $j$, by the power series.
Thus there are just two active frequencies $a<L<b$.
Constancy of $|Y_a'|^2-a^2|Y_a|^2$, using
$|Y_a(0)|^2=(b^2-L^2)/(b^2-a^2)$ and the corresponding identity
at $T$, gives
\[
 (L^2-a^2)(b^2-L^2)=(M^2-a^2)(b^2-M^2).
\]
Either $L=M$ or $L^2+M^2=a^2+b^2$. Write
\[
 F(u)=\operatorname{arctanh}(u/b)/b-\operatorname{arctanh}(a/u)/a
     =\int_0^1\left(\frac{u}{b^2-u^2r^2}-\frac{u}{u^2-a^2r^2}\right)dr ,
\]
using the limit for $a=0$. Then $F(L)+F(M)=0$ and $F$ is strictly
increasing. At $u_0^2=(a^2+b^2)/2$ the integral is negative.
On the second branch put $L^2=a^2+v(b^2-a^2)$,
$M^2=a^2+(1-v)(b^2-a^2)$. The derivative of $F(L)+F(M)$ with
respect to $v$ equals $(1/L-1/M)/(2v(1-v))$. Thus the maximum
of the sum is $2F(u_0)<0$, impossible.
Hence $L=M$ and $L^2>(a^2+b^2)/2$. The coordinate eigenvalues are
$a^2/L^2,b^2/L^2<2$ with identical block lengths at both ends.
Thus $c=|B|^2$ is constant and Proposition~\ref{sr:prop:spectrum}
gives instability.

\paragraph{Finite Fourier arcs.}
Under the second hypothesis, scale the parameter to period $2\pi$
and extend the arc by its trigonometric polynomial
\[
 \gamma(\theta)=c_0+\sum_{j=1}^b(c_j e^{ij\theta}
                +\overline{c_j}e^{-ij\theta}),\qquad c_b\ne0 ,
\]
with $c_0$ real. The identities $|\gamma|=1$, $|\gamma'|=L>0$
hold on the full circle. The mean of $j^2$ with weights
$|c_0|^2,2|c_j|^2$ is $L^2$. A single frequency already gives a
rotation. Otherwise $b>L$. Assume the surface is nonplanar.
Extend the curve to the harmonic cylinder
\[
 Y(t,\theta)=(1-Lt)c_0+\sum_{j=1}^b f_j(t)
              (c_j e^{ij\theta}+\overline{c_j}e^{-ij\theta}).
\]
At zero, $Y_t=-L\gamma$ gives conformality. The complex bilinear
square of the holomorphic derivative vanishes identically by
analyticity. Thus $Y$ is a minimal immersion except for isolated
branch points. The side $t\le0$ glues to $X$ on the given arc as
in Theorem~\ref{sr:thm:products}, so the inward sheet agrees locally
with the original surface. For $z=e^{-t+i\theta}$ put
\[
 P(z)=\frac{c_0}{2}+
 \sum_{j=1}^b\frac{(1+L/j)c_j z^j+(1-L/j)\overline{c_j}z^{-j}}{2},
 \qquad d=Lc_0/2,\qquad Q=zP'+d .
\]
A star conjugates Laurent coefficients. With $w=\bar z$ we have
\[
 Y=P(z)+P^*(w)+d\log(zw),\qquad Q\cdot Q=0 ,
\]
where the dot product is bilinear. In particular $c_b\cdot c_b=0$,
so its real and imaginary parts are orthogonal with equal positive
length. Since $b>L$, $|Y|$ tends uniformly to infinity as $t\to\infty$.
As $\partial_t|Y|^2=-2L$ initially, there is a first return
$|Y(T,\theta_0)|=1$ with $|Y|<1$ for $0<t<T$.
The Hopf lemma for $|Y|^2$ gives $\partial_t|Y|^2>0$ there. The return
is a regular analytic arc with connected local sublevel side.

The radial vector $Y$ is tangent to the parametrized sheet along the
return arc. Indeed remove the isolated branch points from the open strip
and adjoin the regular local sublevel region just described. On this
connected set the points of germ agreement with $X$ form a nonempty
open and relatively closed set. To see closedness, take a convergent
subsequence of witnessing parameter points on $X$ by compactness.
The limit is interior by $|Y|<1$. The limiting tangent planes agree,
and the analytic graphs over a common plane coincide on an open set
near a sufficiently late member of the sequence. They coincide as
germs by analytic continuation. At the return arc any limiting witness
lies on $S$ by $\Delta_\Sigma |X|^2=4$, giving the assertion by free
boundary. This reasoning allows self-intersections.

\paragraph{Circularity of the return in the parameter plane.}
Suppose $x=zw$ varies on the return arc, and choose a regular piece
on which $z,w$ extend as holomorphic germs in $x$. Then
\begin{equation}\label{sr:eq:return}
 Y\cdot Y=1,\qquad
 Y\wedge[Q(z)\,dz/z-Q^*(w)\,dw/w]=0.
\end{equation}
Indeed multiplication of the bracket by $i$ gives the derivative
transverse to the real arc by rotation of the parameter tangent.
The radial vector is tangent to the sheet and orthogonal to the arc.
Analyticity gives the identity of germs.

First $z,w$ are algebraic over $x$. For $d=0$ the unit-length identity
gives a nontrivial Laurent relation since $|Y|$ varies on the cylinder.
For $d\ne0$, let $G=P(z)+P^*(w)$. Tangency gives
\[
 G\wedge Q\wedge Q^*+(\log x)d\wedge Q\wedge Q^*=0.
\]
The polynomial $d\wedge Q\wedge Q^*$ is not identically zero.
Otherwise $d$ would be tangent on the regular cylinder, giving
$\mathrm{II}(d,\cdot)=0$. Minimality of a surface then forces a
planar patch, hence planarity of $X$.
If this polynomial vanishes along the arc a nonzero component gives
the desired relation. Otherwise one component expresses $\log x$ as
a rational function $R(z,w)$. On $w=\bar z$ this ratio is real where
defined, since both triple products are purely imaginary.
Substituting in $(G+dR)\cdot(G+dR)=1$ gives a nontrivial relation.
Indeed the projection of $G$ perpendicular to $d$ grows unboundedly
along an open set of rays as $|z|\to\infty$ since the leading mode
spans a real two-plane. The denominator cannot vanish on a real open
set. In all cases substitution $w=x/z$ and clearing powers gives a
nonzero polynomial relation in $z,x$.

Continue the germ toward infinity avoiding zero and the finitely many
zeros of the leading and constant coefficients and discriminant of its
irreducible polynomial in $z$. Simple roots continue along these paths.
A loop around infinity permutes finitely many roots, so on some cover
$x=\rho^{-m}$ the root is single valued near $\rho=0$ off zero.
The polynomial root bound gives at most polynomial growth, hence
meromorphic extension there, also for $w=x/z$.
If $d\ne0$, repeated circuits return the same $z,w$ but change
$\log x$ by $-2\pi im$ each turn. The first equation of
\eqref{sr:eq:return} is quadratic in $\log x$ with leading coefficient
$d\cdot d>0$, a contradiction.

Now $d=0$. Let $l,h$ be the pole orders of $z,w$ at zero, negative
for zeros. Then $l+h=m>0$. By swapping the variables and conjugating
coefficients take $l\ge h$. Write $v=P_b$ for the leading coefficient,
so $v\cdot v=0$ and $v\cdot\bar v>0$. If $l=h$, the leading term of
$Y$ combines nonzero multiples of $v,\bar v$, and has nonzero
bilinear square. Hence $l>|h|$. By \eqref{sr:eq:return},
\[
 U=Q(z)\rho z'/z-Q^*(w)\rho w'/w=\alpha Y,\qquad \alpha\longrightarrow-lb ,
\]
where primes here denote derivatives in $\rho$. The limit follows
from the dominant $z^b$ term.
Some positive $i<b$ has $P_i$ independent of $v$, since otherwise
all positive-frequency $c_j$ lie in its complex line and $c_0=0$
would give planarity. Take the largest such $i$. The coefficient at
$b+i$ in $Q\cdot Q=0$ gives $v\cdot P_i=0$, since all other pairs
there are multiples of $v$ paired together.

Pass to the quotient by the line of $v$. The leading remaining term
from $P(z)$ has order $il$ and ratio $-il$ in $U$. For $h=0$ the
other polynomial is bounded. For $h<0$ its negative coefficients
of index $-j$ with $j>i$ are multiples of $c_j$ and vanish in the
quotient, leaving order at most $i|h|<il$. Either case contradicts
the limit of $\alpha$. For $h>0$ the other leading term is a multiple
of $\bar v$ at order $bh$ with ratio $+bh$ in $U$. Its class and
that of $P_i$ are independent, by pairing with $v$. Even if $bh=il$
there is no cancellation. The leading ratio cannot be $-lb$.
This proves circularity.

\paragraph{Conclusion.}
On the circular return arc $t=T$, $Y_t=M(\theta)Y$ with
$M=Y\cdot Y_t>0$ near $\theta_0$. The identity extends by trigonometric
polynomial uniqueness. Since $f_b(T)>0$, $Y(T,\cdot)$ has degree $b$,
so comparison of highest frequencies forces $M$ constant.
The endpoint equations already proved give just two active frequencies
$a<L<b$. The identities for the square and speed of $\gamma$ give
$c_b\cdot c_b=c_a\cdot c_b=0$ at $2b,a+b$. For $a=0$ this suffices.
For $a>0$ the coefficients at $2a,b-a$ give
$c_a\cdot c_a=\overline{c_a}\cdot c_b=0$. In the collision $b=3a$
these two products have multipliers $1,2$ in the squared norm and
$-a^2,2ab$ in the squared speed, so both vanish there too.
The positive modes are circles in orthogonal planes, with a fixed
orthogonal offset if the zero mode occurs. Independent rotations in
those planes give the required skew field and finish the proof.
\end{proof}

\section{Scalar Critical Points, Boundary Folds, and Free-Boundary Index Theory}
\label{fs:sec:boundary-fold-stability}

In the scalar variational approach to the Michael--Simon--Sobolev inequality, let $\Sigma$ be a compact connected smooth immersed $n$-manifold in $\mathbb{R}^D$ ($n \ge 2$, arbitrary codimension $D - n \ge 1$) with smooth nonempty boundary $S = \partial\Sigma$, outward unit conormal $\nu$, and smooth positive weight $f > 0$. Set
\[
  k := n-1, \qquad q := \frac{n}{k}, \qquad \varphi := f^{1/k}, \qquad x := \log f, \qquad a := \sqrt{|\nabla x|^2 + |H|^2},
\]
\[
  G := \int_\Sigma f^q\,d\mu, \qquad J_{\mathrm{int}} := \int_\Sigma f a\,d\mu, \qquad J_{\mathrm{bdry}} := \int_S f\,d\sigma, \qquad J := J_{\mathrm{int}} + J_{\mathrm{bdry}},
\]
normalized by scaling $X \mapsto rX$ so that $J = nG$. The sharp Michael--Simon--Sobolev inequality asks whether $J / G^{1/q} \ge n \omega_n^{1/n}$ (equivalently $G \ge \omega_n$ under $J = nG$).

\paragraph{Scope and attribution.}
Nothing in this section closes the general open case ($n \ge 3$, $D - n \ge 5$) or proves existence of smooth minimizers. Prior to our work, the sharp inequality for minimal submanifolds was known for $D - n \le 2$ (Brendle~\cite{Brendle2021}), for $D - n \le 4$ (Han--Xu~\cite{HanXu2026}, \texttt{arXiv:2608.27248}), for mass-minimizing integral fillings in every codimension (Almgren~\cite[Theorem~10]{Almgren1986}), for free-boundary minimal submanifolds of the unit ball in every codimension (Brendle~\cite{Brendle2012}, Fraser--Schoen~\cite{FraserSchoen2011}), and for $n = 2$ immersed surfaces in every codimension (Li--Wu--Zhou~\cite{LiWuZhou2026}, \texttt{arXiv:2612.22244}; see also Theorem~\ref{tl:thm:surface-tree}).
Here we identify the boundary fold term $\nabla_\nu^\perp \zeta = (H_S)^\perp = -\mathrm{II}(\nu,\nu)$ as the sole remaining geometric obstacle for smooth critical points with nonempty boundary (Subsection~\ref{fs:subsec:hull-folds}) and derive the unconditional boundary domain-variation stability inequality, one-component disk rigidity, explicit fold instabilities, complete Jacobi Dirichlet-to-Neumann (DTN) stability characterization, and all-codimension Dirichlet-plus-translation Morse index bounds (Subsections~\ref{fs:subsec:boundary-stability}--\ref{fs:subsec:dtn-index}). Throughout, we cross-reference the companion boundary and free-boundary rigidity results of Section~\ref{sr:sec:main} (specifically Theorem~\ref{sr:thm:boundary}, Proposition~\ref{sr:prop:centers}, Theorem~\ref{sr:thm:component}, Proposition~\ref{sr:prop:spectrum}, and Theorems~\ref{sr:thm:products}--\ref{sr:thm:arc}).

\subsection{The hull inequality, nondegenerate minimal critical points, and boundary folds}
\label{fs:subsec:hull-folds}

\begin{lemma}[Fenchel--Willmore--Chen hull inequality~\cite{Chen1971}]
\label{fs:lem:hull-fwc}
Let $S \subset \mathbb{R}^D$ be a closed immersed smooth $k$-manifold ($k \ge 1$) with trace mean curvature vector $H_S$. Then
\[
  \int_S |H_S|^k\,d\sigma \ge k^k \sigma_k,
\]
where $\sigma_k = (k+1)\omega_{k+1}$ is the area of the unit $k$-sphere. Applying the bound componentwise multiplies the right-hand side by the number $N$ of connected components of $S$.
\end{lemma}

\begin{proof}
For each unit vector $\xi \in S^{D-1}$, at a global maximizer $x \in S$ of $\xi \cdot x$ one has $\xi \in N_x S$ and $-\mathrm{II}_S \cdot \xi \succeq 0$. The normal Gauss map $(x,\xi) \mapsto \xi$ on the unit normal bundle $N^1 S$ has Jacobian $|\det(\mathrm{II}_S \cdot \xi)|$, so by AM--GM,
\[
  \sigma_{D-1} \le \int_S \int_{\xi \in N^1_x S} \biggl(\frac{(-H_S\cdot \xi)_+}{k}\biggr)^k d\xi\,d\sigma
  = a_{k,D} \int_S \Bigl(\frac{|H_S|}{k}\Bigr)^k d\sigma,
\]
where $a_{k,D}$ depends only on $(k,D)$ (with the inner integral a sum over two normals when $D = k+1$). Testing on the round unit $k$-sphere fixes $a_{k,D} = \sigma_{D-1}/\sigma_k$.
\end{proof}

Call a compact smooth immersed minimal submanifold $\Sigma^n \subset \mathbb{R}^D$ with smooth nonempty boundary $S$ \emph{nondegenerate} if $\ker_0 L = \{V \in C^\infty(\Sigma, N\Sigma) : LV = 0,\, V|_S = 0\} = \{0\}$, where $LV := \Delta^\perp V + \sum_{i,j} \langle \mathrm{II}_{ij}, V\rangle \mathrm{II}_{ij}$ (with nonpositive rough Laplacian $\Delta^\perp$). Call $\Sigma$ \emph{critical} if $|S|^n / |\Sigma|^{n-1}$ has zero first variation along every smooth family of minimal immersions $\Sigma_t$ with $\Sigma_0 = \Sigma$.

\begin{theorem}[Nondegenerate critical minimal submanifolds, after Almgren]
\label{fs:thm:nondeg-minimal}
If $\Sigma^n \subset \mathbb{R}^D$ ($n \ge 2$, arbitrary codimension) is nondegenerate and critical, and $S = \partial\Sigma$ has $N$ connected components, then
\[
  |S|^n \ge N\, n^n \omega_n |\Sigma|^{n-1}.
\]
\end{theorem}

\begin{proof}
For any smooth ambient field $y \in C^\infty(S, \mathbb{R}^D)$, extend $y$ smoothly to $\Sigma$ and deform $\Sigma$ by $y$ plus a small normal correction vanishing on $S$ to preserve minimality; invertibility of the Dirichlet Jacobi operator $L$ (nondegeneracy) supplies a smooth minimal family $\Sigma_t$ with boundary velocity $y$. Since $\delta|\Sigma| = \int_S y \cdot \nu\,d\sigma$ and $\delta|S| = -\int_S H_S \cdot y\,d\sigma$, criticality for all $y$ forces $H_S = -\lambda \nu$ with $\lambda = (n-1)|S|/(n|\Sigma|)$. Applying Lemma~\ref{fs:lem:hull-fwc} ($k=n-1$) on each component of $S$ yields $\lambda^{n-1} |S| \ge N (n-1)^{n-1} \sigma_{n-1} = N (n-1)^{n-1} n \omega_n$, which rearranges to the claim.
\end{proof}

\paragraph{Weighted Euler equations and the fold obstacle.}
For a smooth local minimum $(\Sigma, f)$ with smooth nonempty boundary $S$ (normalized by $J = nG$), the bounded-polar elliptic regularity analysis of Section~\ref{sr:sec:boundary} (Theorem~\ref{sr:thm:boundary}) requires no smoothness hypothesis on the supporting polar $Z = \tau + \zeta$ ($|Z| \le 1$, $\nabla x = -a\tau$, $H = -a\zeta$ a.e.) and establishes:
\begin{itemize}
  \item $\zeta \in C^{2,\alpha}(\overline{\Sigma}, N\Sigma)$ solves $L(f\zeta) = f[(k\varphi - a)H + a\,\mathrm{II}(\tau,\tau)]$ with $\zeta|_S = 0$;
  \item on each connected component $S_i$ of $S$, $f \equiv f_i > 0$ is constant ($\varphi \equiv \varphi_i = f_i^{1/k}$), $H = 0$, $H_S \cdot \nu = -k\varphi_i$, and $(H_S)^\perp = -\mathrm{II}(\nu,\nu) = \nabla_\nu^\perp \zeta$;
  \item the smooth vector field $P = \nabla x + H$ is flat to all orders at $S$, and every collar of $S_i$ contains a nonempty open region where $f \equiv f_i$ and $H = 0$ (forcing $H \equiv 0$ and $f = \text{const}$ globally whenever $X$, $H$, or $f$ is real analytic on $\operatorname{int}(\Sigma)$).
\end{itemize}
If $\nabla_\nu^\perp \zeta \equiv 0$ on $S$, then $|H_S| = k\varphi$ on $S$, and Lemma~\ref{fs:lem:hull-fwc} applied to $S$ alone immediately gives
\[
  n G = J \ge \int_S f\,d\sigma = \int_S \varphi^k\,d\sigma = \int_S \Bigl(\frac{|H_S|}{k}\Bigr)^k d\sigma \ge N \sigma_k = N n\omega_n,
\]
so $G \ge N\omega_n$ regardless of interior force. Thus, for smooth local minima with nonempty boundary, a nonzero boundary fold term $\nabla_\nu^\perp \zeta = -\mathrm{II}(\nu,\nu)$ on $S$ is the sole geometric obstacle. Such degenerate fold critical points exist in every dimension $n \ge 2$: every non-flat free-boundary minimal submanifold $\Sigma^n \subset B^D$ satisfies the weighted Euler system with $f \equiv 1$ and $Z = X$ ($\zeta = X^\perp \in \ker_0 L$, $\nabla_\nu^\perp \zeta = -\mathrm{II}(\nu,\nu) \not\equiv 0$).

\subsection{Unconditional boundary domain-variation stability and rigidity}
\label{fs:subsec:boundary-stability}

Let $A_S^\Sigma$ denote the scalar-valued second fundamental form of $S$ in $(\Sigma,g)$ with respect to the outward unit conormal $\nu$, so $\langle A_S^\Sigma(e_\alpha), e_\beta \rangle = \langle \nabla^\Sigma_{e_\alpha}\nu, e_\beta\rangle$, $h_S := \operatorname{tr}_S A_S^\Sigma = -H_S\cdot\nu = k\varphi_i$ on $S_i$, and let $(A_S^\Sigma)_0 := A_S^\Sigma - \varphi_i I_{n-1}$ be its traceless part. Put
\[
  C := |\nabla_\nu^\perp \zeta|^2 + |\mathrm{II}(\nu,\cdot)|_S^2 - |(A_S^\Sigma)_0|^2 = -\operatorname{Ric}_\Sigma(\nu,\nu) - |(A_S^\Sigma)_0|^2 \qquad \text{on } S,
\]
where $|\mathrm{II}(\nu,\cdot)|_S^2 := \sum_{\alpha=1}^{n-1} |\mathrm{II}(\nu, e_\alpha)|^2$ for an orthonormal frame $\{e_\alpha\}_{\alpha=1}^{n-1}$ of $TS$.

\begin{theorem}[Unconditional boundary domain-variation stability]
\label{fs:thm:bdry-stability}
Let $(\Sigma^n, f)$ be a smooth local minimum of $J/G^{1/q}$ in $\mathbb{R}^D$ ($n \ge 2$, arbitrary codimension) with smooth nonempty boundary $S$, allowing interior force and without any polar regularity assumption. Then for every $v \in C^\infty(S)$,
\begin{equation}
\label{fs:eq:bdry-stab-ric}
  \int_S f \Bigl[ |\nabla_S v|^2 - \bigl(\operatorname{Ric}_\Sigma(\nu,\nu) + |A_S^\Sigma|^2\bigr) v^2 \Bigr] d\sigma
  + \frac{k}{nG} \biggl( \int_S f \varphi v\,d\sigma \biggr)^2 \ge 0.
\end{equation}
Equivalently,
\begin{equation}
\label{fs:eq:bdry-stab-C}
  \int_S f \Bigl[ |\nabla_S v|^2 + \bigl(C - k\varphi^2\bigr) v^2 \Bigr] d\sigma
  + \frac{k}{nG} \biggl( \int_S f \varphi v\,d\sigma \biggr)^2 \ge 0.
\end{equation}
\end{theorem}

\begin{proof}
Extend $(\Sigma, X, f)$ smoothly across $S$ to a slightly larger manifold $\widetilde{\Sigma} \supset \Sigma$ with smooth immersion $\widetilde{X}$ and positive weight $\widetilde{f}$. Because all derivatives of $P = \nabla x + H$ vanish on $S$ from inside, all derivatives of $\nabla_{\tilde{g}} \log \widetilde{f}$ and $\widetilde{H}$ vanish on $S$ from outside as well. In signed geodesic normal distance $r$ to $S$ in $(\widetilde{\Sigma},\tilde{g})$ ($r > 0$ outside $\Sigma$, $\partial_r = \nu$ on $S$), Taylor's theorem gives for every $N \ge 1$ a constant $C_N$ such that on a compact collar $|r| \le \delta$,
\[
  |\nabla_{\tilde{g}} \log \widetilde{f}| \le C_N |r|^N, \qquad |\widetilde{H}| \le C_N |r|^N, \qquad |\widetilde{f} - f_i| \le C_N |r|^N \text{ near } S_i.
\]
For $v \in C^\infty(S)$ and small $t$, let $\Sigma_t := \{r \le t v(y)\} \subset \widetilde{\Sigma}$ with boundary $S_t = \{r = t v(y)\}$, and pull $(\widetilde{X}, \widetilde{f})|_{\Sigma_t}$ back to $\Sigma$ by smooth diffeomorphisms $\psi_t \colon \Sigma \to \Sigma_t$ ($\psi_0 = \operatorname{id}$). Because $\Sigma_t \triangle \Sigma \subset \{|r| \le C|t|\}$ has measure $O(|t|)$ and $\tilde{a} = O(|r|^N)$,
\begin{align*}
  J_{\mathrm{int}}(t) &= J_{\mathrm{int}}(0) + O(|t|^{N+1}), \qquad
  J_{\mathrm{bdry}}(t) = \sum_i f_i |S_{i,t}| + O(|t|^N), \\
  G(t) &= G(0) + \sum_i f_i^q \Delta V_i(t) + O(|t|^{N+1})
\end{align*}
for every $N \ge 1$, where $\Delta V_i(t)$ is the signed volume swept across $S_i$. Standard first and second variation of hypersurface area and signed swept volume along the geodesic normal variation $t \mapsto (y, t v(y))$ give (using $f_i^q = f_i \varphi_i$ and $h_S = k\varphi_i$ on $S_i$):
\begin{align*}
  G'(0) &= \sum_i f_i \varphi_i \int_{S_i} v\,d\sigma, & G''(0) &= \sum_i k f_i \varphi_i^2 \int_{S_i} v^2\,d\sigma, \\
  J'(0) &= \sum_i f_i \int_{S_i} h_S v\,d\sigma = k G'(0), &
  J''(0) &= \sum_i f_i \int_{S_i} \Bigl[ |\nabla_S v|^2 - \bigl(\operatorname{Ric}_\Sigma(\nu,\nu) + |A_S^\Sigma|^2 - h_S^2\bigr) v^2 \Bigr] d\sigma.
\end{align*}
Since $J(0) = nG(0)$ and $J'(0) = kG'(0)$, local minimality of $n\log J - k\log G$ yields
\[
  0 \le G(0)(n\log J - k\log G)''(0) = J''(0) - k G''(0) - \frac{J'(0)^2}{nG(0)} + \frac{k G'(0)^2}{G(0)}.
\]
The $h_S^2 = k^2 \varphi_i^2$ term cancels $-k G''(0)$ identically on each $S_i$, while $-k^2/(nG) + k/G = k/(nG)$, proving~\eqref{fs:eq:bdry-stab-ric}. Since $H = \mathrm{II}(\nu,\nu) + \operatorname{tr}_S \mathrm{II} = 0$ on $S$, the Gauss equation gives $-\operatorname{Ric}_\Sigma(\nu,\nu) = |\mathrm{II}(\nu,\nu)|^2 + |\mathrm{II}(\nu,\cdot)|_S^2$, while $|A_S^\Sigma|^2 = k\varphi^2 + |(A_S^\Sigma)_0|^2$ and $-\mathrm{II}(\nu,\nu) = \nabla_\nu^\perp \zeta$, yielding~\eqref{fs:eq:bdry-stab-C}.
\end{proof}

\begin{corollary}[One-component disk rigidity, free-boundary deviation, spectral/moment bounds, and capillary rigidity]
\label{fs:cor:bdry-consequences}
Let $(\Sigma^n, f)$ be a smooth local minimum as in Theorem~\ref{fs:thm:bdry-stability}, with boundary components $S = S_1 \cup \dots \cup S_N$ and mass fractions $p_i := f_i |S_i|/(nG) \in (0,1]$.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Global weight test:} Testing~\eqref{fs:eq:bdry-stab-C} with $v = \varphi_i^{-1}$ on $S_i$ gives
  \[
    \int_S f \varphi^{-2} C\,d\sigma \ge \frac{k J_{\mathrm{bdry}} J_{\mathrm{int}}}{nG} \ge 0.
  \]
  \item[\textup{(b)}] \emph{One-component averaged disk rigidity} (sharpened in Theorem~\ref{sr:thm:component}): If \textbf{even one} connected component $S_1$ satisfies $\int_{S_1} C\,d\sigma \le 0$---in particular if $\operatorname{Ric}_\Sigma(\nu,\nu) \ge 0$ on $S_1$, or if $\Sigma^n \subset \mathbb{R}^{n+1}$ is weakly convex near $S_1$, with no interior curvature assumption in any dimension $n \ge 2$ and any codimension $D - n \ge 1$---then $\Sigma$ is a single flat round $n$-ball with constant weight $f$.
  \item[\textup{(c)}] \emph{Free-boundary deviation bound:} If $(\Sigma,1)$ is minimal ($f \equiv 1$, $H \equiv 0$, $|S| = n|\Sigma|$) with centroid $\bar{X} := |S|^{-1}\int_S X\,d\sigma$, then for every $p \in \mathbb{R}^D$,
  \begin{equation}
  \label{fs:eq:fb-dev}
    \int_S C |X - p|^2\,d\sigma \ge (n-1) \int_S |X - \bar{X} - \nu|^2\,d\sigma.
  \end{equation}
  \item[\textup{(d)}] \emph{Single-component intrinsic/moment bounds and $n=2$ doubling exclusion:} On each component $S_i$ (with first nonzero Laplace eigenvalue $\mu_1(S_i) > 0$ and centroid $\bar{X}_i := |S_i|^{-1}\int_{S_i} X\,d\sigma$),
  \begin{align}
    \max_{S_i} C &\ge k\varphi_i^2 - \mu_1(S_i), \nonumber \\
    \int_{S_i} C |X - p|^2\,d\sigma &\ge k \int_{S_i} \bigl(\varphi_i^2 |X - \bar{X}_i|^2 - 1\bigr)\,d\sigma + k(1 - p_i)\varphi_i^2 |S_i| |\bar{X}_i - p|^2 \qquad (\forall p \in \mathbb{R}^D). \label{fs:eq:comp-moment}
  \end{align}
  When $n = 2$ (where $(A_S^\Sigma)_0 \equiv 0$, $C = -K_\Sigma$, and $S_i \cong S^1(L_i)$ has length $L_i = |S_i|$), every component satisfies the averaged bound
  \begin{equation}
  \label{fs:eq:n2-avg-curv}
    \frac{1}{L_i} \int_{S_i} (-K_\Sigma)\,ds \ge f_i^2 - \Bigl(\frac{2\pi}{L_i}\Bigr)^2.
  \end{equation}
  In particular, every free-boundary minimal surface $\Sigma^2 \subset B^D$ ($f \equiv 1$, $-K_\Sigma = |\mathrm{II}(\nu,\nu)|^2$) having a boundary component $S_i$ with $L_i^{-1}\int_{S_i} |\mathrm{II}(\nu,\nu)|^2\,ds < 1 - (2\pi/L_i)^2$---including all sufficiently advanced members of any sequence of immersed connected-boundary $m$-sheeted ($m \ge 2$) equatorial-disk doublings in $B^3$ (or embedded doublings in $B^D$, $D \ge 4$) with $L \to 2\pi m$ and $|\mathrm{II}(\nu,\nu)| \to 0$---is strictly unstable.
  \item[\textup{(e)}] \emph{Spherical-boundary contact identity and non-orthogonal capillary hypersurface rigidity:} Let $(\Sigma^n,1)$ ($n \ge 2$, arbitrary codimension) be a compact connected smooth minimal critical point ($H \equiv 0$, $|S| = n|\Sigma|$, $H_S = -k\nu - \mathrm{II}(\nu,\nu)$, and $\zeta \in \ker_0 L$ with $\nabla_\nu^\perp \zeta = -\mathrm{II}(\nu,\nu)$) whose boundary $S$ lies in a sphere $\partial B_R(p)$. Then $R \ge 1$ (with $R = 1 \iff$ free boundary in $B_1(p)$) and
  \[
    \langle (X - p)^\perp, \mathrm{II}(\nu,\nu) \rangle = k\bigl(1 - \langle X - p, \nu\rangle\bigr) \qquad \text{everywhere on } S.
  \]
  In codimension $1$ ($D = n+1$, possibly nonorientable), if $R > 1$ and $\langle X - p, \nu\rangle$ is constant on $S$ (constant contact angle with $\partial B_R(p)$), then $\langle X - p, \nu\rangle \equiv 1$, $\mathrm{II}(\nu,\cdot) \equiv 0$ everywhere on $S$, and $\zeta \equiv 0$ on $\Sigma$. Consequently $(\Sigma,1)$ obeys the sharp isoperimetric inequality $|S|^n \ge n^n \omega_n |\Sigma|^{n-1}$ by Lemma~\ref{fs:lem:hull-fwc}, and if $(\Sigma,1)$ is a smooth local minimum then $\Sigma$ is a single flat unit $n$-ball slicing $\partial B_R(p)$ at contact angle $\arcsin(1/R)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Since $\varphi_i$ is constant on $S_i$, $\nabla_S v = 0$, $\int_S f\varphi v = J_{\mathrm{bdry}}$, and $-k J_{\mathrm{bdry}} + (k/(nG)) J_{\mathrm{bdry}}^2 = -k J_{\mathrm{bdry}} J_{\mathrm{int}}/(nG)$.

(b) Put $M_1 := f_1 |S_1| \le nG$ and $B_1 := f_1 \varphi_1^{-2} \int_{S_1} C\,d\sigma \le 0$. Testing~\eqref{fs:eq:bdry-stab-C} with $v = \varphi_1^{-1}\mathbf{1}_{S_1}$ yields $0 \le B_1 - k M_1(1 - M_1/(nG)) \le 0$. Thus $B_1 = 0$ and $M_1 = nG$, forcing $S = S_1$ (connected) and $J_{\mathrm{int}} = 0$ (hence $H \equiv 0$ and $f \equiv f_1$). Rescale $X \mapsto \varphi_1 X$ and $f \mapsto 1$, preserving $|S| = n|\Sigma|$ and $\int_S C = 0$. The positive semidefinite form $I(v) = \int_S(|\nabla_S v|^2 + (C-k)v^2)\,d\sigma + (k/|S|)(\int_S v)^2 \ge 0$ satisfies $I(1) = \int_S C = 0$; polarization gives $I(1,w) = \int_S C w = 0$ for all $w \in C^\infty(S)$, so $C \equiv 0$ pointwise on $S$. By~\eqref{fs:eq:fb-dev} (proved in (c) below), $X - \bar{X} \equiv \nu$ on $S$; differentiating along $T \in TS$ yields $D_T \nu = T \in TS$, so $(A_S^\Sigma)_0 \equiv 0$ and $\mathrm{II}(\nu,T) \equiv 0$ on $S$. Then $C = |\mathrm{II}(\nu,\nu)|^2 \equiv 0$ gives $\zeta = (X-\bar{X})^\perp \equiv 0$ by Aronszajn unique continuation~\cite{Aronszajn1957}, and the covering argument of Proposition~\ref{sr:prop:centers} forces $\Sigma$ to be a single flat round $n$-ball with constant weight. Note $\operatorname{Ric}_\Sigma(\nu,\nu) \ge 0$ gives $C \le 0$ by Gauss, and weak convexity in $\mathbb{R}^{n+1}$ with $H = 0$ on $S_1$ gives $\mathrm{II} = 0$ on $S_1$.

(c) Apply~\eqref{fs:eq:bdry-stab-C} ($f=\varphi=1$, $nG=|S|$) to $v_j = (X-p)_j$ and sum over $j=1,\dots,D$, using $\sum_j |\nabla_S X_j|^2 = n-1$ and $\int_S |X-p|^2 - |S|^{-1}|\int_S(X-p)|^2 = \int_S |X-\bar{X}|^2$. By minimality, $\int_S (X-\bar{X})\cdot\nu = n|\Sigma| = |S|$, so $\int_S |X-\bar{X}-\nu|^2 = \int_S(|X-\bar{X}|^2 - 1)$, giving~\eqref{fs:eq:fb-dev}.

(d) Testing~\eqref{fs:eq:bdry-stab-C} with a first nonzero eigenfunction of $-\Delta_{S_i}$ extended by $0$ outside $S_i$ gives $\max_{S_i} C \ge k\varphi_i^2 - \mu_1(S_i)$. Testing with $v_j = (X-p)_j \mathbf{1}_{S_i}$ and summing over $j$ gives~\eqref{fs:eq:comp-moment}. For $n=2$, adding~\eqref{fs:eq:bdry-stab-C} for $\cos(2\pi s/L_i)\mathbf{1}_{S_i}$ and $\sin(2\pi s/L_i)\mathbf{1}_{S_i}$ gives~\eqref{fs:eq:n2-avg-curv}.

(e) Integrating $\Delta_\Sigma |X-p|^2 = 2n$ gives $|S| = n|\Sigma| = \int_S \langle X-p,\nu\rangle \le R|S|$, so $R \ge 1$ with equality iff $X - p \equiv \nu$ on $S$. Because $|X-p|^2 \equiv R^2$ on $S$, differentiating twice along a geodesic orthonormal frame $\{e_\alpha\}$ of $TS$ gives $\langle X-p, e_\alpha\rangle = 0$ and $0 = k + \langle X-p, H_S\rangle = k - k\langle X-p,\nu\rangle - \langle(X-p)^\perp, \mathrm{II}(\nu,\nu)\rangle$. If $D = n+1$, $R > 1$, and $\langle X-p,\nu\rangle$ is constant on $S$, integration forces $\langle X-p,\nu\rangle \equiv 1$, hence $|(X-p)^\perp|^2 = R^2 - 1 > 0$ on $S$. Locally choosing a smooth unit normal $N$, $(X-p)^\perp = \pm\sqrt{R^2-1}\,N$ with locally constant sign, so the contact identity forces $\mathrm{II}(\nu,\nu) \equiv 0$, and the normal component of $D_T(X-p) = T \in TS$ (using $\langle D_T N, N\rangle = 0$) gives $\mathrm{II}(T,\nu) \equiv 0$ on $S$. Thus $\nabla_\nu^\perp \zeta = -\mathrm{II}(\nu,\nu) \equiv 0$ and $\zeta|_S = 0$ force $\zeta \equiv 0$ on $\Sigma$, while $\operatorname{Ric}_\Sigma(\nu,\nu) \equiv 0$ on $S$ forces the flat unit $n$-ball at any local minimum by (b).
\end{proof}

\begin{corollary}[Multi-component boundary]
\label{fs:cor:multi-comp}
Let $(\Sigma^n, f)$ be a smooth local minimum as in Theorem~\ref{fs:thm:bdry-stability} whose boundary $S = S_1 \cup \dots \cup S_N$ has $N \ge 2$ connected components. Set $M_i := f_i |S_i|$ and $B_i := f_i \varphi_i^{-2} \int_{S_i} C\,d\sigma$. Then for every $i \ne j$,
\begin{equation}
\label{fs:eq:multi-comp}
  \frac{B_i - k M_i}{M_i^2} + \frac{B_j - k M_j}{M_j^2} \ge 0.
\end{equation}
In particular, at least $N - 1$ components satisfy $|S_i|^{-1}\int_{S_i} C\,d\sigma \ge (n-1)\varphi_i^2$ (ruling out any sequence of free-boundary minimal submanifolds in $B^D$ with $N \ge 2$ boundary components that are stable under the domain variations of Theorem~\ref{fs:thm:bdry-stability} and along which $|S_i|^{-1}\int_{S_i} |\mathrm{II}(\nu,\nu)|^2\,d\sigma \to 0$ on at least two components, such as multi-sheeted equatorial ball doublings converging $C^2$ to the equatorial $n$-ball near their boundaries).
\end{corollary}

\begin{proof}
Test~\eqref{fs:eq:bdry-stab-C} with $v = (M_j/\varphi_i)\mathbf{1}_{S_i} - (M_i/\varphi_j)\mathbf{1}_{S_j}$, which has $\nabla_S v = 0$ and $\int_S f\varphi v = 0$, and divide by $M_i^2 M_j^2$.
\end{proof}

\subsection{Explicit fold instabilities and the constant-\texorpdfstring{$|H_S|$}{|H\_S|} spectral threshold}
\label{fs:subsec:explicit-instab}

On any compact connected smooth free-boundary minimal submanifold $\Sigma^n \subset B^D$ ($f \equiv 1$, $nG = |S|$, $X = \nu$ on $S$), differentiating $\nu = X$ along $T \in TS$ gives $A_S^\Sigma = I_{n-1}$, $(A_S^\Sigma)_0 = 0$, and $\mathrm{II}(\nu,T) = 0$, so~\eqref{fs:eq:bdry-stab-C} reduces to
\begin{equation}
\label{fs:eq:fb-bdry-form}
  I(v) := \int_S \Bigl[ |\nabla_S v|^2 + \bigl(|\mathrm{II}(\nu,\nu)|^2 - (n-1)\bigr) v^2 \Bigr] d\sigma
          + \frac{n-1}{|S|} \biggl(\int_S v\,d\sigma\biggr)^2 \ge 0.
\end{equation}

\begin{theorem}[All critical catenoids and rotational collars, every $n \ge 2$]
\label{fs:thm:crit-catenoid}
For every $n \ge 2$ and every $D \ge n+1$, the $n$-dimensional critical catenoid in $B^{n+1} \subset B^D$ (with $f \equiv 1$) is strictly unstable for $J/G^{1/q}$. More generally, no rotational minimal collar $\Sigma^n \subset \mathbb{R}^D$ satisfying $H_S \cdot \nu = -(n-1)$ and $|S| = n|\Sigma|$ (with $f \equiv 1$) is a smooth local minimum of $J/G^{1/q}$.
\end{theorem}

\begin{proof}
By Proposition~\ref{sr:prop:centers}, any such rotational minimal collar is free-boundary minimal in a single unit ball. Rescale the profile so its waist lies at $t=0$ with $r(0)=1$, $r'(0)=0$, solving $r r'' = (n-1)(1+r'^2)$, $r'(t) = \operatorname{sgn}(t)\sqrt{r(t)^{2n-2}-1}$, and write $X(t,\theta) = R^{-1}(r(t)\theta, t)$ on $[t_1,t_2]$. The condition $H_S\cdot\nu = -(n-1) < 0$ at both ends forces $t_1 < 0 < t_2$. Put $u_i := r(t_i) > 1$, $t(u) := \int_1^u dw/\sqrt{w^{2n-2}-1}$, $F(u) := t(u) - u/\sqrt{u^{2n-2}-1}$, and $g(u) := \sqrt{u^{2n-2}-1}/u^n$. Then $1/R = g(u_1) = g(u_2)$, and equating axial centers $X(t_i) - \nu(t_i)$ gives $F(u_1) + F(u_2) = 0$.

At $u_0 := n^{1/(2n-2)} > 1$, substituting $w^{2n-2} = 1 + (n-1)s$ ($s \in [0,1]$) gives $dw = \tfrac{1}{2} w^{3-2n}\,ds \le \tfrac{1}{2}\,ds$, hence $t(u_0) \le (n-1)^{-1/2} < u_0 (n-1)^{-1/2}$ and $F(u_0) < 0$. To rule out asymmetric collars ($u_1 \ne u_2$), put $z = u^2$, $z_0 = u_0^2 = n^{1/(n-1)}$, and $h(z) := z^{-1} - z^{-n} = g(\sqrt{z})^2$, which increases on $(1,z_0)$ and decreases on $(z_0,\infty)$. Assuming $1 < u_1 < u_0 < u_2$ and writing $z_1 = z_0 e^{-s}$ ($s > 0$), we have $h(z_0 e^s) - h(z_0 e^{-s}) = 2 z_0^{-1}(\sinh(ns)/n - \sinh s) > 0$, so $h(z_2) = h(z_1) < h(z_0^2/z_1)$ forces $z_2 > z_0^2/z_1$, i.e.\ $y_1 y_2 > n$ for $y_i := u_i^{n-1}$ ($1 < y_1 < \sqrt{n} < y_2$). Along $g(u_1)^2 = g(u_2)^2 = c$, direct differentiation gives $F'(u)/(g^2)'(u) = \frac{n-1}{2c^{3/2}} \frac{y}{n - y^2}$, whence
\[
  \frac{d}{du_1}\bigl(F(u_1) + F(u_2)\bigr) = (g^2)'(u_1)\frac{n-1}{2c^{3/2}} \frac{(y_1+y_2)(y_1 y_2 - n)}{(n - y_1^2)(y_2^2 - n)} > 0.
\]
Hence $F(u_1) + F(u_2) < 2 F(u_0) < 0$, contradiction.

Therefore $u_1 = u_2 = r(T)$ and $t_1 = -t_2 = -T$ (symmetric critical catenoid), with $F(r(T)) = 0$. Since $F' > 0$ and $F(u_0) < 0$, we obtain $r(T) > u_0$ and $r'(T)^2 = r(T)^{2n-2} - 1 > n-1$. The rescaled boundary normal curvature satisfies $|\mathrm{II}(\nu,\nu)|^2 = R^2 \kappa_t(T)^2 = (n-1)^2/r'(T)^2 < n-1$ on both components, violating Corollary~\ref{fs:cor:multi-comp} (with $v = +1$ on $S_1$ and $v = -1$ on $S_2$ giving $I(v) < 0$).
\end{proof}

\begin{theorem}[Critical M\"obius band in $B^4$]
\label{fs:thm:crit-mobius}
Fraser--Schoen's critical M\"obius band $\Sigma^2 \subset B^4$~\cite{FraserSchoen2016} (connected boundary $S \cong S^1$, codimension $2$, $f \equiv 1$) is strictly unstable for $J/G^{1/q}$.
\end{theorem}

\begin{proof}
Parameterize $\Sigma$ by $[-T,T] \times (\mathbb{R}/2\pi\mathbb{Z})$ modulo $(t,\theta) \sim (-t,\theta+\pi)$, where $\tanh T = 1/\sqrt{3}$ and
\[
  X(t,\theta) = \frac{1}{\sqrt{6}}\bigl(2\sinh t\cos\theta,\, 2\sinh t\sin\theta,\, \cosh(2t)\cos(2\theta),\, \cosh(2t)\sin(2\theta)\bigr).
\]
One checks $X_{tt} + X_{\theta\theta} = 0$, $X_t \cdot X_\theta = 0$, $|X_t|^2 = |X_\theta|^2 = \lambda(t)^2 = \frac{1}{3}(\cosh(2t) + \cosh(4t))$, $|X(T,\theta)| = 1$, $X_t(T,\theta) = \sqrt{3}X(T,\theta)$, $\lambda(T) = \sqrt{3}$, and $L = |S| = 2\pi\sqrt{3}$. For $u(t) = 3\lambda(t)^2$, $u(T)=9$, $u'(T)=18\sqrt{3}$, $u''(T)=120$, so $|\mathrm{II}(\nu,\nu)|^2 = -K_\Sigma(T) = \frac{1}{2\lambda(T)^2}(\log u)''(T) = \frac{2}{9}$. Testing~\eqref{fs:eq:fb-bdry-form} with $v(\theta) = \cos\theta$ (or applying~\eqref{fs:eq:n2-avg-curv}: $\frac{2}{9} < 1 - \frac{1}{3} = \frac{2}{3}$) yields $I(\cos\theta) = -\frac{4}{9}\pi\sqrt{3} < 0$.
\end{proof}

\begin{theorem}[Connected-boundary $O(p+1)\times O(q+1)$-invariant free-boundary minimal hypersurfaces, $n \ge 3$]
\label{fs:thm:opq-hypersurfaces}
Let $p, q \ge 1$, $n = p+q+1 \ge 3$, and let $\Sigma^n \cong D^{p+1}\times S^q \subset B^{n+1} \subset B^D$ be any compact smooth $O(p+1)\times O(q+1)$-invariant free-boundary minimal hypersurface with connected boundary $S \cong S^p(r_1) \times S^q(r_2)$ ($r_1^2 + r_2^2 = 1$, $r_1,r_2 > 0$), arising from any free-boundary intersection point $a_k > 0$ ($k \ge 1$) of the smooth profile curve from $(0,1)$. Then $(\Sigma,1)$ is strictly unstable under~\eqref{fs:eq:fb-bdry-form}.
\end{theorem}

\begin{proof}
Parameterize the unrescaled smooth profile by arclength $(r_1(s),r_2(s))$ from $(0,1)$ with tangent angle $\theta(s)$ ($(r_1',r_2') = (\cos\theta,\sin\theta)$, $\theta(0)=0$). Minimality reads $\theta'(s) = q\cos\theta/r_2 - p\sin\theta/r_1$, which traps $\theta(s) \in (0,\pi/2)$ for all $s > 0$. After rescaling into $B^{n+1}$ with $x_k := r_1^2 \in (0,1)$, the spherical principal curvatures on $S$ are $r_2/r_1$ (mult.\ $p$) and $-r_1/r_2$ (mult.\ $q$), so $H=0$ gives $|\mathrm{II}(\nu,\nu)|^2 = t_k^2 / (x_k(1-x_k))$ where $t_k := p - (p+q)x_k$.

Let $P \colon \mathbb{R}^{p+1}\times \mathbb{R}^{q+1} \to \mathbb{R}^{p+1}$ be orthogonal projection. Off the measure-zero core $\{r_1 = 0\}$, $\Delta_\Sigma |PX|^2 = 2\operatorname{tr}_{T\Sigma}(P) = 2(p + \cos^2\theta)$, while $\partial_\nu |PX|^2 = 2x_k$ on $S$. Integrating over $\Sigma$ and using $|S| = n|\Sigma|$ (the Laplacian projection identity) yields
\[
  n x_k = p + \frac{1}{|\Sigma|} \int_\Sigma \cos^2\theta\,d\mu \in (p, p+1),
\]
since $0 < \cos^2\theta < 1$ on $\operatorname{int}(\Sigma) \setminus \{r_1 = 0\}$. Moreover $x_k \ne x_* := p/(p+q)$, else the profile would coincide with the Clifford ray $r_2 = \sqrt{q/p}\,r_1$ by ODE uniqueness, contradicting $(r_1(0),r_2(0))=(0,1)$. Thus $x_k \in (p/n, (p+1)/n) \setminus \{x_*\}$. If $x_k > x_*$, then $t_k < 0$ and $p+1-n x_k > 0$, so a first spherical harmonic $v$ on $S^p(r_1)$ gives $I(v)/\int_S v^2 = p/x_k - (p+q) + t_k^2/(x_k(1-x_k)) = t_k(p+1-nx_k)/(x_k(1-x_k)) < 0$. If $x_k < x_*$, then $t_k > 0$ and $p-nx_k < 0$, so a first spherical harmonic $v$ on $S^q(r_2)$ gives $I(v)/\int_S v^2 = q/(1-x_k) - (p+q) + t_k^2/(x_k(1-x_k)) = t_k(p-nx_k)/(x_k(1-x_k)) < 0$.
\end{proof}

\begin{proposition}[Unifying Bhatia--Davis spectral threshold for constant $|H_S|$]
\label{fs:prop:bhatia-davis}
Let $\Sigma^n \subset B^D$ ($n \ge 2$, arbitrary codimension) be a compact connected smooth non-flat free-boundary minimal submanifold whose boundary $S$ has constant $|H_S|$ (equivalently constant $|\mathrm{II}(\nu,\nu)| = c > 0$). Expand $X|_S = \sum_{\alpha \ge 0} X_\alpha$ into $L^2(S)$-orthogonal eigencomponents of $-\Delta_S$ with distinct eigenvalues $0 = \mu_0 < \mu_1 < \dots$. If $X|_S$ is supported on eigenspaces with $\mu_\alpha < n$, then $(\Sigma,1)$ is strictly unstable under~\eqref{fs:eq:fb-bdry-form}. (If $\mu_\alpha \le n$, stability forces $X|_S$ to be $2$-type on $\{\mu_{\min}, n\}$ with $c^2 = k - \mu_{\min}$.)
\end{proposition}

\begin{proof}
Since $\int_S X = \int_S \nu = 0$, every $X_\alpha$ has mean zero on $S$. Define a discrete random variable $M$ with $\mathbb{P}(M = \mu_\alpha) = |S|^{-1}\int_S |X_\alpha|^2\,d\sigma$. Because $|X|=1$, $|\nabla_S X|^2 = k = n-1$, and $|\Delta_S X|^2 = |H_S|^2 = k^2 + c^2$, we have $\mathbb{E}[M] = k$ and $\operatorname{Var}(M) = c^2 > 0$. Setting $\mu_{\min} := \min\operatorname{supp}(M) < k < \mu_{\max} := \max\operatorname{supp}(M) < n = k+1$, the Bhatia--Davis identity gives
\[
  c^2 = \operatorname{Var}(M) = (\mu_{\max} - k)(k - \mu_{\min}) - \mathbb{E}\bigl[(\mu_{\max}-M)(M-\mu_{\min})\bigr] < k - \mu_{\min}.
\]
Any nonzero scalar coordinate $v$ of $X_{\alpha_{\min}}$ therefore satisfies $I(v) = (\mu_{\min} + c^2 - k)\int_S v^2\,d\sigma < 0$.
\end{proof}

Theorems~\ref{fs:thm:crit-catenoid}--\ref{fs:thm:opq-hypersurfaces}, the spherical minimal product patch exclusion (Theorem~\ref{sr:thm:products}), and the $n=2$ rotational and finite-spectrum boundary arc exclusions (Theorem~\ref{sr:thm:arc}) are all instances of Proposition~\ref{fs:prop:bhatia-davis}; for variable $|H_S|$, see Proposition~\ref{sr:prop:spectrum}.

\subsection{Jacobi-field second variation, DTN spectral gap, and all-codimension Morse index}
\label{fs:subsec:dtn-index}

Assume now $f \equiv 1$ and $H \equiv 0$ on $\Sigma$ ($|S| = n|\Sigma|$, $H_S = -(n-1)\nu + \nabla_\nu^\perp \zeta$, $\zeta \in \ker_0 L$). For any normal Jacobi field $V \in C^\infty(\Sigma, N\Sigma)$ ($LV = 0$, unrestricted boundary values) and smooth $W \in C^\infty(\Sigma, N\Sigma)$, along $X_t = X + tV + \tfrac{1}{2}t^2 W$ both $DH(X)[W] = LW$ and $Q(V,V) := D^2 H(X)[V,V]$ are purely normal, so $H_t = \tfrac{1}{2}t^2(Q(V,V) + LW) + O(t^3)$.

\begin{lemma}[Unrestricted solvability of $L$]
\label{fs:lem:unrestricted-L}
For every $F \in C^\infty(\Sigma, N\Sigma)$ there exists $W \in C^\infty(\Sigma, N\Sigma)$ (with unrestricted boundary value $W|_S$) solving $LW = F$ on $\Sigma$.
\end{lemma}

\begin{proof}
Let $\{\psi_1,\dots,\psi_M\}$ be an $L^2(\Sigma)$-orthonormal basis of $\ker_0 L$. By Aronszajn unique continuation, the boundary sections $\eta_j := \nabla_\nu^\perp \psi_j$ are linearly independent in $C^\infty(S, N\Sigma)$. Choose $g_1,\dots,g_M \in C^\infty(S, N\Sigma)$ with $\int_S g_i \cdot \eta_j\,d\sigma = \delta_{ij}$ and extend each smoothly to $G_i \in C^\infty(\Sigma, N\Sigma)$. By Green's identity, $\int_\Sigma (LG_i)\cdot\psi_j = -\delta_{ij}$, so $W_1 := -\sum_i (\int_\Sigma F\cdot\psi_i) G_i$ makes $F - LW_1 \perp \ker_0 L$. By Fredholm theory for the Dirichlet operator $L$, there exists $W_0$ with $W_0|_S = 0$ and $LW_0 = F - LW_1$; set $W := W_0 + W_1$.
\end{proof}

\begin{theorem}[Normal Jacobi-field second variation]
\label{fs:thm:jacobi-2nd}
Let $(\Sigma^n,1)$ be a smooth minimal local minimum of $J/G^{1/q}$ with smooth nonempty boundary $S$. Then every normal Jacobi field $V \in C^\infty(\Sigma, N\Sigma)$ ($LV = 0$) has zero first variation and obeys
\begin{equation}
\label{fs:eq:jacobi-Q2}
\begin{split}
  Q_2(V) := {}&\int_S \Bigl[ |\nabla_S^{\perp\Sigma} V|^2 + |\mathrm{II}(\nu,\cdot)\cdot V|_S^2 - |\mathrm{II}_S\cdot V|^2 + \langle \mathrm{II}(\nu,\nu), V\rangle^2 - (n-1) V\cdot \nabla_\nu^\perp V \Bigr] d\sigma \\
              &- \int_\Sigma \zeta \cdot Q(V,V)\,d\mu \ge 0.
\end{split}
\end{equation}
\end{theorem}

\begin{proof}
Choose $W$ solving $LW = -Q(V,V)$ by Lemma~\ref{fs:lem:unrestricted-L} and set $X_t = X + tV + \tfrac{1}{2}t^2 W$, $f_t \equiv 1$. Then $H_t = O(t^3)$, so $J_{\mathrm{int}}(t) = O(|t|^3)$. Since $V,W \perp T\Sigma$ and $H = 0$, $\delta|\Sigma| = 0$; by Green's identity ($L\zeta = 0$, $\zeta|_S = 0$, $LV = 0$), $\delta|S| = -\int_S (\nabla_\nu^\perp \zeta)\cdot V = 0$. Hence the second variation gives $\delta^2|S| - (n-1)\delta^2|\Sigma| \ge 0$. Standard second variation yields $\delta^2|\Sigma| = \int_S V\cdot\nabla_\nu^\perp V\,d\sigma$ (using $LV = 0$) and $\delta^2|S| = \int_S [|\nabla_S^{\perp\Sigma}V|^2 + |\mathrm{II}(\nu,\cdot)\cdot V|_S^2 - |\mathrm{II}_S\cdot V|^2 + \langle H_S, V\rangle^2 - \langle H_S, W\rangle]\,d\sigma$. Substituting $\langle H_S,V\rangle = -\langle \mathrm{II}(\nu,\nu),V\rangle$ and $-\int_S \langle H_S,W\rangle = -\int_S (\nabla_\nu^\perp\zeta)\cdot W = \int_\Sigma \zeta\cdot LW = -\int_\Sigma \zeta\cdot Q(V,V)$ yields~\eqref{fs:eq:jacobi-Q2}.
\end{proof}

Now specialize to a compact connected smooth free-boundary minimal submanifold $\Sigma^n \subset B^D$ ($n \ge 2$, arbitrary codimension, possibly nonorientable; $f \equiv 1$, $Z = X$, $\zeta = X^\perp$, $|S| = n|\Sigma|$). For $\lambda \in \mathbb{R}$, consider the Robin Jacobi form on $H^1(\Sigma, N\Sigma)$,
\[
  Q_\lambda(V) := \int_\Sigma \bigl(|\nabla^\perp V|^2 - |A_V|^2\bigr)\,d\mu - \lambda \int_S |V|^2\,d\sigma,
\]
with ordered eigenvalues $\mu_1(\lambda) \le \mu_2(\lambda) \le \dots \to +\infty$ (boundary condition $\nabla_\nu^\perp V = \lambda V$ on $S$). Put $\operatorname{ind}_{\mathrm{FB}}(\Sigma) := \#\{k : \mu_k(1) < 0\}$, $\operatorname{ind}^{\mathrm{Neu}}(\Sigma) := \#\{k : \mu_k(0) < 0\}$, $\operatorname{ind}_0^{\mathrm{Neu}}(\Sigma) := \#\{k : \mu_k(0) \le 0\}$, and $\ker_{\mathrm{Neu}} L := \{V : LV = 0,\, \nabla_\nu^\perp V = 0 \text{ on } S\}$.

Set $E := (\nabla_\nu^\perp \ker_0 L)^\perp \subset L^2(S, N\Sigma)$. Each $u \in C^\infty(S, N\Sigma) \cap E$ admits a unique canonical Jacobi extension $V$ solving $LV = 0$, $V|_S = u$, and $\nabla_\nu^\perp V \in E$. Define the Jacobi Dirichlet-to-Neumann operator $\Lambda u := \nabla_\nu^\perp V$ on the domain $\operatorname{dom}(\Lambda) := H^1(S, N\Sigma) \cap E \subset E$. To see that $\Lambda$ is self-adjoint with compact resolvent and discrete spectrum bounded below, choose a sufficiently negative Robin parameter $\lambda_0 < 0$ avoiding $0 \in \operatorname{spec}(Q_{\lambda_0})$ (which exists by the Dirichlet limit $\lim_{\lambda \to -\infty} \mu_k(\lambda) = \mu_k^{\mathrm{Dir}}$ proved in Theorem~\ref{fs:thm:all-codim-index}(c)). For each $g \in E$, the Robin problem $LV = 0$ in $\Sigma$, $\nabla_\nu^\perp V - \lambda_0 V = g$ on $S$ has a unique weak solution $V \in H^1(\Sigma, N\Sigma)$; its trace $T_{\lambda_0} g := V|_S$ lies in $H^1(S, N\Sigma) \cap E$ by smooth-boundary elliptic trace regularity and Green's identity against $\ker_0 L$, defines a compact self-adjoint operator on $E$ by trace compactness $H^1(\Sigma) \hookrightarrow L^2(S)$, has trivial kernel by definition of $E$, and satisfies $(\Lambda - \lambda_0) T_{\lambda_0} = \operatorname{id}_E$ with at most finitely many negative eigenvalues (inherited from $Q_{\lambda_0}$). Hence $\Lambda$ has discrete real spectrum $\lambda_1 \le \lambda_2 \le \dots \to +\infty$, $L^2(S)$-orthonormal eigenbasis $\{u_j\}$ (canonical extensions $V_j$), and $\ker(\Lambda - \lambda) \cong \{V : LV = 0,\, \nabla_\nu^\perp V = \lambda V \text{ on } S\}$ for every $\lambda \in \mathbb{R}$. If $\Sigma$ is non-flat, $\operatorname{ind}^{\mathrm{Neu}}(\Sigma) \ge 1$ because $0 \ne \zeta = X^\perp \in \ker_0 L$ has $Q_0(\zeta) = 0$ and cannot minimize $Q_0$ without $\nabla_\nu^\perp \zeta = 0$.

\begin{theorem}[Complete free-boundary second-order stability, DTN spectral gap, and coupled Schur complement]
\label{fs:thm:fb-dtn}
Let $\Sigma^n \subset B^D$ ($n \ge 2$, arbitrary codimension) be a compact connected smooth free-boundary minimal submanifold such that $(\Sigma,1)$ is a smooth local minimum of $J/G^{1/q}$. Then:
\begin{enumerate}
  \item[\textup{(a)}] For every $V \in C^\infty(\Sigma, N\Sigma)$ with $LV = 0$ and every $v \in C^\infty(S)$,
  \begin{equation}
  \label{fs:eq:coupled-Q2}
  \begin{split}
    Q_2(V,v) := {}&\int_S \Bigl[ \bigl|\nabla_\nu^\perp V + v\,\mathrm{II}(\nu,\nu)\bigr|^2 - V\cdot\bigl(\nabla_\nu^\perp V + 2v\,\mathrm{II}(\nu,\nu)\bigr) + |\nabla_S v|^2 - (n-1)v^2 \Bigr] d\sigma \\
                  &+ \frac{n-1}{|S|}\biggl(\int_S v\,d\sigma\biggr)^2 \ge 0.
  \end{split}
  \end{equation}
  Moreover,~\eqref{fs:eq:coupled-Q2} is the complete second-order stability test for $(\Sigma,1)$ along all first-order null smooth variations $(X_t, f_t)$ (without claiming sufficiency for genuine local minimality).
  \item[\textup{(b)}] Setting $v = 0$ gives $\int_S (|\nabla_\nu^\perp V|^2 - V\cdot\nabla_\nu^\perp V)\,d\sigma \ge 0$ for all $LV = 0$. Equivalently, $\Lambda$ has no eigenvalue in $(0,1)$, and
  \begin{equation}
  \label{fs:eq:dtn-gap}
    \operatorname{ind}_{\mathrm{FB}}(\Sigma) = \operatorname{ind}_0^{\mathrm{Neu}}(\Sigma).
  \end{equation}
  \item[\textup{(c)}] For every $V \in \ker_{\mathrm{Neu}} L$, $V \cdot \mathrm{II}(\nu,\nu) \equiv 0$ on $S$. In particular, if $D = n+1$ (hypersurface, possibly nonorientable) and $\Sigma$ is non-flat, then $\ker_{\mathrm{Neu}} L = \{0\}$ and $\operatorname{ind}_{\mathrm{FB}}(\Sigma) = \operatorname{ind}^{\mathrm{Neu}}(\Sigma)$.
  \item[\textup{(d)}] For every $v \in C^\infty(S)$, setting $g := v\,\mathrm{II}(\nu,\nu)$ and $g_j := \langle g, u_j\rangle_{L^2(S)}$, one has $g \perp \ker\Lambda$ and the coupled Schur-complement inequality
  \begin{equation}
  \label{fs:eq:schur}
    \int_S \bigl(|\nabla_S v|^2 - (n-1)v^2\bigr)\,d\sigma + \frac{n-1}{|S|}\biggl(\int_S v\,d\sigma\biggr)^2
    + \sum_{\lambda_j \ne 0} \frac{g_j^2}{\lambda_j} \ge 0.
  \end{equation}
  \item[\textup{(e)}] If $\Sigma$ is non-flat, then $\Lambda$ has at least one strictly negative eigenvalue $\lambda_1 < 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $X_t = X + tV$ ($LV = 0$), differentiating the Minkowski identity $\int_{\Sigma_t} (n + H_t \cdot X_t)\,d\mu_t = \int_{S_t} X_t\cdot\nu_t\,d\sigma_t$ twice at $t=0$ gives $-\int_\Sigma X^\perp \cdot Q(V,V)\,d\mu = n\delta^2|\Sigma| - \frac{d^2}{dt^2}|_0 \int_{S_t} X_t\cdot\nu_t\,d\sigma_t$, whence $Q_2(V,0) = \frac{d^2}{dt^2}|_0 \int_{S_t}(1 - X_t\cdot\nu_t)\,d\sigma_t + \delta^2|\Sigma|$. On $S$, $X = \nu$, $V\cdot\nu = 0$, $-\nu\cdot\ddot{\nu} = |\dot{\nu}|^2$, and $\dot{\nu} = \nabla_\nu^\perp V$ (using $\mathrm{II}(\nu, TS) = 0$), so $Q_2(V,0) = \int_S (|\nabla_\nu^\perp V|^2 - V\cdot\nabla_\nu^\perp V)\,d\sigma$.

For simultaneous $(V,v)$, choose $LW = -Q(V,V)$ by Lemma~\ref{fs:lem:unrestricted-L}, extend smoothly to $\widetilde{\Sigma}$, and evaluate along $\Sigma_t = \{r \le tv(y)\}$ immersed by $\widetilde{X}_s = \widetilde{X} + s\widetilde{V} + \tfrac{1}{2}s^2\widetilde{W}$ at $s = t$, where $\widetilde{H}_{s,t} = O(|s|^3 + |t|^N)$. The cross term is $2B(V,v)$ with $B(V,v) = \partial_s\partial_t|_{0,0}(|\partial\Sigma_t|_{\widetilde{X}_s} - (n-1)|\Sigma_t|_{\widetilde{X}_s}) = \int_S v\,\partial_s|_0(-H_{S_s}\cdot\nu_s)\,d\sigma$. Computing $-H_S\cdot\dot{\nu} = \mathrm{II}(\nu,\nu)\cdot\nabla_\nu^\perp V$ and $-\dot{H}_S\cdot\nu = -\mathrm{II}(\nu,\nu)\cdot V$ (using $\mathrm{II}(\nu,TS) = 0$ and $\langle \mathrm{II}_S(e_\alpha,e_\beta),\nu\rangle = -\delta_{\alpha\beta}$) gives $B(V,v) = \int_S v\,\mathrm{II}(\nu,\nu)\cdot(\nabla_\nu^\perp V - V)\,d\sigma$; combining $Q_2(V,0)$, $I(v)$, and $2B(V,v)$ proves~\eqref{fs:eq:coupled-Q2}.

For completeness along arbitrary smooth variations $(X_t, f_t)$ of $(\Sigma,1)$, extend $X$ smoothly across $S$ to $\widetilde{\Sigma} \supset \Sigma$; by the sheetwise implicit function theorem close to the identity on the parameter domain $\Sigma$, represent $X_t$ as a smooth local normal graph $\widetilde{X} + U_t$ over moving domains $\Sigma_t = \{r \le \rho_t(y)\} \subset \widetilde{\Sigma}$, so tangential derivatives enter only through reparametrization and boundary speed $v := \dot{\rho}_0$. Let $F_t := -(\nabla_{\tilde{g}_t}\widetilde{f}_t + \widetilde{f}_t \widetilde{H}_t)\,d\mu_{\tilde{g}_t}$ be the signed interior force density (including the volume factor), so $F_0 = 0$ and $F' := \partial_t|_0 F_t = -(\nabla_\Sigma \dot{f}_0 + L\dot{U}_0)\,d\mu$. Using the supporting polar $X$ ($|X| < 1$ on $\operatorname{int}(\Sigma)$, $X = \nu$ on $S$, $X^\perp \in \ker_0 L$), the first variation of $J_{\mathrm{bdry}} - (n-1)G$ equals $-\int_\Sigma X\cdot F'$ (boundary-speed terms cancel identically), so the one-sided first-order gap of $J - (n-1)G$ is $\int_\Sigma (|F'| - X\cdot F') \ge 0$. Since $|X| < 1$ on $\operatorname{int}(\Sigma)$, vanishing of the first variation forces $F' \equiv 0$, i.e.\ $LV = 0$ ($V := \dot{U}_0$) and $\dot{f}_0$ constant; remove this constant by scaling homogeneity of $f$. For any such first-order null velocity, $F_t = \tfrac{1}{2}t^2 F'' + O(|t|^3)$ with $F'' = -(\nabla_\Sigma \ddot{f}_0 + LW + Q(V,V))\,d\mu$ ($W := \ddot{U}_0$), and the collar error is $O(|t|^3)$ by smooth extension. Comparing $(X_t, f_t)$ against the reference path with the same $(V,v)$, constant weight, zero boundary acceleration, and interior acceleration $\widehat{W}$ from Lemma~\ref{fs:lem:unrestricted-L} ($L\widehat{W} + Q(V,V) = 0$), all quadratic first-derivative terms cancel, boundary accelerations drop out by the first-variation identity, and the same first-variation identity on $(W - \widehat{W}, \ddot{f}_0)$ yields the exact second-order excess $\int_\Sigma (|F''| - X\cdot F'') \ge 0$, which vanishes on $\widehat{W}$ with constant $\ddot{f}_0$.

(b) Decomposing $V = V_0 + V_E$ ($V_0 \in \ker_0 L$, $V_E|_S, \nabla_\nu^\perp V_E \in E$) yields $Q_2(V,0) = \int_S |\nabla_\nu^\perp V_0|^2 + \langle \Lambda V_E, (\Lambda - I)V_E\rangle_{L^2(S)}$, which is $\ge 0$ for all $V$ iff $\Lambda \cap (0,1) = \emptyset$. Each ordered Robin eigenvalue $\mu_k(\lambda)$ is continuous and strictly decreasing in $\lambda$: for $\lambda' > \lambda$, testing $Q_{\lambda'}$ on the span of the first $k$ eigenfunctions of $Q_\lambda$ gives $\mu_k(\lambda') \le \mu_k(\lambda)$ by min--max, and equality would force a nonzero top eigenfunction $V$ with $V|_S = 0$ and $\nabla_\nu^\perp V = \lambda V = 0$ on $S$, contradicting Aronszajn unique continuation~\cite{Aronszajn1957}. Hence the number of eigenvalues of $\Lambda$ in $(0,1)$ equals $\operatorname{ind}_{\mathrm{FB}}(\Sigma) - \operatorname{ind}_0^{\mathrm{Neu}}(\Sigma)$, giving~\eqref{fs:eq:dtn-gap}.

(c) For $V \in \ker_{\mathrm{Neu}} L$, $Q_2(tV, v) = I(v) - 2t\int_S v(V\cdot\mathrm{II}(\nu,\nu))\,d\sigma \ge 0$ for all $t \in \mathbb{R}$ and $v \in C^\infty(S)$, forcing $V\cdot\mathrm{II}(\nu,\nu) \equiv 0$ on $S$. When $D = n+1$, any nonzero $V \in \ker_{\mathrm{Neu}} L$ cannot vanish on a nonempty open subset of $S$ (by unique continuation), forcing $\mathrm{II}(\nu,\nu) \equiv 0$ on $S$ and $\Sigma$ flat.

(d) Write $g = P_0 g + \sum_j g_j u_j$ ($P_0 g \in \nabla_\nu^\perp(\ker_0 L)$, $g_j = 0$ if $\lambda_j = 0$ by (c)), choose $V_0 \in \ker_0 L$ with $\nabla_\nu^\perp V_0 = -P_0 g$, test~\eqref{fs:eq:coupled-Q2} with $V^{(N)} := V_0 - \sum_{j \le N,\, \lambda_j \ne 0,1} (g_j/\lambda_j) V_j$, and let $N \to \infty$ to get~\eqref{fs:eq:schur}.

(e) For an orthonormal basis $\{e_j\}_{j=1}^D$ of $\mathbb{R}^D$, the translation Jacobi fields $V_j = e_j^\perp$ satisfy $\nabla_\nu^\perp V_j = -(e_j\cdot\nu)\mathrm{II}(\nu,\nu)$ on $S$ and $V_j|_S \in E$, giving $\sum_{j=1}^D \langle e_j^\perp|_S, \Lambda(e_j^\perp|_S)\rangle_{L^2(S)} = -\int_S \nu^\perp \cdot \mathrm{II}(\nu,\nu)\,d\sigma = 0$. If $\Lambda \ge 0$, every $e_j^\perp|_S \in \ker\Lambda$; by (c), $e_j^\perp \cdot \mathrm{II}(\nu,\nu) \equiv 0$ for all $j$, forcing $\mathrm{II}(\nu,\nu) \equiv 0$ and $\Sigma$ flat.
\end{proof}

Finally, for non-flat $\Sigma$, let $d_{\mathrm{aff}} := \dim\operatorname{span}(\Sigma) \in [n+1, D]$ be the dimension of the minimal ambient affine subspace containing $\Sigma$ (a linear subspace since $0 = |S|^{-1}\int_S X\,d\sigma \in \operatorname{conv}(S)$). Restricting variations to $\operatorname{span}(\Sigma) \cong \mathbb{R}^{d_{\mathrm{aff}}}$, let $0 \le \nu_1^\perp \le \nu_2^\perp \le \dots$ be the Neumann eigenvalues of $-\Delta^\perp$ on $N_{\operatorname{span}(\Sigma)}\Sigma$, write $\|\mathcal{A}\|_{\mathrm{op}} := \sup_{|V|=1} |A_V|^2 \le |\mathrm{II}|^2$ for the operator norm of the Simons potential $\mathcal{A}(V) = \sum_{i,j}\langle \mathrm{II}_{ij}, V\rangle \mathrm{II}_{ij}$, let $\mu_1^{\mathrm{Dir}} \le \mu_2^{\mathrm{Dir}} \le \dots$ be the Dirichlet eigenvalues of $-L$ on $H^1_0(\Sigma, N_{\operatorname{span}(\Sigma)}\Sigma)$, and put $\operatorname{ind}_{\mathrm{Dir}} := \#\{k : \mu_k^{\mathrm{Dir}} < 0\}$, $\operatorname{ind}_0^{\mathrm{Dir}} := \#\{k : \mu_k^{\mathrm{Dir}} \le 0\} = \operatorname{ind}_{\mathrm{Dir}} + \dim(\ker_0 L) \ge 1$ (since $0 \ne \zeta = X^\perp \in \ker_0 L$).

\begin{theorem}[All-codimension Dirichlet-plus-translation Morse index and negative DTN spectrum]
\label{fs:thm:all-codim-index}
Let $\Sigma^n \subset B^D$ ($n \ge 2$, arbitrary codimension, possibly nonorientable) be a compact connected smooth non-flat free-boundary minimal submanifold.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Translation identity (unconditional; Fraser--Schoen~\cite[Theorem~3.1]{FraserSchoen2016}):} For every $a \in \mathbb{R}^D$,
  \[
    Q_0(a^\perp) = \int_S |a^\perp|^2\,d\sigma - n\int_\Sigma |a^\perp|^2\,d\mu, \qquad
    Q_1(a^\perp) = -n \int_\Sigma |a^\perp|^2\,d\mu < 0 \quad (a \ne 0).
  \]
  \item[\textup{(b)}] \emph{Dirichlet-plus-translation index bound (unconditional):} Without any stability assumption,
  \begin{equation}
  \label{fs:eq:dir-trans-index}
    \operatorname{ind}_{\mathrm{FB}}\bigl(\Sigma|_{\operatorname{span}(\Sigma)}\bigr)
    \ge \operatorname{ind}_0^{\mathrm{Dir}}\bigl(\Sigma|_{\operatorname{span}(\Sigma)}\bigr) + d_{\mathrm{aff}}
    \ge \operatorname{ind}_{\mathrm{Dir}}\bigl(\Sigma|_{\operatorname{span}(\Sigma)}\bigr) + d_{\mathrm{aff}} + 1
    \ge n + 2,
  \end{equation}
  and in $\mathbb{R}^D$, $\operatorname{ind}_{\mathrm{FB}}(\Sigma) \ge \operatorname{ind}_0^{\mathrm{Dir}}(\Sigma) + D \ge D + 1$. (Sharp on the critical catenoid in $B^3$, where $\operatorname{ind}_{\mathrm{FB}} = 4$ by Smith--Zhou~\cite[Theorem~1.1]{SmithZhou2019}, and on Fraser--Schoen's nonorientable critical M\"obius band in $B^4$, where $\operatorname{ind}_{\mathrm{FB}} = 5$ by Medvedev~\cite[Theorem~1.2 and \S 7]{Medvedev2021}; numerical computations of Smith--Stern--Tran--Zhou~\cite[Tables~4 and~10]{SmithSternTranZhou2017} also give index $n+2$ for the critical catenoid in $B^{n+1}$ at $n = 3, 4$, with the even $\ell = 2$ eigenvalue crossing below $1$ at $n = 5$.)
  \item[\textup{(c)}] \emph{Exact negative DTN spectrum count (unconditional):} Inside $\operatorname{span}(\Sigma)$ (or $\mathbb{R}^D$),
  \begin{equation}
  \label{fs:eq:neg-dtn-count}
    \#\{\lambda_j(\Lambda) < 0\} = \operatorname{ind}^{\mathrm{Neu}} - \operatorname{ind}_0^{\mathrm{Dir}}, \qquad
    \#\{\lambda_j(\Lambda) \le 0\} = \operatorname{ind}_0^{\mathrm{Neu}} - \operatorname{ind}_0^{\mathrm{Dir}}.
  \end{equation}
  For the traceless symmetric $d_{\mathrm{aff}}\times d_{\mathrm{aff}}$ translation matrix $T_{ab} := Q_0(e_a^\perp, e_b^\perp)$ ($\operatorname{tr} T = 0$), one has $\#\{\lambda_j(\Lambda) \le 0\} \ge n_-(T) + n_0(T)$. (Compare Tran~\cite[Theorem~1.2 and \S 3]{Tran2020} for the fixed-boundary plus Dirichlet-to-Neumann index decomposition on orientable hypersurfaces; the normal-bundle argument below applies in arbitrary codimension and on nonorientable submanifolds with nontrivial normal bundles.)
  \item[\textup{(d)}] \emph{Stability upgrades for smooth local minima $(\Sigma,1)$ of $J/G^{1/q}$:}
  \begin{enumerate}
    \item[\textup{(i)}] In every codimension (orientable or nonorientable),
    \begin{gather*}
      \#\{\lambda_j(\Lambda) \le 0\} \ge d_{\mathrm{aff}}, \qquad
      \operatorname{ind}_0^{\mathrm{Neu}}\bigl(\Sigma|_{\operatorname{span}(\Sigma)}\bigr) = \operatorname{ind}_{\mathrm{FB}}\bigl(\Sigma|_{\operatorname{span}(\Sigma)}\bigr) \ge \operatorname{ind}_0^{\mathrm{Dir}} + d_{\mathrm{aff}}, \\
      \max_\Sigma \|\mathcal{A}\|_{\mathrm{op}} \ge \nu_{\operatorname{ind}_0^{\mathrm{Dir}} + d_{\mathrm{aff}}}^\perp > 0.
    \end{gather*}
    \item[\textup{(ii)}] In codimension $1$ ($D = n+1$, orientable or nonorientable), $\ker\Lambda = \{0\}$, so
    \[
      \#\{\lambda_j(\Lambda) < 0\} \ge n + 1, \qquad
      \operatorname{ind}^{\mathrm{Neu}}(\Sigma) = \operatorname{ind}_{\mathrm{FB}}(\Sigma) \ge \operatorname{ind}_0^{\mathrm{Dir}}(\Sigma) + n + 1 \ge \operatorname{ind}_{\mathrm{Dir}}(\Sigma) + n + 2,
    \]
    and $\max_\Sigma |A|^2 > \nu_{\operatorname{ind}_0^{\mathrm{Dir}} + n + 1} \ge \nu_{n+2}$ when $\Sigma$ is two-sided (where $0 = \nu_1 < \nu_2 \le \dots$ are the scalar Neumann eigenvalues of $-\Delta_\Sigma$).
    \item[\textup{(iii)}] In arbitrary codimension, if a subgroup $G \subset O(\operatorname{span}(\Sigma))$ acts irreducibly on $\operatorname{span}(\Sigma)$ by ambient isometries preserving $\Sigma$ (via intrinsic isometries intertwining $X$), then strictly $\#\{\lambda_j(\Lambda) < 0\} \ge d_{\mathrm{aff}}$ and $\operatorname{ind}^{\mathrm{Neu}}(\Sigma|_{\operatorname{span}(\Sigma)}) \ge \operatorname{ind}_0^{\mathrm{Dir}}(\Sigma|_{\operatorname{span}(\Sigma)}) + d_{\mathrm{aff}}$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $L(a^\perp) = 0$ and $\nabla_\nu^\perp(a^\perp) = -(a\cdot X)\mathrm{II}(\nu,\nu)$ on $S$, integrating $\Delta_S(a\cdot X) = -(n-1)(a\cdot X) - a\cdot\mathrm{II}(\nu,\nu)$ against $a\cdot X$ over $S$ and using $|\nabla_S(a\cdot X)|^2 = |a|^2 - (a\cdot X)^2 - |a^\perp|^2$ gives $Q_0(a^\perp) = n\int_S(a\cdot X)^2 - |a|^2|S| + \int_S|a^\perp|^2$. Integrating $\Delta_\Sigma(a\cdot X)^2 = 2(|a|^2 - |a^\perp|^2)$ over $\Sigma$ with $\partial_\nu(a\cdot X)^2 = 2(a\cdot X)^2$ and $|S| = n|\Sigma|$ gives $n\int_S(a\cdot X)^2 = |a|^2|S| - n\int_\Sigma|a^\perp|^2$, proving both formulas. If $a^\perp \equiv 0$ for some $a \ne 0$, then $u := a\cdot X$ is harmonic with $\nabla_\Sigma u \equiv a \ne 0$ and $\partial_\nu u = u$ on $S$, so $\{u \ne 0\}$ is dense in $S$ by unique continuation; then $0 = \nabla_\nu^\perp(a^\perp) = -u\,\mathrm{II}(\nu,\nu)$ forces $\mathrm{II}(\nu,\nu) \equiv 0$ on $S$ and $\Sigma$ flat, contradiction.

(b) Let $E_{<0}^{\mathrm{Dir}} \subset H^1_0(\Sigma, N_{\operatorname{span}(\Sigma)}\Sigma)$ be the negative Dirichlet eigenspace of $-L$ (dimension $\operatorname{ind}_{\mathrm{Dir}}$) and let $\{\psi_1,\dots,\psi_{d_0}\}$ be a basis of $\ker_0 L$ ($d_0 \ge 1$). As in Lemma~\ref{fs:lem:unrestricted-L}, choose smooth $\phi_1,\dots,\phi_{d_0}$ with $\int_S \phi_l \cdot \nabla_\nu^\perp \psi_j\,d\sigma = -\delta_{jl}$, and define $\Phi_\varepsilon(u,a,c) := u + a^\perp + \sum_{j=1}^{d_0} c_j(\psi_j + \varepsilon\phi_j)$ on $E_{<0}^{\mathrm{Dir}} \times \operatorname{span}(\Sigma) \times \mathbb{R}^{d_0}$. By Green's identity, $u$, $a^\perp$, and $\psi_j$ are pairwise $Q_1$-orthogonal, $Q_1(\psi_j,\psi_l)=0$, and $Q_1(\psi_j,\phi_l) = -\delta_{jl}$, so
\[
  Q_1(\Phi_\varepsilon(u,a,c)) = Q_0(u) + Q_1(a^\perp) - 2\varepsilon|c|^2 + 2\varepsilon\sum_l c_l Q_1(u+a^\perp, \phi_l) + \varepsilon^2 Q_1\Bigl(\sum_l c_l \phi_l\Bigr).
\]
Using $Q_0(u) \le -\gamma_1 \|u\|_{L^2}^2$, $Q_1(a^\perp) \le -\gamma_2 |a|^2$ by (a), and AM--GM, for sufficiently small $\varepsilon > 0$ we get $Q_1(\Phi_\varepsilon(u,a,c)) \le -\frac{1}{2}\gamma_1\|u\|_{L^2}^2 - \frac{1}{2}\gamma_2|a|^2 - \varepsilon|c|^2 < 0$ for all $(u,a,c) \ne (0,0,0)$. Thus $\Phi_\varepsilon$ is injective and $Q_1 < 0$ on its $(\operatorname{ind}_0^{\mathrm{Dir}} + d_{\mathrm{aff}})$-dimensional image, proving~\eqref{fs:eq:dir-trans-index}.

(c) Each Robin eigenvalue $\mu_k(\lambda)$ is continuous and strictly decreasing in $\lambda$ (Theorem~\ref{fs:thm:fb-dtn}(b)), with $\mu_k(\lambda) \le \mu_k^{\mathrm{Dir}}$ by $H^1_0 \subset H^1$. For $k \le m_0 := \operatorname{ind}_0^{\mathrm{Dir}}$, strict monotonicity forces $\mu_k(\lambda) < 0$ for all $\lambda \in \mathbb{R}$. As $\lambda \to -\infty$, $\mu_k(\lambda) \uparrow L_k \le \mu_k^{\mathrm{Dir}}$. Choosing $L^2(\Sigma)$-orthonormal eigenfunctions $V_1^{(\lambda)},\dots,V_k^{(\lambda)}$ of $Q_\lambda$, for $\lambda < 0$ we have
\[
  \int_\Sigma |\nabla^\perp V_j^{(\lambda)}|^2\,d\mu + |\lambda|\int_S |V_j^{(\lambda)}|^2\,d\sigma
  \le \mu_k^{\mathrm{Dir}} + \max_\Sigma \|\mathcal{A}\|_{\mathrm{op}}.
\]
By Rellich--Kondrachov compactness and weak trace continuity, a subsequence $\lambda_m \to -\infty$ converges weakly in $H^1$ and strongly in $L^2(\Sigma)$ to $L^2(\Sigma)$-orthonormal $V_1,\dots,V_k \in H^1_0(\Sigma, N_{\operatorname{span}(\Sigma)}\Sigma)$ satisfying $Q^{\mathrm{Dir}}(\sum c_j V_j) \le L_k$ for all $\sum c_j^2 = 1$, whence $\mu_k^{\mathrm{Dir}} \le L_k$ by min--max and $\lim_{\lambda \to -\infty} \mu_k(\lambda) = \mu_k^{\mathrm{Dir}}$. For $k > m_0$, $\mu_k^{\mathrm{Dir}} > 0$, so $\mu_k(\lambda)$ crosses $0$ in $(-\infty,0)$ iff $\mu_k(0) < 0$ and in $(-\infty,0]$ iff $\mu_k(0) \le 0$, proving~\eqref{fs:eq:neg-dtn-count}.

By (a), $a \mapsto a^\perp|_S$ is injective (if $a^\perp|_S \equiv 0$, then $Q_1(a^\perp) = 0$, impossible). On the $(n_-(T)+n_0(T))$-dimensional nonpositive eigenspace $U_- \oplus U_0$ of $T$, $W := \{a^\perp|_S : a \in U_- \oplus U_0\} \subset E$ has $\langle u, \Lambda u\rangle \le 0$, so $W \to E_{\le 0}(\Lambda)$ is injective, giving $\#\{\lambda_j(\Lambda) \le 0\} \ge n_-(T) + n_0(T)$.

(d) Part~(i) follows from (b), (c), Theorem~\ref{fs:thm:fb-dtn}(b), and min--max for $-\Delta^\perp$, because its Neumann kernel has dimension at most $d_{\mathrm{aff}} - n < \operatorname{ind}_0^{\mathrm{Dir}} + d_{\mathrm{aff}}$. Part (ii) uses $\ker\Lambda = \{0\}$ in codimension $1$ (Theorem~\ref{fs:thm:fb-dtn}(c)); for two-sided hypersurfaces, strictness $\max_\Sigma |A|^2 > \nu_{\operatorname{ind}_0^{\mathrm{Dir}} + n + 1}$ follows because the $(\operatorname{ind}_0^{\mathrm{Dir}} + n + 1)$-st Neumann eigenvalue of $-L = -\Delta_\Sigma - |A|^2$ is strictly negative ($\mu_{\operatorname{ind}_0^{\mathrm{Dir}} + n + 1}(0) < 0$). For (iii), irreducibility of $G$ on $\operatorname{span}(\Sigma)$ and $\operatorname{tr} T = 0$ force $T \equiv 0$, so $\langle u, \Lambda u\rangle = 0$ on the irreducible $d_{\mathrm{aff}}$-dimensional $G$-module $W_{\mathrm{trans}} := \{a^\perp|_S : a \in \operatorname{span}(\Sigma)\} \subset E$. If $W_{\mathrm{trans}} \subset \ker\Lambda$, Theorem~\ref{fs:thm:fb-dtn}(c) gives $a\cdot\mathrm{II}(\nu,\nu) \equiv 0$ for all $a \in \operatorname{span}(\Sigma)$, forcing $\mathrm{II}(\nu,\nu) \equiv 0$ and $\Sigma$ flat; thus $W_{\mathrm{trans}} \cap \ker\Lambda = \{0\}$ by irreducibility, so the projection $W_{\mathrm{trans}} \to E_{<0}(\Lambda)$ is injective, giving $\#\{\lambda_j(\Lambda) < 0\} \ge d_{\mathrm{aff}}$.
\end{proof}

\section{Ellipsoidal Fourier Blowup at Critical Points of the Weight}
\label{eb:sec:ellipsoidal}

We now turn to the scalar variational problem: smooth local minima (and interior-jointly stable critical points) of the Michael--Simon--Sobolev quotient under simultaneous variations of a compact smooth immersion $X \colon \Sigma^n \to \R^{n+p}$ ($n \ge 2$, codimension $p \ge 1$) and a smooth positive weight $f > 0$. Following the normalization used throughout Sections~\ref{sr:sec:main}--\ref{ss:sec:main}, write
\[
  x = \log f, \qquad a^2 = |\nabla x|^2 + |H|^2, \qquad k = n - 1, \qquad q = \frac{n}{k}, \qquad \varphi = f^{1/k},
\]
with $G = \int_\Sigma f^q\,d\mu$, $J = \int_\Sigma f a\,d\mu + \int_{\partial\Sigma} f\,d\sigma = n G$ after scaling, and $U = \{q_0 \in \operatorname{int}(\Sigma) : a(q_0) > 0\}$. By \emph{interior joint stability} we mean that the first and second variation inequalities for $J/G^{1/q}$ hold on all smooth variations of $(X, f)$ compactly supported in $U$.

At an interior critical point $q_0 \in U$ of $x$ (so $\nabla x(q_0) = 0$ and $a = |H(q_0)| > 0$), set $\zeta = -H(q_0)/a$, $(B_\zeta)_{ij} = \langle \II_{ij}(q_0), \zeta \rangle$ (so $\tr B_\zeta = -a$), and write $(B_\zeta)_0 = B_\zeta + (a/n) I$ for its traceless part. As derived in Section~\ref{ss:sec:main}, the polar tangent derivative and joint stability tensor at $q_0$ are
\[
  B = -\frac{\Hess x(q_0)}{a}, \qquad m = B - B_\zeta, \qquad \tr B = n\varphi - a, \qquad \tr m = n\varphi,
\]
and the frequency-blowup stability inequality asserts that every $\chi \in C_c^\infty(\R^n \setminus \{0\})$ satisfies
\begin{equation}
\label{eb:eq:fourier-blowup}
  \int_{\R^n} \left( \frac{|\Pi_\theta B \nabla\chi|^2}{a} + \frac{\varphi - 2 m(\theta,\theta)}{|\xi|^2}\,|\chi|^2 \right) d\xi \ge 0,
\end{equation}
where $\theta = \xi / |\xi|$ and $\Pi_\theta = I - \theta\theta^T$. In dimension $n = 2$, Section~\ref{ss:sec:main} already excludes every interior critical point in $U$; the regularized ellipsoidal test below operates across all dimensions $n \ge 2$ and provides the key input to the sharp $73/74$ threshold in Section~\ref{ss:sec:main}.

\begin{theorem}[Regularized ellipsoidal test for semidefinite Hessian]
\label{eb:thm:ellipsoid}
Suppose $(X, f)$ is interior-jointly stable, and let $q_0 \in U$ be an interior critical point of $x$ at which $B$ is semidefinite ($\varepsilon B \ge 0$ for a sign $\varepsilon \in \{+1, -1\}$; in particular, at any interior local maximum or minimum of $x$ in $U$, degenerate or nondegenerate). For each $\delta > 0$, set $A_\delta := (\varepsilon B + \delta I)^{-1} > 0$, $H_\delta(\theta) := (\theta \cdot A_\delta \theta)^{-(n-2)/4}$, and define the positive definite trace-one covariance matrix
\[
  W_\delta := \frac{\displaystyle\int_{S^{n-1}} (\theta \otimes \theta)\, H_\delta(\theta)^2\,d\sigma(\theta)}{\displaystyle\int_{S^{n-1}} H_\delta(\theta)^2\,d\sigma(\theta)}.
\]
Then for every $\delta > 0$,
\begin{equation}
\label{eb:eq:ellipsoid-delta}
  2\tr(W_\delta m) \le \varphi + \frac{(n-2)^2}{4a}\,\delta(\|B\| + \delta).
\end{equation}
In particular, along any convergent subsequence $W_\delta \to W_0$ ($\delta \to 0^+$, $W_0 \ge 0$, $\tr W_0 = 1$),
\begin{equation}
\label{eb:eq:ellipsoid-limit}
  \lambda_{\min}(m) \le \tr(W_0 m) \le \frac{\varphi}{2}.
\end{equation}
\end{theorem}

\begin{proof}
Extend $H_\delta(\xi) = (\xi \cdot A_\delta \xi)^{-(n-2)/4}$ to $\R^n \setminus \{0\}$, where it is smooth and homogeneous of degree $-(n-2)/2$. Differentiating gives
\[
  \nabla H_\delta(\xi) = -\frac{n-2}{2} (\xi \cdot A_\delta \xi)^{-(n+2)/4} A_\delta \xi.
\]
Using the identity $\varepsilon B A_\delta = I - \delta A_\delta$, we have
\[
  \varepsilon B \nabla H_\delta(\xi) = -\frac{n-2}{2} (\xi \cdot A_\delta \xi)^{-(n+2)/4} (\xi - \delta A_\delta \xi).
\]
Applying $\Pi_\theta$ annihilates $\xi$, leaving
\[
  \Pi_\theta B \nabla H_\delta(\xi) = \varepsilon \frac{n-2}{2}\,\delta (\xi \cdot A_\delta \xi)^{-(n+2)/4} \Pi_\theta(A_\delta \xi).
\]
On the unit sphere $|\xi| = 1$ ($\xi = \theta$), let $\lambda_1, \dots, \lambda_n \ge 0$ be the eigenvalues of $\varepsilon B$ in an orthonormal eigenbasis. Since $\lambda_i \le \|B\|$,
\[
  \delta^2 |A_\delta \theta|^2 = \sum_{i=1}^n \frac{\delta^2 \theta_i^2}{(\lambda_i + \delta)^2}
  \le \delta \sum_{i=1}^n \frac{\theta_i^2}{\lambda_i + \delta} = \delta (\theta \cdot A_\delta \theta),
  \qquad
  \theta \cdot A_\delta \theta \ge (\|B\| + \delta)^{-1}.
\]
Consequently, uniformly for all $\theta \in S^{n-1}$,
\begin{equation}
\label{eb:eq:ellipsoid-pointwise}
  |\Pi_\theta B \nabla H_\delta(\theta)|^2
  \le \frac{(n-2)^2}{4} (\theta \cdot A_\delta \theta)^{-(n+2)/2} \delta^2 |A_\delta \theta|^2
  \le \frac{(n-2)^2}{4}\,\delta(\|B\| + \delta)\, H_\delta(\theta)^2.
\end{equation}
Fix a nonzero $\psi \in C_c^\infty(\R)$ with $\int_\R \psi^2 = 1$, and for $L > 0$ test~\eqref{eb:eq:fourier-blowup} with the cutoff $\chi_{\delta,L}(\xi) = H_\delta(\xi)\psi((\log|\xi|)/L) \in C_c^\infty(\R^n \setminus \{0\})$. Setting $\rho = |\xi| = e^s$ and using the homogeneity identities $H_\delta(\rho\theta) = \rho^{-(n-2)/2} H_\delta(\theta)$ and $\nabla H_\delta(\rho\theta) = \rho^{-n/2}\nabla H_\delta(\theta)$, we obtain
\[
  \Pi_\theta B \nabla\chi_{\delta,L}(\rho\theta)
  = \rho^{-n/2}\Bigl[\psi(s/L)\,\Pi_\theta B \nabla H_\delta(\theta) + L^{-1}\psi'(s/L)\,H_\delta(\theta)\,\Pi_\theta B\theta\Bigr].
\]
Integrating against $d\xi = \rho^n\,ds\,d\sigma(\theta)$, the cross term vanishes because $\int_\R \psi(s/L)\psi'(s/L)\,ds = 0$, leaving
\[
  0 \le L \int_{S^{n-1}} \left(\frac{|\Pi_\theta B \nabla H_\delta(\theta)|^2}{a} + (\varphi - 2m(\theta,\theta)) H_\delta(\theta)^2\right) d\sigma(\theta) + O(L^{-1}),
\]
with finite $O(L^{-1})$ coefficient for each fixed $\delta > 0$. Dividing by $L$ and sending $L \to \infty$ yields
\[
  \int_{S^{n-1}} \left(\frac{|\Pi_\theta B \nabla H_\delta(\theta)|^2}{a} + (\varphi - 2m(\theta,\theta)) H_\delta(\theta)^2\right) d\sigma(\theta) \ge 0.
\]
Inserting~\eqref{eb:eq:ellipsoid-pointwise} and dividing by $\int_{S^{n-1}} H_\delta(\theta)^2\,d\sigma(\theta) > 0$ proves~\eqref{eb:eq:ellipsoid-delta}, and~\eqref{eb:eq:ellipsoid-limit} follows by compactness as $\delta \to 0^+$.
\end{proof}

\begin{theorem}[Non-umbilicality at interior maxima]
\label{eb:thm:nonumbilic}
Suppose $(X, f)$ is interior-jointly stable. At every interior local maximum $q_0 \in U$ of $x$ (degenerate or nondegenerate),
\begin{equation}
\label{eb:eq:nonumbilic}
  \lambda_{\max}\bigl((B_\zeta)_0\bigr) = \lambda_{\max}(B_\zeta) + \frac{a}{n} \ge \frac{\varphi}{2}.
\end{equation}
\end{theorem}

\begin{proof}
At an interior local maximum of $x$, $B = -\Hess x(q_0)/a \ge 0$ ($\varepsilon = +1$). Work in an orthonormal eigenbasis of $B$ with eigenvalues $b_1 \ge b_2 \ge \dots \ge b_n \ge 0$. By coordinate sign-flip symmetry of $H_\delta(\theta)^2 = (\sum_k \theta_k^2/(b_k + \delta))^{-(n-2)/2}$, $W_\delta$ is diagonal with entries $W_{\delta,i} > 0$, $\sum_i W_{\delta,i} = 1$. For $i < j$, $b_i \ge b_j$ implies $(b_i+\delta)^{-1} \le (b_j+\delta)^{-1}$; swapping coordinates $i$ and $j$ via $S_{ij}$ shows that whenever $\theta_i^2 > \theta_j^2$, $H_\delta(\theta)^2 \ge H_\delta(S_{ij}\theta)^2$, whence
\[
  \int_{S^{n-1}} (\theta_i^2 - \theta_j^2) H_\delta(\theta)^2\,d\sigma(\theta)
  = \frac{1}{2}\int_{S^{n-1}} (\theta_i^2 - \theta_j^2)\bigl(H_\delta(\theta)^2 - H_\delta(S_{ij}\theta)^2\bigr)\,d\sigma(\theta) \ge 0,
\]
so $W_{\delta,1} \ge W_{\delta,2} \ge \dots \ge W_{\delta,n}$. By Chebyshev's sum inequality,
\[
  \tr(W_\delta B) = \sum_{i=1}^n W_{\delta,i} b_i \ge \frac{1}{n}\left(\sum_{i=1}^n b_i\right)\left(\sum_{i=1}^n W_{\delta,i}\right) = \frac{1}{n}\tr B = \varphi - \frac{a}{n}.
\]
Since $m = B - B_\zeta$ and $\tr(W_\delta B_\zeta) \le \lambda_{\max}(B_\zeta)$,~\eqref{eb:eq:ellipsoid-delta} implies
\[
  \varphi - \frac{a}{n} - \lambda_{\max}(B_\zeta) \le \tr(W_\delta m) \le \frac{\varphi}{2} + \frac{(n-2)^2}{8a}\,\delta(\|B\| + \delta).
\]
Letting $\delta \to 0^+$ yields~\eqref{eb:eq:nonumbilic}.
\end{proof}

\begin{corollary}[Round spheres and low-dimensional convex hypersurfaces]
\label{eb:cor:spheres}
\mbox{}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For every dimension $n \ge 2$ and codimension $p \ge 1$, no closed connected totally umbilical immersed submanifold $\Sigma^n \subset \R^{n+p}$ (in particular, no round sphere $S^n(R)$ of any radius $R > 0$) with any smooth positive weight $f$ is jointly stable. On any compact immersed domain $\Sigma^n \subset S^n(R)$ with boundary, an interior-jointly stable smooth positive weight $f$ has no interior local maxima (and at any smooth local minimum of $J/G^{1/q}$ with nonempty boundary, Theorem~\ref{sr:thm:boundary} forces $H = 0$ on $\partial\Sigma$, ruling out all domains in $S^n(R)$ directly).
  \item For $2 \le n \le 5$ and arbitrary codimension $p \ge 1$, if $(X, f)$ is interior-jointly stable then no interior local maximum $q_0 \in U$ of $x$ can satisfy $B_\zeta(q_0) \le 0$.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(a), a closed connected totally umbilical Euclidean submanifold ($n \ge 2$) is a round sphere $S^n(R)$, which has $|H| = n/R > 0$ and $(B_\zeta)_0 \equiv 0$ everywhere; any interior local maximum of $x$ violates~\eqref{eb:eq:nonumbilic} since $\varphi/2 > 0$. For~(b), if $B_\zeta(q_0) \le 0$ at an interior maximum $q_0 \in U$, then~\eqref{eb:eq:nonumbilic} forces $t := a/\varphi \ge n/2$, while $\tr B = n\varphi - a \ge 0$ gives $t \in [n/2, n]$. Substituting $(n-t)^2 \le n^2/4$ and $t \ge n/2$ into the Hardy bound
\[
  (n-1)(n-2)^2(n-t)^2 \ge 4n(n+2)t
\]
of Section~\ref{ss:sec:main} gives $(n-1)(n-2)^2 \ge 8(n+2)$, which fails for $2 \le n \le 5$.
\end{proof}

\begin{remark}[High-dimensional limit of the standalone Fourier inequality]
\label{eb:rem:high-n-fourier}
Section~\ref{ss:sec:main} sharpens Corollary~\ref{eb:cor:spheres}(b) all the way to the exact threshold $2 \le n \le 73$ in arbitrary codimension and excludes all closed weakly convex hypersurfaces in every $n \ge 2$. By contrast, the standalone Fourier inequality~\eqref{eb:eq:fourier-blowup} cannot exclude all $B_\zeta \le 0$ maxima in arbitrarily high dimension: already for every even $n = 2d \ge 112$ (equivalently $(d-4)^2/4 \ge 6n$), splitting $\R^n = \R^d_y \times \R^d_z$ with $\varphi = 1$, $B = \frac{1}{2} I_y \oplus 0_z \ge 0$, $a = \frac{3}{4}n = \frac{3}{2}d$, and $B_\zeta = 0_y \oplus (-\frac{3}{2}I_z) \le 0$ satisfies $\tr B = n - a$, $\tr B_\zeta = -a$, and $\varphi - 2m(\theta,\theta) = -2|z|^2/(|y|^2 + |z|^2)$. Dropping the spherical part of $\nabla_y \chi$ reduces~\eqref{eb:eq:fourier-blowup} (at $|z| = 1$, $r = |y|$) to
\[
  \int_0^\infty \frac{r^{d-1}}{1+r^2}\,(\partial_r \chi)^2\,dr \ge 6n \int_0^\infty \frac{r^{d-1}}{(1+r^2)^2}\,\chi^2\,dr,
\]
which holds for all $\chi$ via the positive supersolution $v(r) = (1+r^2)^{-\gamma}$ with $2\gamma = (d-4)/2$, since $-(r^{d-1} v'/(1+r^2))' \ge 4\gamma^2 r^{d-1}(1+r^2)^{-2} v$ and $(d-4)^2/4 \ge 6n$. Section~\ref{ss:sec:main} sharpens this pointwise barrier all the way down to $n \ge 74$ using a two-block supersolution in codimension $2$, matching the $2 \le n \le 73$ exclusion to the exact integer.
\end{remark}

\section{Interior stability and the dimension threshold at a maximum}
\label{ss:sec:main}

Use the normalization and notation of Section~\ref{sr:sec:main}.
For a symmetric matrix $B$ write $B_0=B-(\operatorname{tr}B)I/n$
and use the Hilbert--Schmidt product $B:C=\operatorname{tr}(BC)$.
In this section a smooth joint local minimum allows all smooth
variations of the immersion and positive weight in the given Euclidean
space. Conditions on curvature are imposed only at the proposed minimum.

\begin{theorem}\label{ss:thm:closed}
There is no smooth joint local minimum on a closed surface in any
codimension, on a closed weakly convex hypersurface in any dimension,
or on a closed immersion of nonnegative Ricci curvature in dimensions
$2\le n\le73$ in any codimension.

For a smooth joint local minimum, possibly with boundary, consider
an interior local maximum of $x$ with $H\ne0$. Put $\zeta=-H/|H|$
at this point. If $\mathrm{II}\cdot\zeta\le0$, then
\begin{equation}\label{ss:eq:threshold}
 n\ge74,\qquad
 |\nabla^\perp(H/|H|)|^2>\tfrac12\varphi(n\varphi-|H|).
\end{equation}
Both the dimension threshold and the uniform factor $1/2$ are optimal
for the Euler equations and Fourier inequality at a point.
\end{theorem}

\begin{theorem}\label{ss:thm:ranks}
On a closed smooth joint local minimum some global minimum of $x$
has $H\ne0$. In dimension three at such a minimum $|H|/\varphi>36$
and $\operatorname{rank}\nabla^2x\ge2$. At an interior minimum
with $H\ne0$, the ranks compatible with the two Euler equations
and the full Fourier inequality at one point are precisely
\[
 \varnothing\ (n=2),\qquad \{2,3\}\ (n=3),\qquad
 \{1,\ldots,n\}\ (n\ge4).
\]
\end{theorem}

The examples in the sharpness assertions prescribe point data only.
They give neither a stationary neighborhood nor a counterexample to
the Sobolev inequality. We prove the two theorems in stages.

\subsection{The joint second variation}\label{ss:sec:joint}
On the interior open set $U=\{a>0\}$ write
\[
 Z=-(\nabla x+H)/a=\tau+\zeta,\quad r=|\tau|^2,\quad
 m_{ij}=\langle D_iZ,e_j\rangle,\quad N_i=(D_iZ)^\perp .
\]
Here $D$ is the ambient connection and $\{e_i\}$ an orthonormal frame.
Equation~\eqref{sr:eq:trace} gives $\operatorname{tr}m=n\varphi$.
For a compactly supported normal field $V$ and function $h$ on $U$
vary by $X_t=X+tV$, $f_t=f(1+th)$, and put $U_i=\nabla^\perp_iV$.
Use the volume ratio $j_t$ and the ambient vector
$P_t=\nabla_t\log f_t+H_t$. By \eqref{sr:eq:variation},
\begin{align*}
 (P')^T&=\nabla h+B_V\nabla x+a\sum_i\langle\zeta,U_i\rangle e_i,\\
 (P')^\perp&=LV+\nabla^\perp_{\nabla x}V .
\end{align*}
If $\Pi_Z$ projects perpendicular to $Z$, differentiation at $P=-aZ$
gives the second derivative of $\int -f_t j_t Z\cdot P_t$ plus
$\int(f/a)|\Pi_Z P'|^2$ for $J''$. Integrating by parts rewrites the
first integral, up to a constant, as
$\int f_t j_t g_t^{ij}\langle D_i Z,D_jX_t\rangle$.
A fixed cutoff equal to one around the support suffices.
Local minimality gives
\begin{equation}\label{ss:eq:second}
 0\le J''-kG''+k(G')^2/J .
\end{equation}
The first two terms on the right are the integral against $f$ of
\begin{equation}\label{ss:eq:leading}
 \frac{|\Pi_Z P'|^2}{a}
 +\sum_{ij}(\varphi\delta_{ij}-2m_{ij})\langle U_i,U_j\rangle
 +2h\sum_i\langle N_i,U_i\rangle-q\varphi h^2+R ,
\end{equation}
where $|R|\le C|V|(|V|+\sum_i|U_i|+|h|)$ on any fixed compact
subset of $U$. Indeed $j'=-H\cdot V$,
$j''=\sum|U_i|^2+O(|V|^2)$ and
$(g^{ij})''=-2\langle U_i,U_j\rangle+O(|V|^2)$.
The coefficient of $j''$ is $\operatorname{tr}m-k\varphi=\varphi$.
The only second derivatives of $V$ occur in the displayed square.

\subsection{Regular levels and flat extremal sets}\label{ss:sec:levels}
On an interior regular level $\Lambda$ write $b=|\nabla x|$,
$s=-\nabla x/b$ and $w=b/a=\sqrt r$. For smooth compactly supported
$\psi$ on the level one has
\begin{equation}\label{ss:eq:regular}
 \int_\Lambda\left\{\frac{|\nabla_\Lambda\psi|^2}{a}
 +\frac{\psi^2}{r}[\varphi(1-r)-q\varphi r-2m(s,s)]\right\}
 \frac{d\sigma}{b}\ge0 .
\end{equation}
Indeed for amplitude $A$ compactly supported where $b>0$, take
\[
 h=A\cos(x/\epsilon),\qquad
 V=\epsilon Y\sin(x/\epsilon)+\epsilon^2 W\cos(x/\epsilon),\qquad
 Y=-A\zeta/(ar).
\]
Then $U_i=A\tau_i\zeta\cos(x/\epsilon)/r+O(\epsilon)$. The leading
term of $P'$ is $(aA/\epsilon)Z\sin(x/\epsilon)$.
The terms of order one multiply $\cos(x/\epsilon)$ and are
\[
 T=\nabla A+aA(1-r)\tau/r,\qquad
 R_N-b^2W=2\nabla^\perp_{\nabla x}Y+(\Delta x+b^2)Y-b^2 W
\]
in tangent and normal directions. With $c=T\cdot\tau/r$ take
$W=(R_N-c\zeta)/b^2$. The projected term is then $\nabla_\Lambda A$.
Use $\langle N_i,\zeta\rangle=-\sum_j m_{ij}\tau_j$ to combine
the two $m$ terms in \eqref{ss:eq:leading}. Oscillatory squares
average to $1/2$ and $G'\to0$, by integration by parts with
$\nabla x/b^2$. Coarea and localization give \eqref{ss:eq:regular}
by extending $\psi$ along this flow and multiplying by cutoffs of
$x$, since the tangential derivative ignores the cutoffs.

We next record the cancellation that relates the level geometry to
the normal equation. Set
\[
 u=|\zeta|^2=1-w^2,\quad F=n\varphi-au,\quad
 I=\Delta w-w(|A_\Lambda|^2+\operatorname{Ric}(s,s))-s(F),
\]
where $A_\Lambda$ is the derivative of $s$ on tangent directions
to the level, with trace $h$. On each compact interior regular component,
\begin{equation}\label{ss:eq:flux}
 \int_\Lambda I=\int_\Lambda w|\nabla_\Lambda\log b|^2 .
\end{equation}
Indeed $\operatorname{div}(ws)=F$. Move the level by signed parallel
distance and subtract the signed swept integral of $F$ from its
$w$-weighted area. The change is the integral of $w|s-\nu_t|^2/2$
on the moved level, with $\nu_t$ the parallel normal.
Its second derivative at zero is $\int w|\nabla_s s|^2$ and
$\nabla_s s=\nabla_\Lambda\log b$ by Hessian symmetry. Direct
differentiation using $s(w)+wh=F$ and
$h'=-|A_\Lambda|^2-\operatorname{Ric}(s,s)$ gives the left side,
since $\nabla^2w(s,s)+h s(w)=\Delta w-\Delta_\Lambda w$.

Write $B_\zeta=\mathrm{II}\cdot\zeta$ and
$|\mathrm{II}_s|^2=\sum_i|\mathrm{II}(s,e_i)|^2$. Pointwise,
\begin{align}
 wI={}&|B_\zeta|^2+w^2|\mathrm{II}_s|^2-|\nabla^\perp\zeta|^2
        -|\nabla w|^2-w^2|A_\Lambda|^2 \notag\\
     &+a\varphi[(1+q)w^2-1].\label{ss:eq:cancel}
\end{align}
To check this, $w\Delta w=-\zeta\cdot\Delta^\perp\zeta-
|\nabla^\perp\zeta|^2-|\nabla w|^2$. Expanding \eqref{sr:eq:normal}
gives
\begin{align*}
 -\zeta\cdot\Delta^\perp\zeta
  ={}& |B_\zeta|^2+u[\Delta x+a^2w^2+(k\varphi-a)a]\\
     &-aw\,s(u)-aw^2 B_\zeta(s,s).
\end{align*}
Use $-w s(F)=qa\varphi w^2+wu\,s(a)+aw\,s(u)$,
$\Delta x=-aF-ws(a)$, and
$\operatorname{Ric}(s,s)=-a B_\zeta(s,s)-|\mathrm{II}_s|^2$.
All derivatives of $u$ and $a$ cancel.

The sum $|\nabla^\perp\zeta|^2+|\nabla w|^2$ is at least
$s(w)^2/u$ when $u>0$. At $u=0$ omit this quotient since
$\nabla w=0$. Together with $w^2h^2/k$ the lower bound is at least
$F^2/(n-w^2)$ by Cauchy. Hence
\[
 wI\le |\mathrm{II}|^2-F^2/(n-w^2)+a\varphi[(1+q)w^2-1].
\]
On a closed immersion, if $H$ vanishes on a whole maximum or minimum
set of $x$, that set contains a point with $|\mathrm{II}|^2\ge n\varphi^2$.
Indeed $x$ cannot be constant in this case as there is no closed
Euclidean minimal immersion. Choose regular levels approaching the
extremum and on each a point with $I\ge0$ by \eqref{ss:eq:flux}.
At a limit $a=0$, $F=n\varphi$, which proves the claim even for a
plateau. Only first variation was needed for this conclusion.

On any compact interior regular component, take $\psi=b$ in
\eqref{ss:eq:regular}. Inserting \eqref{ss:eq:flux} and
\eqref{ss:eq:cancel} cancels the terms in $a\varphi$ and gives
\[
 0\le\int_\Lambda\frac{|B_\zeta|^2+w^2|\mathrm{II}_s|^2-
 |\nabla^\perp\zeta|^2-|\nabla w|^2-w^2|A_\Lambda|^2-2a m(s,s)}{w}.
\]
Now $m(s,s)=s(w)-B_\zeta(s,s)$. Complete the square using
$s(w)+au+wh=n\varphi$ to obtain
\[
 s(w)^2/u+w^2h^2/k+2a s(w)\ge n^2\varphi^2/(n-w^2)-|H|^2
\]
with the same convention at $u=0$. Somewhere on the component,
\[
 n\varphi^2\le |B_\zeta|^2+w^2|\mathrm{II}_s|^2+
                2aB_\zeta(s,s)+|H|^2\le (|\mathrm{II}|+|H|)^2.
\]
Under nonnegative Ricci curvature along the level the middle expression
is at most $2|H|^2$ by Gauss, since $B_\zeta\le0$,
$|\mathrm{II}_s|^2\le-aB_\zeta(s,s)$ and
$|B_\zeta|^2\le(\operatorname{tr} B_\zeta)^2\le |H|^2$.

\subsection{The Fourier inequality at a critical point}\label{ss:sec:fourier}
At a critical point of $x$ in $U$ freeze the quantities
\[
 B=\nabla\tau=-\nabla^2x/a,\qquad m=B-B_\zeta,\qquad
 \operatorname{tr}B=n\varphi-a .
\]
There is also a normal identity
\begin{equation}\label{ss:eq:normal-id}
 |B_\zeta|^2-|B|^2=a\varphi+|\nabla^\perp\zeta|^2 .
\end{equation}
Indeed $\Delta f/f=-a\operatorname{tr}B$ at the point, so
\eqref{sr:eq:normal} reduces to $L\zeta=a\varphi\zeta$.
Pair with $\zeta$ and differentiate $|\zeta|^2=1-|\tau|^2$ twice.

For $\theta=\xi/|\xi|$, $\Pi_\theta=I-\theta\theta^T$, every smooth
$\chi$ compactly supported off zero in $\mathbb R^n$ satisfies
\begin{equation}\label{ss:eq:fourier}
 0\le\int_{\mathbb R^n}\left[
  |\Pi_\theta B\nabla\chi|^2+a(\varphi-2m(\theta,\theta))
                       |\chi|^2/|\xi|^2\right]d\xi .
\end{equation}
In geodesic coordinates $z$ use $y=z/\epsilon$ and a normal frame
parallel at the point, with first vector $\zeta(0)$. Test
\eqref{ss:eq:second} with
\[
 h=\epsilon v(y),\qquad V=\epsilon u(y)\zeta(z)+\epsilon^2 W(y),
\]
where all amplitudes have compact support and $W$ has zero first
component. Then $U_i=\zeta(0)\partial_i u+O(\epsilon)$ in this frame.
Subtract $\epsilon^{-1}Z(z)\Delta u$ before projecting $P'$.
The remaining terms to order one are
\[
 \nabla v+a\nabla u-By\,\Delta u,\qquad
 2\sum_i(\nabla^\perp_i\zeta)(0)\partial_i u+\Delta W.
\]
Indeed the metric differs from the identity by $O(\epsilon^2)$ and
$\tau(z)=\epsilon By+O(\epsilon^2)$. The normal remainder is perpendicular
to $\zeta(0)$. Divide by $\epsilon^n f(0)$ and pass to the limit,
using $G'=O(\epsilon^{n+1})$. The normal remainder can be made
arbitrarily small in $L^2$, since the orthogonal complement of
$\Delta C_c^\infty$ consists of harmonic $L^2$ functions and is zero.
Setting $w=v+au$ yields
\[
 0\le\int_{\mathbb R^n}\left[
 |\nabla w-By\,\Delta u|^2+a(\varphi I-2m)(\nabla u,\nabla u)\right].
\]
By approximation and splitting real and imaginary parts one can use
complex Schwartz functions with Hermitian squares. With
$\partial_j\mapsto i\xi_j$, take $\widehat u=-\chi/|\xi|^2$ and
$\widehat w=\xi\cdot B\nabla\chi/|\xi|^2$. Plancherel gives
\eqref{ss:eq:fourier}.

Use $\chi=|\xi|^{-\alpha}\psi(\theta)\eta(\log|\xi|/L)$,
$\alpha=(n-2)/2$, with a smooth compactly supported nonzero cutoff
$\eta$. Divide by the radial factor $L\int\eta^2$ and let $L\to\infty$.
The cutoff derivative square tends to zero and its cross term
integrates to zero. With spherical probability average in brackets,
\begin{equation}\label{ss:eq:angular}
 0\le\left\langle |\Pi_\theta B(\nabla_S\psi-\alpha\theta\psi)|^2
           +a(\varphi-2m(\theta,\theta))\psi^2\right\rangle .
\end{equation}
Here $\nabla_S$ is the unit sphere gradient. The constant test gives
\begin{equation}\label{ss:eq:radial}
 (n-2)^2|B_0|^2\ge4(n+2)a\varphi ,
\end{equation}
since the second and fourth spherical moments give
$\langle|\Pi_\theta B\theta|^2\rangle=|B_0|^2/(n+2)$.
This excludes dimension two and rank zero at every such point.
On a closed immersion some global minimum has $a\ge n\varphi$.
Otherwise take $g\ge0$ nonincreasing and positive at the minimum,
supported on low values where $a<n\varphi$. The first identity of
\eqref{sr:eq:weight} gives
$\int n\varphi fg=\int fa(g+rg')\le\int fag$, a contradiction.

\subsection{A two-value comparison for maxima}\label{ss:sec:comparison}
At a maximum in $U$, divide $a,B,m,B_\zeta$ by $\varphi$ and
retain the same letters. This removes a common factor from
\eqref{ss:eq:fourier}. Assume $B_\zeta\le0$. Thus $B\ge0$ is
nonscalar by \eqref{ss:eq:radial}, $m\ge B$, $\operatorname{tr}m=n$.
Put
\[
 d=\operatorname{tr}B=n-a,\quad z=n/d,\quad u=z-1,\quad T=zB,
 \quad \nu=n/2,\quad N=(n-2)^2/(4n).
\]
In this subsection and the next $q\in(0,1)$ denotes an interpolation
parameter and $\nu$ a number. Let $s=1-q$, $Q=sI+qT$.
Write $E$ for uniform mean over the eigenvalues $T_i$ of $T$, so
$ET_i=1$. In the eigenbasis set
\[
 Y=\omega\cdot Q\omega,\quad h=\langle1/Y\rangle,\qquad
 W_i=Q_i\langle\omega_i^2/Y^2\rangle/h .
\]
The diagonal matrix $W$ has trace one. In the test of Theorem~\ref{eb:thm:ellipsoid}
retain the full gradient term. Namely take the angular part of
$L(\xi)=(\xi\cdot Q^{-1}\xi)^{(2-n)/4}$ in \eqref{ss:eq:angular}.
The change $\theta=Q^{1/2}\omega/\sqrt Y$ has Jacobian
$\sqrt{\det Q}\,Y^{-n/2}$ by adjoining the radial column.
The normalized measure weighted by $L^2$ thus becomes the probability
with density $1/(hY)$ in $\omega$, whose $\theta$ covariance is $W$.
Since $B=(Q-sI)/(qz)$, projecting $B\nabla L$ perpendicular to
$\theta$ removes the $Q$ term. The squared norm divided by $L^2$
at $\theta$ equals $[(n-2)s/(2qz)]^2[Y(\omega\cdot Q^{-1}\omega)-1]$.
Using $a=nu/z$ yields
\begin{equation}\label{ss:eq:ellipsoid}
 uz(2W:m-1)\le N(s/q)^2[E(1/Q_i)/h-1].
\end{equation}

\paragraph{Matching a reciprocal moment.}
For $0<\lambda<1$ set $D_i=T_i-1$ and
\[
 V(\lambda)=E\frac{D_i^2}{1+\lambda D_i},\qquad
 y(\lambda)=\frac{E[T_iD_i/(1+\lambda D_i)]}{E[T_i/(1+\lambda D_i)]}.
\]
The derivative of $y$ is the negative covariance of $D_i$ and
$D_i/(1+\lambda D_i)$ with weights proportional to
$T_i/(1+\lambda D_i)$, hence is nonpositive.
The numerator and denominator of $y$ are $(1-\lambda)V$ and
$1-\lambda(1-\lambda)V$. Thus $y>0$ and
\[
 E(1+\lambda D_i)^{-1}=1+\lambda^2 V,\qquad
 V=\frac{y}{(1-\lambda)(1+\lambda y)}.
\]
Put $t=qy(q)$, so $E(1/Q_i)=1+qt/[s(1+t)]$.
Consider the probability law $E_*$ with $T_i=0,1+y(q)$ of respective
probabilities $t/(q+t),q/(q+t)$. It has mean one, $Q$ values
$s,1+t$ and $y_*(\lambda)=y(q)$. Hence $V(\lambda)\ge V_*(\lambda)$
for $\lambda\le q$. The masses need not give integer multiplicities.

For $x\ge0$ write $F(x)=\exp(-\nu E\log(1+xQ_i))$, and similarly
$F_*$ under the comparison law. Then $F/F_*$ is nondecreasing
from one. Indeed put $v=x/(1+x)$, write
$\log(1+xQ_i)=\log(1+x)+\log(1+qvD_i)$, and use
$(E\log(1+\lambda D_i))'=-\lambda V(\lambda)$.
Likewise $F_*/(1+x)^{-\nu}$ is nondecreasing.

Let $M,M_*$ denote expectation with normalized densities $F,F_*$ on
the half-line. Gaussian integration gives
\begin{equation}\label{ss:eq:gaussian}
 h=(\nu-1)\int_0^\infty F,\qquad
 nW_i=\nu M\frac{xQ_i}{1+xQ_i},\qquad
 W:Q=\nu-\left(\int_0^\infty F\right)^{-1}.
\end{equation}
Indeed for standard Gaussian $g$ we have
$F=\mathbb E e^{-x g\cdot Qg/2}$ and
$\mathbb E[2/|g|^2]=1/(\nu-1)$. Differentiate $h$ in $Q_i$
using $W_i=-Q_i\partial_{Q_i}\log h$. The last identity follows by
integrating $-F'=\nu E[Q_i/(1+xQ_i)]F$ and using $EQ_i=1$.
Define $w_-,w_+$ by the same expression as $nW_i$ with $M_*$ at
$Q_i=s,1+t$. Integrating $-xF_*'$ gives $E_*w=1$, and
$E_*[wQ_i]=\nu-1/\int F_*$ as before. Hence
\[
 W:T=(W:Q-s)/q\ge E_*[wT_i]=w_+,\qquad nW_i\ge w_- .
\]
The first bound uses $F\ge F_*$, the second $Q_i\ge s$ and the
nonnegative covariance of $F/F_*$ and $xs/(1+xs)$ under $M_*$.

Put $J_0=\nu M_*[v^2/((1-qv)(1+tv))]$ and $j=s(1+t)J_0$.
Subtracting $w_+/(1+t)$ from $w_-/s$ gives $(q+t)J_0$.
Thus $w_-=1-q(1-j)$, $w_+=1+t(1-j)$ and $0\le j\le1$, the last
inequality by $w_+\ge w_-$. Since $m-B\ge0$ has trace $nu/z$,
\[
 z(2W:m-1)\ge 2w_++2uw_--z,\qquad
 1/h\le1-qt(1-j)/(\nu-1)
\]
by \eqref{ss:eq:gaussian}. Substitution in \eqref{ss:eq:ellipsoid} gives
\begin{equation}\label{ss:eq:two}
 (1+t)[1+u-2(1-j)(qu-t)]\le
 \frac{Ns}{qu}\,t\left[1-\frac{(1-j)(s+t)}{\nu-1}\right].
\end{equation}
When $t\le q$ we have $J_0\ge4/(n+2)$. Indeed the denominator in
$J_0$ is at most one and $M_*v^2$ is bounded below by the mean for
the normalized density proportional to $(1+x)^{-\nu}$, by the
monotone ratio proved above. The latter mean is $2/[\nu(\nu+1)]$
by integrating against $(\nu-1)(1-v)^{\nu-2}\,dv$.

\paragraph{Choosing the ellipsoid.}
Dividing \eqref{ss:eq:two} by $1+t$ and taking $q\uparrow1$ gives
$u\ge1$, since the left side after division is at least $1-u$.
Take
\[
 w=7/(8u),\quad q=(1+w)/2,\quad p=qu=(7/16)(1+1/w),
 \quad A=1+u-2p=1/8 .
\]
All terminating decimals below are exact rationals.
For $3\le n\le73$,
\[
 Ns/p\le K(w):=19.73\,w(1-w)/(1+w)\le19.73(3-2\sqrt2)<3.39 .
\]
We must have $t<p$. Otherwise increase the parameter from $q$
toward one. While $y(q')\ge u$ the left side of
\eqref{ss:eq:two} divided by $1+t(q')$ is at least $1+u$,
which cannot persist up to one. By continuity at some $q'\ge q$,
$y(q')=u$ and $ (1+u)(1+q'u)\le N(1-q')\le Ns<4p$.
But the product is at least $(1+p)^2\ge4p$.

Now $(1+t)(A+2t)\le Kt$ by \eqref{ss:eq:two}. Hence
$K\ge2+A+2\sqrt{2A}=3.125$ and $w>1/4$, since $K$ increases up to
$\sqrt2-1$ and $K(1/4)<3$. Also $0.1<t<0.52$, since
$0.125-1.265t+2t^2$ is positive outside this interval. In particular
$t<q$ and $j\ge j_0=(4/75)s(1+t)$.
Replace $Ns/p$ in \eqref{ss:eq:two} by $K$ and $1/(\nu-1)$ by
$2/71$, increasing the right side. The coefficient of $j$ on the
left minus that on the right is
$2(1+t)(p-t)-(2/71)Kt(s+t)>0$ by $p\ge15/16$, $s<3/8$.
Thus we may replace $j$ by $j_0$. Since
$(2/71)(1-j_0)>0.0265$, it follows that
\begin{align*}
 P(w,t)&=(1+t)(A+2t)+(4/75)(1-w)(p-t)(1+t)^2-tD(w,t)\le0,\\
 D(w,t)&=K(w)[1-0.0265(s+t)] .
\end{align*}

In fact $P>0$ on the full rectangle
$1/4\le w\le7/8$, $0.1\le t\le0.52$. The term
$(1-w)(p-t)=(7/16)(1/w-w)-t(1-w)$ is convex in $w$ and
\[
 D_{ww}=\frac{-78.92[1-0.0265(s+t)]}{(1+w)^3}+0.0265K'(w)<-10
\]
by $K'=19.73[2/(1+w)^2-1]\le19.73$. Hence $P_{ww}\ge10t$.
At $w_0=0.44$ write $K_i=K^{(i)}(w_0)$ for $i=0,1$.
For $f=P(w_0,t)$, $g=P_w(w_0,t)$, completion of the square gives
$P\ge f-g^2/(20t)\ge f-g^2/2$. Explicitly
\begin{align*}
 f={}&(1+t)(1/8+2t)+(4/75)\cdot0.56(63/44-t)(1+t)^2\\
     &-tK_0[1-0.0265(0.28+t)],\\
 g={}&(4/75)(1+t)^2[t-(7/16)(1+1/w_0^2)]\\
     &-t\{K_1[1-0.0265(0.28+t)]+0.01325K_0\}.
\end{align*}
Using $3.3760<K_0<3.3761$ and $-0.701<K_1<-0.700$ gives at $t_0=0.285$
\[
 f(t_0)>0.0015,\qquad |f'(t_0)|<0.006,\qquad |g(t_0)|<0.035 .
\]
On the interval $f''=4+(8/75)\cdot0.56(63/44-2-3t)+0.053K_0>4$.
In $g'$ the derivative of the first line for $g$ is between $-0.4$
and zero, and the rest lies between $0.6$ and $0.7$.
Thus with $X=|t-t_0|$,
\[
 P\ge 0.0015-0.006X+2X^2-(0.035+0.7X)^2/2>0
\]
by the negative discriminant. This proves the dimension bound.

\subsection{The derivative of the mean curvature direction}\label{ss:sec:normal}
Keep the normalization of Subsection~\ref{ss:sec:comparison} and take
$n\ge74$. In this subsection set
\[
 y=E(T_i-1)^2,\quad p=y/z,\qquad
 e=\frac{|\nabla^\perp(H/|H|)|^2}{d\varphi^2}.
\]
Here $y$ is the variance, independent of $q$. Equation~\eqref{ss:eq:normal-id}
and $a+(d^2-a^2)/n=d$ give
$|(B_\zeta)_0|^2=|B_0|^2+d(1+e)=d(1+p+e)$
in the rescaled units. The derivative of the normal polar agrees
with that of $-H/|H|$ at the critical point. Suppose $e\le1/2$.

Write $w_i=nW_i$, $c_q=E[(T_i-1)(w_i-1)]$,
$\kappa_q=E(w_i-1)^2$. By \eqref{ss:eq:gaussian}, $w_i$ increases
with $Q_i$ and $w_i/Q_i$ decreases. Their covariance under weights
$Q_i/n$ is nonpositive, so $\kappa_q\le q c_q$. Consequently
\[
 W:m\ge1+c_q/z-\sqrt{\kappa_q(1+p+e)/z}\ge1-q(1+p+e)/4 .
\]
By \eqref{ss:eq:ellipsoid}, $2W:m-1\le n(1-q)/[4z(z-1)q]$
using $h\ge1$, $E(1/Q_i)\le1/(1-q)$. Let $q\uparrow1$, then take
$q=1/(1+p+e)$. This gives
\begin{equation}\label{ss:eq:pe}
 p+e\ge1,\qquad n(p+e)\ge2z(z-1).
\end{equation}
Write $W,c,\kappa,w_i$ for subsequential limits at $q=1$.
Since $1/2\ge W:m\ge W:B=(1+c)/z$, we have
\[
 1/2+c/z\le\sqrt{\kappa(1+p+e)/z},\qquad 0<\kappa\le c\le z/2-1 .
\]

For $Y=\omega\cdot T\omega$, $h=\langle 1/Y\rangle$ we have
$c=(\nu-1)(1-1/h)$ by \eqref{ss:eq:gaussian} and monotone convergence
of the reciprocal of $Y+(1-q)/q$. Cauchy applied to
$(Y-1/h)/\sqrt Y$ and $\sqrt Y(Y-1)$ gives
\[
 1-1/h\ge \langle(Y-1)^2\rangle^2/\langle Y(Y-1)^2\rangle
\]
also for $h=\infty$. The centered spherical moments of orders two
and three are $2y/(n+2)$ and $8E(T_i-1)^3/[(n+2)(n+4)]$.
These follow by expanding $\det(I-2t(T-I))^{-1/2}$ at zero and
dividing Gaussian moments by the corresponding radial moments.
As $T_i-1\le\sqrt{ny}$,
\[
 y/c\le\frac{n+2}{n-2}\left(1+\frac{4\sqrt{ny}}{n+4}\right)
       \le19/18+4.01\sqrt{y/n}.
\]
We claim $p<0.88$. Otherwise $r=\sqrt{z-1}>1$ and \eqref{ss:eq:pe}
would give
\[
 1\le\frac{z-2}{2z}\left[\frac{19}{18p}
       +4.01\sqrt{(1+e/p)/2}\,/r\right]
 \le\frac{r^2-1}{2(r^2+1)}(1.2+3.6/r)<1 .
\]
For the last inequality set $t=r-2.5$ and use
$2r^3-9r^2+8r+9=4+0.5t+(6+2t)t^2>0$.
Thus $z(z-1)<0.69 n$, giving $z/n<0.105$, $y/n<0.0924$ and
$c<\nu-1$. In particular $h<\infty$.
Formula~\eqref{ss:eq:gaussian} holds directly at $Q=T$ by domination
for $q\ge1/2$ by the integrable density $\det(I+xT/2)^{-1/2}$.

For $T_i>T_j$ let $b=(T_i+T_j)/2$. The difference quotient satisfies
\begin{align*}
 \frac{w_i-w_j}{T_i-T_j}
 &=\nu M\frac{x}{(1+xT_i)(1+xT_j)}\ge \nu M\frac{x}{(1+xb)^2}\\
 &\ge \nu(\nu-1-c)\int_0^1\frac{v(1-v)^{\nu-1}}{[1+(b-1)v]^2}\,dv\\
 &\ge \frac{\nu-1-c}{\nu+1}[1+2(b-1)/(\nu+2)]^{-2}.
\end{align*}
Indeed $F\ge(1+x)^{-\nu}$, $\int F=1/(\nu-1-c)$,
$v=x/(1+x)$, and the last step is Jensen under the density
proportional to $v(1-v)^{\nu-1}$ with mean $2/(\nu+2)$.
Since $b-1\le\sqrt{ny/2}$ this lower bound is at least
\[
 \frac{n-z}{n+2}[1+\sqrt{8y/n}]^{-2}
   >\frac{0.895\cdot74}{76\cdot1.86^2}>1/4.
\]
Under weights $T_i/n$ on the positive indices, $1-w_i/T_i$ has
mean zero since $w_i=0$ on zero indices. It increases with $T_i$,
as does $w_i-T_i/4$ by the slope estimate.
Their covariance gives $c-\kappa\ge(y-c)/4$.
Squaring the earlier bound on $1/2+c/z$ yields
\begin{align*}
 e&\ge \frac{z}{4\kappa}+\frac{c-\kappa}{\kappa}
       +\frac{c(c-\kappa)/\kappa-(y-c)}{z}\\
  &\ge\frac12+\frac1{2\kappa}
       +\left(\frac{3}{2\kappa}+\frac{c}{\kappa z}-\frac4z\right)
          (c-\kappa)>\frac12 ,
\end{align*}
since $z\ge2(c+1)$ and $c\ge\kappa$. This proves \eqref{ss:eq:threshold}.

For a weakly convex hypersurface the normal direction is parallel
in the normal bundle wherever $H\ne0$, and $B_\zeta\le0$ there.
For nonnegative Ricci curvature the same sign follows from Gauss.
In both settings $H=0$ forces $\mathrm{II}=0$. Thus the conclusion
for closed immersions follows by considering the maximum set, using
Subsection~\ref{ss:sec:levels} when $H$ vanishes on the entire set.

\subsection{Point data at maxima}\label{ss:sec:maximum}
In the following constructions $\varphi=1$ at the origin.
Split $\mathbb R^n$ into two blocks of dimensions $r=n-21\ge53$ and
$k=21$ (here $k$ denotes the second block size).
With small $\epsilon>0$, give the following matrices the indicated
block eigenvalues
\[
 B=(b,c)=(0.49-\epsilon,\epsilon),\quad
 m=(0.49,1+0.51r/k),\quad S=B-m,\qquad a=n-\operatorname{tr}B .
\]
Then $B>0$, $S<0$, $\operatorname{tr}m=n$, $\operatorname{tr}S=-a$,
and $E_0=|S|^2-|B|^2-a>0$, since at zero parameter it equals
$(0.51-0.49^2)r+0.51^2r^2/k$.

For $\xi=(y,z)$ put $Y=|y|^2$, $Z=|z|^2$, $R=Y+Z$,
$A=B\Pi_\theta B$. The potential in \eqref{ss:eq:fourier} is
$U=a[0.02Y-(1+1.02r/k)Z]/R^2$.
Set
\begin{gather*}
 u=\frac{cY+bZ}{bR},\quad h=21/2,\quad s=1/14,\quad
 w=\frac{s-u}{s+u},\\
 v=u^{(r/2+h)/2}(1+u/s)^{-h},\quad \lambda=2uv'/v=r/2+hw .
\end{gather*}
Since $A\nabla(cY+bZ)=0$, $A\nabla v=-\lambda v A\xi/R$ and
$A\xi=(b-c)(bZy,-cYz)/R$. Thus
\[
 -\frac{\operatorname{div}(A\nabla v)}v
 =\frac{\lambda(b-c)(rbZ-kcY)}{R^2}
  -\frac{(4\lambda+\lambda^2+2u\lambda')(b-c)^2 YZ}{R^3}.
\]
After adding $U$ and multiplying by $R$, the formula is continuous
in $\epsilon$ and $Y/R$ up to $\epsilon=0$. In that limit write
$a_0=21+0.51r$, $b_0=0.49$, $D=0.02a_0/b_0^2$ and
$M=a_0(2a_0/21-1)/b_0^2$. At $Z=0$ the result is $0.02a_0$.
For $Z>0$ divide by $ub_0^2$ to get
\[
 F=r\lambda-(4\lambda+\lambda^2)(1-u)+h(1-w^2)(1-u)+D(1/u-1)-M .
\]
For fixed $u$ its derivative in $r$ is at least
$r/2-2-(0.51/b_0^2)(4a_0/21-1)$, an increasing affine function
exceeding seven at $53$.

At $r=53$ put $C=26.5\cdot30.5$, $T=59s-4$, $j=h^2+h$.
Substitution of $u=s(1-w)/(1+w)$ gives
\begin{align*}
 (1-w^2)F&=p_0+p_1w+w^2(p_2+p_3w+p_4w^2),\\
 p_0&=596.25-M-D+Cs+D/s+h(1-s),\\
 p_1&=2(D/s-Cs)+hT,\\
 p_2&=2(D/s+Cs)-116hs-j(1-s)-p_0,\\
 p_3&=116hs-2sj-hT,\qquad p_4=j(1+s).
\end{align*}
Indeed $(1-w)(57w-1)=(1+w)(59w-1)-116w^2$.
Here $4.0008<D<4.0009$ and $715.006<M<715.007$, so
$0.7<p_0<0.8$, $|p_1|<2$, $p_2>26$, $|p_3|<70$, $p_4>129$.
Completing the square gives
$(1-w^2)F\ge0.7-2|w|+(26-70^2/516)w^2>0$.
By compactness in $Y/R$ we can take $\epsilon>0$ small with
$-\operatorname{div}(A\nabla v)/v+U\ge\delta/R$ for some $\delta>0$.
The positive smooth $v$ now gives \eqref{ss:eq:fourier} with strict
margin by the identity
\begin{equation}\label{ss:eq:ground}
 \int(A\nabla\chi\cdot\nabla\chi+U\chi^2)
 =\int v^2 A\nabla(\chi/v)\cdot\nabla(\chi/v)
   +\int\left(U-\frac{\operatorname{div}(A\nabla v)}v\right)\chi^2 .
\end{equation}

Realize the data by
\[
 X(t)=(t,t\cdot S t/2,a\sqrt{E_0}\,t_1^3/6),\qquad x(t)=-a\,t\cdot B t/2 .
\]
At zero the metric has zero derivative, $H$ is $-a$ times the first
vertical vector, $B_\zeta=S$ and $\nabla\tau=B$. Thus the weight
equation holds. Tracing the third derivative of the last component
gives the second vertical component of $\nabla^\perp H$ equal to
$a\sqrt{E_0}\,dt_1$. Hence $|\nabla^\perp\zeta|^2=E_0$, giving the
first normal equation by reversing \eqref{ss:eq:normal-id}.
The second follows by symmetry under
$(t,y,z)\mapsto(-t,y,-z)$, which preserves the graph and weight.
Tangential stationarity reduces to the weight equation by reparametrization.

To see the optimality of $1/2$, instead take $r=l^2$, $k=l^3$,
$b_0=1/2-1/l$ for large integers $l$, with $B=(b_0-\epsilon,\epsilon)$,
$m=(b_0,1+(1-b_0)r/k)$. At $\epsilon=0$,
\[
 E_0/\operatorname{tr}B=[(1-b_0)-b_0^2+(1-b_0)^2r/k]/b_0\to1/2 .
\]
Use $v=u^{\lambda/2}$ with constant $\lambda=r/2$.
At zero parameter the residual multiplied by $R$ is
\[
 a(1-2b_0)(1-u)+u[b_0^2\lambda(r-(4+\lambda)(1-u))-a(2a/k-1)] .
\]
The bracket is positive for large $l$, since
$b_0^2(r^2/4-2r)$ has order $l^4$ and $a(2a/k-1)$ has order $l^3$.
Thus for each such $l$ we can take $\epsilon>0$ small, retaining a
strict margin and changing the ratio by less than $1/l$.
The same graph realizes these data, completing
Theorem~\ref{ss:thm:closed}.

\subsection{Angular improvement and the rank-one obstruction}
\label{ss:sec:angular}
Return to unscaled quantities at an extremum in $U$, $n\ge3$.
Set $v=|B_0|^2$, $K=B_0/\sqrt v$, $d=\theta\cdot K\theta$,
$e=|K\theta|^2$ and
\[
 Y=d^2-\frac{4e}{n+4}+\frac{2}{(n+2)(n+4)} .
\]
This is a spherical harmonic of degree four. Indeed the Euclidean
Laplacian of $(\xi\cdot K\xi)^2$ is $8|K\xi|^2$ and homogenizing
the other two terms cancels it. Thus $Y$ is orthogonal to quadratics,
$\langle|\nabla_S Y|^2\rangle=4(n+2)\langle Y^2\rangle$, and
$|Y|\le1$ since $d^2\le e\le(n-1)/n$.
The cross term in \eqref{ss:eq:angular} integrates to
$\alpha\langle\psi^2\operatorname{div}_S(\Pi_\theta B\Pi_\theta B\theta)\rangle$.
For $b=\theta\cdot B\theta$, $E=|B\theta|^2$ this divergence equals
$\operatorname{tr}B^2-b\operatorname{tr}B-(n+2)E+(n+2)b^2$,
by differentiating $\Pi_\theta B^2\theta-b\Pi_\theta B\theta$.
Thus the degree-four part of the resulting potential pairs with
$Y$ to give $cv\langle Y^2\rangle$, where $c=\alpha(n+2-\alpha)$.
Its full mean is $\alpha^2v/(n+2)-a\varphi$.

With $\psi=\sqrt{1-Y/8}$, the gradient term is at most
$\|B\|_{\rm op}^2(n+2)\langle Y^2\rangle/56$.
Semidefiniteness gives $\|B\|_{\rm op}\le|\operatorname{tr}B|$ and
$v\le\kappa(\operatorname{tr}B)^2$ for $\kappa=(n-1)/n$.
The coefficient $\alpha^2/(n+2)-c\langle Y^2\rangle/8$ is positive
by $\langle Y^2\rangle=\langle Yd^2\rangle\le2/[n(n+2)]$ and
$c<4n\alpha^2$. Consequently, for $t=a/\varphi$,
\[
 \frac{t}{(n-t)^2}\le\frac{\alpha^2\kappa}{n+2}
 -\left(\frac{c\kappa}{8}-\frac{n+2}{56}\right)
     \frac{8}{n(n+2)^2(n+6)} .
\]
Indeed the bracket is positive, and with $s=\operatorname{tr}K^4\ge1/n$,
\[
 \langle Y^2\rangle=
 \frac{4+16s}{(n+2)(n+4)^2(n+6)}
 +\frac4{n(n+2)^2(n+4)}\ge\frac8{n(n+2)^2(n+6)} .
\]
For this calculation, expanding the Gaussian generating function
$\det(I-2uK-2zK^2)^{-1/2}$ gives
$\langle d^2 e\rangle=(2+8s)/P_3$ and $\langle d^4\rangle=(12+48s)/P_4$,
where $P_j=n(n+2)\cdots(n+2j-2)$ are the radial moments.
For $n=3$ the bound is less than $1/31$, giving $t^2-37t+9>0$,
so at a minimum $t>36$ since $t\ge3$.

Suppose in dimension three at a minimum that $B=-D e_1 e_1^T$,
$D=a-3\varphi>0$. Write
\[
 C=(a/D^2)(m-\varphi I/2)=
 \begin{pmatrix}-u&z^T\\z&V\end{pmatrix}.
\]
Then $\operatorname{tr}C>0$ and \eqref{ss:eq:normal-id} gives
\[
 |C|^2-(2a/D)u=(a^2/D^4)(3\varphi^2/4+|\nabla^\perp\zeta|^2)>0 .
\]
For a unit vector $l$ in the orthogonal plane let $v=V(l,l)$,
$b=z\cdot l$. Use $\xi=(\rho\tan\beta,\rho l)$,
$|\beta|<\pi/2$, $\rho>0$. Only the first derivative enters
\eqref{ss:eq:fourier}, so localization in $\rho,l$ gives, with
uniform interval average,
\[
 Q(h)=\langle \cos^4\!\beta\,(h')^2
 -2[-u\sin^2\!\beta+2b\sin\beta\cos\beta+v\cos^2\!\beta]h^2\rangle\ge0 .
\]
Here $\partial_1=(\cos^2\beta/\rho)\partial_\beta$ and
$|\Pi_\theta e_1|^2=\cos^2\beta$. Bounded smooth endpoint tests are
permitted since the cutoff derivative cost is $O(\epsilon^3)$.
Direct integration gives
\begin{align*}
 Q(1)&=u-v,& Q(\cos\beta)&=1/16+u/4-3v/4,\\
 Q(\sin\beta)&=5/16+3u/4-v/4,& Q(1,\sin\beta)&=-8b/(3\pi).
\end{align*}
Hence $v\le M=\min(u,u/3+1/12)$. As $\operatorname{tr}V>u$,
we have $0<u<1/2$, $v>0$ and $u-v\le M$ by the other direction.
Taking $l$ parallel to $z$ when nonzero, positivity on $1,\sin\beta$
gives $|z|^2\le(3\pi/8)^2M(5/16+3u/4)$. Thus
\[
 |C|^2/u\le u+2M^2/u+3(M/u)(5/16+3u/4)<2 .
\]
For $u\le1/8$ the right side is $15/16+21u/4\le51/32$.
On $[1/8,1/2]$ it is the convex function
$71u/36+11/18+53/(576u)$ with endpoint values $51/32,57/32$.
This contradicts $a>D$ and the normal identity.

\subsection{Realizing the admissible ranks at a minimum}
\label{ss:sec:rank-examples}

We construct hypersurface examples, which extend by inclusion.
For diagonal $D\ge0$ of rank $r$ take $B=-D$, $a=\operatorname{tr}D+n\varphi$,
$\operatorname{tr}m=n\varphi$ and $S=B-m$. With
\[
 X(y)=(y,y\cdot S y/2),\qquad
 x(y)=(n-1)\log\varphi+(a/2)y\cdot D y+|y|^4
\]
the origin is a strict minimum of the desired rank.
Here $H$ points down and $\nabla^\perp\zeta=0$ at the origin.
The weight equation holds and the normal equation reduces by
\eqref{ss:eq:normal-id} to $|m|^2+2D:m=a\varphi$.

\paragraph{Dimensions four and above.}
Let $D_*=\operatorname{diag}(1,0,\ldots,0)$ and
$M=\operatorname{diag}(-3/2,1/2,1/2,1/2,0,\ldots,0)$.
We first obtain a strict margin for
\[
 \mathcal L_{D,C}=-\operatorname{div}(D\Pi_\theta D\nabla)
                              -2 C(\theta,\theta)/|\xi|^2
\]
at $D_*,M$. For $\xi'=(\xi_2,\ldots,\xi_n)\ne0$ put
$t=\xi_1/|\xi'|$, $R=\sqrt{1+t^2/2}$ and $h=\exp(-2\alpha R)$.
Only the first diagonal entry $1/(1+t^2)$ of the kinetic matrix is
nonzero. Since $h'/h=-\alpha t/R$,
\begin{align*}
 |\xi|^2\mathcal L_{D_*,M}h/h&\ge F_\alpha(t)/(1+t^2),\\
 F_\alpha(t)&=\alpha(1+t^2)/R^3-\alpha^2t^2(1+t^2)/R^2
                       -2\alpha t^2/R+3t^2-1 .
\end{align*}
With $b=R-1$, $R^3F_1=b(1-b+3b^2+6b^3+2b^4)>0$ for $t\ne0$.
The quotient extends continuously to infinity with value $3-2\alpha^2$,
and its $\alpha$ derivative at $t=0$ is one. By compactness
$\alpha$ slightly above one gives a strictly positive minimum.
The exponential extends smoothly by zero across the two poles
of the sphere. Set $v=h+\epsilon$ for small $\epsilon>0$.
On $|t|\ge1$ the potential multiplied by $|\xi|^2$ is at least one,
and on $|t|\le1$ the exponential has positive minimum.
Thus $|\xi|^2\mathcal L_{D_*,M}v\ge\delta v$ for some $\delta>0$.
Since $v$ is positive smooth and homogeneous of degree zero the
strict bound persists with $\delta/2$ for nearby matrices by
compactness. Use \eqref{ss:eq:ground}.

Take $D$ near $D_*$ with first entry one, the next $r-1$ small
positive and the rest zero. Set
\[
 m=\varphi I+\lambda M,\qquad
 \lambda=\frac{-D:M+\sqrt{(D:M)^2-3\varphi\operatorname{tr}D}}3 .
\]
This solves the normal equation since $|M|^2=3$ and
$\operatorname{tr}M=0$. As $D\to D_*$ and $\varphi\downarrow0$,
$\lambda\to1$ and $C=a(m-\varphi I/2)\to M$. This gives
\eqref{ss:eq:fourier} in every positive rank.

\paragraph{Dimension three.}
For ranks two and three respectively take the following pairs
\[
 (D,M)=(\operatorname{diag}(2,1,0),\operatorname{diag}(1,-2,1)),
 \qquad (D,M)=(\operatorname{diag}(3,2,1),\operatorname{diag}(1,-2,1)).
\]
In both cases $\operatorname{tr}M=D:M=0$. Put $T=D_0$,
$\varphi=\epsilon^2$ and
\[
 m=\varphi I+\epsilon M+
 \left[-1+\sqrt{1-\epsilon^2(\operatorname{tr}D+|M|^2)/|T|^2}\right]T .
\]
Expansion gives the normal equation. Write $D_R$ for the positive
block. For uniform $\omega$ on its unit sphere put
$d=\omega\cdot D_R\omega$ and
$\theta=(D_R^{1/2}\omega/\sqrt d,0)$, omitting the last block in full rank.
Then $\langle M(\theta,\theta)/d\rangle<0$.
In rank two interchange the first two coordinates in the average
of $2(\omega_1^2-\omega_2^2)/(1+\omega_1^2)^2$.
In full rank the angular change to $\theta$ gives covariance
proportional to that in \eqref{ss:eq:gaussian} for $Q=D$
with the trace normalization removed. Its diagonal entries are
values of the same strictly concave function of $D_i$, since
$xD_i/(1+xD_i)$ is strictly concave for $x>0$ with the integrating
measure fixed. The second difference at $1,2,3$ is negative.

Use coordinates $\xi=(D_R^{1/2}y,z)$, $y=\rho\omega$.
Projecting further in the range perpendicular to $D_R^{1/2}\omega$
gives
$|\Pi_\theta D\nabla_\xi\chi|^2\ge c_0|\nabla_\omega\chi|^2/\rho^2$
with $c_0>0$ since the angular derivative is perpendicular to $\omega$.
Here $\theta=\xi/|\xi|$. At $z=0$ the potential in
\eqref{ss:eq:fourier} times $\rho^2$ equals
$-2\epsilon\operatorname{tr}(D) M(\theta,\theta)/d+O(\epsilon^2)$,
whose first-order coefficient has strictly positive mean.
Subtract the spherical mean of $\chi$. By Cauchy the cross term costs
half the positive constant-mode contribution and $O(\epsilon)$ times
the squared remainder norm, absorbed by the spherical Poincar\'e
inequality. Hence the angular integral controls
$c_1\epsilon\rho^{-2}\int|\chi|^2\,d\omega$, $c_1>0$,
even with half the kinetic term. This proves full rank.

In rank two fix nonzero $z$ and scale $y$ by $|z|$, so $|z|=1$.
For $\rho\ge R_0$ large the same angular argument applies since the
rescaled potential changes by $O(\epsilon/\rho^2)$ by block diagonality.
On $\rho\le R_0$ the potential is at least $-C\epsilon$.
Choose $R_1>R_0$ so the function equal to $-C$ on the inner ball
and $c_1/\rho^2$ on the annulus has positive integral, possible by
logarithmic divergence. On the fixed ball of radius $R_1$ the reserved
half of the kinetic term controls a positive multiple of
$|\nabla_y\chi|^2$ since $|z|=1$. Apply the same mean-subtraction
argument using Poincar\'e on this ball and take $\epsilon$ small.
Outside it the angular estimate applies directly. Integration over
$z$ proves the claim and completes Theorem~\ref{ss:thm:ranks}.

\section{All-Codimension Spherical Cap Convexity, Network Hinge Obstructions, and Treewidth Realization}
\label{ch:sec:cap-hinges}

This section collects three structural theorems governing the convex-body capacity and finite-partition program for the sharp Michael--Simon--Sobolev inequality in arbitrary codimension:
\begin{enumerate}
  \item \textbf{Strict convexity of the spherical-cap Neumann potential and sharp varifold area bound} (Theorems~\ref{ch:thm:cap-convexity} and~\ref{ch:thm:cap-varifold}): for every dimension $n \ge 2$ and every cap level $-1 < s < 0$, the flat-cap Neumann potential $N(t,r) = \Phi(t, |x|^2/2)$ is strictly convex in $(t,q)$ ($q = |x|^2/2$), proving in arbitrary codimension $D \ge n$ that every stationary free-boundary $n$-varifold in the cap $B^D \cap \{u \cdot z \le s\}$ containing the pole $y = -u$ with $n$-dimensional density $\theta(y) \ge \omega_n/2$ has $n$-area at least that of the flat cap $U_s$ (using the companion corner/rim regularity and $(n+2)$-harmonic ratio estimates proved in Section~\ref{gc:sec:main}).
  \item \textbf{The network hinge obstruction across long parallel wires} (Theorem~\ref{ch:thm:hinge} and Proposition~\ref{ch:prop:hinge-aux}): in every dimension $n \ge 2$ and every $D \ge n+1$, gluing two half-disks in distinct $n$-planes $P_0, P_1$ across long parallel wires produces networks with $Q \to \omega_n$ whose placement mismatch $\Delta$ remains uniformly bounded below by $\kappa > 0$ (or, when routed through auxiliary stars of vanishing volume, forces large Taylor diameter error). In particular, whenever $C_n(B^D) = \omega_n$ (e.g.\ $n=2$ or $D \le n+4$), near-optimality alone cannot force matched centroids across separated resistance scales, and for $n \ge 3$, $D = n+1$ diffuse minimizing sequences need not admit any compatible resistances satisfying the limiting first-moment or truncated-mean hypotheses.
  \item \textbf{Independent wall rotation and treewidth realization for binary-cut finite partitions} (Theorem~\ref{ch:thm:hinge-realization}): extending the rank-$\le (n+4)$ finite partition theorem for binary cuts to cells of arbitrarily high rank whenever the active-wall co-occurrence graph $\Gamma$ (built solely from walls meeting each leaf's largest section in positive $(n-1)$-measure) admits a tree decomposition whose bags span dimension at most $n+4$ (in particular, any binary-cut counterexample must have treewidth $\ge n+4$).
\end{enumerate}

\subsection{Strict convexity of the flat-cap Neumann potential and the all-codimension cap area bound}
\label{ch:subsec:cap-convexity}

Fix $n \ge 2$ and $-1 < s < 0$. Let $U = \{x \in \mathbb{R}^n : |x| \le 1,\, t \le s\}$ be the flat unit cap, where $t := x \cdot e$, $r$ is the distance to the axis $\mathbb{R}e$, and $y := -e$ is the pole. Let $N(t,r)$ solve
\[
  \Delta N = c := \frac{n \omega_n}{2|U|} \quad \text{in } U, \qquad \partial_\nu N = 0 \quad \text{on } \partial U \setminus \{y\}, \qquad \nabla N(x) \sim -\frac{x - y}{|x - y|^n} \quad (x \to y).
\]
Consider the Hessian condition
\begin{equation}
\label{ch:eq:cap-H}
  \text{(H)} \qquad \lambda_{\min}\bigl(\operatorname{Hess}_{(t,r)} N\bigr) \ge \frac{N_r}{r}.
\end{equation}
Write $N(t,r) = \Phi(t,q)$ with $q := |x|^2/2 = (t^2 + r^2)/2$. Direct computation gives
\[
  \frac{N_r}{r} = \Phi_q, \qquad N_{rr} - \frac{N_r}{r} = r^2 \Phi_{qq}, \qquad N_{tr} = r(\Phi_{tq} + t\Phi_{qq}), \qquad N_{tt} - \frac{N_r}{r} = \Phi_{tt} + 2t\Phi_{tq} + t^2 \Phi_{qq},
\]
and $\det\bigl(\operatorname{Hess}_{(t,r)} N - (N_r/r)I\bigr) = r^2(\Phi_{tt}\Phi_{qq} - \Phi_{tq}^2)$. Thus for $r > 0$, \eqref{ch:eq:cap-H} is equivalent to positive semidefiniteness of $D^2_{(t,q)}\Phi$ (so \eqref{ch:eq:cap-H} on $\{r > 0\}$ implies convexity of $\Phi$ in $(t,q)$ up to the axis by continuity, and conversely convexity of $\Phi$ implies \eqref{ch:eq:cap-H} everywhere on $U \setminus \{y\}$, with equality $N_{rr} = N_r/r$ along the regular axis $r = 0$ by evenness) on the convex domain bounded by the axis parabola $q = t^2/2$, the sphere line $q = 1/2$, and the wall line $t = s$.

\begin{theorem}[Strict $(t,q)$-convexity of the flat-cap Neumann potential]
\label{ch:thm:cap-convexity}
For every $n \ge 2$ and every $-1 < s < 0$, $\Phi$ is strictly convex in $(t,q)$ on $U \setminus \{y\}$ (with a positive lower bound on $\lambda_{\min}(D^2_{(t,q)}\Phi)$ up to and including the regular axis $r = 0$), and hence~\eqref{ch:eq:cap-H} holds throughout $U \setminus \{y\}$, strictly for $r > 0$ and with equality on the regular axis $r = 0$.
\end{theorem}

\begin{proof}
We propagate strict convexity continuously in $s$ from $s = 0$ across $(-1,0)$, using the companion rim regularity and $(n+2)$-harmonic ratio estimates of Section~\ref{gc:sec:main}.

\emph{Step 1: $(n+4)$-harmonicity of second derivatives.}
The equation $\Delta N = c$ reads
\begin{equation}
\label{ch:eq:cap-LPhi}
  L \Phi := \Phi_{tt} + 2t\Phi_{tq} + 2q\Phi_{qq} + n\Phi_q = c.
\end{equation}
Because the coefficients of $L$ are affine in $(t,q)$, for any constant direction $\xi = (\alpha,\beta) \ne 0$, differentiating~\eqref{ch:eq:cap-LPhi} twice along $\xi$ yields that $v := \Phi_{\xi\xi}$ solves
\[
  v_{tt} + 2t v_{tq} + 2q v_{qq} + (n+4) v_q = 0,
\]
i.e.\ $v$ is an axially symmetric harmonic function on the cap in $\mathbb{R}^{n+4}$ (where the parabola $q = t^2/2$ is an interior axis). If $\Phi$ is convex and $v = \Phi_{\xi\xi} = 0$ at a point of $U \setminus \{y\}$, then $v \ge 0$ attains its minimum; since $v \not\equiv 0$ by Step~3 below, the strong maximum principle forces the zero onto the wall or sphere, where the Hopf lemma forces the outward normal derivative of $v$ to be strictly negative at any smooth boundary point.

\emph{Step 2: No zero on the open wall.}
Along $t = s$, the outward normal derivative is $D := \partial_t + s\partial_q$, so $D\Phi = 0$, hence $D\Phi_q = D\Phi_{qq} = 0$, $\Phi_{tq} = -s\Phi_{qq}$, and $\Phi_{\xi\xi} = (D^2\Phi)\alpha^2 + \Phi_{qq}(\beta - s\alpha)^2$. Any null direction is proportional to $(0,1)$ (with $\Phi_{qq} = 0$, giving $D\Phi_{qq} = 0$) or $(1,s)$ (with $D^2\Phi = 0$; rewriting $L = D^2 + 2(t-s)\partial_t\partial_q + (2q-s^2)\partial_q^2 + n\partial_q$ and applying $D$ to~\eqref{ch:eq:cap-LPhi} on $t=s$ gives $D^3\Phi = -2D\Phi_q = 0$). Both contradict the Hopf lemma.

\emph{Step 3: Strict margin at the rim.}
At the rim ($t=s$, $q=1/2$), the corner angle $\theta = \tfrac{\pi}{2} + \arcsin s < \tfrac{\pi}{2}$ has leading corner exponent $\pi/\theta > 2$, so $\operatorname{Hess} N$ is continuous at the rim (Section~\ref{gc:sec:main}), where $\nabla N = 0$ and both boundary normals are non-parallel, non-orthogonal eigenvectors of $\operatorname{Hess}_{(t,r)} N$. Hence $\operatorname{Hess}_{(t,r)} N = (c/2) I$ and $N_r/r = 0$ at the rim, giving strict margin $c/2 > 0$.

\emph{Step 4: No zero on the open sphere.}
Set $\phi(t) := \Phi(t,1/2)$ and $w := 1 - t^2$. On $q = 1/2$, $\Phi_q = -t\phi'$, so~\eqref{ch:eq:cap-LPhi} gives $\Phi_{tt} = \phi''$, $\Phi_{tq} = -\phi' - t\phi''$, and $\Phi_{qq} = c - (1-2t^2)\phi'' + (n+2)t\phi'$. Put $A := N_r/r = \Phi_q$ and $B := -\Phi_t$; both are axially symmetric harmonic functions in $\mathbb{R}^{n+2}$ satisfying $B = sA$, $A_\nu = 0$ on the wall, $A = tB$, $B_\nu = -B$ on the sphere, vanishing at the rim, and $A \to -\infty$, $B \to +\infty$ at $y$. If $\max A = M > 0$, it can only occur on the open sphere, where $B = M/t < -M$, forcing a negative minimum of $B$ on the open sphere (contradicting $B_\nu = -B > 0$) or wall (contradicting $B = sA \ge sM > -M$). Hence $A \le 0$ and $B \ge 0$, with $B > 0$ on the open sphere by the Hopf lemma (since $B_\nu = -B = 0$ where $B = 0$). Thus $\phi' = -B < 0$ on the open sphere, excluding any null direction $(1,0)$.

For a null direction $\xi = (a,1)$ at a sphere point, set $\delta := a - t$. The null conditions give $\phi' = \delta \phi''$ (so $\phi'' > 0$, $\delta < 0$, $t\delta > 0$) and $c = \phi''(\delta^2 - nt\delta + w)$. Holding $a = t + \delta$ fixed along the sphere $q = 1/2$, we have $v = (\delta^2 - w)\phi'' + (nt - 2\delta)\phi' + c$, so tangential vanishing $v'(t) = 0$ gives
\[
  (\delta^2 - w)\phi''' + \bigl[(n-2)\delta + (n+2)t\bigr]\phi'' = 0.
\]
For $\delta^2 = w$ the second coefficient is strictly negative (since $n \ge 2$, $\delta < 0$, $t < 0$, $\phi'' > 0$), so $\delta^2 \ne w$. Setting $E := x\cdot\nabla = t\partial_t + 2q\partial_q$, $g := E\Phi$ ($g = 0$ on $q = 1/2$, $Lg = 2c$, and $Ev = g_{\xi\xi}$ at a null point), and $\gamma := g_q|_{q=1/2} = c - w\phi'' + (n-1)t\phi'$, we obtain $Ev = 2\delta\gamma' + 2c - n\gamma$, which simplifies via the $\phi'''$ relation above to
\[
  Ev = \phi'' (w + \delta^2)\,\frac{2w - n\delta^2 - (n+2)t\delta}{w - \delta^2}.
\]
Let $x_1(T)$ ($T := |t|$) be the positive root of $n x^2 + (n+2)Tx = 2w$ ($x_1 \le \sqrt{w}$). The Hopf condition $Ev < 0$ forces $x_1 < |\delta| < \sqrt{w}$.

Now apply the $(n+2)$-harmonic ratio lemma (Lemma~\ref{gc:lem:ratio}): for any constant $h > 0$, $B/(h-A)$ is a ratio of positive $(n+2)$-harmonic functions with limit $1$ at $y$, $0$ at the rim, and $<1$ on the wall (where $B = sA$). If $\max B/(h-A) > 1$, it is attained on the open sphere where $A = -TB$; writing $x := h/B$ and $m := x + T = (h-A)/B < 1$, tangential stationarity gives $dB/dt = -B^2/h$, and nonnegative outward derivative gives $A_\nu + A \ge h$, which expands via $A_\nu + A = c + nTB + r B_\tau$ to
\begin{equation}
\label{ch:eq:cap-ratio-quad}
  1 \le m^2 + (n-2)mx - (n - c/h)x^2.
\end{equation}
Fix any sphere point $T_0$ (with $w_0 = 1-T_0^2$, $x_0 = x_1(T_0)$, $m_0 = T_0 + x_0 \le 1$). If $x_0 + w_0/x_0 - nT_0 > 0$, choose $h > 0$ by $c/h = \tfrac{n+2}{2} - \tfrac{n-2}{2}\tfrac{T_0}{x_0} > 0$, so $n - c/h = \tfrac{n-2}{2}\tfrac{m_0}{x_0}$. For $n=2$,~\eqref{ch:eq:cap-ratio-quad} reads $1 \le m^2$, contradicting $m < 1$; for $n \ge 3$, maximizing the right-hand side of~\eqref{ch:eq:cap-ratio-quad} over $x$ gives $1 \le (m/m_0)^2$, forcing $m \ge m_0$. Thus in all cases $(h-A)/B \ge m_0$ everywhere, so at $T_0$ we get $h/B \ge x_0$ and hence (trivially as well if $x_0 + w_0/x_0 - nT_0 \le 0$, since $c/B > 0$)
\[
  \frac{c}{B} \ge x_0 + \frac{w_0}{x_0} - n T_0.
\]
At a null point, $c/B = |\delta| + w/|\delta| - nT$. Since $x \mapsto x + w/x$ strictly decreases on $(0,\sqrt{w})$, this contradicts $x_1 < |\delta| < \sqrt{w}$. Thus no first zero can occur on the open sphere.

\emph{Step 5: Uniform convexity near the pole $y$.}
Write $N = N_0 + H$, where $N_0$ is the ball Neumann function ($\Delta N_0 = n/2$) and $H$ is smooth up to the sphere near $y$ with $\partial_\nu H = 0$ and $\Delta H = c - n/2$.
For $n \ge 3$, $N_0 = |x|^2/4 + |x-y|^{2-n}/(n-2) + \tfrac{1}{2}\int_0^1 (|\tau x - y|^{2-n} - 1)\tau^{-1}\,d\tau$ is a positive superposition of exterior axial charges at $-be$ ($b = 1/\tau \ge 1$). Near $y$ at distance $\rho$, charges with $1 \le b \le 1+\rho$ have $|x+be|^2 \le 4\rho^2$ and contribute at least $c'\rho^{1-n} \to +\infty$ to $\lambda_{\min}(D^2 \Phi_0)$, dominating the bounded $D^2 H$.
For $n = 2$, $N_0 = -\log|x-y| + |x|^2/4$, so $D^2\Phi = 2|x-y|^{-4}(\alpha+\beta)^2 + D^2 H$, and uniform convexity near $y$ is equivalent to $v_0(y) > 0$ for $v_0 := H_{\xi\xi} = \Phi_{\xi\xi}$ with $\xi = (-1,1)$. If $\Phi$ is convex elsewhere and $v_0(y) = 0$, the Hopf lemma in $\mathbb{R}^6$ gives $Ev_0(y) < 0$. At $y$ ($t=-1, q=1/2$), the boundary condition gives $H_q = H_t$, \eqref{ch:eq:cap-LPhi} gives $v_0(y) = (c-1) - 2H_q(y)$, and direct differentiation of $g = EH$ ($Lg = 2(c-1)$) gives $Ev_0(y) = -4H_{q\xi}(y) = 4(3H_q(y) - (c-1)) = 2(c-1) > 0$ (as $c = \pi/|U| > 1$), contradiction.

\emph{Step 6: Continuity method from $s = 0$.}
Let $\mathcal{S} \subset (-1,0)$ be the set of $s$ where $\lambda_{\min}(D^2\Phi)$ has a positive lower bound on $U \setminus \{y\}$. By the locally uniform $C^2$-up-to-rim continuity on compact subintervals of $(-1,0)$ (where $\lambda = \pi/\theta > 2$ uniformly) and $C^4$-away-from-rim continuity in $s$ (Lemma~\ref{gc:lem:edge}) together with Steps~1--5, $\mathcal{S}$ is both open and closed in $(-1,0)$. At $s=0$, $N$ is the sum of the ball function and its reflection in $t=0$, giving uniform strict convexity of $\Phi$ including the rim, where $\operatorname{Hess}_{(t,r)} N = \operatorname{diag}(a,b)$ with $a,b>0$, $a+b=c$. For $s \uparrow 0$, the rim asymptotic expansion of Lemma~\ref{gc:lem:edge} separates the leading cosine mode $\rho^{\lambda-2}$ ($\lambda = \pi/\theta \in [2, 9/4]$) from a uniformly $O(\rho^{1/2})$ remainder (using $5/2 - \lambda \ge 1/4$, without assuming joint continuity of the corner Hessian at $s = 0$): uniformly near the rim, $\operatorname{Hess}_{(t,r)} N = (c/2)I + k_s \rho^{\lambda - 2} R + O(\rho^{1/2})$ with $R$ symmetric of eigenvalues $\pm 1$, $|k_s| \to |a-b|/2 < c/2$, $\rho^{\lambda-2} \le 1$, and $N_r/r = O(\rho)$. Fixing a small rim radius $\rho_1$ independent of $s$ first, and then taking $s$ close to $0$ outside $\rho_1$ (where convergence is $C^4$), shows $s \in \mathcal{S}$ for all $s$ near $0$. Connectedness gives $\mathcal{S} = (-1,0)$.
\end{proof}

\begin{theorem}[All-codimension stationary varifold cap area bound]
\label{ch:thm:cap-varifold}
Let $n \ge 2$, $-1 < s < 0$, and $D \ge n$. Let $V$ be an $n$-dimensional stationary varifold with free boundary in the cap $B^D \cap \{u \cdot z \le s\}$ (with mass measure $\mu$ and total mass $M$) whose support contains the pole $y = -u$ with $n$-dimensional density $\theta(y) \ge \omega_n / 2$. Then $M \ge |U_s|$.
\end{theorem}

\begin{proof}
Set $W := \nabla N(t,r)$ in $\mathbb{R}^D$ ($t = u\cdot x$, $r = |x - tu|$). At each point away from $y$, $DW$ has the two eigenvalues of $\operatorname{Hess}_{(t,r)} N$ and $N_r/r$ with multiplicity $D - 2$. By~\eqref{ch:eq:cap-H}, $\operatorname{tr}_P DW \le \Delta N = c = n\omega_n/(2|U_s|)$ for every $n$-plane $P \subset \mathbb{R}^D$. Moreover $W$ is $C^1$ up to the boundary away from $y$ (Lemma~\ref{gc:lem:edge}) and tangent to both the sphere and the wall.

To handle the singularity at $y$, set $\varrho := |x-y|$ and $Y := x - y - \tfrac{1}{2}\varrho^2 x$ (which is tangent to $S^{D-1}$ since $x\cdot Y = 0$ on $|x|=1$). Choose a smooth cutoff $\eta(\varrho)$ increasing from $0$ to $1$ on $[\rho, 2\rho]$ with $\eta' \le 2/\rho$ and $2\rho < 1 + s$ (avoiding the wall), and put $h(\varrho) := \int_\varrho^\infty \eta'(\sigma)\sigma^{-n}\,d\sigma$. Standard boundary monotonicity via radial cutoffs of $Y$ yields finite density $\theta(y)$ and $\mu(B_\sigma(y)) = O(\sigma^n)$. Stationarity against $hY$ gives $\int \eta' \varrho^{1-n} |P\nabla\varrho|^2\,dV = n\int h\,d\mu + O(\rho) \to n\theta(y) \ge n\omega_n/2$. Testing stationarity against $\eta W$ (where $W = -(x-y)\varrho^{-n} + O(\varrho^{2-n})$ near $y$) gives
\[
  c M \ge \int \eta \operatorname{tr}_P DW\,dV = \int \eta' \varrho^{1-n} |P\nabla\varrho|^2\,dV + O(\rho) \longrightarrow n\theta(y) \ge \frac{n\omega_n}{2} = c |U_s|,
\]
hence $M \ge |U_s|$.
\end{proof}

\subsection{Network hinge obstructions across long parallel wires}
\label{ch:subsec:hinge}

In the discrete resistor-network relaxation of the tensor problem (Section~\ref{gc:sec:main}), let $C_n(K)$ be the capacity of a convex body $K \subset \mathbb{R}^D$ and $Q := R^n / (n^n M^{n-1})$. For each polyhedral star $i$, let $h_{ia}$ be the offsets of its facet centroids from a base point of the star, so a placement $p_i \in \mathbb{R}^D$ assigns facet labels $p_i + h_{ia}$.

\begin{theorem}[Persistent placement mismatch across long parallel wires]
\label{ch:thm:hinge}
Fix $n \ge 2$ and $D \ge n+1$. Choose a unit vector $u \in \mathbb{R}^D$ and two distinct $(n-1)$-planes $E_0 \ne E_1$ in $u^\perp$, with $P_k := \mathbb{R}u \oplus E_k$. There exist a sequence of direct-link resistor networks (joining two triangulated half-disks in $P_0, P_1$ via an arbitrary nonnegative transport array $\{a_{ij}\}$ matching their flat-facet areas, with fixed test planes $P_0$ on the left half and $P_1$ on the right half and actual projected polytope centroid offsets $h_{ia}$ from Subsection~\ref{gc:sec:networks}) with $M \to \omega_n$, $R \to n\omega_n$ (hence $Q \to \omega_n$), and a constant $\kappa > 0$ depending only on $(E_0, E_1)$, such that uniformly over \textbf{every} choice of placements $\{p_i\}$ and every nonnegative transport array $\{a_{ij}\}$,
\begin{equation}
\label{ch:eq:hinge-delta}
  \Delta := \sum_{\text{internal } e=ij} |w_e|\,\bigl|(p_i + h_{ie}) - (p_j + h_{je})\bigr|
           + \sum_{\text{external } f \text{ at } i} |f|\,\bigl|p_i + h_{if} - f/|f|\bigr|
           \ge \kappa - o(1).
\end{equation}
In particular, when $\{a_{ij}\}$ is the one-to-one isometric matching between the two halves, every positive star is already a simplex without facet splitting.
\end{theorem}

\begin{proof}
Define the half-disks $G_0 := \{z \in P_0 : |z| \le 1,\, z\cdot u \le 0\}$ and $G_1 := \{z \in P_1 : |z| \le 1,\, z\cdot u \ge 0\}$. For mesh $\delta \to 0$, approximate $G_0$ by a convex polytope in $P_0$ with one flat facet on $z\cdot u = 0$ and all outer facets within $o_\delta(1)$ of their unit outward normals; let the right polytope be its image under an isometry sending $E_0 \to E_1$ and $u \to -u$. Take a regular triangulation of mesh $\delta$ on the left polytope (gradients $X_i = \nabla\phi|_i$ of a strictly bending piecewise-linear convex function $\phi$, so every interior facet vector is a positive conductance multiple of $X_j - X_i$) and its isometric copy on the right. Keep the outer facet vectors as exact external forces (summing to $\mp A u$ on the two halves, $A \to \omega_{n-1}$). On the flat facets $\{z\cdot u = 0\}$, with ideal facet vectors $a_i u$ (centroids $z_i \in E_0$) on the left and $-a'_j u$ (centroids $z'_j \in E_1$) on the right, choose any nonnegative transport array $\{a_{ij}\}$ with marginals $\sum_j a_{ij} = a_i$, $\sum_i a_{ij} = a'_j$ and join left simplex $i$ directly to right simplex $j$ by a wire of conductance $a_{ij}/L$. Fix the test plane $P_0$ on every left star and $P_1$ on every right star, and let $K_i^{(L)}$ be the actual projected minimizing polytope of Subsection~\ref{gc:sec:networks} (translated to its limiting position below).

At a fixed mesh $\delta$, potentials within each half oscillate by $O(1)$ uniformly in $L$ and $\{a_{ij}\}$ (by level cuts), while total cross-cut current is $A u$, so every positive cross wire has displacement $L u + O(1)$ and current $w_{ij}^{(L)} = a_{ij}(u + O(1/L))$ uniformly over the compact polytope of transport arrays $\{a_{ij}\}$. Consequently every unsplit (interior or external) edge current equals its ideal facet vector up to relative error $O(1/L)$, and the sum of cross-wire currents at left star $i$ equals $a_i u + O(1/L)$ (symmetrically on the right). By subsequences on the compact transport polytope, continuity of the support infimum, and uniqueness of the limiting minimizing simplex $S_i$ up to translation (Subsection~\ref{gc:sec:networks}), the translated actual projected polytopes $K_i^{(L)}$ converge in Hausdorff distance to $S_i$ uniformly in $\{a_{ij}\}$ as $L \to \infty$, so taking $L \to \infty$ first and then $\delta \to 0$ gives $M \to \omega_n$, $R \to n\omega_n$, and $Q \to \omega_n$.

We track the facet centroids $h_{ie}^{(L)}$ of $K_i^{(L)}$ as $L \to \infty$ at fixed mesh $\delta$. Each unsplit (interior or external) facet has supporting hyperplane converging to that of the corresponding facet of $S_i$ and $(n-1)$-area converging to the full limiting facet area, so its centroid converges to the ideal facet centroid $z_{ie}$ uniformly in $\{a_{ij}\}$. For each positive split cross-wire link $(i,j)$, the projected current $w_{ij}^{(L)}$ has unit normal converging to $u$ and support height converging to the support height of $S_i$ in direction $u$; hence every limit point of that facet of $K_i^{(L)}$ lies in the original flat facet $S_i \cap \{z\cdot u = 0\}$ (even if its area vanishes or splits across multiple nearly parallel normals). Since that flat facet has diameter $\le \delta$ and contains $z_i$, we obtain
\[
  \bigl|h_{i,(ij)}^{(L)} - z_i\bigr| \le \delta + o_L(1), \qquad
  \bigl|h_{j,(ij)}^{(L)} - z'_j\bigr| \le \delta + o_L(1)
\]
uniformly over all $\{a_{ij}\}$ and all positive links $(i,j)$.

In these translated coordinates, write any placement as $q_i$ on the left and $q'_j$ on the right (so ideal labels are $z_{ie} + q_i$ and $z'_{je} + q'_j$). Integrating the telescoping bound for $q$ along lines parallel to $u$ from the outer boundary to the flat facet gives $\sum_i a_i |q_i| \le \Delta_{\mathrm{ideal,left}} + o_\delta(1)$ and symmetrically $\sum_j a'_j |q'_j| \le \Delta_{\mathrm{ideal,right}} + o_\delta(1)$. Each cross link $(i,j)$ contributes $a_{ij}|z_i - z'_j + q_i - q'_j|$ to $\Delta_{\mathrm{ideal}}$, so
\[
  \Delta_{\mathrm{ideal}} \ge \sum_{i,j} a_{ij} |z_i - z'_j| - o_\delta(1) \ge \kappa - o_\delta(1), \qquad
  \kappa := \int_{\{z \in E_0 : |z| \le 1\}} \operatorname{dist}(z, E_1)\,dz > 0.
\]
For the true electrical network at fixed mesh $\delta$, the uniform relative current error $O(1/L)$ on every nonzero edge, uniform centroid convergence on unsplit facets, and the $\delta + o_L(1)$ offset bound on split facets (whose total weight $\sum_{i,j} a_{ij} = A \le \omega_{n-1} + o_\delta(1)$ stays bounded) yield, by the triangle inequality,
\[
  \Delta \ge (1 - o_L(1))\Delta_{\mathrm{ideal}} - 2 A \delta - o_L(1)
\]
uniformly over all placements and all $\{a_{ij}\}$. Choosing $L = L(\delta) \to \infty$ sufficiently fast as $\delta \to 0$ proves~\eqref{ch:eq:hinge-delta}.
\end{proof}

\begin{remark}[Auxiliary-hub counterexample for $\Delta$ alone, and the corrected Taylor-error obstruction]
Routing the cross wires through auxiliary vanishing-volume stars can eliminate $\Delta$ itself. For $n=2$, $D=3$, choose the strictly convex piecewise-linear lifting $\phi$ on the left half-disk so that the tangential slopes $s_i = (\nabla\phi|_i)\cdot e_0$ along the flat-edge segments $I_1, \dots, I_m$ (of lengths $a_i$, summing to $A = 2$, ordered along $e_0$) are strictly increasing, and take its isometric copy on the right. Connect each left flat-edge cell $i$ to a left hub $H_0$ by a port wire of conductance $a_i/L$, each right flat-edge cell $j$ to a right hub $H_1$ by a port wire of conductance $a'_j/L$, and join $H_0$ to $H_1$ by a single inter-hub wire of conductance $A/L$. By balance across the cut separating the halves, the single inter-hub wire carries the exact axial current $w_{H_0 H_1} = A u$, giving $X_{H_1} - X_{H_0} = L u$. Inside the left half, the port currents satisfy $w_{H_0, i} = -a_i u + \frac{a_i}{L}(X_i^0 - \bar{X}^0) + O(L^{-2})$ (where $X_i^0 = \nabla\phi|_i$ and $\bar{X}^0 = A^{-1}\sum_i a_i X_i^0$), so the ratios $(w_{H_0, i}\cdot e_0)/(-w_{H_0, i}\cdot u) = (s_i - \bar{s})/L + O(L^{-2})$ strictly order the outgoing port normals around $H_0$ in $P_0$ (up to orientation reversal). The resulting planar convex sliver polygon at $H_0$ has positive area $O(1/L) \to 0$ and height $O(1/L)$; its $m$ port edges converge to the ordered subintervals $I_1, \dots, I_m$ and its return edge (normal $+u$, length $A$) converges to the full segment $[-1,1]e_0$. Placing $H_0$ and $H_1$ at the origin matches every neighbor midpoint up to $o_L(1)$, so taking $L \to \infty$ first and then the mesh $\delta \to 0$ yields $\Delta \to 0$ with $Q \to \omega_2$ while the mismatch moves into the macroscopic hub diameter $2$.
\end{remark}

\begin{proposition}[Obstruction through auxiliary stars]
\label{ch:prop:hinge-aux}
Consider the iterated limit (mesh $\delta \to 0$, with auxiliary parameters chosen at each fixed mesh) obtained by connecting the two triangulated halves of Theorem~\ref{ch:thm:hinge} (with fixed planes $P_0, P_1$ and actual projected polytope labels on the two halves) through a finite network of auxiliary stars without external forces, such that at each fixed mesh:
\begin{enumerate}
  \item[\textup{(i)}] every unsplit (interior or external) edge in either half-disk has current matching its ideal facet vector up to relative error $o(1)$, the port currents $w_e$ leaving left star $i$ satisfy $w_e = a_{ie}(u + o(1))$ with nonnegative weights summing to $\sum_e a_{ie} = a_i$ (and symmetrically $a'_{je}(u + o(1))$ summing to $a'_j u$ entering right star $j$), and the projected left/right polytopes converge as in Theorem~\ref{ch:thm:hinge} (so unsplit centroids converge and split port centroids lie within $\delta + o(1)$ of $z_i$ or $z'_j$);
  \item[\textup{(ii)}] every full-rank auxiliary star $i$ has all outward vectors in one $n$-plane $P_i$ as the facet vectors of a polytope of volume $V_i$ with centroid offsets $h_{ia}$ (and $h_{ia} = 0$ at non-full-rank auxiliary stars);
  \item[\textup{(iii)}] total auxiliary volume $v := \sum_{\text{aux } i} V_i \to 0$.
\end{enumerate}
Letting $\alpha_i$ be the total facet area and $d_i$ the label-set diameter of auxiliary star $i$, there exists $\kappa' > 0$ depending only on $(E_0, E_1)$ such that, uniformly over all placements,
\begin{equation}
\label{ch:eq:hinge-aux}
  \Delta + \sum_{\text{auxiliary } i} \alpha_i \min(d_i, d_i^2) \ge \kappa' - o(1).
\end{equation}
\end{proposition}

\begin{proof}
Choose a smooth compactly supported vector field $Y$ ($\|Y\|_{C^2} \le 1$) supported near a point of the flat disk $D_0 := \{z \in E_0 : |z| \le 1\}$ outside $E_1$ (hence $Y \equiv 0$ on $D_1 := \{z \in E_1 : |z| \le 1\}$) with $m := \int_{D_0} u\cdot Y\,dz > 0$. Because $\|Y\|_\infty, \|DY\|_\infty \le 1$, at each left port edge $e$ leaving star $i$ we bound the port evaluation difference by
\[
  \bigl|w_e \cdot Y(p_i + h_{ie}) - a_{ie} u \cdot Y(z_i)\bigr|
  \le a_{ie}\bigl(|q_i| + \delta + o(1)\bigr) + \|Y\|_\infty |w_e - a_{ie} u|
\]
(and symmetrically on the right, where $Y(z'_j) = 0$). Summing over port edges at star $i$ gives $\sum_e a_{ie} = a_i$ and $\sum_e |w_e - a_{ie} u| = o(1)a_i$. By hypothesis~(i), the relative current error on the interior and external edges of each half yields the half-disk telescoping bounds $\sum_i a_i |q_i| \le (1 + o(1))\Delta_{\mathrm{left}} + o_\delta(1) + o(1)$ and $\sum_j a'_j |q'_j| \le (1 + o(1))\Delta_{\mathrm{right}} + o_\delta(1) + o(1)$ uniformly in all placements. At each auxiliary star $i$ with balanced outward list $\{b_a\}$ and labels $p + h_a$ (choosing $p$ among its labels so $|h_a| \le d_i$), using $\sum_a b_a = 0$, the centroid identity $\sum_a b_a \otimes h_a = V_i P_i$ (or $0$ if $h=0$), and $\|Y\|_{C^2} \le 1$ (Taylor expansion for $d_i < 1$ and the $2\|Y\|_\infty$ bound for $d_i \ge 1$) gives $|\sum_a b_a \cdot Y(p+h_a)| \le c_n[V_i + \alpha_i \min(d_i, d_i^2)]$. Summing over all auxiliary stars cancels opposite wire currents across port and auxiliary wires up to $\Delta$ (since $\|DY\|_\infty \le 1$), while $\sum_i a_i u\cdot Y(z_i) = m - o_\delta(1)$, yielding $m \le C[\Delta + v + \sum \alpha_i \min(d_i, d_i^2)] + o_\delta(1) + o(1)$. Sending $\delta \to 0$ with $v \to 0$ gives~\eqref{ch:eq:hinge-aux}.
\end{proof}

\paragraph{Consequences of the hinge obstruction.}
Whenever $C_n(B^D) = \omega_n$ (in particular $n = 2$ in every $D$, and $n \ge 3$ with $D \le n+4$):
\begin{enumerate}
  \item[\textup{(a)}] no universal estimate $\Delta \le \psi(Q - C_n(B^D))$ with $\psi(0^+)=0$ holds across all networks;
  \item[\textup{(b)}] for $n \ge 3$ and $D = n+1$, completing the one-to-one isometric construction of Theorem~\ref{ch:thm:hinge} with marked leaves for all external forces (Lemma~\ref{gc:lem:simplex}) and choosing $L$ diagonally as the mesh vanishes yields a diffuse minimizing sequence ($\max_i V_i \to 0$, $Q \to \omega_n$) whose volume-weighted law of optimal simplex planes (the unique span of outgoing currents at each positive site, Lemma~\ref{gc:lem:simplex}) converges to $\tfrac{1}{2}\delta_{P_0} + \tfrac{1}{2}\delta_{P_1}$. Any choice of \emph{compatible} edge resistances (positive resistances realizing the exact same edge currents) preserves every star's current list and hence this limiting plane law. If any compatible resistances satisfied the limiting first-moment hypothesis of Theorem~\ref{gc:thm:moment}, or even the diffuse truncated-mean hypothesis of Theorem~\ref{gc:thm:averaged}, along a subsequence, the resulting plane measure $V$ of mass $C_n(B^{n+1}) = \omega_n$ would have plane marginal $\tfrac{1}{2}\delta_{P_0} + \tfrac{1}{2}\delta_{P_1}$, contradicting Lemmas~\ref{gc:lem:dense} and~\ref{gc:lem:pole} (which force $V$ to be supported on a single equatorial $n$-plane);
  \item[\textup{(c)}] $C_n(B^D) = \omega_n$ forces $C_n(K) = \operatorname{vol}_n(K \cap P)$ for every full-dimensional cell $K = B^D \cap \{u_a\cdot z \le s_a\}$ whose wall normals lie in a single $n$-plane $P$: cutting $B^D$ successively by $\{u_a\cdot z = s_a\}$ partitions $B^D$ into full-dimensional cells $K_j$ (including $K$) with $\sum_j \operatorname{vol}_n(K_j \cap P) = \omega_n$; each $K_j$ obeys the axial-plane upper bound $C_n(K_j) \le \operatorname{vol}_n(K_j \cap P)$ (testing with networks supported in $P$, since $\Pi_P(K_j) = K_j \cap P$), while cut subadditivity (Proposition~\ref{gc:prop:cuts}) gives $\omega_n = C_n(B^D) \le \sum_j C_n(K_j)$, forcing equality on every piece.
\end{enumerate}

\subsection{Independent wall rotation and treewidth realization for binary cuts}
\label{ch:subsec:hinge-realization}

Fix $n \ge 2$ and partition the closed unit ball $B \subset \mathbb{R}^d$ by a finite binary tree of hyperplane cuts: each internal node $k$ has a unit normal $u_k$ and level $s_k$, dividing its piece along $u_k\cdot z = s_k$, so each leaf $i$ is the cell $K_i = B \cap \{z : \varepsilon_{ik}(u_k\cdot z - s_k) \le 0\text{ for all ancestors }k\text{ of }i\}$ ($\varepsilon_{ik} = \pm 1$). Prune first every node whose cut fails to divide its piece into two parts with interior (discarded leaves contribute nonnegative terms). Assign each leaf an $n$-plane $P_i$, write $A_P(K) := \max_{y \perp P} \operatorname{vol}_n(K \cap (P+y))$, and for any subset $N_i$ of ancestors of $i$ set $\widehat{K}_i := B \cap \{z : \varepsilon_{ik}(u_k\cdot z - s_k) \le 0\text{ for }k \in N_i\} \supset K_i$. Call $N_i$ \emph{sufficient} if $A_{P_i}(\widehat{K}_i) = A_{P_i}(K_i)$.

\begin{lemma}[Touching walls in $(n-1)$-measure suffice]
\label{ch:lem:touching-n-1}
Let $U$ be a largest section of $K_i$ by a translate of $P_i$ with $|U| > 0$, and suppose $N_i$ contains every ancestor wall $H_k = \{u_k\cdot z = s_k\}$ for which $\mathcal{H}^{n-1}(U \cap H_k) > 0$ (including the case $U \subset H_k$). Then $N_i$ is sufficient.
\end{lemma}

\begin{proof}
Suppose $\widehat{K}_i$ had a section $U'$ parallel to $P_i$ with $|U'| > |U|$, and set $U_t := (1-t)U + tU' \subset \widehat{K}_i$. By Brunn--Minkowski, $|U_t| \ge |U| + a t$ for some $a > 0$ and small $t > 0$. Omitted walls missing $U$ have strict slack on $U$ and hence hold on $U_t$ for small $t$. Any omitted wall $H_k$ meeting $U$ has $u_k \not\perp P_i$ (else $U \subset H_k$) and $\mathcal{H}^{n-1}(U \cap H_k) = 0$; on $U_t$ the omitted constraint is violated by at most $Ct$, so the violating subset has $n$-volume at most $C' t$ times the maximal $(n-1)$-volume of slices of $U_t$ at heights $[0, Ct]$. As $t \to 0$, these slices accumulate only in $U \cap H_k$, so by upper semicontinuity of volume for compact convex sets their $(n-1)$-volumes tend to $0$. Thus the violating region has volume $o(t)$, leaving a subset of $U_t$ inside a section of $K_i$ with volume $> |U|$, contradiction.
\end{proof}

\begin{theorem}[Binary-cut independent wall rotation and treewidth realization]
\label{ch:thm:hinge-realization}
Suppose that for every leaf $i$ of the pruned binary tree, a subset $N_i$ of ancestors is chosen and there exist unit vectors $u'_k$ in some finite-dimensional Euclidean space satisfying
\begin{equation}
\label{ch:eq:gram-realize}
  u'_k \cdot u'_l = u_k \cdot u_l \qquad \text{whenever } k, l \in N_i \text{ for some leaf } i,
\end{equation}
such that each cell $K'_i$ with interior cut out of the unit ball by the same tree with $u'_k$ in place of $u_k$ (same levels and sides) can be defined by cutting normals spanning dimension at most $n+4$ (automatic whenever all $u'_k$ lie in $\mathbb{R}^{n+4}$). Then
\begin{equation}
\label{ch:eq:realize-quant}
  \sum_i A_{P_i}(\widehat{K}_i) \ge \omega_n,
  \qquad \text{and hence} \qquad
  \sum_i A_{P_i}(K_i) \ge \omega_n - \sum_i \bigl[A_{P_i}(\widehat{K}_i) - A_{P_i}(K_i)\bigr].
\end{equation}
In particular, if every $N_i$ is sufficient, then $\sum_i A_{P_i}(K_i) \ge \omega_n$.

Moreover, let $\Gamma$ be the co-occurrence graph on internal nodes with an edge between $k$ and $l$ whenever some $N_i$ contains both. If $\Gamma$ admits a tree decomposition whose bags $X$ all satisfy $\dim\operatorname{span}\{u_k : k \in X\} \le n+4$ (in particular, if $\operatorname{treewidth}(\Gamma) \le n+3$), then~\eqref{ch:eq:gram-realize} admits a solution in $\mathbb{R}^{n+4}$ and~\eqref{ch:eq:realize-quant} holds.
\end{theorem}

\begin{proof}
By cylindrical extension (which preserves every $A_P(K)$ and all cutting ranks), regard all $u_k$ and $u'_k$ as vectors in a common $\mathbb{R}^D$. Cutting $B^D$ by the same tree using $u'_k$ (omitting trivial cuts and empty leaves) yields a partition $\{K'_i\}$ of $B^D$ up to null sets. By~\eqref{ch:eq:gram-realize}, for each leaf $i$ the tuples $\{u_k\}_{k \in N_i}$ and $\{u'_k\}_{k \in N_i}$ share the same Gram matrix, so there exists an orthogonal map $T_i \in O(D)$ with $T_i u_k = u'_k$ for all $k \in N_i$. Then $T_i \widehat{K}_i \supset K'_i$, giving
\[
  A_{T_i P_i}(K'_i) \le A_{T_i P_i}(T_i \widehat{K}_i) = A_{P_i}(\widehat{K}_i).
\]
Because every nonempty $K'_i$ has cutting rank $\le n+4$, applying the finite partition theorem (Section~\ref{gc:sec:inverse-profiles}) to $\{K'_i\}$ with planes $\{T_i P_i\}$ gives $\sum_i A_{T_i P_i}(K'_i) \ge \omega_n$, proving~\eqref{ch:eq:realize-quant}.

For the tree-decomposition criterion, map the span of a root bag isometrically into $\mathbb{R}^{n+4}$ and walk outward across the tree: at each adjacent bag $X'$, the normals shared with the parent bag already have images with the exact inner products, and because $\dim\operatorname{span}\{u_k : k \in X'\} \le n+4$, this partial linear isometry extends to $\operatorname{span}\{u_k : k \in X'\}$. Running-intersection connectedness of bags containing $k$ ensures each $u'_k$ is uniquely defined, and every edge of $\Gamma$ lies in a bag, preserving all inner products in~\eqref{ch:eq:gram-realize}.
\end{proof}

\section{Sections, spherical caps and symmetric graph capacity}
\label{gc:sec:main}
We first prove two geometric estimates used in the preceding sections.
The first bounds the cost of a partition by differentiating the volumes
of the cells inside concentric balls. The second controls the cap
Neumann problem as the edge angle approaches a right angle.

\subsection{Inverse radial profiles and independent cutting spaces}
\label{gc:sec:inverse-profiles}
Write $B^d$ for the closed unit ball and
$A_P(C)=\max_{b\in P^\perp}\operatorname{vol}_n(C\cap(b+P))$
for an $n$-plane $P$ and compact convex set $C$. The maximum exists
by upper semicontinuity, using reverse Fatou in $P$.

\begin{theorem}\label{gc:thm:profiles}
Let $1\le n\le d$. Suppose finitely many closed convex cells partition
$B^d$ up to null overlaps. Suppose each full-dimensional cell $C_i$
either is cut out in the ball by finitely many half-spaces with normals
spanning dimension at most $n+4$, or equals $(b_i+K_i)\cap B^d$
for $b_i\in B^d$ and a closed convex cone $K_i$. For arbitrary
individual $n$-planes $P_i$,
\[
 \sum_i A_{P_i}(C_i)\ge\omega_n .
\]
The cone vertices may differ. For cones with a common vertex one
may even use countable covers with overlaps.
\end{theorem}

\begin{proof}
In dimension $n+m$ split coordinates as $(x,y)\in P\oplus P^\perp$
and put
\[
 f(y,u)=|\{x:(x,y)\in C,\ |x|^2\le u\}|,\qquad
 h_s(y)=\inf\{u:f(y,u)\ge s\}\quad (s>0).
\]
By convex interpolation of sections and Brunn--Minkowski,
$\{f\ge s\}$ is convex. By reverse Fatou it is closed and is the
epigraph of $h_s$, allowing $+\infty$. Layering gives
\[
 V_C(t):=|C\cap\sqrt t B^{n+m}|=
 \int_0^{A_P(C)}|\{y:|y|^2+h_s(y)\le t\}|\,ds .
\]
For each $s$ strictly between the endpoints take the unique minimizer
$y_0$ of the potential. On a ray from it the potential reads
$a+r^2+g(r)$ with $g$ closed convex and $g(0)=0$. Minimality gives
$g(r)\ge-r^2$, so $g(r)/r\ge g(v)/v\ge-v$ for $0<v<r$ where finite.
Thus $g$ is nonnegative and nondecreasing.
For the sublevel radius $\rho(t)$, taken zero before onset,
$\rho^2$ is $1$-Lipschitz. Also $(\rho^4)''\le2$ in distributions.
Indeed on the increasing part its right derivative at radius $r$
is $F(r,p)=4r^3/(2r+p)$ with $p=g'_+(r)\ge0$ nondecreasing.
This decreases in $p$, and at fixed $p$,
\[
 \frac{\partial_rF}{2r+p}=3z^2-z^3\le2,\qquad z=\frac{2r}{2r+p}.
\]
Between radii $r_1<r_2$ freeze $p$ at $p_1$ to bound the increment
by $2(r_2^2-r_1^2+p_1(r_2-r_1))\le2(t_2-t_1)$.
Initially $F\le2r^2\le2(t-a)$, and saturation gives only a downward
jump. This proves the assertion including corners.
Polar integration of $\rho^m/m$, then integration in $s$, gives
\begin{equation}\label{gc:eq:profiles}
 V_C'\le\pi A_P(C)\quad(m=2),\qquad V_C''\le\pi^2 A_P(C)\quad(m=4).
\end{equation}
All bounds are distributional. Applying them at each fixed $s$
before integrating avoids a choice of measurable centers.

\paragraph{Tilting a cylinder.}
For a polyhedron $A$ in an $n$-plane $E$ and a ball of radius one,
$C=\{z\in B^d:\Pi_E z\in A\}$ satisfies $A_P(C)\ge |A\cap B_E|$.
For $n=1$ tilt a segment about its midpoint. Its projection stays in
the original segment and the maximum squared distance to zero cannot
increase. For $n\ge2$ first consider any polyhedron $C'$ in dimension
$n$, $U=C'\cap B_R$, $D=C'\cap\partial B_R$, and the volume centroid
$m_U$ at positive volume. For a unit $v$,
\[
 \int_D((x-m_U)\cdot v)^2\,d\sigma\le R|U|.
\]
Indeed $\int_{C'}(t-|x-z|^2)_+dx$ is logarithmically concave by
Pr\'ekopa's theorem, since the integrand is concave on its convex
positive set. Along $z=\lambda v$, $t=R^2-2\lambda m_U\cdot v$,
the derivative at zero vanishes and the second derivative is
$-2|U|+(2/R)\int_D((x-m_U)\cdot v)^2$. One may differentiate
radially near $R$, since the moving cutoff has bounded derivative
and the directions where it meets a polyhedral wall at zero parameter
have zero spherical measure.

Use principal directions $e_i$ in $E$, $f_i$ perpendicular to $E$
for nonzero angles, and abbreviate $c_i=\cos\theta_i$, $s_i=\sin\theta_i$.
Coordinates $u_i$ along $c_i e_i+s_i f_i$ and offsets $b_i$ along
$-s_i e_i+c_i f_i$ give the slice $U$ above with
$C'=\{u:(c_i u_i-s_i b_i)_i\in A\}$ and $R^2=1-|b|^2$.
Unused offsets can be zero. For angles below $\pi/2$, change variables
to $x_i=c_i u_i-s_i b_i$ in the fixed polyhedron. Differentiating
the ellipsoid cutoff and the Jacobian gives
\begin{align*}
 \partial_{b_i}|U|&=-R^{-1}\int_D(\tan\theta_i\,u_i+b_i),\\
 \partial_{\theta_i}|U|&=\tan\theta_i\,|U|-
 R^{-1}\int_D u_i(\tan\theta_i\,u_i+b_i).
\end{align*}
At a positive maximum over offsets the first derivative is zero.
Centering the second integral at the surface centroid, which minimizes
the second moment, gives $\partial_{\theta_i}|U|\ge0$.
If $D$ has zero area this is immediate. The maximum is continuous
below right angles by the fixed-polyhedron integral, and its lower
right derivative is nonnegative by using a maximizing offset.
Hence it is nondecreasing, as seen by adding a small positive linear
function and testing a maximum on any interval. Right angles follow
by compactness of offsets and upper semicontinuity. The zero-volume
case is trivial. Scaling gives the same assertion for all radii.

\paragraph{Radial differentiation.}
Add unused coordinates if necessary, extending cuts cylindrically
inside the ball, to get $d=n+2r$ with $r\ge2$. This preserves all
section costs by setting extra offsets to zero. Put
$\mathcal D_C=\pi^{-r}V_C^{(r)}$ on $0<t<1$, so
$\mathcal D_{B^d}=\omega_n t^{n/2}$. For a cell of the first kind
take an $(n+4)$-space $E$ containing the cut normals and an $n$-plane
$Q$ in $E$ containing $\Pi_E P$. Integrating out $2(r-2)$ unused
variables gives $\mathcal D_C=\pi^{-2}V_{C\cap E}''$.
For each offset $b\in E\cap Q^\perp$ with $|b|<1$ use the tilt
comparison in $b+Q+E^\perp$ with radius $\sqrt{1-|b|^2}$.
Thus $A_Q(C\cap E)\le A_P(C)$, so \eqref{gc:eq:profiles} gives
$\mathcal D_C\le A_P(C)$ even when $E$ varies by cell.

For $C=(b+K)\cap B^d$ let
$Y_b=(I-bb^T)^{1/2}G-bS$, with $G$ standard Gaussian and $S$
independently the norm of a standard Gaussian in dimension $n+1$.
For a nonnegative smooth bump $\eta$ of integral one supported in
$(1,2)$, $\eta_h(t)=h^{-1}\eta((1-t)/h)$, we claim
\begin{equation}\label{gc:eq:apex}
 \lim_{h\downarrow0}\langle\mathcal D_C,\eta_h\rangle
    =\omega_n\Pr(Y_b\in K)\le A_P(C).
\end{equation}

In dimension $n+2$ take $b=\beta e_1$, $\beta<1$,
$\alpha=1-\beta^2$, $D=\sqrt{\alpha+\beta^2\theta_1^2}$,
$\rho=D-\beta\theta_1$. The direction density relative to uniform
probability is $\rho^{n+1}/D$. In fact substitute
$S=\sqrt\alpha\,t$, $|Y_b|=\sqrt\alpha\,u/D$ in the joint density.
Up to a common constant this gives
\[
 \alpha^{n+1}D^{-n-2}\int_{u,t>0} u^{n+1}t^n
 e^{-(u^2+t^2+2cut)/2}\,du\,dt,\qquad c=\beta\theta_1/D .
\]
Symmetrize the monomial to $(ut)^n(u+t)/2$ and change variables
to $ut,u-t$. The integral is its value at zero parameter times
$(1+c)^{-n-1}$. Normalizing at $\beta=0$ gives the stated density.
The ray length inside the ball of squared radius $t$ near one is
$\sqrt{t-\beta^2+\beta^2\theta_1^2}-\beta\theta_1$. Differentiating
its $(n+2)$-volume gives $V_C'(1^-)=\pi\omega_n\Pr(Y_b\in K)$.
This calculation works for any Borel set of directions.

In arbitrary $d=n+2r$, the limiting functional in
\eqref{gc:eq:apex} divided by $\omega_n$ on Borel direction sets
defines a finite signed measure absolutely continuous with respect
to area. For $|b|<1$ this follows by differentiating the ray formula
$r$ times. For $|b|=1$ put $s=-b\cdot\theta$ and $u=1-t$.
The volume per unit solid angle vanishes for $s\le0$ and otherwise
equals $s^d f(u/s^2)$, where
\[
 f(w)=\big[(1+\sqrt{1-w})^d-(1-\sqrt{1-w})^d\big]/d
\]
on $[0,1]$ and zero for $w>1$. The Taylor remainder at zero through
degree $r$ is $o(w^r)$ and bounded by $Cw^r$ globally. After division
by $u^r$ the scaled remainder is dominated by $Cs^n$. Thus the
integrated one-sided expansion can be tested against $\eta_h^{(r)}$
of $L^1$ norm $O(h^{-r})$. In dimension $n+2$ the same calculation
gives density $2^{n+1}s_+^n$ relative to uniform probability, the
limit of the interior formula since $\rho\le2D$.

Project the signed angular measure to directions in any $(n+2)$-plane
$E$. The inverse image test depends only on the direction of
$\Pi_E(x-b)$, so its volume is a cylindrical extension,
\[
 V_C(t)=\frac{\pi^{r-1}}{(r-2)!}\int_0^t(t-v)^{r-2}V_E(v)\,dv .
\]
Hence $\mathcal D_C=V_E'/\pi$. The projected law is therefore
the direction law of $Y_{\Pi_E b}$, exactly the projection of the
law of $Y_b$ by covariance. These laws determine the full signed
measure. Indeed for a unit $e$ and each unit $v\perp e$ they determine
the sign of $\theta\cdot e$ and the ratio
$(\theta\cdot v)/(\theta\cdot e)$. Fourier uniqueness on each
hemisphere determines the law of $\theta/(\theta\cdot e)-e$.
The equator is null. This proves the equality in \eqref{gc:eq:apex}.

For the inequality, first take $|b|<1$ and probability $p>0$.
Choose an $(n+2)$-plane $E$ containing $P,b$ and the conditional
centroid of $Y_b$ on $K$. Decompose $Y_b=U+V$ with $V$ standard
Gaussian in $E^\perp$ independent of $U$. Then
$f(v)=\Pr(U+v\in K)$ is log concave by Pr\'ekopa, using the
log concave chi density proportional to $s^n e^{-s^2/2}$.
The conditional law $(f/p)\,d\gamma$ of $V$ has mean zero.
Thus $\log f(0)\ge\int(f/p)\log f\,d\gamma\ge\log p$ by Jensen.
Use the dimension $n+2$ formula in $E$ and \eqref{gc:eq:profiles}
to bound $\omega_n f(0)$ by $A_P(C\cap E)$. At a boundary vertex
take limits from the interior by reverse Fatou on maximizing slices
and almost sure convergence, since $Y_b$ has a Lebesgue density.
This proves \eqref{gc:eq:apex}. Sum the tested volume derivatives
and let $h\downarrow0$. For a common vertex, even with countable
overlaps, the cones cover all inward directions, which have total
probability one. The probability bound alone suffices.
\end{proof}

\subsection{The moving cap edge and a harmonic quotient}\label{gc:sec:corner}
For a unit vector $e$ and $-1<s\le1$ let $t=x\cdot e$,
$K_s=B^D\cap\{t\le s\}$ and $U_s$ be its section by an $n$-plane
containing $e$. Thus
\[
 V_n(s)=|U_s|=\omega_{n-1}\int_{-1}^s(1-\xi^2)^{(n-1)/2}\,d\xi .
\]
We use this full range for capacities, with $K_1=B^D$.
In this subsection restrict to $-1<s\le0$ and write $r=|x-te|$,
$q=|x|^2/2$. We supply the analytic estimates used in
Theorem~\ref{ch:thm:cap-convexity} for $s<0$, including the limit
as $s\uparrow0$. Norms below are locally uniform in $s\in(-1,0]$
away from any pole moving onto the boundary.

\begin{lemma}\label{gc:lem:edge}
For the spherical pole $y=-e$ there is a solution $N_s=\Phi(t,q)$
of the cap problem in Subsection~\ref{ch:subsec:cap-convexity},
unique modulo constants after subtracting the ball singularity
and requiring an $H^1$ remainder. The regular part varies smoothly
in space with continuous dependence in every fixed derivative away
from the edge. For $s<0$ the meridian Hessian extends to the edge
as $(c_s/2)I$, where $c_s=n\omega_n/(2|U_s|)$.
As $s\uparrow0$ the least eigenvalue of the meridian Hessian minus
$(N_r/r)I$ stays uniformly positive in a fixed edge neighborhood.
\end{lemma}

\begin{proof}
Subtract the ball potential in the proof of
Theorem~\ref{ch:thm:cap-convexity}, of Laplacian $n/2$.
The remainder has Laplacian $c_s-n/2$, zero sphere derivative
and wall derivative minus that of the ball potential. Integration
after deleting a small ball around $y$ gives compatibility by the
limiting flux $n\omega_n/2$. The variational Neumann problem on a
bounded connected Lipschitz domain gives existence and uniqueness
modulo constants, hence axial symmetry. To identify nearby caps
use the flow of $\chi(t)(e-tx)/(1-t^2)$, with $\chi$ equal to one
near the reference wall and supported away from the poles.
This fixes a neighborhood of $y$, preserves the sphere and moves
the wall at unit speed. The pulled-back forms on $H^1$ modulo
constants are uniformly coercive and converge in operator norm,
and the right sides converge in dual norm by the trace inequality.
Subtraction gives strong $H^1$ convergence after fixing averages.
Interior and smooth boundary estimates away from the edge now give
convergence in all fixed derivatives of the regular part. Evenness
in $r$ gives the required derivatives in $q$ at the axis, for example
$N_r/r=\int_0^1 N_{rr}(t,ar)\,da$.

In the meridian $z=t+ir$ put $z_s=s+i\sqrt{1-s^2}$. A constant
multiple of $(z-z_s)/(z-\bar z_s)$, with a reflection if needed,
straightens the two sides into a sector of angle
$\theta_s=\pi/2+\arcsin s$. Choose the differential at the vertex
isometric. The maps and inverses have locally uniform smooth bounds
and depend continuously on $s$. In sector coordinates
$Z=(\rho\cos\phi,\rho\sin\phi)$, the potential $U$ satisfies
\[
 \Delta U=f=c_s J+b\cdot DU,\qquad U_\phi=0\quad(\phi=0,\theta_s),
\]
where $J(0)=1$ and $J,b$ have uniform smooth bounds. This follows
from the conformal change in the meridian equation with drift
$(n-2)r^{-1}\partial_r$. The weight $r^{n-2}$ is bounded away from
zero here, giving a uniform local $H^1$ bound.

Set $\lambda=\pi/\theta_s\ge2$ and $E(a)=\|DU\|_{L^2(S_a)}$ on the
sector of radius $a$. Harmonic replacement with the same outer
arc trace and free sides gives
\[
 E(a/2)\le 2^{-\lambda} E(a)+Ca\|f\|_{L^2(S_a)} .
\]
Indeed the difference has zero outer trace, so testing its equation
against itself and applying scaled Poincar\'e gives the error bound.
The harmonic replacement minimizes energy and has nonconstant
modes $\rho^{j\lambda}\cos(j\lambda\phi)$ for $j\ge1$ by cosine
expansion and finite energy. Orthogonality gives the displayed
decay, improved to $2^{-2\lambda}$ on modes $j\ge2$.
The error is $O(a^2+aE(a))$. Starting with $1/4+Ca<2^{-3/2}$
gives $E(a)=O(a^{3/2})$ by iteration. On annuli of radius $a$,
\[
 \|DU\|_\infty+a^{1/2}[DU]_{1/2}\le C a^{1/2}.
\]
Indeed after rescaling to unit size and subtracting the mean the
$H^1$ norm is $O(a^{3/2})$ on an enlarged annulus and the rescaled
Laplacian has $L^2$ norm $O(a^2+aE(4a))$.
Local even reflection at the rays and the $W^{2,2}$ estimate first
give an $L^4$ gradient bound. The equation then gives the same
$O(a^{3/2})$ bound for the rescaled Laplacian in $L^4$. Use
$W^{2,4}$ and Morrey embedding on smaller patches.

Subtract $c_s\rho^2/4$ and call the difference $V$.
Its Laplacian $F$ is $O(a^{1/2})$ in $C^{0,1/2}$ on rescaled annuli.
For $s$ near zero, $2\le\lambda\le9/4$. The mean and first cosine
coefficient solve the radial equations with finite energy, giving
\begin{align*}
 V_0(\rho)&=d_s+O(\rho^{5/2}),\\
 V_1(\rho)&=b_s\rho^\lambda+\rho^\lambda
 \int_0^\rho v^{-2\lambda-1}\int_0^v
              \tau^{\lambda+1}F_1(\tau)\,d\tau\,dv .
\end{align*}
Indeed $(\rho V_0')'=\rho F_0$ and
$(\rho^{2\lambda+1}(\rho^{-\lambda}V_1)')'=\rho^{\lambda+1}F_1$.
The second remainder is uniformly $O(\rho^{5/2})$ since
$5/2-\lambda\ge1/4$. Evaluation at fixed small radius and dominated
convergence give continuity of $b_s$ up to zero.
For the higher modes the factor $1/16$ and error $O(a^{5/2})$
give gradient norm $O(a^{5/2})$ by iteration, hence the same
$L^2$ bound on unit rescaled annuli by zero angular mean.
Thus
\[
 U=d_s+c_s\rho^2/4+b_s\rho^\lambda\cos(\lambda\phi)+R_s,\qquad
 |D^jR_s|\le C\rho^{5/2-j}\quad(0\le j\le2).
\]
For the derivatives apply the Poisson Schauder estimates to the full
remainder on rescaled annuli, reflecting the scalar right side evenly
at a ray. On compact parameter intervals below zero use
$\lambda\ge2+\delta$ and apply the energy iteration directly to $V$.
The same expansion without the cosine holds with exponent $2+\eta$
for any $0<\eta<\min(\delta,1/2)$.

The Hessian of the cosine mode has eigenvalues
$\pm\lambda(\lambda-1)\rho^{\lambda-2}$ by the complex power.
Returning to physical coordinates costs $O(\rho)$ since the
differential at the corner is orthogonal and $DU=O(\rho)$.
Also $N_r/r=O(\rho)$. At zero wall level the solution is the sum
of the ball potential and its reflection modulo constants.
Their charge directions in $(t,q)$ are distinct and the meridian
gradient vanishes at the edge, so the meridian Hessian there is
positive definite. Thus $c_0/2-2|b_0|>0$.
Continuity of $b_s$ and $\rho^{\lambda-2}\le1$ give the claimed
uniform margin. Below zero the expansion with exponent $2+\eta$
gives continuity up to the edge, locally uniform in $s$.
\end{proof}

\begin{lemma}\label{gc:lem:ratio}
On the open spherical face $-1<t<s<0$ let
$T=-t$, $w=1-T^2$ and $\phi(t)=\Phi(t,1/2)$.
If $x_1>0$ solves $nx_1^2+(n+2)Tx_1=2w$, then
\[
 \phi'(t)<0,\qquad c_s/(-\phi'(t))\ge x_1+w/x_1-nT .
\]
The same estimate holds with the corresponding Laplacian constant
for the interior and wall-center poles constructed below.
\end{lemma}

\begin{proof}
Put $A=\Phi_q=N_r/r$, $B=-\Phi_t=tA-N_t$ and $c=\Delta N$.
Differentiating \eqref{ch:eq:cap-LPhi} shows that both are
axisymmetric harmonic functions in dimension $n+2$ off the pole.
At a pole $y=-ae$, $\rho=|x-y|$, the behavior used here is
$A\sim-\rho^{-n}$, $B\sim a\rho^{-n}$, $0<a\le1$.
For the spherical pole this follows from the point charge and the
bound $|\tau x+e|^2\ge(1-\tau)^2+\tau\rho^2$ on the integral
correction, giving $O(\rho^{1-n})$ after one $t$ or $q$ derivative.
At the rim both functions vanish. On the wall $B=sA$, $A_\nu=0$
by differentiating the wall condition in $q$. On the sphere $A=tB$,
$B_\nu=-B$ by differentiating $(t\partial_t+2q\partial_q)\Phi=0$
in $t$ at fixed $q$. If $\max A=M>0$ it must occur on the sphere,
giving $\min B\le-M$. A negative minimum there contradicts
$B_\nu=-B$ and on the wall $B\ge sM>-M$. Thus $A\le0$, and the
same argument for $B$ gives $B\ge0$. The strong maximum principle
and Hopf lemma give $B>0$ inside and on the regular spherical face.

For $h>0$, a maximum above one of $B/(h-A)$ must be on $-1<t<s$.
Indeed the denominator is positive harmonic, the pole limit is
$a\le1$, on the wall the ratio is at most $|s|$, and at a regular
$-e$ we have $A=-B$. At such a maximum the tangential derivative
gives $dB/dt=-B^2/h$, and the outward derivative gives
$A_\nu+A\ge h$. Substitution of $\Phi_q=-t\phi'$ and
$\Phi_{tq}=-\phi'-t\phi''$ into \eqref{ch:eq:cap-LPhi} gives
$A_\nu+A=c+nTB+w\,dB/dt$. Hence, with $x=h/B$, $m=T+x<1$,
\[
 1\le m^2+(n-2)mx-(n-c/h)x^2 .
\]
For a prescribed $T_0$ set $x_0=x_1(T_0)$, $m_0=T_0+x_0$.
Then $m_0^2+(n-2)m_0x_0/2=1$. If the proposed lower bound
is positive choose $c/h=(n+2)/2-(n-2)T_0/(2x_0)$.
For $n>2$, $n-c/h=(n-2)m_0/(2x_0)$ and the maximum of the
quadratic in $x$ is $(m/m_0)^2$. For $n=2$ it is simply $m^2$
and $m_0=1$. Therefore $(h-A)/B\ge m_0$ everywhere, also when
the ratio never exceeds one. At $T_0$ this gives $h/B\ge x_0$,
as claimed.
\end{proof}

\subsection{Moving the pole along the axis}\label{gc:sec:axis}
Identify $n$-planes with their orthogonal projections $P$.
A plane measure $V$ has mass marginal $\mu$ and is stationary with
free boundary when $\int P:DY\,dV=0$ for fields tangent to both faces.
We use the unnormalized density
$\theta(y)=\lim_{\rho\downarrow0}\rho^{-n}\mu(B_\rho(y))$.

\begin{theorem}\label{gc:thm:axis}
Let $-1<s<0$, $n\ge2$, and let $V$ be a finite stationary plane
measure with free boundary in $K_s$. Suppose some point
$y\in[-e,se]$ has finite density at least $\omega_n$ in the
interior or $\omega_n/2$ at an endpoint. Then $\mu(K_s)\ge|U_s|$.
If every interior support point has density at least $\omega_n$,
equality forces ordinary volume on a single flat section containing
the axis, with that plane almost everywhere.
\end{theorem}

\begin{proof}
The spherical pole is covered by Theorem~\ref{ch:thm:cap-convexity}.
For $y=-ae$, $0<a<1$, put $b=y/a^2$ and
$G(z)=|z|^{2-n}/(n-2)$ for $n>2$, $G(z)=-\log|z|$ for $n=2$.
With $F=\nabla G$, use the full-ball gradient
\[
 x+F(x-y)+a^{2-n}F(x-b)
        +(n-2)a^{2-n}\int_0^1F(\tau x-b)\,d\tau .
\]
Its potential has Laplacian $n$ off $y$, with integral term
obtained using $[G(\tau x-b)-G(-b)]/\tau$.
On the sphere $|x-b|=|x-y|/a$, so the two discrete charges
have total radial component $-|x-y|^{2-n}$ and the last term
contributes $|x-y|^{2-n}-1$. Each charge is convex in $(t,q)$
since its squared distance is affine there and $G$ is strictly
convex as a function of squared distance. The discrete directions
$(a,1),(1/a,1)$ give a uniform positive Hessian bound.

Vary $s$ in $(-a,0]$ with fixed $a$, solving the Neumann problem
with $c=n\omega_n/|U_s|$. Lemma~\ref{gc:lem:edge} applies verbatim
after subtracting this full-ball solution, using full flux at $y$.
At $s=0$ add the reflected full-ball solution.
We verify the changes to the continuity argument of
Theorem~\ref{ch:thm:cap-convexity}. The harmonic equations for
first and second derivatives, the edge and wall exclusions, and
Lemma~\ref{gc:lem:ratio} apply since
$A=-\rho^{-n}+O(1)$ and $B=a\rho^{-n}+O(1)$.
At the now regular point $-e$ a null direction $(1,0)$ would
give $\phi''=\phi'=0$, impossible. For a null direction
$\xi=(\alpha,1)$ put $\delta=\alpha+1$. Then
$\phi'=\delta\phi''$, $c=\phi''(\delta^2+n\delta)$,
so $\phi''>0$ and $\delta<0$. Write $E=t\partial_t+2q\partial_q$,
$g=E\Phi$, $\gamma=g_q=c-w\phi''+(n-1)t\phi'$ on the sphere.
There $g=0$ and $Lg=2c$ for the operator in \eqref{ch:eq:cap-LPhi}.
The Hessian kills $\xi$, so the commutator terms vanish, giving at $-e$
\[
 E\Phi_{\xi\xi}=g_{\xi\xi}=2\delta\gamma'+2c-n\gamma
        =\phi''[n\delta^2-(n+2)\delta]>0
\]
using $\gamma'=\phi''[(n-1)\delta-(n+1)]$ there.
This contradicts Hopf at a first zero.

At the interior pole the singular Hessian is
$n\rho^{-n-2}(a,1)\otimes(a,1)$. Its null direction $(1,-a)$ gives
a second derivative harmonic through the pole in dimension $n+4$,
since it annihilates the singular part. At a limit of positive
Hessians it stays positive there by the strong minimum principle
and the positive rim value. In the other direction the singular
eigenvalue diverges while all regular entries stay bounded.
The Schur complement thus gives a uniform margin near the pole,
stable for nearby parameters. This proves openness and closedness
as in the spherical case.

For the wall pole fix $s$ and let $a\downarrow-s$.
Divide the potential by two and subtract
$[G(x-y)+G(x-(2s+a)e)]/2$. This pair already has zero wall
derivative. The remainder has constant Laplacian $n\omega_n/(2|U_s|)$
and smooth convergent sphere data. Thus it converges modulo constants
in $H^1$ and smoothly up to either open face, including the wall
center. Near the edge apply the sector estimates to the full halved
potentials with homogeneous data. The limit has one charge $G(x-se)$
and nonnegative two-variable Hessian away from it. The same wall,
sphere and rim exclusions apply since the ratio at the pole tends
to $|s|$. This gives strict positivity off the pole.

\paragraph{Flux and equality.}
Extend $W=\nabla N$ by axial symmetry to $\mathbb R^D$.
Away from the pole $W$ is tangent to both faces, $C^1$ up to the
edge by the sector estimates, and
\[
 c-P:DW=\Phi_{tt}|P^\perp e|^2+
  2\Phi_{tq}P^\perp e\cdot P^\perp x+\Phi_{qq}|P^\perp x|^2\ge0 .
\]
These fields admit local $C^1$ extensions using the two face coordinates
at the edge. Write $\rho=|x-y|$, choose a smooth increasing cutoff
$\eta$ from zero to one on $[\epsilon,2\epsilon]$ with
$\eta'\le C/\epsilon$, and put $h(\rho)=\int_\rho^\infty\eta'(v)v^{-n}dv$.
Use $Y=x-y$ except at the spherical pole, where
$Y=x-y-\rho^2x/2$. Testing with $hY$ gives
\[
 \int\eta'\rho^{1-n}|P\nabla\rho|^2\,dV
    = n\int h\,d\mu+O(\epsilon)\longrightarrow n\theta(y).
\]
Indeed $DY=I+O(\rho)$, and Fubini gives the limit using finite
density. Testing with $\eta W$ and
$W=-(x-y)\rho^{-n}+o(\rho^{1-n})$ gives $c\mu(K_s)\ge n\theta(y)$.
Here $c=n\omega_n/|U_s|$ for the interior and half that value at
either endpoint. In equality the trace deficit vanishes almost
everywhere by Fatou, hence $Pe=e$, $Px=x$.

There is no mass on the boundary in equality. On either open face
test with inward distance times its gradient and a local cutoff
shrinking to the face. Derivatives stay bounded and the limiting
trace there is $|P\nu|^2=1$. At the rim use the two defining functions
as coordinates and take their values in the respective coordinate
directions, zero in the other directions. The field is tangent to
both faces. Its derivative at the rim is a projection of rank two
killing the rim tangent space and thus $P^\perp$, so the limiting
trace on $P$ is two. Shrinking cutoffs give zero mass there as well.

Write $z=x-te$. Testing with $\psi e$ in the open cap gives zero
$t$ derivative of $\mu$, hence $\mu=dt\,d\sigma(z)$ on the fibers
$-\sqrt{1-|z|^2}<t<s$. This follows locally on rectangles by
separated tests and globally by connectedness of each fiber.
Testing with $\psi z$ and a local $t$ cutoff of integral one gives
$\int[(n-1)\psi+z\cdot D_z\psi]\,d\sigma=0$. Integration along
dilations gives homogeneity of degree $n-1$ up to the radius cutoff.
Thus $\sigma(B_R)=bR^{n-1}$, and the total mass fixes
$b=\omega_{n-1}$ by integration of transverse disks.

Dilate at an interior axial point to a stationary plane measure on
the whole space, taking a locally weakly convergent subsequence.
Its mass is the homogeneous extension of the product just obtained,
with mass $\omega_n R^n$ in every centered ball. At any support point
the density is at least $\omega_n$ by the given interior bound and
local product structure. The ratio at infinity is $\omega_n$
by comparison of balls. Stationary monotonicity thus gives equality
at every radius about each such center $p$, so $P(x-p)=x-p$ almost
everywhere. Taking zero and countably many dense centers gives a
fixed span contained in $P$. It has dimension at least $n$ by covering
a unit ball and using the mass upper bound at every center.
Thus it is an $n$-plane, and stationarity and normalization give ordinary
volume there. Restriction of the product gives the original mass.
Testing with orthogonal displacement from that plane times a cutoff
gives the original planes as well.
\end{proof}

\subsection{The wall force and a high-dimensional obstruction}
\label{gc:sec:wall}
Let $-1<s\le0$ and write $D_s$ for the flat wall.
Suppose nonnegative finite measures satisfy
\begin{equation}\label{gc:eq:wall}
 \int P:DY\,dV=\int x\cdot Y\,d\beta+\int e\cdot Y\,d\gamma
\end{equation}
for all smooth fields, with $\beta$ on the sphere and $\gamma$ on the
wall, both including the rim. Denote the mass of $V$ by $M$.
\begin{proposition}\label{gc:prop:wall}
For $n=3$ one has $\gamma(D_s)\le V_3'(s)M/V_3(s)$, sharply.
For all sufficiently large $n$, $D\ge n+1$ and
$-1/(100\sqrt n)\le s\le0$, there are triples satisfying
\eqref{gc:eq:wall} violating the corresponding $n$-dimensional inequality.
These examples concern plane measures without density assumptions.
\end{proposition}

\begin{proof}
For $n=3$ write $z=x-te$, $r=|z|$, $A=-t$, $S=-s$, and set
\[
 Q=(1-t^2-r^2)/2,\quad L=(1+A)^{-1},\quad b=2/5,\quad
 j=b[(1+S)^{-1}-L],\quad h=L-Qj .
\]
Use $W=fe+gz$, $f=t+2h+rh_r$, $g=1-h_t$. It is smooth across
the axis and $f_t+2g+rg_r=3$. On the wall $f=s+2/(1-s)=3V_3/V_3'$
by $V_3=\pi(1+s)^2(2-s)/3$. On the sphere
$x\cdot W=1+2tL-r^2L^2=0$.
At $r>0$ the symmetric derivative minus $gI$ is supported on the
meridian plane with matrix
\[
 \begin{pmatrix}
 3h_t+rh_{tr}&(3h_r+rh_{rr}-rh_{tt})/2\\
 (3h_r+rh_{rr}-rh_{tt})/2&-rh_{tr}
 \end{pmatrix}.
\]
Here $h_r=rj$, $h_{tr}=-brL^2$, $h_t=L^2(1+bQ)+tj$ and
$h_{tt}=2L^3(1+bQ)-2tbL^2+j$. Substitution using $AL=1-L$
gives the determinant divided by $r^2 L^4$ as
\[
 b[1+2L-b+bQ(3+2L)]-[L(1+bQ)-3j/(2L^2)]^2 .
\]
If the squared bracket is negative before squaring, its magnitude
is at most $7/10$ by $1/2\le L\le1$ and $0\le j\le b(1-L)$.
The first term is at least $16/25$. Otherwise drop $j$, decreasing
the expression. The result is concave in $L$ and at the endpoints
is at least $16/25-(3/5)^2$ and $(1-4Q^2)/25$, respectively.
Thus the matrix is positive definite for $r>0$. At zero the axial
excess is $3h_t>0$ since $h_t\ge1/4-b/2$. Consequently
$P:DW\le3$, with equality requiring $Pe=e$, $Px=x$.
Use \eqref{gc:eq:wall} to conclude. Ordinary volume on $U_s$
gives equality.

\paragraph{Separation in high dimensions.}
Write $F=nV_n/V_n'$. If $F\gamma(D_s)\le nM$ for every triple,
then for each $\epsilon>0$ there is a smooth field $W$ with
\[
 P:DW\le n+\epsilon,\qquad x\cdot W\ge0\ \text{on the sphere},
 \qquad e\cdot W\ge F\ \text{on the wall}.
\]
Indeed in the continuous functions on the disjoint union of the three
compact parameter spaces, $(n,0,-F)$ belongs to the closure of the
nonnegative cone plus the subspace $(P:DY,-x\cdot Y,-e\cdot Y)$.
Otherwise separation and the representation of positive functionals
give a violating triple. Testing with $x+e/2$ shows its mass is positive.
Adding a small multiple of this field repairs the two uniform
boundary errors, since both outward components are at least $1/4$.

Suppose this holds along a sequence $n\to\infty$ in the proposed
range and take $\epsilon\le e^{-n^2}$. Average under rotations and
reflections fixing $e$, writing $W=fe+gz$ as above.
Set $k=n-1$, $R=\sqrt{1-S^2}$, $T(r)=\sqrt{1-r^2}$.
Use $A=-t$ between $S$ and $T(r)$. The trace on an aligned plane gives
\[
 E=n+\epsilon-f_t-kg-rg_r\ge0,\qquad p=1+\epsilon/n-g .
\]
The divergence theorem on $U_s$ gives
\[
 \int_{U_s}E+\int_{\rm wall}(f-F)+\int_{\rm sphere}x\cdot W
       =\epsilon V_n(s)
\]
with all terms nonnegative. Divide by $k\omega_k$ so the volume
element is $r^{k-1}dr\,dA$. On $r\ge1/5$ the unweighted integrals
of $E$ and of $f-F$ on the wall are smaller than every fixed power
of $1/n$. Denote such errors by $o_*$.
Dropping an arbitrary unit meridian direction and adding an angular
one, possible in $D\ge n+1$, shows that
\[
 \begin{pmatrix}
 f_t-g+E &(f_r+rg_t)/2\\
 (f_r+rg_t)/2&rg_r+E
 \end{pmatrix}\succeq0 .
\]
Its trace is $np+E$, so $p\ge-E/n$, $g_r\ge-E/r$ and
$|f_r+rg_t|\le2\sqrt{(np+E)(rg_r+E)}$.

Apply the divergence theorem up to transverse radius $r\ge1/5$.
The new cylinder contributes $r^k\int_S^{T(r)}g\,dA$ and the
remaining errors are bounded by the preceding flux identity.
Uniformly for $r\le R$ this gives
\[
 P_0(r):=\int_S^{T(r)}p(-A,r)\,dA
 =T(r)-S+\frac Fk-\frac n{r^k}
     \int_0^r y^{k-1}(T(y)-S)\,dy+o_* .
\]
In particular $P_0\le F/k+o_*$, where
$F=n R^{-k}\int_S^1(1-a^2)^{k/2}da\le6\sqrt n$ for large $n$
by the Gaussian bound and $R^{-k}\le2$. On $[1/5,1/2]$ the main
term varies by $O(1/n)$ since $T(rv)-T(r)=O(1-v)$ after $y=rv$.
At $\delta=1/n$, $r_*=\sqrt{1-(S+\delta)^2}$ the radial integral
is at most its value $R^kF/(nk)$ at $R$, whence
\[
 P_0(r_*)\ge\delta-(F/k)[(R/r_*)^k-1]+o_*\ge\delta/2 .
\]
Indeed $\log(R/r_*)\le2(S+\delta)\delta$ and
$4F(S+\delta)\le24(1/100+1/\sqrt n)<1/2$ eventually.

Choose $a\in[1/5,1/4]$ with $\int_S^{T(a)}E(-A,a)\,dA=o_*$
and $b=1/2$. On the rectangle $a\le r\le b$, $S\le A\le T(b)$,
the integral of $g_r$ is at most $P_0(a)-P_0(b)+o_*$ since
$p\ge-E/n$. The negative part costs $o_*$, so
$\iint|g_r|=O(n^{-1})$. Also $\iint|p|=O(n^{-1/2})$.
The matrix bound and Cauchy give $\iint|f_r+rg_t|=O(n^{-1/4})$.
For a fixed smooth nonnegative $\chi$ of integral one supported
in $(1/4,1/2)$ we have $|\int\chi f_r\,dr|=O(1)$ uniformly in $A$.
Indeed integrate $f_t=1+\epsilon/n+kp-rg_r-E$ from the wall and
pair with $-\chi'$. The wall error is $o_*$, the constant term drops
out and the $kp$ term costs at most
$k\|\chi\|_\infty\iint |g_r|$ by integration by parts.

On $[S,S+n^{-1/4}]$ the function
$m(A)=\int\chi(r)rp(-A,r)\,dr$ thus has oscillation $O(n^{-1/4})$
by integrating $m'=\int\chi r g_t\,dr$. Its average absolute value
is $O(n^{-1/4})$, so it tends uniformly to zero. But $p_r\le E/r$.
Integrating to $r_*$ then over $S\le A\le S+\delta$ gives
$\int_S^{S+\delta}p(-A,r)\,dA\ge\delta/2-o_*$ throughout the
support of $\chi$. The mean of $m$ on that shorter interval is
at least $1/8-o(1)$, a contradiction.
\end{proof}

\subsection{Network volume and capacity}\label{gc:sec:networks}
Fix $n\ge2$, $d\ge n$ and a full-dimensional compact convex body
$K\subset\mathbb R^d$, with support function $h_K$.
At a vertex $i$ of a finite undirected network let the outgoing currents
be $w_{ij}=c_{ij}(X_j-X_i)$ for positive symmetric conductances on
its edges. Append finitely many external vectors so that the resulting
list $U_i$ sums to zero. With $p=1/(n-1)$, $q=np$, and an individual
$n$-plane $P_i$ define
\begin{align*}
 m_i&=\frac1n\inf_{\substack{L\subset P_i\ {\rm convex}\\ |L|=1}}
                     \sum_{w\in U_i}h_L(w),&
 V_i&=m_i^q,\qquad M=\sum_i V_i,\\
 R_K&=\sum_{f\ {\rm external}} h_K(f),&
 C_n(K)&=\inf_{M>0}\frac{R_K^n}{n^nM^{n-1}} .
\end{align*}
The last infimum uses all such networks and planes.
The total external vector is zero, so $R_K$ is translation invariant.
Disconnected networks give no improvement. Sum the component bounds
for $M_\alpha^{1/q}$ and use
$(\sum_\alpha M_\alpha)^{1/q}\le\sum_\alpha M_\alpha^{1/q}$.
We omit zero currents and zero loads from directional expressions.
We can also
join components by negligible conductances with vanishing corrections
to their external lists. Repeated positions can be perturbed in the
same manner.

For a balanced projected list in an $n$-plane, the volume $V_i$
vanishes in deficient rank by using bodies thin in its span.
In full rank the projected vectors positively span. After translating
a competing body to contain zero, bounded support sum thus bounds
its diameter, uniformly for lists close to this one. Compactness
gives a minimizer and continuity there. At rank loss continuity
follows from upper semicontinuity and nonnegativity.
The minimizing body equals the polytope of its listed supports
by enlargement and rescaling. Group parallel vectors and omit zeros.
Varying one support height, the volume derivative is the facet area
by integrating in strips. The sum of the prescribed heights weighted
by the vector lengths bounds the support sum above with equality
at zero displacement. Differentiating the normalized upper bound
gives facet area equal to the grouped length divided by $m_i$.
Dilation by $m_i^p$ now gives a polytope of volume $V_i$ with exactly
the grouped area vectors. Conversely, a polytope with these vectors
has that volume by the mixed-volume inequality, obtained by applying
Brunn--Minkowski to addition of a small multiple of the test body.

\begin{lemma}\label{gc:lem:allocation}
The inequality $C_n(K)\ge A>0$ is equivalent to the following
allocation for every finite family $X_i,P_i$ and positive shares
$a_i$ summing to $A$. There are compact convex $S_i\subset K$
in translates of $P_i$, $|S_i|\ge a_i$, with
\[
 h_{S_i}(X_j-X_i)+h_{S_j}(X_i-X_j)\le0\quad(i\ne j).
\]
A sufficient condition is that every partition of $K$ into winning
regions of affine scores has total maximal section cost at least $A$
for arbitrary test planes, ignoring cells without interior.
\end{lemma}
\begin{proof}
For an allocation, summing the support bounds gives
$n\sum_i a_i^{1/n}m_i\le R_K$ since internal contributions are
nonpositive. Let $a_i$ tend to $AV_i/M$. Conversely, the family
of such sections before imposing inclusion or pair constraints
is convex under Minkowski interpolation by Brunn--Minkowski,
and the support evaluations are linear. If allocation fails, finitely
many support constraints $h_{S_i}(v)\le h_K(v)$ together with the
pair constraints already fail. Indeed exhaust a countable dense set
starting with signed coordinate directions, which bound all sets
in a box, then use Hausdorff compactness. The upward closure of
the finite vector of residuals is closed by the same compactness
and convex by interpolation. Separation from zero gives nonnegative
multipliers with strictly positive infimum of the weighted residuals.
Those of the pairs are the conductances, and those of the support
constraints give external vectors along $v$. Infimizing in translations
forces balance. Infimizing in shapes gives
$n\sum_i a_i^{1/n}m_i>R_K$, contrary to H\"older and the capacity bound.

For the sufficient condition use distinct $X_i$ by approximation
and scores $X_i\cdot z+\log t_i$ for $t$ in the probability simplex,
omitting zero entries. Costs $A_i(t)$ of the winning cells, set to
zero on cells without interior, are lower semicontinuous. Contract
a maximizing section toward a strictly feasible point to see this.
For $\delta>0$ the open sets $A_i(t)>(1-\delta)a_i$ cover each face
by its indices. They have a common point, since a subordinate partition
of unity gives a face-preserving map onto the simplex. For surjectivity
at an interior target $\lambda$ take a Brouwer fixed point of the
normalized positive parts of $t+\lambda-F(t)$ for this map $F$.
No coordinate can vanish at the fixed point, so $F(t)=\lambda$.
The winning sections satisfy the pair constraints by adding the two
score comparisons. Pass to a compact limit as $\delta\downarrow0$.
\end{proof}

In particular $C_n(K)\le A_P(K)$ for any $P$ by the one-site
allocation. In dimension $d=n$ capacity is exactly volume. Also
$C_n(B^d)=\omega_n$ for $d\le n+4$ by Theorem~\ref{gc:thm:profiles},
which supplies the graph bound used in the projection argument.

\begin{lemma}[Simplex reduction]\label{gc:lem:simplex}
It suffices in the capacity infimum to take connected networks with
one force per marked leaf and all other degrees at most $n+1$.
At each unmarked degree-$n+1$ vertex take $D_i$ to be the exterior
norm of any $n$ outgoing currents. Then
\[
 V_i=a_nD_i^p,\qquad a_n=((n-1)!)^p/n ,
\]
with zero volume at lesser degrees. These are the maximum projected
volumes, attained in the span of the currents at positive sites.
\end{lemma}
\begin{proof}
Balance makes $D_i$ independent of the omitted current.
The coefficient follows by transforming the coordinate simplex,
whose first $n$ area vectors are $-e_j/(n-1)!$. The area transformation
$|\det L|L^{-T}$ realizes any invertible map $T$ by
$L=|\det T|^p T^{-T}$.

Move each force $f$ at $X_i$ to a new leaf at $X_i+2f$ through an
auxiliary point $X_i+f$ and two unit wires. Split any unmarked
vertex into two, dividing incident edges in arbitrary nonnegative
fractions summing to one, with the corresponding proportions of
their currents. Add a link with current fixed by balance. These
prescribed currents are electrical limits with the same leaf loads.
In fact displace the second vertex from the first by $\epsilon$
times the new current, use conductance $1/\epsilon$ on that link
and the corresponding fractions of the old conductances on split
edges. These trial potentials have vanishing imbalance error.
The exact correction changes each current by at most half the total
variation of that error, independently of conductance. To see this
project in the direction of the correction current and cut by a
strict intermediate potential level. The crossing currents have one
scalar sign and sum to the load on a side up to sign. Iterated splits
follow by a finite diagonal choice.

Cut each positive projected polytope successively into simplices.
For example refine the cones over its facets by the hyperplanes
through an interior apex and the ridges, then recursively cut the
pyramid bases and lift the cuts through the apex. In each split
divide all currents assigned to an old facet in the proportions of
the two resulting facet areas. Assign zero projections arbitrarily.
The new link has the projected area vector of the cutting face by
balance. Adjacent splits merely divide an assigned current into
proportional parts. After all cuts, separate each group at a simplex
facet into an auxiliary vertex attached by one link, retaining the
sum at the simplex. Its exterior norm gives at least the projected
volume. Resolve every remaining high degree by grouping whole edges
in a trivalent tree, preserving the marked leaves. Passing to the
electrical limits gives the same cost and at least the old total
volume in the limit.
\end{proof}

In particular $C_n(B^d)>0$ for each finite $d$. Sum the dimension-$n$
inequality over coordinate $n$-planes, using that the sum of the
$p$ powers of coordinate minors dominates the $p$ power of the
exterior norm. This gives $C_n(B^d)\ge\omega_n/\binom dn^{n-1}$.
Inclusion and homogeneity of degree $n$ then give positivity and
Hausdorff continuity on full-dimensional bodies by comparison with
homothetic copies about an interior ball.

\paragraph{Scalar quadratic duality.}
For $n>2$ let $T_i$ report the first $n$ outgoing currents at a
degree-$n+1$ vertex on the space of balanced scalar leaf loads.
Omit maps of rank less than $n$. The inequality for all vector load
matrices $F$ with balanced columns, in unrestricted finite dimension,
\[
 \sum_i\det(T_iFF^T T_i^T)^{p/2}
       \le H\left(\sum_\ell |F_{\ell,\cdot}|\right)^q
\]
is equivalent to the following certificate for each positive
probability vector $\eta$ on the leaves. There are positive definite
$A_i$ with
\[
 \sum_i(T_i x)^TA_i(T_i x)\le\sum_\ell x_\ell^2/\eta_\ell,\qquad
 \sum_i(\det A_i)^{-1/(n-2)}\le n^{n/(n-2)}H^{2(n-1)/(n-2)}
\]
for every balanced $x$. Indeed apply the scalar bound columnwise,
use the arithmetic-geometric mean on $A_i^{1/2}T_iFF^TT_i^TA_i^{1/2}$
and H\"older with exponents $2/q,2/(2-q)$, then minimize over $\eta$.
Conversely maximize $S=\sum_i s_i$,
$s_i=\det(U_i)^{p/2}$, $U_i=T_i G T_i^T$, on positive semidefinite
$G$ on the balanced subspace with $\sum G_{\ell\ell}/\eta_\ell=1$.
If any maps remain then $S>0$ and every $U_i$ is invertible.
Mixing in a positive definite competitor in proportion $t$ gains at
least order $t^{jp/2}$ at corank $j$ and loses $O(t)$ at regular
terms, with $jp/2<1$. Differentiating toward normalized $xx^T$
gives the first bound for $A_i=s_iU_i^{-1}/(nS)$.
Its determinant sum is $(nS)^{n/(n-2)}S$, as required since
$G=FF^T$ and Cauchy give $S\le H$.
The sharp ball target is $H=(n!\omega_n)^{-p}$.

\subsection{Cuts, products and optimal external loads}\label{gc:sec:cuts}

\begin{proposition}\label{gc:prop:cuts}
For a hyperplane cutting $K$ into two full-dimensional bodies $K_\pm$,
\[
 C_n(K)\le C_n(K_-)+C_n(K_+).
\]
For bodies in orthogonal factors and $n_1,n_2\ge2$ one has
$C_{n_1+n_2}(K_1\times K_2)\le C_{n_1}(K_1) C_{n_2}(K_2)$.
For $n\ge3$, writing $K_t$ for the transverse sections at height $t$,
\[
 C_n(K\cap\{a\le t\le b\})\le\int_a^b C_{n-1}(K_t)\,dt .
\]
\end{proposition}
\begin{proof}
For a cut $u\cdot z=h$, every minus-side load admits a decomposition
$h_{K_-}(f)=h_K(f-\alpha u)+\alpha h$ with $\alpha\ge0$,
by taking a supporting slope of the increasing concave maximum
of $f\cdot z$ as a function of cut height. On the plus side reverse
both signs. If one total $\alpha$ vanishes use its graph alone.
Otherwise scale one network's conductances and loads to equalize the
totals, preserving the quotients. Match the two lists of coefficients
by a nonnegative matrix $(\alpha_{ij})$ with those margins. Translate
the plus sites by $Lu$, and add links of conductance $\alpha_{ij}/L$.
Their currents tend to $\alpha_{ij}u$ as $L\to\infty$. Use the residual
loads on each side with vanishing balance corrections. The support
costs tend to the sum of the two original scaled costs. Splitting
vectors into sums never decreases the support infimum, so the limiting
mass is at least the sum of the scaled masses. H\"older gives the cut
inequality by taking infima.

Scale the two factor networks so costs are $n_1 A,n_2 B$ for
masses $A=\sum a_i,B=\sum b_j$. At the pair of sites use the direct
sum of their test planes. Repeat the first network with conductances
and forces multiplied by $b_j$, the second by $a_i$. The polytope
at a positive pair is the product, since area vectors acquire exactly
the other volume as multiplier. Thus mass is at least $AB$ and cost
$(n_1+n_2)AB$. Zero multipliers may be omitted. For an interval $I$
use the same prism construction with old conductances and loads scaled
by $|I|$ and two added vertical loads $\pm a_i$ at each site.
This gives $C_{k+1}(K\times I)\le |I|C_k(K)$ for $k\ge2$.

Cut into slabs over a grid. Each slab lies in the product of its
interval with its transverse projection. The projected bodies converge
to $K_t$ at interior heights by compactness and interpolation toward
points on each side. The resulting piecewise constant transverse
capacities are bounded and converge there by continuity. Dominated
convergence proves the last claim.
\end{proof}

In particular in fixed codimension $m$ the ratios
$C_n(B^{n+m})/\omega_n$ are nonincreasing in $n$. For $n\ge3$,
any limiting direction measure of the loads, weighted by length
and normalized by $R_K=nM$ on a minimizing sequence, satisfies
\begin{equation}\label{gc:eq:facet}
 \sigma(\{u\})\le C_{n-1}(F_u)
\end{equation}
at a facet $F_u$ of outer normal $u$, and has no atom at any other
direction. Indeed lengths are bounded in sum by the inradius estimate.
Cut off thickness $\delta$ in direction $u$. The decrease of support
cost against the limiting measure is at least $\delta\sigma(\{u\})$.
Using the original networks on the smaller body gives a capacity
decrease at least $\delta\sigma(\{u\})+O(\delta^2)$ by expanding
the quotient. The cut and slice bounds control this decrease by the
integral of the transverse capacities. Sections converge to the exposed
face, by interpolation with an interior point. For a lower-dimensional
face choose an $(n-1)$-projection containing a transverse direction
of vanishing width and use the one-site bound. This proves
\eqref{gc:eq:facet} and the assertion on atoms.

\paragraph{One fixed load per facet.}
For $n\ge3$ define $S_b(F)$ for balanced loads on $b$ marked leaves
as the supremum of the simplex volumes over the reduced networks
of Lemma~\ref{gc:lem:simplex}, allowing any number of interior sites.
For every nonnegative $a$ by $b$ matrix $A$ of column sums one,
\[
 S_a(AF)\le S_b(F).
\]
Indeed turn the $a$ leaves into unmarked ports, connect port $i$
to hub $j$ with conductance $A_{ij}/L$ when positive, and attach one
new leaf by a unit wire to each hub. For scalar input $x$ keep the
old solution for $Ax$ and give hub and leaf values $Lx_j,(L+1)x_j$.
The imbalances are $O(1/L)$ and correcting them changes each
current by $O(1/L)$ as in the splitting argument. Split ports
and hubs into trivalent trees by large conductances. These contribute
no volume since $n+1>3$. This proves the assertion on a basis of
balanced loads simultaneously. Parallel splitting preserves the
supremum by applying this inequality both ways.

For a polytope $K$ with unit facet normals $u_j$ and levels $h_j>0$
after translation, $b$ facets in all, it follows that
\[
 (n C_n(K)^{1/n})^{-q}
 =\max\left\{ S_b((\alpha_j u_j)_j):
  \alpha_j\ge0,\ \sum\alpha_j u_j=0,\ \sum h_j\alpha_j=1\right\}.
\]
Indeed split each old load among the active normals at a supporting
point. This preserves support cost. Sum the coefficients for each
normal to get $\alpha_j$. Dividing each column of coefficients by
its sum, arbitrarily filling zero columns by probabilities, realizes
the original loads as $AF$. For attainment on this compact set put
$E_b=\mathbf1^\perp\subset\mathbb R^b$ and associate to a graph the
measure on $n$-planes in $E_b$
\[
 \tau=\sum_i a_n\operatorname{Jac}_n(T_i)^p\,\delta_{\operatorname{row}T_i}
\]
omitting deficient maps. The mass functional on $F$ equals
$\int\operatorname{Jac}_n(UF)^p\,d\tau(U)$ using orthonormal row
bases $U$. The measure masses are bounded by taking $F$ an orthonormal
basis of $E_b$ in columns and using positivity of ball capacity there.
The kernel is jointly continuous on bounded closed load sets and
the compact Grassmannian. Maximizing on the weak closure thus gives
a continuous $S_b$. This yields a fixed optimal load list along an
approximating sequence. The long links used above give no control
of the resistance moments below.

\subsection{Thick products in arbitrary codimension}\label{gc:sec:thick}

\begin{theorem}\label{gc:thm:thick}
For $n\ge2$, $m\ge1$, let $L=\sqrt{m+2}$, $\epsilon=1/(10L)$,
and let $D\subset\epsilon B^n$ be a convex body. If
$D\times LB^m\subset K\subset D\times\mathbb R^m$, then
$C_n(K)=|D|$. The infimum of total projection volumes and that
of maximal parallel section volumes over finite convex partitions
with individual test planes both equal $|D|$.
\end{theorem}

\begin{proof}
Give $x$ Lebesgue measure on $D$ and independently give $Z$ uniform
probability on $LB^m$. Put $y=\sqrt{1-|x|^2}\,Z$. The resulting
measure in $K$ has mass $|D|$ and density bounded by
$[\omega_mL^m(1-\epsilon^2)^{m/2}]^{-1}$.
We prove that each orthogonal $n$-projection $Cx+Sy$,
$CC^T+SS^T=I$, has density at most one.

First assume $C$ invertible and $\|B\|_{\rm op}\le\delta=1/(2L)$
for $B=C^{-1}S$. For fixed $v=BZ$ the map before applying $C$ is
$w=x+v\sqrt{1-|x|^2}$, with $|v|\le1/2$, $|w|\le3/4$.
Solving $|w-\lambda v|^2+\lambda^2=1$ for its unique positive
root and inverting the determinant $1-x\cdot v/\lambda$ gives
\[
 \frac{1}{1+|v|^2}\left(1+
 \frac{w\cdot v}{\sqrt{(w\cdot v)^2+(1+|v|^2)(1-|w|^2)}}\right).
\]
This is positive on $|w|<1$. Drop the indicator of membership
of the inverse point in $D$ and average over opposite $v$ to cancel
the odd term. Since $\mathbb E ZZ^T=I$, the density before applying
$C$ is bounded by
\[
 \mathbb E(1+|BZ|^2)^{-1}\le1-\|B\|_{\rm HS}^2/2
 \le\det(I+BB^T)^{-1/2}=|\det C| .
\]
Here $(1+t)^{-1}\le1-t/2$ on $[0,1]$ and
$\log\det(I+BB^T)\le\|B\|_{\rm HS}^2$.

Otherwise diagonalize the row Gram matrices and use orthogonal
input coordinates so the rows are $c_i x_i+s_i y_i$ with
$c_i^2+s_i^2=1$, $c_i,s_i\ge0$. Omit $y_i$ for $s_i=0$.
At least one $s_i\ge\eta=\delta/\sqrt{1+\delta^2}$.
Choose the $y_i$ coordinates in all $k\ge1$ such rows and $x_i$
elsewhere. The determinant on the chosen variables is at least
$\eta^k(1+\delta^2)^{-m/2}$. The others range over
$\epsilon B^k\times L B^{m-k}$, giving density at most
\[
 \left(\frac{1+\delta^2}{1-\epsilon^2}\right)^{m/2}
 \frac{\omega_k\omega_{m-k}}{\omega_m}
       \left(\frac{\epsilon}{\eta L}\right)^k<1.
\]
Indeed $\omega_j/\omega_{j-1}\ge1/\sqrt j$ by slicing at
$|t|\le1/\sqrt j$, with $\omega_0=1$. Thus the volume ratio
is at most $(2L)^k$ and $1/\eta\le3L$. The last two factors
are at most $(3/5)^k$, and the first at most $\exp(27/200)<3/2$.
This proves the projection assertion by summing over the pieces.

\paragraph{From projections to sections.}
We show that any convex body $C$ with plane $P$ can be partitioned
by binary cuts with total projection cost arbitrarily close from
above to $A_P(C)$ or smaller. First take a polytope and coordinates
$(x,y)\in P\oplus P^\perp$ with maximizing offset zero.
Any cut $v\cdot x=t_0$ of the largest section into volumes $a,b>0$
extends to an affine cut $v\cdot x=t(y)$ with both child sections
still maximizing there. Indeed in $(y,t)$ the two sets where the
lower piece has volume $>a$ or the upper piece has volume $>b$
are convex by Brunn--Minkowski and disjoint. Their projections
overlap on an open set by interpolating the maximizing section
slightly toward an open ball of interior offsets. They contain
opposite vertical rays over that overlap. Separation gives an
affine graph $t(y)$ between them, with $t(0)=t_0$ by strict increase
of lower volume through a proper cut. Continuity in $t$ puts the
graph outside both strict sets.

Apply this to a binary subdivision of the section into simplices
as in Lemma~\ref{gc:lem:simplex}. On a leaf with maximal section
a simplex of facet normals $a_j$, levels $c_j$ and areas $w_j$,
we can take supporting inequalities $a_j\cdot x+b_j\cdot y\le c_j$
with $\sum w_j b_j=0$. Indeed let $B_j$ be the convex hull of the
slopes of constraints active on that facet, normalized to unit
horizontal normal. Let $L$ be the cone of active pure offset normals.
For any direction $v$ with $L\cdot v\le0$, the right volume derivative
is $-\sum w_j h_{B_j}(v)$ by integration in facet strips, since
lower-dimensional contacts cost $o(t)$ and the tightest constraint
in each group determines the displacement. Maximality and separation
give $0\in\sum w_jB_j+L$. Add the selected element of $L$ divided
by $w_1$ to the first slope. Since the unique dependence of the
simplex normals is $\sum w_j a_j=0$ up to scale, we obtain
$b_j=T^Ta_j$ for a linear map $T$. Thus $(x,y)\mapsto x+Ty$
maps the leaf onto the simplex. Orthogonal projection perpendicular
to its kernel has volume equal to the simplex volume divided by
$\sqrt{\det(I+TT^T)}$.

For general $C$ approximate from outside by decreasing polytopes.
Their section maxima converge by compactness of offsets and reverse
Fatou. Repeat the cuts on $C$ and use projection monotonicity.
Refining all cells this way yields the section assertion. The
capacity bound follows by Lemma~\ref{gc:lem:allocation}, and testing
the base plane gives all reverse inequalities.
\end{proof}

\subsection{The limiting first moment}\label{gc:sec:moment}

Fix finite $d\ge n\ge3$. Normalize a minimizing sequence of connected
simplex networks by $R_K=nM$ and electrical energy
$\sum_e R_e|w_e|^2=1$ with $R_e=1/c_e$, summing unoriented edges once.
First scale the currents so $M$ equals the quotient, then rescale
all resistances and positions together keeping currents unchanged.
For each positive simplex of diameter $d_i$ put
\[
 k_i=\frac{d_i^2}{MV_i}\sum_{e\ni i}3c_e,\qquad
 \nu_j=\sum_{i:V_i>0}(V_i/M)\delta_{k_i}
\]
in network $j$. The \emph{limiting first-moment hypothesis} is
that on a subsequence $\nu_j$ converge weakly to a probability
on $[0,\infty)$ of finite mean. This does not require uniform
integrability of the original laws. Existence of such a minimizing
sequence for the general ball is open here.

\begin{theorem}\label{gc:thm:moment}
Under this hypothesis there are a plane measure $V$ of mass
$C_n(K)$, a measure $\Lambda$ of supporting unit forces and a closed
set $G$ as in Subsection~\ref{gc:sec:density}, satisfying
\eqref{gc:eq:variation} and both versions of \eqref{gc:eq:cutoff}.
The direction marginal of $\Lambda$ is a subsequential limit of the
external directions weighted by length. Before redistribution the
limiting terminal measure is a weak limit of atoms, one per terminal.
Each nonzero atom either persists or is replaced by ordinary area on
one simplex facet in the same direction.

Consequently $C_n(B^d)=\omega_n$ under the hypothesis for the ball.
The same conclusion follows from the hypothesis separately on
polytopes approaching the ball, or caps approaching level one.
Levels approaching zero suffice for exact capacity on all nonpositive
caps. No common bound on the different limiting means is required.
\end{theorem}

The last conclusions follow from Lemmas~\ref{gc:lem:dense}
and~\ref{gc:lem:pole} and Corollary~\ref{gc:cor:closure} below.

\paragraph{The selected pressure field.}
Translate $K$ so $rB^d\subset K\subset R B^d$ with $r>0$.
Orient all edges. Denote by $W$ the current matrix,
$\mathcal R=\operatorname{diag}(R_e)$ and $D$ the head-minus-tail
difference. Thus $D^TW$ is incoming minus outgoing and equals the
external load. Use the norm $\|Y\|_{\mathcal R}^2=\langle Y,\mathcal RY\rangle$.
Fix $T\ge1$ and select $I=\{i:V_i>0,\ k_i\le T\}$. Put
\[
 C=C_n(K),\quad \delta=1-(C/M)^{1/n}+\nu_j((T,\infty)),
 \qquad B_2(T)=\int_{[0,T]}k^2\,d\nu_j(k).
\]
At a selected simplex let $h_{ie}$ be the centroid of facet $e$
minus that of a distinguished last facet, and use zero at other sites.
Write $H_e=h_{ie}-h_{je}$ for the edge from $i$ to $j$.
We claim there are $p_i\in K$ with
\begin{equation}\label{gc:eq:polar}
 \|H-Dp\|_{\mathcal R^{-1}}^2\le C_*[T\delta+B_2(T)/T] .
\end{equation}
In these estimates $C_*$ denotes constants independent of the network
and threshold for $M$ near $C>0$ and small $\delta$.

Let $J_i$ extract the first $n$ signed outgoing rows, put
$W_i=J_i W$ and $A_i=V_i(W_iW_i^T)^{-1}$. The divergence theorem
gives $\sum_e w_{ie}\otimes h_{ie}=V_iP_i$, so the first $n$
offsets are the rows of $A_iW_i$, and $H=\sum_I J_i^TA_i W_i$.
Thus entries of $A_i$ are bounded by $d_i^2/V_i$ and
$\sum_I J_i^TA_i J_i\preceq C_*T\mathcal R$.
For a perturbation $B$ of the first rows let $V_i(B)$ be the volume
using the negative sum for the last row. Both
$(n-1)(V_i(B)-V_i)$ and
$n(V_i^{1/n}V_i(B)^{1/q}-V_i)$ are bounded below by
\begin{equation}\label{gc:eq:taylor}
 \langle A_iW_i,B\rangle-C_*\operatorname{tr}(B^TA_iB).
\end{equation}
Divide by $V_i$ and left multiply the rows by $(W_iW_i^T)^{-1/2}$.
This gives Taylor bounds at orthonormal rows for two powers of the
Jacobian, valid also far from them by increasing the quadratic
constant using nonnegativity of volumes.

For an electrical $Y$ (meaning $\mathcal RY$ is a gradient), use
$W+tY$ with additional loads $tD^TY$. At selected sites group the
new force with the distinguished slot. This only lowers the volume
since support functions are subadditive. H\"older and the definition
of capacity give
\[
 nM+t\sum h_K((D^TY)_i)\ge
 (C/M)^{1/n}\sum_I n V_i^{1/n} V_i(tJ_iY)^{1/q}.
\]
By \eqref{gc:eq:taylor}, optimizing the errors
$O(\delta/t+Tt\|Y\|_{\mathcal R}^2)$ gives
\[
 \langle H,Y\rangle\le \sum h_K((D^TY)_i)
              +C_*\sqrt{T\delta}\,\|Y\|_{\mathcal R}.
\]
The prefactor error uses
$|\langle H,Y\rangle|\le C_*\sqrt T\,\|Y\|_{\mathcal R}$
by Cauchy and $\sum_I\operatorname{tr}(W_i^TA_iW_i)\le nM$.

\paragraph{Variations by complete graphs.}
Let $Z$ be the circulation with
$\langle\mathcal R Z,Y\rangle=\langle H,Y\rangle$ on all
circulations $D^TY=0$. Trim resistance $R_e/3$ at each selected
end, and replace each trimmed star by the complete graph on its
$n+1$ ports. Write $q_j$ for the reciprocal trimmed resistances,
$Q=\sum q_j$, and start with conductances $d_{jl}=q_j q_l/Q$,
obtained by eliminating the center. Write $B$ for the clique
Laplacian grounded at the last port. Its inverse is the energy matrix
on the first $n$ outgoing rows. For arbitrary positive conductances
the total new volume at these ports equals the old simplex volume
of the retained current pattern times
\[
 L(d)=\sum_j\left(\frac{\prod_{l\ne j}d_{jl}}{\det B}\right)^p .
\]
Indeed ground at port $j$. Internal current rows there are obtained
from the other outward loads by the grounded inverse and the diagonal
conductances, and all grounded determinants coincide.
Initially the terms are $q_j/Q$, by direct star elimination.
The logarithmic derivative of the numerator sum
$\sum_j(\prod_{l\ne j}d_{jl})^p$ in $\log d_{ab}$ is
$p(q_a+q_b)/Q$. This equals that of $(\det B)^p$ by differentiating
the determinant, since the effective resistance is $1/q_a+1/q_b$.
Thus $L=1$ and its first derivatives vanish initially.

Change $B_i^{-1}$ to $B_i^{-1}-t A_i$ with $t=c_*/T$ for a small
fixed $c_*>0$. Conductances stay positive and
$|L_i-1|\le C_*t^2 k_i^2$. In fact the ungrounded Laplacian $B_0$
has absolute row sums at most $2q_j$. Pad $A_i$ by a zero last row
and column. The inverse expansion
$B_0+tB_0A_iB_0+\cdots$ has the required grounded block and zero row
sums. The order-$l$ coefficient at $a,b$ for $l\ge1$ is bounded by
$2^{l+1}q_a q_b(d_i^2/V_i)^l Q^{l-1}$. Thus relative changes are
$O(t k_i)$. The logarithm of the tree polynomial $\det B$ is a log
sum of exponentials in log conductances, with bounded first and
second derivatives by the mean and covariance of the tree indicators.
The numerator has the same bounds, proving the stated error.

The retained change $\Delta$ is a circulation. Minimizing the new
energy first in the cliques and then on retained currents gives
\[
 \langle\mathcal R\Delta,Y\rangle
 =t\langle H,Y\rangle+t\sum_I\langle A_iJ_i\Delta,J_iY\rangle
\]
for every circulation. Thus $\|\Delta\|_{\mathcal R}\le
2t\|Z\|_{\mathcal R}$ and $\langle H,\Delta\rangle\ge
(t/2)\|Z\|_{\mathcal R}^2$ for sufficiently small $c_*$.
Multiply \eqref{gc:eq:taylor} in its volume form by
$1-C_*t^2k_i^2\ge1/2$. A loss in the linear term is bounded by
$C_*(t^2 k_i^2 V_i+\operatorname{tr}((J_i\Delta)^TA_iJ_i\Delta))$
by Cauchy and Young. Absorb the summed quadratic terms
$O(T\|\Delta\|_{\mathcal R}^2)$ in the linear gain. Since the loads
are unchanged, $M_{\rm new}\le M(M/C)^p$. Hence
\[
 t\|Z\|_{\mathcal R}^2\le C_*[\delta+t^2 B_2(T)] .
\]
Every edge field splits $\mathcal R$-orthogonally into a circulation
and an electrical current with unchanged divergence. The electrical
estimate and the last bound control the pairing with $H$ by the
support function of $\{Dp:p_i\in K\}$ plus the norm error of
\eqref{gc:eq:polar}. Convex separation proves that estimate.

\paragraph{Choice of scales.}
For increasing continuity thresholds $T$ of the limiting law $\nu$,
both $T\nu((T,\infty))$ and $T^{-1}\int_{[0,T]}k^2\,d\nu$ tend
to zero by integrability. Choose a diagonal subsequence increasing
$T$ slowly so $T\delta+B_2(T)/T\to0$ and the selected first moments
converge to $\int k\,d\nu$. The latter implies uniform integrability
on the selection by subtracting fixed truncations.
In particular for $z_{ie}=p_i+h_{ie}$,
\[
 \sum_{e=ij}|w_e||z_{ie}-z_{je}|\le\|H-Dp\|_{\mathcal R^{-1}}=o(1).
\]
Pairing $H$ with $W$ gives $n\sum_I V_i$, so
$\sum_{\ell}(h_K(f_\ell)-f_\ell\cdot p_\ell)\to0$.
The terminal measures at $(p_\ell,f_\ell/|f_\ell|)$ weighted by
$|f_\ell|$ therefore have a limiting supporting measure $\Lambda_0$
along a subsequence. Their masses are bounded by $nM/r$.

Order sites by decreasing volume, passing to subsequences at every
fixed index. A positive limiting volume defines a macroscopic site.
Such sites have bounded $k_i$ by tightness and are eventually selected.
Their currents are bounded by the electrical cut estimate in the
proof of Lemma~\ref{gc:lem:simplex}. Nonzero
limiting exterior norms give convergence after extraction of the
planes, simplices based at their last facet centroids, and all their
face vectors. The corresponding conductances are bounded above by
the $k_i$ bound and below by $|w_e|^2$ since energy is one.
Put $a_i=\sum_{e\ni i}|w_e|$, $E_i=\sum_{e\ni i}R_e|w_e|^2$.
Cauchy and $a_i\ge c_n V_i^{1/q}$ give
\[
 d_i a_i\le\sqrt{M k_iV_i E_i/3},\qquad
 d_i^2a_i\le C_* k_i V_i^{1/n} E_i .
\]
Thus $\sum_I d_i a_i$ is bounded. The tail on $k_i>L$ tends to
zero uniformly as $L\to\infty$ by uniform integrability and
$\sum E_i\le2$. On $k_i\le L$, $V_i\le v$, the sum of $d_i^2a_i$
is $O(L v^{1/n})$. Consequently
\begin{equation}\label{gc:eq:tail}
 \lim_{v\downarrow0}\limsup_j
 \sum_{i\in I,\ V_i\le v}a_i\min(d_i,d_i^2)=0 .
\end{equation}
Let $\mu_0$ be the limiting measure of weights $V_i$ at $(p_i,P_i)$
after subtracting the macroscopic atoms with their multiplicities.
It is positive by subtracting finite initial segments first.
For bounded smooth $Y$ with bounded first and second derivatives,
telescoping at the two ends of each edge and Taylor expansion yield
\begin{equation}\label{gc:eq:coarse}
 \int P:DY\,d\mu_0+\sum_i\sum_{f\text{ facet of }i}w_{if}\cdot Y(z_{if})
   =\int v\cdot Y\,d\Lambda_0 .
\end{equation}
The sum here and below is over limiting macroscopic sites and is
absolutely convergent grouped by site, by $\sum d_i a_i<\infty$.
The Taylor remainder at a selected site is bounded by
$C_Y a_i\min(d_i,d_i^2)$, so \eqref{gc:eq:tail} accounts for the
entire microscopic remainder. A rigid common translation of the
limiting labels and the test functions preserves this equation.

\paragraph{Cuts and routing of perturbations.}
Let $m_i=V_i/M$ and $b_i$ be the external support cost at $i$
divided by $nM$, now two probability weights.
For $\chi_i\ge0$ use Lemma~\ref{gc:lem:allocation} with demands
proportional to $V_i\chi_i^q$ summing to $C$, by limits at zero.
Weight the original support sums by $\chi_i$ and cancel the common
smaller weight on each internal pair. This gives
\[
 nM(C/M)^{1/n}\left(\sum m_i\chi_i^q\right)^{1/q}
 \le nM\sum b_i\chi_i+R\sum_{e=ij}|w_e||\chi_i-\chi_j|.
\]
For any set $S$ of sites put $\tau(S)=\sum_{e\text{ crossing }S}|w_e|$,
$\varepsilon=1-(C/M)^{1/n}$. If $a=m(S)\le1/2$, applying this
to both indicators gives
\[
 a^{1/q}+b(S)\le C_*[\tau(S)+\varepsilon] .
\]
Indeed add the bounds and use $(1-a)^{1/q}\ge1-a$ and
$a\le2^{-1/n}a^{1/q}$, then use the complement alone for $b$.
Every cut separating two fixed macroscopic vertices thus has
$\tau(S)$ bounded below. For a scalar potential $h$ the integral
of $\tau$ over level cuts is
$\sum |w_e||D_eh|\le\|Dh\|_{\mathcal R^{-1}}$ by unit energy.
Testing potentials with differences one between these sites gives
a uniform effective resistance bound for that pair. The same holds
for points inserted in fixed proportions along their incident edges
because $R_e\le |w_e|^{-2}$. For any $m$-median $h_0$ the two tails
$|h-h_0|\ge L$ have combined $(m+b)$-mass at most
$C_*[\|Dh\|_{\mathcal R^{-1}}/L+\varepsilon]$ by choosing cuts
between the median and each tail. Thus spatial positions $X_i$ are
tight after coordinate median translation. Retain $X_i$ in both
limiting laws $\mu_0,\Lambda_0$, suppressing this coordinate in
pressure-only formulas.

A balanced scalar load $\rho$ bounded by $D(m_i+b_i)$ therefore
has an electrical realization to $\ell^1$ error $O(D\varepsilon)$
with energy norm $O(D)$. Indeed evaluate its sum on either cut
by the smaller side in $m$, then integrate in the threshold to get
\[
 |\langle h,\rho\rangle|\le C_*D
       (\|Dh\|_{\mathcal R^{-1}}+\varepsilon\operatorname{osc}h).
\]
The right side is the support function of divergences of the
corresponding energy ball plus a balanced error ball of radius
$2C_*D\varepsilon$. Apply separation and minimize energy at fixed
divergence. Apply coordinatewise for vector inputs. Bounded loads
at a fixed finite set of inserted points are also allowed by moving
them first to a macroscopic site, then back by the resistance bound.

\paragraph{Chords, supporting bodies and a common translation.}
Take $t\downarrow0$ with $\delta=o(t)$, $Tt\to0$.
For an old electrical correction $\Delta$ of energy norm $O(t)$,
\eqref{gc:eq:polar} gives
$\langle H,\Delta\rangle=\sum p_i\cdot(D^T\Delta)_i+o(t)$.
After grouping new slots at the last facet, \eqref{gc:eq:taylor}
bounds the change in $(n-1)M$ below by this pairing up to
$O(Tt^2)+O(\delta)=o(t)$. Inserting a point strictly inside a fixed
macroscopic arm preserves this estimate. Give it the centroid label
from the macroscopic end, so the same discrepancy occurs on a fixed
fraction of the original resistance.

At a fixed limiting simplex $S_i$ keep the new slots $g_j$ separate
when their total length is $O(t)$. In addition to the pairing one
can count $\sum_j h_{S_i-p_i}(g_j)+o(t)$ in the lower bound.
Indeed project to the old span and adjust the lengths of the first
$n$ perturbed old vectors by factors $1+O(t)$ to balance them with
the last. Uniform invertibility permits this. Apply the ordinary
simplex derivative and undo the length adjustment by comparing the
two support sums at the minimizing unit-volume body for the new
list. These minimizing bodies converge up to translation to the
old unit-volume simplex by compactness, uniform positive spanning
and uniqueness by equality in Brunn--Minkowski. Thus the support
difference of order $O(t)$ is evaluated there with error $o(t)$.
The derivative of $(n-1)V$ in the raw unit-volume support infimum
is $V^{1/n}$, restoring the actual scale. The adjustment terms cancel
since each old vector supports its centroid. This proves the claim.

At an inserted point on an arm with limiting current $A u$,
$A>0$, $|u|=1$, label $y$, give an extra slot $t g+o(t)$.
Add $n-2$ opposite load pairs of length $\lambda t$ in mutually
orthogonal directions perpendicular to this slot and the old current.
Keep one of each pair separate and group the rest with one old
segment. The exterior formula gives new volume at least
\[
 t a_n(A|\Pi_{u^\perp}g|)^p\lambda^{1-p}+o(t).
\]
An added support cost $tL+o(t)$ permits at most $tL+o(t)$ increase
in $(n-1)M$ by the definition of $C$. Deduct the cost
$2R(n-2)\lambda t$ of the pairs and maximize over $\lambda$ to
obtain the extra support of a transverse disk of radius
$c_K A$, with $c_K=a_n^{n-1}/(2R)^{n-2}$, in units of $t$.

Consider the family consisting of the limiting simplices, the pressure
points of the joint microscopic and terminal supports, and these
transverse disks centered at $y$. For any finite selection $D_j$
and vectors $\sum g_j=0$, one has
$\sum h_{D_j}(g_j)\le\sum h_K(g_j)$.
Indeed route loads $tg_j$ as above, using separate inserted fractions
for repeated requests. At support points distribute each load
according to the corresponding probability law restricted to a
fixed small neighborhood and normalized. These restrictions have
bounded densities for each fixed neighborhood by weak convergence.
The routing errors cost $o(t)$, the pressure pairing gives the base
values, and the preceding two improvements give the supports.
Shrink neighborhoods after passing to the limit.
Finite-dimensional separation now gives a common translation placing
all the sets in $K$. Otherwise finitely many inequalities
$z\cdot g\le h_K(g)-h_{D_j}(g)$ would fail and admit a nonnegative
balanced combination violating the bound. Compactness follows by
including signed coordinate directions at one object.
The translated terminal measure is still supporting since it is
balanced and the integrated support gap remains zero.

The same variations compare two points $(X,D_1),(X',D_2)$ with
their limiting pressure bodies. Namely
\begin{equation}\label{gc:eq:chords}
 h_{D_1}(X'-X)+h_{D_2}(X-X')\le0.
\end{equation}
Use new links of conductances $t\pi_{ij}$ where $\pi$ is the product
of two neighborhood probabilities as above or point masses on fixed
sites. The planned currents $t\pi_{ij}(X_j-X_i)$ have balanced
divergence of size $O(t)$ dominated by these laws on fixed bounded
spatial sets. First route the negative of this full planned divergence
on the old graph. By the median estimate the change in positions, up
to translation, tends to zero in probability and at the fixed sites.
Keep this routed correction and all old edges. Discard only the
proposed new links touching sites where the change exceeds a slowly
vanishing bound. This loses $o(t)$ current. Using the corrected
positions on the remaining new links changes currents by $o(t)$ in
total. Close the residual imbalances by external loads of total length
$o(t)$, allowed at any vertex in the capacity comparison.
The two support evaluations just proved, with new
links counted as slots, give \eqref{gc:eq:chords} in the shrinking
neighborhood limit. The inserted points can approach either endpoint
by continuity.

In particular for an arm $X+[0,L]u$ with centroid $y$, the support
points $(x,z)$ of the microscopic measure satisfy
\[
 (x-X)\cdot z\ge h_{S_i}(x-X),\qquad
 (x-X-su)\cdot(z-y)\ge c_K A|\Pi_{u^\perp}(x-X)|\quad(0\le s\le L).
\]
If $|z-y|<c_K A/2$, put $h=u\cdot(z-y)$, $r=u\cdot(x-X)$,
$v=\Pi_{u^\perp}(x-X)$. Then both $rh$ and $(r-L)h$ dominate
$c_K A|v|/2$. Negative $r$ is impossible for sufficiently small
$|z-y|$, since $|v|/|r|$ would tend to zero and the first inequality
would fail at another facet centroid of $S_i$.

The microscopic volume gives zero mass to every spatial affine
$k$-plane with $k<n$. Indeed let $Q$ project perpendicular to it,
and truncate the perpendicular displacement by nearest projection
to the ball of radius $2\eta$. Testing the electrical equations
with this map bounds $\sum R_e |Q w_e|^2$ on edges in that tube
by $O(\eta)$, since all edge terms are nonnegative by monotonicity.
At selected vertices in the $\eta$-tube with neighbors in the larger
tube, $(n-k)V_i\le d_i\sum_{e\ni i}|Qw_e|$ by the centroid identity.
Cauchy and bounded $\sum_I d_i^2\sum_{e\ni i}c_e$ give total volume
$O(\sqrt\eta)$. For the remaining vertices charge a wire of length
at least $\eta$. Such wires have summed current lengths at most
$1/\eta$ by energy one. At $d_i\le h$ the charged volume is at most
$2h/(n\eta)$ by the pyramid bound $nV_i\le d_i|w_{ie}|$.
For fixed $h>0$ the microscopic remainder with $d_i>h$ vanishes
by \eqref{gc:eq:tail}. Let $h\downarrow0$ then $\eta\downarrow0$.
Thus off a null set $h=u\cdot(z-y)>0$ and $r>L$ in the preceding
arm comparison.

\subsection{Transverse sections of wires}\label{gc:sec:interpolation}
For the next argument a body has $k$-allocation capacity at least $b$
if it supplies the sets of Lemma~\ref{gc:lem:allocation} in dimension
$k$ for every finite test with demands summing to $b$. This property
passes to Hausdorff limits by compactness for each test. Call the
pairwise comparisons in that lemma monotonicity.

\begin{lemma}\label{gc:lem:interpolation}
Fix a network and $s>0$ with $L=R_K-nsM>0$ and $b=C-s^nM>0$.
There are simultaneous monotone allocations of vertex volumes
$s^n V_i$ and, at every interior site of an edge of current magnitude
$A$, a convex set in a transverse hyperplane with $(n-1)$-allocation
capacity at least $bA/L$. All sets are contained in $K$.
\end{lemma}
\begin{proof}
Start with finitely many groups $g$ at distinct interior edge points
$Y_g$, away from old sites. In each prescribe a transverse test with
sites $u_l$, planes $Q_l$ and shares $\lambda_l$.
For any positive probability vector $\alpha_g$, use the $n$-allocation
with old demands $s^nV_i$ and new demands $b\alpha_g\lambda_l$ at
$Y_g+\eta u_l$, adding the edge direction to $Q_l$.
Let $\eta\downarrow0$, retaining the internal comparisons by dividing
by $\eta$. Zero vertex demands are obtained by approximation.
The axial ranges of the groups on each edge are ordered between its
endpoint sets. If $d_g$ denotes their widths then
$\sum A_{e(g)}d_g\le L$, since summing the old support tests gives
at least $nsM$ and at most $R_K$ minus all current-weighted axial gaps.
In each new set take a largest transverse slice $D_{gl}$.
Then $B_g=\min_l |D_{gl}|/\lambda_l\ge b\alpha_g/d_g$.

For configurations of these slices and old sets with the required
comparisons, $\sum_g\alpha_g A_{e(g)}/B_g\le L/b$ is thus attainable
for every $\alpha$. The upward set of finite upper bounds for
$(A_{e(g)}/B_g)_g$ is closed by compactness and convex by Minkowski
interpolation, since $B_g^{1/(n-1)}$ is concave. Separation by a
nonnegative probability vector gives one configuration with every
ratio at most $L/b$ (zero coefficients follow by approximation).
To put all slices of a group at the same height repeat each group
at $N$ nearby sites. One copy has height range at most
$\operatorname{diam}(K)/N$ by order. Retain it, let $N\to\infty$
and collapse the sites to the prescribed ones. Finally place a
countable dense family of tests densely on each wire and use a
diagonal limit. At any interior site take the closed convex hull
of all limit points from the left. The height is unique by order,
and approximating each finite test from the left proves its capacity
by compactness. Comparisons between distinct sites pass to the limit.
\end{proof}

For normalized near-minimizers take $s=1-h$ with $M-C=o(h)$.
Then $b/L\to1$ and the sum of all support excesses at old sites,
current-weighted axial gaps and external support deficits is $nMh$.
In particular these gaps vanish on nonvanishing currents. After
a chord perturbation of order $t$ with deficit $o(t)$, choose
$M-C=o(h)$ and $h=o(t)$ after normalization, so the gap vanishes
also on a chord with magnitude comparable to $t$.

\paragraph{Continuation on a ray.}
At a limiting macroscopic star put its center at zero, with
displacements $v_j$, conductances $c_j$, currents $c_jv_j$,
simplex $S$ of volume $V$ in the span $P$, and transverse tests
$D_j$ at $t_jv_j$, initially $0<t_j<1$. These are auxiliary
allocations, distinct from the polar labels.
Vanishing gaps give constant heights $H_j=v_j\cdot D_j$ with
$\sum c_j H_j=nV$ by vanishing support excess.
The inequalities in $P$ with normals $v_l$ and heights $h_{D_j}(v_l)$
define a translate of $\rho_j S$,
$\rho_j=\sum_l c_l h_{D_j}(v_l)/(nV)$, since the only dependence
among $v_l$ is $\sum c_lv_l=0$. The projection of $D_j$ lies in
the $j$th face. The transverse one-site test in $P\cap v_j^\perp$
gives projected area at least $|c_jv_j|$, so $\rho_j\ge1$.
Monotonicity implies
\[
 \frac{h_{D_j}(v_l)-H_l}{t_j}+
 \frac{h_{D_l}(v_j)-H_j}{t_l}\le0 .
\]
Sum with weights $c_jc_l$ to get
$\sum_j(c_j/t_j)nV(\rho_j-1)\le0$. Thus every projection fills
a translate of the corresponding facet. Replace the first test
by any monotone transverse test at $t_1v_1$, $t_1>0$, even beyond
the original arm, of the same height. The argument still gives
$\rho_1\le1$. Its capacity is therefore at most $|c_1v_1|$,
and equality again forces the entire projected facet.

\paragraph{Uniqueness of the transverse plane.}
Suppose a compact convex body $D$ has $k$-allocation capacity at
least $b>0$ and projections $K_1,K_2$ on two $k$-planes $A,B$
which are polytopes of volume $b$, $k\ge2$. We prove $A=B$.
Every successive binary partition of $D$ costs at least $b$ in
maximal parallel sections. Otherwise prescribe leaf demands strictly
above their costs summing to $b$ and use sites separated along each
cut normal on successively smaller scales. In the limit, dividing
each comparison by the first separating scale orders the two
clusters along that normal. One cluster is wholly in its assigned
half-space. Descend to a leaf to contradict its demand.

This comparison restricts to a slice fixing coordinates in a
subspace $H\subset A$ at an interior point of the projected footprint,
with lower bound the volume of the corresponding slice of $K_1$.
Isolate a small cube in $H$ by cuts, testing all outside pieces
with $A$. Their costs are at most their projected volumes in $K_1$.
Inside use the proposed cuts in $H^\perp$ and enlarge each test
plane by $H$. Fubini bounds each cost by cube volume times the
supremal section cost in nearby slices. Shrink the cube, using
continuity of the original slice volume and upper semicontinuity of
the new costs by compactness of offsets and reverse Fatou.
In particular any chord in $K_1$ can be matched in length in every
direction of the ambient slice fixing the perpendicular coordinates
in $A$, including limiting slices by contraction toward an interior
point. This also holds for $K_2$.

Let $W=A\cap B$. The two volume laws project identically to $W$.
Indeed cut in a common direction, testing opposite sides in $A,B$
and then reversing them. Both sums of projected volumes are at least
$b$, forcing equal one-dimensional marginals, hence equality by
Fourier uniqueness. Freeze interior $W$ coordinates. For the residual
polytopes in $A_0=A\ominus W$, $B_0=B\ominus W$ write
$T=\Pi_{A_0}|_{B_0}$, so $\|T\|<1$ if the dimension is positive.
Let $h$ be the smallest width of either polytope, say attained in
the second along a unit $b'$. For unit $a\in A_0$ the first
polytope's longest $a$-chord has length $l(a)$ satisfying
\[
 h\ge l(a)\sqrt{1-|\Pi_{A_0\cap a^\perp}Tb'|^2}.
\]
This follows by taking the normalized projection of $b'$ onto
the available chord slice. The difference polytope contains the
$h$-ball and has radial lengths $l(a)\ge h$. In dimension at least
two, $Tb'=0$ would make it a ball. Otherwise at $a=Tb'/|Tb'|$
the radial length is $h$ and the supporting normal is $a$ by
tangency. At angle $\theta$ to $a$ the radial bound is
$h/\sqrt{1-|Tb'|^2\sin^2\theta}$. A second point of the supporting
face would give length at least $h/\cos\theta$ at small positive
angles. Thus the supporting point is a unique vertex, which remains
maximal under a small tilt of the normal, decreasing width below $h$.
This excludes residual dimension at least two.

Suppose the residual dimension is one. For a common unit direction
$u\in W$ let $m_i(r)$ be the slice centroids of $K_i$ at $u\cdot x=r$
and $a_r$ their common slice area. At two interior levels $s<t$
make the cuts $u\cdot x=r+\epsilon v\cdot x/a_r$, $r=s,t$,
with $v\in A$. Test the outer pieces by $A$, the middle by $B$.
The projected outer upper bounds change to first order by
$\epsilon v\cdot(m_1(s)-m_1(t))$. For a middle translate of offset
$y\in B^\perp$ the upper bound in $K_2$ changes by
$\epsilon v\cdot(m_2(t)+y-m_2(s)-y)$. These expansions are uniform
in bounded offsets by integrating the moving strips and using
continuity of their section moments. Both signs force
$v\cdot(m_1-m_2)$ constant in $r$. Reverse the tests for $v\in B$.
Integration gives the constant as the full centroid difference
paired with $v$. By Fourier uniqueness the centered first moments
also agree over $W$. Thus the residual fibers have constant centers
by independence of the residual lines, and identical lengths.

Translate to zero residual centers. Choose a line in $W$ inside a
region of affine half-length and freeze the remaining coordinates
using the slice comparison. With line coordinate $w$ and unit residual
directions $a,b'$, $g=a\cdot b'$, denote the two residual coordinates
by $x,y$. Locally $|x|,|y|\le l(w)$ in the respective projections.
For nonconstant width arrange $l(w)=cw$ with $c>0$, choosing
$0<s<t$ in this region. Cut at $w=r+\epsilon x/r$, $r=s,t$.
Test the outside in the first plane and the middle in translates of
the plane spanned by $b'$ and $e_w-h\epsilon(a-gb')/(1-g^2)$.
There $x=gy+z_0-h\epsilon w$ with bounded offset $z_0$ and area
factor $\sqrt{1+h^2\epsilon^2/(1-g^2)}$. In the first projection
area below each cut changes by $c^3\epsilon^2+O(\epsilon^4)$
from the triangle formula $cr^2/(1-c^2\epsilon^2/r^2)$, so the
outside changes cancel to second order. In the middle retain just
$|y|\le cw$ and the two cuts. Before the area factor the bound is
the difference at $t,s$ of
\[
 \frac{c(r+\epsilon z_0/r)^2}{(1+h\epsilon^2/r)^2-c^2g^2\epsilon^2/r^2}
\]
by intersecting with $y=\pm cw$. After the area factor, the increment
is
\[
 c\epsilon^2\left[z_0^2(t^{-2}-s^{-2})-2h(t-s)
       +\frac{h^2(t^2-s^2)}{2(1-g^2)}\right]+O(\epsilon^3).
\]
This is strictly negative for fixed small $h>0$. For constant
$l(w)=c$ cut instead at $w=r+\epsilon x$. Outside changes cancel
exactly, while the middle bound is
$2c(t-s)\sqrt{1+h^2\epsilon^2/(1-g^2)}/(1+h\epsilon^2)$, again strictly
smaller than its original area for small fixed $h>0$ and small nonzero
$\epsilon$. Both contradict binary comparison. This proves uniqueness
and hence the matching claim for any two limiting full faces projecting
from the same transverse test.

\subsection{Matching and the pressure of a single arm}\label{ar:sec:arrival}
Call an occurrence of a facet at a macroscopic simplex a slot.
Its spatial arm is the limiting segment $X+[0,L]u$, with $X$ its
star center, $Au$ its outward area vector and $y$ its lifted centroid.
Each spatial arm has $L>0$. A singleton is a centroid with exactly
one slot. The allocation sets in the preceding subsection will be
used only to identify shapes and areas. Their offsets need not agree
with the limiting polar labels.

\begin{proposition}\label{ar:prop:cone}
Each repeated centroid has exactly two slots whose facets coincide
with opposite normals. At a singleton $(X,u,L,A,y)$, all other
slots of centroid $z$ sufficiently near $y$ have, along their full
spatial arms $x=X+su+v$ with $v\perp u$,
\[
 s\ge L,\qquad h=u\cdot(z-y)>0,\qquad
 |v|\le 2h(s-L)/(c_K A).
\]
\end{proposition}

\begin{proof}
If slots share an original edge they have equal limiting centroid by
the mismatch bound. The midpoint test projects to both full facets
by the ray comparison. Uniqueness of the transverse plane then
identifies both facets up to translation and the equal centroids
remove that translation.

On distinct edges compare any two arm points using
\eqref{gc:eq:chords} on the transverse disks. For $D=x'-x$ this gives
\[
 (z-y)\cdot D\ge c_K(A|\Pi_{u^\perp}D|+A'|\Pi_{(u')^\perp}D|).
\]
For $z=y$, varying the fractions shows collinearity, and comparison
with the whole simplex at either center puts the other arm on
its forward ray. Distinct original arms cannot overlap in positive
length on the same line, even with different labels. Indeed subdivide
at two strictly interior common positions and move the two pairs of
new vertices by $o(1)$ to identify corresponding locations.
This costs $o(1)$ in closing loads by the fixed positive sublengths
and bounded conductances. Combine the middle wires, oriented along
the same line, into a single wire of limiting magnitude $A+A'$.
The changed graph still has the old limiting mass and cost by
continuity at the touched stars and the capacity bound.
Apply Lemma~\ref{gc:lem:interpolation} with scales tending to one.
At each inserted vertex the two opposing axial currents have a
common nonzero limiting magnitude after grouping parallel currents.
Vanishing support excess thus gives zero axial width there.
Vanishing gaps on the three consecutive parts put the combined
middle test at the original supporting height. Its transverse
capacity is at least $A+A'$, contradicting the ray bound $A$.
Consequently equal centers and directions cannot occur. Distinct
centers with the same label face each other, so there are at most two.

For two facing arms on a line, at common axial label height, insert
two points at small fixed interior fractions between the centers.
Link them by conductance $t$ with $\delta=o(t)$, $tT\to0$.
If the spatial displacement is $D$ in the finite graph, the added
current is $tD/(1+t\rho)$, with $\rho=O(1)$ the mutual effective
resistance, by solving the scalar two-terminal response in each
coordinate. The correction has energy norm $O(t)$ and no added
loads. Its first-order pairing is $t(y-z)\cdot D+o(t)=o(t)$.
By \eqref{gc:eq:taylor} the new deficit is $o(t)$.
Use the two scales of Lemma~\ref{gc:lem:interpolation} to force
zero limiting axial gap also along the chord. At the inserted sites
vanishing support excess again gives zero limiting axial width from
the two opposing old currents. Thus both auxiliary allocations have
the same supporting height in the common direction. Compare a
transverse test on the near part of each arm to the other star by
the ray bound. This gives $A=A'$ and a single test projecting to
both full facets up to translation. The transverse planes coincide,
proving the pairing assertion when $y=z$.

For $|z-y|<c_K A/2$ the preceding chord inequality gives
$(s-r)h\ge c_K A|v|/2$ for $0\le r\le L$. The whole-simplex
comparison excludes $s<0$ near $y$ as above. An interior point
with $0<s<L$ would force $v=0$, and then the other arm would
overlap the original by continuity and the same inequality along
that arm. Since the arm has positive length, $s\ge L$ everywhere.
If $h=0$, the second arm lies on the forward line. Comparing its
whole simplex to the first arm shows its outward direction is $-u$.
The equal-height argument gives $A'=A$. There are only finitely
many such slots, by $\sum_i a_i d_i<\infty$ and the positive diameter
needed for this fixed area. Shrink the neighborhood at a singleton
to exclude all of them.
\end{proof}

\begin{theorem}\label{ar:thm:no-singletons}
There is no singleton $y\in\operatorname{int}K$.
\end{theorem}

\paragraph{Accumulation and spatial limits.}
Suppose such a singleton exists. Other centroids must accumulate
at $y$. Otherwise in a neighborhood of $y$ equation
\eqref{gc:eq:coarse} gives a first variation for the microscopic
measure consisting of a single nonzero atom. Testing with displacement
from $y$ times radial cutoffs gives ordinary monotonicity centered at
$y$ since the atom pairs to zero. Its mass in radius $r$ is $O(r^n)$,
contradicting the atom by a constant vector cutoff of derivative
$O(1/r)$.

For other approaching arms and almost all microscopic points with
$z\to y$ we have $s\ge L$, $h>0$, $|v|\le C h(s-L)$.
All compare monotonically by \eqref{gc:eq:chords}. If $s\to\infty$,
divide the comparison with a fixed such point by $s$ and use
$v/s\to0$ to obtain $-h'\ge0$, impossible. Any limiting point is
therefore $X+s_*u$, $s_*\ge L$. Comparing it to any fixed primed
point gives
\[
 s_*\le s'+v'\cdot(z'-y)/h'\le s'+C(s'-L)|z'-y|.
\]
Let the primed points tend to another subsequential limit and reverse
the roles to prove uniqueness. Write $x_*=X+s_*u$.

\paragraph{Joint stress.}
Interpolate the spatial and lifted pressure endpoints linearly along
each wire. Weight arclength $dl$ by $A_e u_e\otimes u_e$ with
$A_e=|w_e|$, $u_e=w_e/A_e$ on nonzero edges. Take a vague limit
$\Sigma$ in $(x,z)$, a positive symmetric matrix measure of trace
mass at most one by energy. For smooth compactly supported fields
the same telescoping as in \eqref{gc:eq:coarse} gives
\begin{equation}\label{ar:eq:joint-id}
 \int D_xY:d\Sigma+\int P:D_zY\,d\mu_0+
 \sum_i\sum_f w_{if}\cdot Y(X_i,z_{if})
     =\int v\cdot Y(x,z)\,d\Lambda_0 .
\end{equation}
Indeed the pressure interpolation error is at most
$\|D_zY\|_\infty\sum A_e|z_{ie}-z_{je}|$. Spatial trace mass in a
ball of radius $R_0$ is $O(R_0)$ by testing electrical balance with
nearest projection to that ball, subtracting its center.
The projected measure $u^T\Sigma u$ on the $u$ coordinate is bounded
by a fixed multiple of length measure by the intermediate-level
current cut.

All stress support points also satisfy \eqref{gc:eq:chords}
as point bodies. Here are the routing details. In a fixed spatial
ball attach to each vertex the sum $\lambda_i$ of incident energies
with both endpoints inside. For any vertex set $S$,
$\sum_S\lambda_i\le C_{R_0}[b(S)+\tau(S)]$ by testing with projection
onto the ball on $S$ and zero elsewhere. Internal terms are nonnegative
and counted crossings cost at most $2R_0$ times their current.
Thus the cut, median and routing proofs extend to $m+b+\lambda$.
In any bounded neighborhood of a stress support point take a smaller
one of positive limiting trace. Wires longer than $L_0$ contribute
at most $2R_0/L_0$ inside the ball. On the others a fixed
pressure mismatch threshold $\eta>0$, however small, removes trace
at most $(L_0/\eta)\sum A_e|z_{ie}-z_{je}|=o(1)$.
Subdivide the relevant wires at the midpoints of a sufficiently
fine fixed mesh. A positive total of midpoint weights $\lambda_i$
then lies in the larger neighborhood. Use interpolated pressures
at those sites. This preserves squared mismatch by series addition,
and the Taylor constants grow by only a fixed factor. The subdivided
wires have bounded labels since they meet the neighborhood with
oscillation at most $\eta$. Conditioning on these midpoints and
shrinking neighborhoods in the chord test proves the assertion,
including comparisons with the original disks and simplices.

Restrict $\Sigma$ to $z=y$ and project to $x$, obtaining $\Sigma_y$.
In \eqref{ar:eq:joint-id} take $Y=G(x)\chi_r(z)$ for $G$ vanishing
near $x_*$ and $\chi_r$ equal to one near $y$ and zero outside
$B_{2r}(y)$. For small $r$ coalescence removes all other macroscopic
and microscopic terms, while the terminal term vanishes because
$y$ is interior. Thus $\int DG:d\Sigma_y=-Au\cdot G(X)$.
For $G(x_*)=0$ cut off near $x_*$, using absence of spatial atoms.
Subtracting $G(x_*)$ times cutoffs at infinity gives
$\int DG:d\Sigma_y=Au\cdot[G(x_*)-G(X)]$ in general.
Test with $\Pi_{u^\perp}(x-X)$ using large cutoffs. Positivity
forces $\Sigma_y$ to be axial. The difference of its scalar factor
from $A$ times length on $[X,x_*]$ is finite and invariant under
translation by $u$, hence zero.

\begin{proposition}\label{ar:prop:extended-stem}
Write $Q=I-u\otimes u$, $\tau=u\cdot(x-x_*)$,
$v=Q(x-x_*)$, $h(z)=u\cdot(z-y)$ and let $S$ be the union
of the joint stress and microscopic supports in $(x,z)$ and the
labeled macroscopic arms. In a pressure neighborhood $U$ of $y$
compactly contained in the interior there is a constant $K_0$ with
\[
 |v|\le K_0\tau h,\quad h>0\quad(\tau>0),\qquad
 v=0,\quad h=0\quad(-s_*<\tau<0)
\]
on $S$. At $\tau=0$ one has $v=0$, $h\le0$.
All other macroscopic slots there and almost every microscopic point
there satisfy $\tau>0$, $h>0$.
\end{proposition}

\begin{proof}
We extend the disk comparison along the entire segment to $x_*$.
If $L<s_*$ fix $L<l<s_*$. Use spatial origin $X$ and write
$s=u\cdot x$. Take a closed interval $I\subset(l,s_*)$ of positive
length. On each finite wire take fraction $\lambda_e=\psi_r(z_e)$
of its conductance, with either lifted endpoint $z_e$, and a smooth
cutoff equal to one on $B_r(y)$ and zero outside $B_{2r}(y)$.
Let $b_i$ be the outgoing sum of these fractional currents.
As the graphs advance and then $r\downarrow0$,
\[
 b_X\to Au,\qquad \sum_{i\ne X,\ s(X_i)\le\max I}|b_i|\to0 .
\]
For fixed small $r$ changing to each site's own evaluation costs
$o(1)$ in total by the mismatch. On this spatial side coalescence
leaves only the original slot among fixed positive stars. On the
remaining tail use \eqref{gc:eq:tail} at fixed $r$, then the zero
microscopic mass on this side at nearby pressures and tightness
of the spatial laws. The terminal term vanishes by interiority.

Across every regular slice $s=a$ in $I$, orient crossings upward,
writing $d_e=u\cdot u_e>0$. Summing below the slice gives
$\sum_{\rm cross}\lambda_e A_e d_e=A+o(1)$ uniformly.
On any smaller interval the local axial stress converges, in the
successive limits, to the full axial mass on the central line by
the formula for $\Sigma_y$. One may replace interpolation by
one endpoint since the length of each wire's intersection with
a fixed ball is bounded by the ball's diameter and the
current-weighted mismatch vanishes. Thus outside each fixed transverse
tube the integrated axial sum tends to zero. By Cauchy and
$\int_I\sum_{\rm cross}\lambda_e A_e/d_e\,da\le1$, the same holds
without $d_e$. Inside the tube the transverse trace tends to zero,
so Cauchy gives a regular slice on a diagonal with
\[
 \sum_{\rm cross}\lambda_e A_e
  (|Qu_e|+\min(1,|v(x_e(a))|))\to0,\qquad
 \sum_{\rm cross}\lambda_e A_e\to A ,
\]
where $x_e(a)$ is the crossing point and $1-d_e\le|Qu_e|$.

Remove the fraction $\lambda_e$ on every wire with an endpoint below
this slice. Replace the original slot by one wire of its full finite
current $A_j u_j$ from the origin to $B=l u_j$.
Discard crossings at transverse distance above one. For every other
removed crossing join $B$ to its old upper endpoint $Z_e$ with
conductance $\lambda_e A_e/|Z_e-B|$. The new directions differ from
$u_e$ by $o(1)$ in summed $\lambda_e A_e$ weight, since
$Z_e-B=(a-l)u+v(x_e(a))+l(u-u_j)+d u_e$ for $d\ge0$ and
$a-l$ is bounded below. Thus closure costs $o(1)$ by the preceding
estimates and energy remains bounded. The list at the origin is
unchanged. No other fixed macroscopic site is eventually touched,
since incident currents there have positive limits and distinct labels
from $y$.

Omit touched selected sites except the origin from the Taylor estimate.
Their total volume tends to zero. Indeed for fixed $r$ the small-volume
tail with $d_i>r$ is negligible by \eqref{gc:eq:tail}. If $d_i\le r$
and $|p_i-y|>4r$ a touched edge has mismatch at least $r$, which
pays for the volume by $nV_i\le A_e d_i$. The remaining microscopic
mass tends to zero with $r$ since it has no atom at $y$ by the arm
comparison. Erasing the omitted shifts costs $o(1)$ in squared
conductance norm by uniform integrability of the selected first
moments. Set $p_B=y$ in translated coordinates. Equivalently, for
common translation $z_0$ use $p_B=y-z_0$ in the original coordinates
and evaluate $\psi_r$ at $z_e+z_0$. The new links have bounded total conductance
and their discrepancy tends to zero in that norm, since each
conductance is at most a constant times $\lambda_e A_e$, base labels
are bounded, and in weighted absolute norm the error is bounded by
the original mismatch, $2r$ times crossing mass and the erased shifts.
For the last term use Cauchy and bounded energy.

Let $\varepsilon_j$ be the sum of the absolute deviations of the
retained volume from $C$ and the modified support cost from $nC$.
Choose new thresholds $T'_j\to\infty$ slowly enough that
$T'_j\varepsilon_j\to0$. Discard from the retained selection the
stars with $k_i>T'_j$, using the modified conductance at the origin,
where the factor stays bounded. The additional lost volume $b_j$
satisfies $T'_j b_j\to0$ by uniform integrability. Erasing the
corresponding shifts again preserves vanishing discrepancy.
Choose a chord scale $t_j>0$ with
$\varepsilon_j+b_j=o(t_j)$ and $T'_j t_j\to0$.
Use only retained volumes in the Taylor lower bound and the total
new volume in the capacity upper bound. Thus any new sites with
uncounted volume are harmless. For corrections of energy norm
$O(t_j)$ the dual mismatch $o(1)$ costs $o(t_j)$ in the pairing,
and the quadratic Taylor error is $O(T'_j t_j^2)=o(t_j)$.
This gives the routing and chord comparisons for the modified graph.
The uniform energy bound suffices in every cut and routing estimate,
and the transverse radius constant $c_K$ depends only on the support
cost bound and dimension.
Microscopic and fixed macroscopic data persist. Away from pressure
$y$ the new limiting stress dominates the old one. Indeed deleted
fractions had an endpoint near $y$, hence contribute negligibly away
from it by current-weighted mismatch on bounded lengths and the
long-wire estimate on spatial compact sets. Erased shifts have
vanishing current-weighted norm by Cauchy. New links contribute
positive stress. This justifies using the extended comparison for
all original support points away from $y$.

Let $l\uparrow s_*$. At pressure $y$ the original disk inequality
already gives $v=0$. At all nearby labels the comparison with $x_*$
gives $\tau h\ge (c_K A-|z-y|)|v|$. Comparison also with the origin
gives $v=h=0$ on $-s_*<\tau<0$. Every other sufficiently near
macroscopic arm has $h>0$ and hence $\tau\ge0$. It lies strictly
forward except possibly at an endpoint, because its length is
positive. There are therefore points of these arms with
$\tau'>0$, $h'\downarrow0$ and $\tau'\to0$ by coalescence.
At $\tau=0$ monotonicity against these gives
$h\le(1+K_0|z-z'|)h'\to0$, excluding even the endpoint exception.
At $\tau>0$, if $h=0$ then $v=0$ and the same comparisons give
$\tau-\tau'\le K_0\tau' |z-z'|$, impossible. The microscopic
assertion follows from its original strict height off the null axis.
Shrink $U$ so these comparisons also hold on its closure and no
other centroid of the initial star belongs to its closure.
\end{proof}

\subsubsection{Dyadic Lipschitz arrival times}
\label{ar:subsubsec:dyadic-arrival}

\begin{proof}[Proof of Theorem~\ref{ar:thm:no-singletons}]
Suppose for contradiction that a singleton $(X, u, L, A, y)$ exists with $y$ interior, and fix $U$, $K_0$, $S$, and $(\tau, v, h)$ as in Proposition~\ref{ar:prop:extended-stem}. Let $\lambda := u^{\mathsf{T}} \Sigma u$ be the axial stress measure, and fix a smooth cutoff $0 \le \psi \le 1$ supported in $U$ with $\psi \equiv 1$ near $y$.

\emph{Step 1: Axial flux lower bound.}
For $g\in C_c^\infty(\R)$ first multiply $Y=u\psi(z)g(\tau)$ by a smooth
transverse cutoff $\chi_R(|v|)$ increasing to one, equal to one for
$|v|\le R$ and zero for $|v|\ge 2R$, with derivative $O(1/R)$.
Its derivative costs $O(R^{-1}\|g\|_\infty\tr\Sigma(\{|v|\ge R\}))$,
and the grouped star terms converge by summability.
Testing~\eqref{ar:eq:joint-id} and letting $R\to\infty$ shows that the pushforward of $\psi\lambda$ to the $\tau$-line has distributional derivative given by the projection of $(Pu)\cdot D\psi$ against $\mu_0$ plus macroscopic atoms $\sum_{f \text{ at } i}(u\cdot w_f)\psi(z_f)$ at center times $\tau_i$ (a finite signed measure, since balance at each star bounds each atom by $\|D\psi\|_\infty \sum_{f \text{ at } i} A_f d_i$, and $\sum A_f d_i < \infty$). For $\tau < 0$, the only contribution is $+A\delta_{-s_*}$, and by Proposition~\ref{ar:prop:extended-stem} there is no atom at $\tau = 0$. Since the measure is finite, its BV density vanishes for $\tau < -s_*$, equals $A$ on $(-s_*, 0)$, and has right limit $A$ at $\tau = 0$. Hence for every sufficiently small $T \in (0, s_*/2)$,
\begin{equation}
\label{ar:eq:flux-lower}
  \int_{0 < \tau < T} \psi\,d\lambda \ge \frac{A T}{2}.
\end{equation}
By the current cut bound, the projection of $\lambda$ (without cutoff) to the $\tau$-line is bounded above by $C_*\,d\tau$.

\emph{Step 2: Dyadic Lipschitz arrival times and smoothed weight $G$.}
Fix $B > 3K_0$ and small $T \in (0, s_*/2)$. For each integer $k \in \Z$, define the $BT$-Lipschitz function
\[
  a_k(z) := \min\Bigl(T,\; \inf\bigl\{\tau' + B T |z - z'| : (x',z') \in \overline S,\; z' \in \overline{U},\; 0 \le \tau' \le T,\; h(z') \ge 2^k\bigr\}\Bigr),
\]
taking $\inf\emptyset = +\infty$. The comparison inequalities extend
to the closure by continuity. The cone bounds $v'$ on the indicated
closed set, so every nonempty infimum is attained.
At every support point $(x,z) \in S$ with $0 < \tau < T$ and $z \in U$,
\begin{equation}
\label{ar:eq:ak-brackets}
  \tau < a_k(z) \implies h < 2^k, \qquad\qquad 2^k > 2h \implies \tau < a_k(z).
\end{equation}
Indeed, the first implication tests the infimum with $(x,z)$ itself. For the second, if some competitor $(x',z')$ with $h' \ge 2^k > 2h$ satisfied $\tau' + BT|z - z'| \le \tau$, then $\tau' < \tau$ (since $\tau' = \tau$ forces $z' = z$, contradicting $h' > 2h$), and monotonicity with Proposition~\ref{ar:prop:extended-stem} gives
\[
  (\tau - \tau')(h' - h) \le |v - v'|\,|z - z'| \le K_0 T (h + h') |z - z'|,
\]
contradicting $h' - h > (h + h')/3$ and $B > 3K_0$.

Convolving $a_k$ with a smooth nonnegative kernel of radius $\varepsilon$ and subtracting $BT\varepsilon$ produces smooth $BT$-Lipschitz minorants $a_{k,\varepsilon} \le a_k$ converging uniformly to $a_k$. Let $p_\varepsilon \in C^\infty(\R)$ be nondecreasing with $p_\varepsilon \equiv 0$ on $(-\infty, 0]$, $0 \le p_\varepsilon' \le 1$, and $p_\varepsilon' \equiv 1$ on $[\varepsilon, \infty)$. For finite $N \ge 1$, put
\[
  G(\tau, z) := \eta(\tau)\,\psi(z) \sum_{k=-N}^N 2^{-k} p_\varepsilon\bigl(a_{k,\varepsilon}(z) - \tau\bigr),
\]
where $\eta \in C^\infty(\R)$ satisfies $0 \le \eta \le 1$, $\eta \equiv 1$ on $[0,\infty)$, and $\eta \equiv 0$ on $(-\infty, -T]$. Then $G \equiv 0$ for $\tau \ge T$. By~\eqref{ar:eq:ak-brackets}, at any $(x,z) \in S$ with $0 < \tau < T$, every active summand (and derivative) has $2^k > h$, and $\sum_{2^k > h} 2^{-k} \le 2/h$, yielding constants independent of $N, \varepsilon, T$:
\begin{equation}
\label{ar:eq:G-bounds}
  h G \le C T, \qquad 0 \le -h\,\partial_\tau G \le C, \qquad h |D_z G| \le C T.
\end{equation}
Similarly, at a fixed time $\tau \in (0,T)$, for $(x_f, z_f) \in S$ and any pressure $z'$ (not necessarily in $U$), keeping only summands positive at $z_f$ and using their $CT$-Lipschitz bound yields the one-sided star comparison
\begin{equation}
\label{ar:eq:G-star}
  h_f\bigl[G(\tau, z_f) - G(\tau, z')\bigr]_+ \le C T |z_f - z'|.
\end{equation}
Moreover, at every $(x,z) \in S$ with $0 < \tau < T$ and $\psi(z) > 0$, choosing $k$ with $2h < 2^k \le 4h$ gives $a_k(z) - \tau > 0$ by~\eqref{ar:eq:ak-brackets}, so for $N \ge |k|$ and all small $\varepsilon > 0$ we have $p_\varepsilon'(a_{k,\varepsilon}(z) - \tau) = 1$, whence
\begin{equation}
\label{ar:eq:G-liminf}
  \liminf_{N \to \infty,\;\varepsilon \downarrow 0} \bigl(-h\,\partial_\tau G(\tau, z)\bigr) \ge \frac{\psi(z)}{4}.
\end{equation}

\emph{Step 3: Weighted microscopic volume and macroscopic endpoint bounds.}
Set $E := \int G^2\,Q : d\Sigma$. We claim that with constants independent of $N, \varepsilon, T$,
\begin{equation}
\label{ar:eq:vol-arm}
  \int G\,d\mu_0 \le C\sqrt{E}, \qquad\qquad
  B_G := \sum_{0 < \tau_i < T,\, z_f \in U} G(\tau_i, z_f) A_f b_f d_i \le C\sqrt{E} + C T D(T),
\end{equation}
where $b_f := |Q u_f|$ and $D(T) := \sum_{0 < \tau_i < T,\, z_f \in U} A_f d_i \to 0$ as $T \downarrow 0$ (summability $\sum A_f d_i < \infty$ follows by Cauchy--Schwarz from $\sum A_f d_i^2 / L_f < \infty$ and $\sum A_f L_f \le 2$ in the selected estimates).

For the first bound in~\eqref{ar:eq:vol-arm}, tracing the centroid identity at each selected finite vertex against $Q$ yields $(n-1)V_i \le d_i \sum_{e \text{ at } i} |Q w_{ie}|$. For fixed $N,\varepsilon,T$ first use $G\chi_R(|v|)$ in the estimate
below, so its square is compactly supported for vague convergence
of the stresses. Then let $R\to\infty$ by monotone convergence.
Holding this localized weight fixed and omitting from the microscopic tail vertices with diameter $> \eta$, an incident edge longer than $\eta$, or an incident pressure mismatch $> \eta$ removes negligible mass as the initial macroscopic list grows at fixed $\eta$ and then $\eta\downarrow0$ (by the selected estimates, the pyramid bound $n V_i \le d_i |w_{ie}|$, total energy, and current-weighted mismatch). For long edges first restrict to diameter at most an arbitrarily small $\delta_0$ and bound the loss by $2\delta_0/(n\eta)$ as in the spatial tube estimate. On the remaining vertices, $G$ differs from its values along each incident interpolated edge by $O_G(\eta)$; applying Cauchy--Schwarz with the uniformly bounded $\sum_{\mathrm{sel}} d_i^2 \sum_{e \text{ at } i} c_e$ and the $G^2$-weighted transverse segment energy (counting each edge at most twice), passing to the graph limit, and sending $\eta \downarrow 0$ eliminates the $O_G(\eta)$ error and gives $\int G\,d\mu_0 \le C\sqrt{E}$.

For the second bound in~\eqref{ar:eq:vol-arm}, each limiting macroscopic arm of original length $L_f$ carries constant pressure $z_f$ and obeys the cone at both endpoints, giving $b_f L_f \le K_0 h_f(2T + L_f)$. If $L_f \le T$,~\eqref{ar:eq:G-bounds} makes $G(\cdot, z_f)$ $C/h_f$-Lipschitz in time along the arm (vanishing past $T$), so $G(\tau_i, z_f) \le \operatorname{avg}_{\mathrm{arm}} G + C L_f / h_f$, and multiplying by $b_f$ gives $b_f G(\tau_i, z_f) \le b_f \operatorname{avg}_{\mathrm{arm}} G + C T$; if $L_f > T$, then $b_f \le 3K_0 h_f$ and~\eqref{ar:eq:G-bounds} directly give $b_f G(\tau_i, z_f) \le C T$. Summing the $CT$ errors yields $C T D(T)$, while applying Cauchy--Schwarz to the arm averages against $\sum A_f d_i^2 / L_f < \infty$ and $\sum A_f L_f b_f^2 \operatorname{avg}_{\mathrm{arm}}(G^2) \le 2E$ yields $C\sqrt{E}$.

\emph{Step 4: The two joint tests and contradiction.}
First test~\eqref{ar:eq:joint-id} with $Y = v G^2$ (cutting off at large spatial radius if needed; the cone confines the active support). The spatial derivative gives $E$ plus a cross term bounded by $C T \sqrt{T E}$ (since $|v||\partial_\tau G| \le K_0 T h |\partial_\tau G| \le C T$ on $\{0 < \tau < T\}$, $v = 0$ on $\tau \le 0$, and $\lambda$ has mass $O(T)$ on $\{0 < \tau < T\}$). The microscopic term is bounded by $C T^2 \int G\,d\mu_0 \le C T^2 \sqrt{E}$ by $|v||D_z G| \le C T^2$ and~\eqref{ar:eq:vol-arm}. At each contributing macroscopic star $i$, let $m_i := \min_f G(\tau_i, z_f)$; subtracting $m_i^2$ from every $G_f^2$ by balance and using~\eqref{ar:eq:G-star}, $|v_i| \le K_0 T h_f$, and $|z_f - z_{f'}| \le d_i$ gives $|v_i|(G_f^2 - m_i^2) \le C T^2 G_f d_i$, while pairing with transverse $v_i$ contributes a factor $A_f b_f$. By~\eqref{ar:eq:vol-arm},
\begin{equation}
\label{ar:eq:E-T3}
  E \le C T\sqrt{T E} + C T^2\bigl(\sqrt{E} + T D(T)\bigr) \implies E \le C' T^3.
\end{equation}

Next test~\eqref{ar:eq:joint-id} with $Y = u h G$. The spatial term is $\int_{0 < \tau < T} h\,\partial_\tau G\,d\lambda$ since $h=0$ for $-s_*<\tau<0$ on the active support and
$\lambda(\{\tau=0\})=0$ by the projection bound in Step~1. The microscopic pressure derivative contributes $G|Pu|^2 + h(Pu)\cdot D_z G$, bounded in integral by $C\int G\,d\mu_0 + C T m(T)$ using~\eqref{ar:eq:G-bounds}, where $m(T) := \mu_0\{0 < \tau < T,\, z \in \operatorname{supp}\psi\} \to 0$ as $T \downarrow 0$ since $\mu_0$ is finite and the open slabs shrink to $\emptyset$. At each macroscopic star $i$, writing $G_f = m_i + (G_f - m_i)$ and using the centroid identity gives
\[
  \sum_{f \text{ at } i} (u\cdot w_f) h_f G_f = m_i V_i |P_i u|^2 + \sum_{f \text{ at } i} (u\cdot w_f) h_f (G_f - m_i).
\]
By the transverse centroid trace $(n-1)V_i \le d_i \sum_f A_f b_f$ and $m_i \le G_f$, the first sum is bounded by $B_G/(n-1)$; by~\eqref{ar:eq:G-star}, the second sum is bounded in absolute value by $C T D(T)$. The original singleton contributes zero (as $h(y) = 0$) and the terminal term vanishes (as $\operatorname{supp}\psi\subset\operatorname{int} K$). Combining~\eqref{ar:eq:vol-arm} and~\eqref{ar:eq:E-T3} yields
\[
  \int_{0 < \tau < T} (-h\,\partial_\tau G)\,d\lambda
  \le C\bigl(T^{3/2} + T m(T) + T D(T)\bigr) = o(T)
\]
uniformly in $N$ and $\varepsilon$. Since $-h\,\partial_\tau G \ge 0$ on $\{0 < \tau < T\}$, Fatou's lemma with~\eqref{ar:eq:G-liminf} and~\eqref{ar:eq:flux-lower} gives
\[
  \frac{A T}{8} \le \frac{1}{4}\int_{0 < \tau < T} \psi\,d\lambda
  \le \liminf_{N \to \infty,\;\varepsilon \downarrow 0} \int_{0 < \tau < T} (-h\,\partial_\tau G)\,d\lambda
  = o(T),
\]
a contradiction for sufficiently small $T > 0$. Thus no interior singleton exists, completing the proof.
\end{proof}

\subsection{Filling the simplices}\label{gc:sec:fill}
We finish the measure assertion of Theorem~\ref{gc:thm:moment}.
At a boundary centroid $y$ the transverse disk forces every supporting
unit normal to be parallel to the facet direction $u$. Since the
simplex extends strictly inward, only $u$ is possible. The entire
facet lies in the support plane and an opposite partner would extend
outside $K$. Every other sufficiently nearby centroid would have
strictly positive $u$-height by Proposition~\ref{ar:prop:cone}, which
is impossible. The same holds for almost every microscopic point by
the arm comparison. Thus \eqref{gc:eq:coarse} has just the contribution
$Au\cdot Y(y)$ on its left for tests near $y$. The terminal atom
there has exactly mass $A$ and direction $u$. There is no hidden
cancellation off $y$, since every supporting normal has positive
pairing with displacement from an interior point.
In particular the areas of these boundary facets are summable.

Spread each such atom into ordinary facet area with the same normal,
obtaining $\Lambda$. Form $V$ by adding to the pressure and plane
marginal of $\mu_0$ ordinary volume on each placed simplex with its
plane. This has mass $C$. The divergence theorem on a simplex
replaces each centroid evaluation by the corresponding facet average.
The differences are summable even face by face, bounded by
$C_Y\sum_i d_i a_i$. For paired facets the differences cancel.
For all others they give precisely the change in terminal measure.
This proves \eqref{gc:eq:variation}. Also each simplex has relative
interior in $\operatorname{int}K$, since an ambient supporting normal
at a relative interior point would be constant on the simplex and
perpendicular to its span, contradicting the transverse disk at any
of its facets.

Take $G$ the closure of the union of these simplices and $\chi\ge0$
as in \eqref{gc:eq:cutoff}. We may use nonnegative smooth extensions
with bounded values and derivatives. Indeed take a smooth extension
vanishing near $G$, add $\delta>0$ and multiply by a compactly
supported nonnegative cutoff equal to one near $K$ and supported
where the sum is positive. Multiply also by a fixed smooth cutoff
between zero and one, zero near $G$ and one outside the neighborhood
where the extension vanishes. The restrictions converge in $C^1(K)$
as $\delta\downarrow0$, so the estimates pass to $\chi$.
Multiply each conductance by $\chi_e$ evaluated at
one translated lifted endpoint and keep the spatial positions fixed,
deleting edges with zero factor. Close at each site by the negative
sum of its new currents. Replacing each evaluation at the other end
by the local one costs $o(1)$ in total closing force by the mismatch
estimate. At selected sites the Taylor estimate leading to
\eqref{gc:eq:coarse} gives closing vectors $-V_iP_i\nabla\chi(p_i)$
up to vanishing total error, since $\chi$ vanishes near all fixed
limiting simplices. Elsewhere the closure equals the old external
load times $\chi(p_i)$ before mismatch. Projecting to $T$ gives
at most the right side of \eqref{gc:eq:cutoff} in the limit.

At a selected site put $u_i=\min_{e\ni i}\chi_e$.
Its projected new volume is at least
$u_i^q V_i\operatorname{Jac}_n(T|_{P_i})^p$.
Indeed remove the balanced list scaled by $u_i$ from the new one.
The remaining list is balanced and has nonnegative support sum,
and proportional parts of an edge add exactly. Moreover
$\sum_I V_i|u_i-\chi(p_i)|\to0$. Fixed macroscopic sites have
all limiting multipliers zero. On the remaining tail with $d_i>1$
use boundedness and \eqref{gc:eq:tail}, since $nV_i\le a_i d_i$.
For $d_i\le1$ the local variation costs at most a constant times
$\sum V_i d_i$, controlled on that tail by the same estimate.
For the endpoint discrepancy use $n V_i\le |w_e|d_i$ for each facet.
Applying the sharp full-dimensional graph inequality after projection
proves \eqref{gc:eq:cutoff}. Keeping the original space and using
the ball capacity gives its unprojected version.

\paragraph{Wall-force interpretation.}
For the caps $K_s$ of Subsection~\ref{gc:sec:corner}, at any
differentiability level $-1<s<1$ of the cap capacity the wall
force in the preceding construction equals $C_n(K_s)'$ when the
hypothesis holds there. Indeed for $a=v\cdot e$, $|v|=1$,
the support function equals one for $a\le s$ and
$sa+\sqrt{1-s^2}\sqrt{1-a^2}$ otherwise. Its continuous level
derivative is precisely the wall coefficient in the decomposition
of $v$ into active normals, including at the edge.
The function $C_n(K_s)^{1/n}$ is an infimum of concave functions
by the network formula, hence locally Lipschitz.
Testing the same sequence at every level $l$ gives
\[
 C_n(K_l)^{1/n}\le
 \frac{\int h_{K_l}(v)\,d\Lambda(x,v)}
      {nC_n(K_s)^{(n-1)/n}}
\]
with equality at $s$. Differentiating this touching bound proves
the identity. Thus for $n=3$ Proposition~\ref{gc:prop:wall} implies
$(\log C_3(K_s))'\le(\log V_3(s))'$ at such nonpositive levels.

\subsection{Averaging over resistance scales}\label{gc:sec:averaged}

\begin{theorem}\label{gc:thm:averaged}
In the setting of Subsection~\ref{gc:sec:moment}, suppose
$\max_i V_i\to0$ and the laws of $k_i$ converge along a subsequence
to a probability $\nu$ on $[0,\infty)$. The conclusions of
Theorem~\ref{gc:thm:moment} hold with no macroscopic simplices if
along some $T\to\infty$ one has
\[
 \int\min(k,T)\,d\nu(k)=o\big((\log T/\log\log T)^2\big).
\]
This includes $\nu((t,\infty))=O((\log t)^a/t)$ for any $a<1$,
in particular weak $L^1$, by integration of the tail.
\end{theorem}
\begin{proof}
In one normalized graph write $\rho$ for its law, $m_i=V_i/M$,
$\epsilon=1-(C/M)^{1/n}$ and $T_j=2^j$ for $1\le j\le N$. Set
\[
 I_j=\{i:V_i>0,\ k_i\le T_j\},\quad
 g_j=T_j[\epsilon+\rho((T_j,\infty))]
       +T_j^{-1}\int_{[0,T_j]} k^2\,d\rho,\quad
 \Gamma=\sum_j g_j>0 .
\]
Use the same distinguished facets at every level. Denote the
resulting cochain $H$ and circulation $Z$ of
Subsection~\ref{gc:sec:moment} by $H_j,Z_j$. Write $(\cdot,\cdot)$
and $\|\cdot\|$ for the resistance inner product and norm.
Then $(Z_j,Y)=\langle H_j,Y\rangle$ on circulations and
$\|Z_j\|^2\le C_*g_j$ by the single-scale clique estimate.
For large deficits this also follows from
$\|H_j\|_{\mathcal R^{-1}}^2\le C_* T_j$.
Put $L=1+\lceil\log_2 N\rceil$. We claim that for some $p_i\in K$,
\[
 \left\|N^{-1}\sum_j H_j-Dp\right\|_{\mathcal R^{-1}}
 \le C_* L\sqrt{\Gamma}/N .
\]

Write $e_i(Y)=\tr((J_iY)^TA_i J_iY)$, bounded by
$C_* k_i\sum_{e\ni i} R_e|Y_e|^2$. Thus
$\sum_j T_j^{-1}\sum_{I_j}e_i(Y)\le C_*\|Y\|^2$ by geometric
summation. For an electrical $Y$ of norm one apply
\eqref{gc:eq:taylor} as in the electrical test, at step
$t_j=\sqrt\Gamma/T_j$. The errors summed over $j$ are at most
\[
 C_*\sum_j\left(\frac{g_j}{T_j t_j}
             +t_j\sum_{I_j}e_i(Y)\right)\le C_*\sqrt\Gamma .
\]
Removing $1-\epsilon$ costs at most $C_*\epsilon\sqrt{T_N}\le C_*\sqrt\Gamma$
by geometric summation. This proves the required bound against
electrical tests, with support term $\sum_i h_K((D^TY)_i)$ after averaging.

For circulations let $A$ be the largest ratio
$\|\sum_{j\in B} Z_j\|^2/\sum_{j\in B}g_j$ over nonempty consecutive
intervals $B$. Fix one such interval. At $j\in B$ put
\[
 U_j=\sum_{\substack{r\in B\\r<j}} Z_r,\qquad
 \alpha_{ij}=\sum_{\substack{r\in B\\r<j}}\mathbf1_{I_r}(i),\qquad
 D_j(Y)=\frac1{T_j}\sum_{I_j}(1+\alpha_{ij})e_i(Y),\qquad
 b_j=\frac1{T_j}\sum_{I_j}\alpha_{ij}^2 k_i^2 m_i .
\]
A star first included at $r\in B$ has $\alpha_{ij}=j-r$ thereafter.
Summing $(1+h)^2 2^{-h}$ for $h\ge0$ gives
\[
 \max_i \alpha_{ij}k_i\le C_* T_j,\qquad
 \sum_{j\in B} D_j(Y)\le C_*\|Y\|^2,\qquad
 \sum_{j\in B} b_j\le C_*\sum_{j\in B}g_j,
\]
charging the last sum to $k_i^2m_i/T_r$ at first inclusion.

For $0<\eta\le\eta_0\le1$ small, vary only the earlier stars by
changing the grounded inverse at $i$ by $-t\alpha_{ij}A_i$,
$t=\eta/T_j$. The clique conductances stay positive and their volume
multiplier is at least $1-C_*t^2\alpha_{ij}^2 k_i^2\ge1/2$.
The retained change $tY$ satisfies
\[
 Y=U_j+\eta B_jY,\qquad
 (B_j Z,Z)=T_j^{-1}\sum_{I_j}\alpha_{ij} e_i(Z)
\]
by the same energy equation, with $B_j$ positive self-adjoint on
circulations. Since $\|B_j\|\le C_*$ and
$\|B_jU_j\|^2\le C_* D_j(U_j)$, inversion gives
$\|Y-U_j\|\le C_*\eta\sqrt{D_j(U_j)}$ and $D_j(Y)\le C_*D_j(U_j)$.
Count the volume change on \emph{all} of $I_j$. Applying
\eqref{gc:eq:taylor} with these multipliers as in the clique estimate
and dividing by $t$ gives
\[
 (Z_j,Y)\le C_*\big[g_j/\eta+\eta b_j+\eta D_j(Y)\big].
\]
By Cauchy and $\|Z_j\|^2\le C_*g_j$ this holds also with $U_j$
in place of $Y$, enlarging the constant.

Now $\sum_{j\in B}D_j(U_j)\le C_* L^2 A\sum_{j\in B}g_j$.
Indeed pad $B$ by zeros to the next power of two and decompose each
strict prefix into at most $L$ disjoint dyadic intervals.
Cauchy in $D_j$ costs one factor $L$. For each occurring interval $I$,
sum over $j$ on the fixed vector $\sum_{r\in I}Z_r$, at cost
at most $C_* A\sum_{r\in I}g_r$. Each $r$ belongs to at most $L$
distinct intervals of this decomposition tree. Expanding the square
on $B$ as $\sum_{j\in B}(\|Z_j\|^2+2(Z_j,U_j))$ therefore gives
$A\le C_*(1/\eta+\eta L^2 A)$. Taking $\eta$ a small constant
divided by $L^2$ gives $A\le C_* L^2$. Orthogonal decomposition and
separation as for \eqref{gc:eq:polar} prove the claim.

Geometric summation gives
$\Gamma\le C_*[T_N\epsilon+\int\min(k,T_N)\,d\rho]$.
Round the hypothesized thresholds down to powers of two. At each
such $N$ take a sufficiently late graph so that $L^2\Gamma=o(N^2)$
and $T_N(\max_i V_i)^{1/n}\to0$, using weak convergence for each
fixed truncation. The averaged offsets are $\theta_i h_{ie}$,
where $\theta_i$ is the fraction of levels selecting $i$ and
$h_{ie}$ is its full centroid offset. Tightness gives
$\sum m_i(1-\theta_i)\to0$. The averaged first moments are
$\theta_iV_iP_i$, and the diameter estimate of
Subsection~\ref{gc:sec:moment} gives
$\sum_{\theta_i>0} a_i d_i^2\le C_*T_N(\max_i V_i)^{1/n}\to0$.
Thus both current-weighted mismatch and total Taylor error vanish.
Pairing with $W$ gives supporting terminal forces in the limit,
with bounded total length since $0\in\operatorname{int}K$.
Telescoping gives \eqref{gc:eq:variation} and the minimum-multiplier
argument of Subsection~\ref{gc:sec:fill} gives both cutoff estimates
with $G=\varnothing$, dropping the vanishing mass at $\theta_i=0$.
For a cutoff nonnegative only on $K$, first add a positive constant
and extend smoothly with bounded derivatives and nonnegative bounded
values, then send the constant to zero.
\end{proof}

\subsection{Sharp density and the pole in the ball}\label{gc:sec:density}
We record the geometric implications of the following two estimates
for a finite measure $V$ on $K$ times the Grassmannian of $n$-planes
with marginal $\mu$. Let $\Lambda$ be a nonnegative finite measure on
pairs $(x,v)$ with $x\in\partial K$, $|v|=1$ and $x\cdot v=h_K(v)$,
and write $\lambda$ for its position marginal. Assume
\begin{equation}\label{gc:eq:variation}
 \int P:DY\,dV=\int v\cdot Y(x)\,d\Lambda
\end{equation}
for all smooth fields. Suppose $G$ is the closure of a union of
$n$-simplices in $K$, each contributing at least ordinary volume to
$\mu$ and having relative interior in $\operatorname{int} K$.
For each $n$-plane projection $T$ and nonnegative smooth $\chi$
vanishing near $G$, suppose
\begin{equation}\label{gc:eq:cutoff}
 n\omega_n^{1/n}\left(\int\chi^q\operatorname{Jac}_n(T|_P)^p\,dV\right)^{1/q}
 \le \int\chi |Tv|\,d\Lambda+\int |TP\nabla\chi|\,dV .
\end{equation}
Assume also the unprojected version with $T=I$, Jacobian one
and $C_n(B^d)$ in place of $\omega_n$.
Here $p=1/(n-1)$ and $q=np$.

\begin{lemma}\label{gc:lem:dense}
Under these hypotheses density at least $\omega_n$ holds on a dense
subset of the mass support and at every interior support point.
On a planar or spherical open face it is at least $\omega_n/2$.
\end{lemma}
\begin{proof}
Test \eqref{gc:eq:variation} with displacement from a point times
a shrinking cutoff, with derivatives of the field uniformly bounded.
This gives $n\mu(\{x\})=0$. At $\mu$-almost every $x$ outside $G$,
$\lambda(B_t(x))\le L_x A(t)$ for all small $t$, where
$A(t)=\mu(B_t(x))$, by differentiation of measures.
Using a thin radial ramp in \eqref{gc:eq:variation} times displacement,
and then in the unprojected cutoff inequality, gives
\[
 n A(t)\le t A'(t)+t L_x A(t),\qquad
 n C_n(B^d)^{1/n} A(t)^{1/q}\le A'(t)+L_x A(t)
\]
at almost every small radius. Approximate ramps at continuity radii
and use $|P\nabla |z-x||\le1$. The singular part of $dA$ is
nonnegative. Thus $e^{L_x t}A(t)/t^n$ is nondecreasing, and integration
for $A^{1/n}$ from zero shows the density is finite and at least
$C_n(B^d)>0$.

Let $S(x)$ be the conditional mean of $P$ at $x$. At a differentiation
point of $S$, take a locally weak limit $\sigma$ of
$t^{-n}\mu(x+t\,\cdot)$ as $t\downarrow0$. It has
$\sigma(B_R)=\theta(x)R^n$ at every radius, by continuity radii
and squeezing. The rescaled tensor measures converge to
$S(x)\sigma$. The rescaled first variation on bounded sets is
$O(t)$ by the bound on $\lambda$. Thus
$\int S(x):DY\,d\sigma=0$, giving translation invariance in the
range of $S(x)$ by differentiation of translated tests.
If its dimension were $l>n$, packing the unit ball with order
$\rho^{-l}$ disjoint $\rho$-balls centered on the range contradicts
the growth formula. The trace $n$ and eigenvalue bounds $[0,1]$
force $S(x)$ to be a projection $T$. Since the average of
$n-\operatorname{tr}(TP)$ on shrinking balls tends to zero,
compactness gives
$\int_{B_t(x)}\operatorname{Jac}_n(T|_P)^p\,dV=(1-o(1))A(t)$.
Now \eqref{gc:eq:cutoff} and the same integration give
$\theta(x)\ge\omega_n$. On $G$ use the relative interiors of the
individual simplices. Interior stationary monotonicity gives upper
semicontinuity of density by comparison at fixed continuity radii.

At a flat face add the reflected measure, canceling the normal force.
At a spherical face use unit sphere coordinates and add the image
by inversion $I(x)=x/|x|^2$, $DI=\rho O$, $\rho=|x|^{-2}$,
with planes $OPO^T$ and weight $\rho^n$ in an invariant annulus.
Apply \eqref{gc:eq:variation} to $Y+\rho^n(DI)^{-1}Y\circ I$ there.
The radial components cancel at the sphere. The main derivative
of the second field gives $\rho^n(OPO^T):DY(I(x))$, and the remaining
terms are bounded by $C|Y(I(x))|$. Thus the doubled first variation
is bounded by a constant times doubled mass. The same radial test
with this constant gives upper semicontinuity of doubled density.
At a face center its value is twice the original by
$|I(x)-y|=|x-y|/|x|$ for $|y|=1$ and squeezing radii by
$1+O(t)$. Apply the dense bound to conclude.
\end{proof}

\begin{lemma}\label{gc:lem:pole}
In the unit ball suppose \eqref{gc:eq:variation} holds with
nonnegative radial force on the sphere and positive total mass.
If the density is at least $\omega_n/2$ and finite at each point
of the force support, then $\mu(B^d)\ge\omega_n$.
Equality forces ordinary volume on a single equatorial disk.
\end{lemma}
\begin{proof}
The force is nonzero by testing with position, balanced by constant
tests and supported on the mass support by testing locally with
position times cutoffs. At any point $y$ of its support the ball
field of Brendle~\cite{Brendle2012} used in
Theorem~\ref{ch:thm:cap-convexity} is tangent to the sphere with
\[
 P:DW\le n/2-n|P^\perp(x-y)|^2/|x-y|^{n+2}.
\]
Indeed each additional exterior charge has nonpositive plane trace.
The spherical pole cutoff of Theorem~\ref{gc:thm:axis} gives
$n\mu(B^d)/2\ge n\theta(y)$. In equality $P(x-y)=x-y$ almost
everywhere by Fatou. Intersect over a countable dense set of such
$y$ and use balance. Then $Px=x$ and $P$ contains the span $L$ of
the force support almost everywhere. Test with $\Pi_{L^\perp}x$.
The nonnegative trace integrates to zero, so $P=L$ almost everywhere.
There is no sphere mass by testing with $(1-|x|^2)x$ times cutoffs
shrinking to the sphere. Interior stationarity in the fixed plane
then gives constant multiplicity, fixed by the mass.
\end{proof}

Thus \eqref{gc:eq:variation}--\eqref{gc:eq:cutoff} with mass
$C_n(B^d)$ imply equality of that capacity with $\omega_n$.
For a hemisphere add the reflected copy across the central plane,
counting multiplicity. Every active wall component cancels, including
at the rim. The doubled measure has the dense lower bound by the
original dense set. Interior monotonicity and inversion as above give
the required half bound on the sphere, so the original capacity
equals $\omega_n/2$ if the original mass is the capacity.

\subsection{Lower density through edges and limits}\label{gc:sec:closure}

\begin{lemma}\label{gc:lem:weak}
A common lower $n$-density bound $b>0$ almost everywhere for mass
passes to weak limits of plane measures on a common compact set
with uniformly bounded total first variation. The conclusion also
holds locally under local bounds.
\end{lemma}
\begin{proof}
Let $\lambda_j$ dominate the first variation and have mass at most
$L$. Remove centers with $\lambda_j(B_r)>H\mu_j(B_r)$ for some
$0<r<1$ and the exceptional null set. Removed mass is at most
$C_d L/H$. Indeed exhaust rational radii, which suffice by continuity
from below. For a finite list choose bad balls in decreasing radius,
each time covering still uncovered centers. Finitely many suffice
by separation. At a common point the directions to distinct centers
subtend at least $\pi/3$, since the centers are separated by at
least the larger radius. This gives bounded overlap and the estimate.
At retained centers radial monotonicity gives
$\mu_j(B_r)\ge b e^{-Hr}r^n$.
Any weak limit of the retained restrictions is dominated by $\mu$
and misses at most $C_dL/H$ mass. At each of its support points
the ball bound holds for $\mu$ by approximating with retained centers,
using slightly enlarged closed balls and then increasing open radii
from below. Let $H\to\infty$. Locally work on smaller balls with
test radii below the distance to the outer boundary.
\end{proof}

\paragraph{Growth near intersections.}
For a fixed polytope satisfying \eqref{gc:eq:variation} with the
dense bound of Lemma~\ref{gc:lem:dense}, let $\delta(x)$ be distance
to the relative boundary of the face whose relative interior contains
$x$, infinite at a vertex. Include the body itself as a face.
Up to $\min(r_0,c\delta(x))$ only facets containing the face meet
$B_r(x)$ for uniform positive $r_0,c$. Indeed each nonactive
inequality has constant positive slack or slack at least the
restricted gradient norm times $\delta(x)$. Thus the force pairs
to zero with displacement from $x$ there, giving ordinary radial
monotonicity. For a fixed spherical cap use the three strata given
by the open interior, open faces and rim. At a rim center $x$ use
the field
\[
 z-x-|z-x|^2(z-p)/(2c_0),\qquad B_{c_0}(p)\subset K .
\]
Its pairing with each generating normal is nonpositive, since
$(z-x)\cdot v$ for a generating normal is at most $|z-x|^2/2$
and $(z-p)\cdot v\ge c_0$. This also works on a single smooth face
at radii missing the other face. Radial testing gives
$(n-Cr)A(r)\le(r+Cr^2)A'(r)$, hence monotonicity with a factor
$e^{C'r}$. The admissible radius is uniformly bounded below on
the rim, and on each open face is at least a fixed multiple of
distance to the rim near it by transversality.

In both settings density exists and is upper semicontinuous on each
stratum. For all support centers and sufficiently small radii,
\begin{equation}\label{gc:eq:growth}
 c_1r^n\le\mu(B_r(x))\le C r^n,\qquad \lambda(B_r(x))\le C r^{n-1}.
\end{equation}
For the upper bound proceed by increasing stratum dimension,
starting at vertices or the rim. At radii at least $c\delta$
compare with a nearest point of a lower stratum at radius at most
$(1+1/c)r$. Propagate down by monotonicity. This upper bound holds
also outside the support. For the lower bound start at a dense good
point within $r/4$, with arbitrarily small ball ratio at least
$\omega_n/2$. Enlarge by monotonicity toward scale
$h=r/[4(1+1/c)]$ until reaching that scale or the admissible radius.
If still below $h$ move to a nearest lower stratum and increase the
radius by the distance moved, losing at most a factor $(1+1/c)^n$
in ratio each time. After at most $d$ moves the radius is between
$h$ and $(1+1/c)h$ and bounds the total displacement. Exponential
factors remain bounded. This proves the lower bound. The force
bound follows by testing with $z-p$ times a cutoff on the doubled
ball since $(z-p)\cdot v\ge c_0$. This also gives
$\operatorname{supp}\lambda\subset\operatorname{supp}\mu$.

\paragraph{Full density almost everywhere on a polytope.}
We prove the bound $\omega_n$ by descending face dimension. If the
support lies locally in the stratum use upper semicontinuity and the
dense bound. Otherwise take $y$ in the relative interior of a face
with direction space $E$, at which the restriction of $\mu$ to
the stratum has relative density one. This covers almost every mass
point of that stratum. Translate $y$ to zero. Locally the body is a
cone with lineality $E$. Put $Q=\Pi_{E^\perp}$. By
\eqref{gc:eq:growth} the mass off $E$ in $B_r$ is $o(r^n)$ and the
maximum support height $|Qx|$ there is $o(r)$, since a higher point
would give a disjoint ball of comparable mass off $E$ in $B_{2r}$.

For integers $j\to\infty$ choose $r_j\downarrow0$ with heights at
most $r_j/(100j^2)$ in $B_{r_j}$. Start at a positive-height support
point in the quarter ball and, while possible, move from height $H$
to a point within $2jH$ of height greater than $(1+1/j)H$.
Geometric increase bounds total movement by $2j(j+1)$ times the
largest previous height. The procedure thus terminates in the ball.
At the last point $x_j$ of height $H_j$ dilate by $H_j^{-1}$ about
$(I-Q)x_j$, scaling mass by $H_j^{-n}$ and force by $H_j^{1-n}$.
A locally weak limit exists by \eqref{gc:eq:growth}, satisfies
\eqref{gc:eq:variation} in the cone and has marginal $\rho$ supported
in $|Qx|\le1$. Along a subsequence $Qx_j/H_j\to a$ with
$a\in E^\perp$, $|a|=1$, and for every $R>0$
\[
 \rho(B_R(a))\ge c_1 R^n,\qquad \rho(B_R(0))\le\theta(y)R^n .
\]
For the second bound use monotonicity at the recentered points up
to a fixed small continuity radius at $y$, then decrease that radius
to zero. The first uses slightly smaller closed balls and the growth
bound. Off $E$, Lemma~\ref{gc:lem:weak} and the induction hypothesis
give lower density $\omega_n$ at almost every mass point of $\rho$,
since the neighboring strata there have larger dimension.

Put $L=a+E$. For $h<1$ sufficiently close to one and
$w\in L$, the function
\[
 R^{-n}\int_{B_R(w)}\psi_h\,d\rho,\qquad
 \psi_h(x)=(a\cdot x-h)_+/(1-h)
\]
is nondecreasing. Indeed on the support with $a\cdot x>h$ we have
$|Qx-a|^2\le2(1-a\cdot x)$, so all active facets contain $L$.
The limiting force lies on the mass support by testing locally with
the negative of an interior cone vector. Thus both $x-w$ and $a$
pair to zero with the force wherever the test is active.
Test with $\psi_h(x)(x-w)\eta(|x-w|)$ for a decreasing nonnegative
radial cutoff. The extra derivative contribution is nonnegative,
since testing with $D\psi_h$ times the primitive
$\int_{|x-w|}^\infty t\eta(t)\,dt$ identifies it with the integral
of that primitive times $P:D^2\psi_h\ge0$. Use smooth convex
approximations vanishing up to $h$. Radial monotonicity follows.
At $w=a$ the weighted ratio is at least $c_1$ by continuity at the
center. As $h\uparrow1$ the weights tend on the support to the
indicator of $L$, giving $\rho(L\cap B_R(a))\ge c_1 R^n$.
Choose a point of $L$ with lower density $\omega_n$, possible since
$L$ misses $E$. Applying the same test there gives
$\rho(B_R(w))\ge\omega_n R^n$. Comparison with $B_{R+|w|}(0)$
as $R\to\infty$ gives $\theta(y)\ge\omega_n$.

\paragraph{Half density almost everywhere on a cap.}
At almost every rim point for mass the restriction to the rim has
relative density one. The same argument applies with $E$ the tangent
space to the rim, height the distance to the rim and centers the
nearest rim points. Indeed \eqref{gc:eq:growth} again gives
$o(r)$ maximum height, and the scaled rim and faces converge on
compact sets to $E$ and the faces of a wedge. The resulting unit
height point $a$ has lower density $\omega_n/2$. To see this,
away from the limiting edge use interior monotonicity or the doubled
measures at the single nearby face. The scaled inversion becomes
reflection, with first variation bounded by $O(H_j)$ times doubled
mass locally. At the approximating centers doubled density is at
least $\omega_n$ by Lemma~\ref{gc:lem:dense}. Pass the ball bounds
to the limit, then halve on the wall.
Apply the convex weight test directly at $a$. Only faces containing
$a+E$ can be active for $a\cdot x>h$ close to one, as before.
Since $\psi_h\le1$ on the support this gives
$\rho(B_R(a))\ge(\omega_n/2)R^n$, and the same upper comparison
proves the half bound at $y$. This assertion concerns mass and
does not require every rim point to have half density.

\begin{corollary}\label{gc:cor:closure}
Suppose \eqref{gc:eq:variation}--\eqref{gc:eq:cutoff} hold with
mass $C_n(K)$ for each of a sequence of polytopes tending to the
unit ball in fixed dimension. Then $C_n(B^d)=\omega_n$.
If instead the bodies are caps $K_{s_j}$, $-1<s_j\le1$,
with $s_j\to a\in\{0,1\}$,
then $C_n(K_s)=V_n(s)$ for all $-1<s\le a$.
\end{corollary}
\begin{proof}
A common interior ball gives uniformly bounded force by
\eqref{gc:eq:variation} applied to displacement from its center.
Take weak limits. The mass is the limiting capacity by continuity
and the force remains supporting by convergence of support functions.
By Lemma~\ref{gc:lem:weak} the mass has lower density almost everywhere
at least $\omega_n$ for polytopes and $\omega_n/2$ for caps.
Interior support points have density at least $\omega_n$ also in
the cap case by passing interior monotonicity at converging centers.
For $a=0$ add the reflected copy. At the rim supporting directions
are nonnegative combinations of the radius and the wall normal,
so the wall force cancels. The doubled measure has full interior
lower density also on the open wall, by doubling the almost everywhere
half bound there and using interior upper semicontinuity.
At $a=1$ or for polytopes simply use the limit. In each case inversion
gives the spherical half bound by upper semicontinuity, using the
interior bound and the almost everywhere half bound on the sphere.
Apply Lemma~\ref{gc:lem:pole}. This proves equality for the limiting
ball or hemisphere by the axial plane upper bound. Finally
$V_n(s)-C_n(K_s)$ is nonnegative and nondecreasing in $s$ by the cut
inequality and the same axial test on each intervening slab.
\end{proof}

\subsection{Triangulated bases and the number of terminals}\label{gc:sec:terminals}
A terminal is a marked leaf with a nonzero external load.
The following result distinguishes preservation of the supremum
from preservation of the limiting first moment.

\begin{theorem}\label{gc:thm:terminals}
Let $D$ be an $n$-polytope with interior, $n\ge3$, and
$K=D\times[-R,R]^m$ for $R$ sufficiently large. Allow $m=0$.
There is an exact finite simplex minimizer satisfying the limiting
first moment as a constant sequence. Every minimizing simplex
sequence with this moment and at most $B$ terminals gives coverings
of the facets of $D$ by at most $B$ closed $(n-1)$-simplices in
total with disjoint relative interiors on each facet.
Such a sequence with at most one outward normal load per facet of
$K$ exists exactly when every facet of $D$ is a simplex.
For the three-dimensional cube the minimum terminal count is twelve.
\end{theorem}

\begin{proof}
Choose $R$ so Theorem~\ref{gc:thm:thick} applies also at $R/2$ after
a common translation and dilation. Both capacities equal $|D|$,
which also holds in full dimension. Write $P_0$ for the base plane
and $N$ for its orthogonal complement. Along the sequence with
$R_K=nM$ and $M\to|D|$, testing the smaller box gives
\[
 nM-(R/2)\sum_\ell|\Pi_N f_\ell|_1
       \ge n |D|^{1/n}M^{(n-1)/n}.
\]
Thus the limiting force directions all lie in the base plane.
In \eqref{gc:eq:variation} test with $\Pi_N x$ to obtain
$P=P_0$ almost everywhere. The force lies over $\partial D$.
Over the open base, tests in base directions multiplied by any
smooth function of the transverse variable show
$\mu=dx\,d\sigma(y)$ by vanishing distributional derivatives.
No mass lies over a base facet of normal $v$ and level $h$.
Indeed test with $v(v\cdot x-h)\chi((v\cdot x-h)/\epsilon)$,
$\chi$ smooth compactly supported and one near zero.
The field tends uniformly to zero with bounded derivatives and
its trace on $P_0$ tends to the facet indicator.
Thus $\sigma$ is a probability. At a point $(x,y)$ over the open
base the density is $\omega_n\sigma(\{y\})$ by integration of
horizontal disks. The dense set in Lemma~\ref{gc:lem:dense}
gives one point with density at least $\omega_n$. Hence $\sigma$
is a single unit atom at some $y_0$.

The limiting force is ordinary oriented facet area on
$\partial D\times\{y_0\}$ by the divergence theorem.
There is only one possible base normal on relative facet interiors,
and supporting unit normals cannot cancel on lower strata because
their pairing with displacement from a fixed interior point is
uniformly positive. Before the redistribution of the terminal
measure there are at most $B$ atoms by compactness. Each either
persists or becomes area on one simplex facet with unchanged direction.
The final measure has no atoms, so all have been redistributed.
Positivity and density one imply the claimed coverings, with a
different direction required for every distinct base facet.

For attainment give the vertices of $D$ generic heights. The lower
convex hull interpolates a convex piecewise affine function whose
maximal affine cells are simplices, since finitely many linear
conditions exclude $n+2$ coplanar lifts above a spanning set.
Put a site at the gradient of each cell. Across a common facet the
gradient jump is perpendicular to the facet by continuity and strictly
outward by convexity and maximality. Set conductance equal to facet
area divided by jump length. At each boundary simplex facet attach
a marked leaf one unit outward with conductance the facet area and
load the outward area vector. Balance follows from the divergence
theorem. The graph is connected by generic segments crossing only
facet interiors. Its mass is $|D|$, cost $n|D|$, and all its positive
sites have finite local factors. No simplex facet of $D$ can be
subdivided since no vertices were added.

For $[-1,1]^n$ use the $n!$ simplices given by ordering the coordinates.
Take site coordinates in each order equal to a fixed strictly increasing
tuple. The adjacent swaps give exactly the required outward directions,
with two exterior terminals per simplex. For $n=3$ this realizes twelve,
and the six squares require two triangles each. The single load per
facet construction for the unrestricted supremum therefore cannot
in general supply the limiting first moment.
\end{proof}

\subsection{From graph capacity to the scalar inequality}
\label{gc:sec:transfer}

\begin{proposition}\label{gc:prop:transfer}
For any smooth compact immersed $\Sigma^n$ in $\mathbb R^d$, $n\ge2$,
with smooth boundary possibly empty and smooth $f\ge0$, one has
\[
 n C_n(B^d)^{1/n}\left(\int_\Sigma f^q\,d\mu\right)^{1/q}
 \le \int_\Sigma |\nabla^\Sigma f+fH|\,d\mu
          +\int_{\partial\Sigma} f\,d\sigma,\qquad q=\frac n{n-1}.
\]
In particular $C_n(B^d)=\omega_n$ implies \eqref{ip:eq:mss}.
This is a sufficient condition. We claim no converse.
\end{proposition}
\begin{proof}
Take $f>0$ and work componentwise in the induced metric.
Use the Voronoi construction in the proof of
Theorem~\ref{tl:thm:surface-tree}, with cubical coordinate lattices
of mesh $\varepsilon$ in dimension $n$. Use distances on a smooth
extension and clip cells $\Omega_i$ to the parameter manifold.
Separation, covering and the generic tie argument are unchanged.
There are $O(\varepsilon^{-n})$ sites of uniformly bounded degree,
of which $O(\varepsilon^{1-n})$ meet the exceptional strip of
width $O(\varepsilon)$ along the chart seams and boundary.
For sites $x_i,x_j$ sharing a face $F_{ij}$ of positive area set
\[
 X_i=X(x_i),\quad c_{ij}=\frac{1}{d(x_i,x_j)}\int_{F_{ij}} f\,dS,
 \quad w_{ij}=c_{ij}(X_j-X_i),\quad b_i=-\sum_j w_{ij}.
\]
Here $b_i$ is the external load. In normal coordinates $z$ at the
intrinsic midpoint let $v$ point along the geodesic from $i$ to $j$
and let $\eta$ be the outward conormal of $\Omega_i$ on the face.
As in \eqref{tl:eq:voronoi-flux}, the bisector has slope
$O(\varepsilon^2)$ over $v^\perp$ and the face has area
$O(\varepsilon^{n-1})$. The midpoint expansion gives
\[
 \int_{F_{ij}} f\,\partial_\eta X\,dS-w_{ij}
 =f(0)D^2X(0)\left[\int_{F_{ij}}z\,dS,v\right]+O(\varepsilon^{n+1}).
\]
The error is always $O(\varepsilon^n)$. At ordinary sites it is
uniformly $o(\varepsilon^n)$. Indeed after rescaling and taking
a subsequence the local sites converge to a translated lattice
in orthonormal coordinates, with only boundedly many neighbors
to compare. Face indicators on the limiting bisector converge
almost everywhere since the other ties lie in finitely many
proper hyperplanes there. Reflection about the midpoint preserves
the lattice and interchanges the pair, so the limiting face has
zero first moment. Dominated convergence gives the improvement,
including faces of vanishing rescaled area.
Summation and the divergence theorem now yield
\[
 \sum_i |b_i|\le
 \int_\Sigma |\operatorname{div}_\Sigma(f\nabla^\Sigma X)|\,d\mu+
 \int_{\partial\Sigma}f|\partial_\nu X|\,d\sigma+o(1).
\]
The divergence is $dX(\nabla^\Sigma f)+fH$ and $|\partial_\nu X|=1$.

At each ordinary site choose $P_i=dX(T_{x_i}\Sigma)$.
Under the isometric identification with the tangent space, the
projected list divided by $\varepsilon^{n-1}$ converges along the
same subsequences to the facet area vectors of the limiting lattice
Voronoi cell multiplied by the limiting weight. The rescaled closing
load tends to zero by balance of those vectors. The cell volumes
divided by $\varepsilon^n$ converge to the lattice cell volume by
the same finite comparisons. Continuity of the list volume in
Subsection~\ref{gc:sec:networks} and homogeneity of degree $q$ give
$V_i=f(x_i)^q\mu(\Omega_i)+o(\varepsilon^n)$ uniformly there.
Exceptional cells have total volume $O(\varepsilon)$ and contribute
nonnegative graph volume. Thus $\liminf M\ge\int_\Sigma f^q\,d\mu$.
Apply the defining capacity bound and pass to the limit. Finally
replace any nonnegative $f$ by $f+\delta$ and send $\delta\downarrow0$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}